\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{bm}
\usepackage{booktabs,array,longtable}
\usepackage{etoolbox}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[final]{microtype}
\usepackage{url}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  bookmarksnumbered=true,
  pdftitle={A Moderate Threshold for Positive Metric Entropy of the Standard Map},
  pdfauthor={}
]{hyperref}

\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\_\do\/\do\.\do\0\do\1\do\2\do\3\do\4\do\5\do\6\do\7\do\8\do\9\do\a\do\b\do\c\do\d\do\e\do\f}

\allowdisplaybreaks
\makeatletter
\renewcommand{\@pnumwidth}{2.2em}
\renewcommand{\@tocrmarg}{3.1em}
\makeatother

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}

\newcommand{\TT}{\mathbb{T}}

\newcommand{\EE}{\mathbb{E}}
\newcommand{\DD}{\mathbb{D}}

\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\leanunderscore}{\textunderscore\allowbreak}
\newcommand{\lean}[1]{{\ttfamily\let\_\leanunderscore #1}}
\newcommand{\leanid}[1]{{\ttfamily\let\_\leanunderscore #1}}
\newcommand{\leanmod}[1]{{\ttfamily\let\_\leanunderscore #1}}

\newcommand{\correspondence}[1]{%
  \par\smallskip{\small\raggedright\setlength{\emergencystretch}{3em}\noindent\emph{Formalization correspondence.} #1\par}\medskip}

\DeclareMathOperator{\opnorm}{op}
\DeclareMathOperator{\Leb}{Leb}
\DeclareMathOperator{\Haar}{Haar}
\DeclareMathOperator{\diam}{diam}

\DeclareMathOperator{\sgn}{sgn}

\newcommand{\blfootnote}[1]{%
  \begingroup
  \renewcommand\thefootnote{}\footnote{#1}%
  \addtocounter{footnote}{-1}%
  \endgroup
}

\title{\vspace{-1.8em}\textbf{A Moderate Threshold for Positive\\ Metric Entropy of the Standard Map}\vspace{-0.8em}}

\author{}

\date{\vspace{-1.6em}}

\begin{document}

\maketitle
\thispagestyle{plain}

\blfootnote{\emph{Provenance note.} This exposition is based on the Lean~4 formalization \texttt{StandardMapModerateThreshold}~\cite{CaoRepo2026}. Section~\ref{sec:provenance} describes the sources and the scope of the checks. Appendix~\ref{sec:appendix-concordance} gives the module concordance.}

\begin{abstract}
\noindent For the standard map $f_k(x,y)=(x+y+k\sin(2\pi x),\,y+k\sin(2\pi x))\pmod 1$ on the unit two-torus with normalized Lebesgue area $m$, we present a Lean~4 proof of an explicit lower bound on metric entropy. For every $k\ge1565/\pi$, or equivalently $K=2\pi k\ge3130$, the entropy in natural logarithms satisfies $0<\log(\pi k)-\frac{11}{1250}\log(2\pi k+4)\le h_m(f_k)<\infty$. As an immediate consequence, the threshold $k_0 = \inf\{b > 0 \mid h_m(f_k) > 0 \text{ for every } k \ge b\}$ for closed positive-entropy rays satisfies $k_0 \le 1565/\pi$. Write $D_n$ for the mean logarithm, in base $M=K+4$, of the operator norm of the $n$-step companion transfer matrix. The entropy identity and a one-step Jensen bound reduce the problem to proving $D_1-D_n/n<11/1250$ for every $n\ge1$. Subadditivity permits a reduction to a starting length and a first crossing of the loss bound. The starting lengths are $60{,}000$ for $3130\le K\le10000$ and $300{,}000$ for $K\ge10000$. A tridiagonal determinant estimate and certified area bounds for orbit segments with small residuals handle both lengths, including resonant parameters. On the upper ray, phase oscillation rules out a crossing even at the stricter loss level $1/250$. On the moderate interval, a two-directional estimate for failed expansion tests and a bound on the cost of long excursions reduce the contradiction to an affine inequality in one area variable. The exposition follows the formal proof and refers to the Lean sources for subsidiary estimates and finite certificates.
\end{abstract}

\newpage
\tableofcontents
\newpage

\section{Introduction, Main Results, and Global Reductions}\label{sec:intro}

\correspondence{The definitions and theorem statements of this section correspond to the independent specification \leanmod{Challenge.lean}, the verified entry module \leanmod{Solution.lean}, the root split \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold.lean}, the cocycle and complex-analytic modules \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/\allowbreak Entropy/*}, the crossing reduction \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/\allowbreak Comparison/\allowbreak Crossing.lean}, and the adapted Pesin-entropy library \leanmod{OAI/\allowbreak Dynamics/\allowbreak StandardMap/*}.}

\subsection{Dynamical Background and the Moderate-Threshold Problem}

The standard map~\cite{Chirikov1979} on the two-dimensional torus $\TT^2 = (\RR/\ZZ)^2$ is the one-parameter family of area-preserving real-analytic diffeomorphisms $f_k : \TT^2 \to \TT^2$ defined for $k \in \RR$ by
\begin{equation}\label{eq:intro-standard-map}
  f_k(x, y) \;=\; \bigl(x + y',\; y'\bigr) \pmod 1, \qquad y' \;=\; y + k\sin(2\pi x).
\end{equation}
In angular coordinates $(X, Y) = (2\pi x, 2\pi y) \in (\RR/2\pi\ZZ)^2$, the map takes the classical kicked-rotor form $(X, Y) \mapsto (X + Y + K\sin X,\, Y + K\sin X) \pmod{2\pi}$ with dimensionless angular coupling
\[
  K \;=\; 2\pi k.
\]
Let $m$ denote the normalized Haar--Lebesgue probability measure on $\TT^2$. Because $\det Df_k(x,y) = 1$ identically, $f_k$ preserves $m$. A central question in smooth ergodic theory, originating in the work of Chirikov and formulated rigorously as Sinai's positive-entropy problem, asks whether the Kolmogorov--Sinai metric entropy~\cite{Kolmogorov1958,Sinai1959} $h_m(f_k)$ is strictly positive. By Pesin's entropy formula~\cite{Pesin1977} for $C^2$ surface diffeomorphisms,
\[
  h_m(f_k) \;=\; \int_{\TT^2} \chi_k(z)\dd m(z), \qquad
  \chi_k(z) \;=\; \lim_{n \to \infty} \frac{1}{n}\log \|Df_k^n(z)\|_{\opnorm},
\]
where the limit exists for $m$-almost every $z$. In particular,
$h_m(f_k)>0$ implies that the upper Lyapunov exponent is positive
on a set of positive area. This conclusion concerns infinitesimal
expansion and does not assert ergodicity.

OpenAI~\cite{OpenAILargeParam2026} proved positivity for all sufficiently
large $k$. We use the companion cocycle and the entropy identity from
that Lean~4 development. At the other end of the parameter range,
the transfer theorem in~\cite{CaoSmallParam2026} implies positivity
throughout some interval $(0,\delta)$ if $h_m(f_k)>0$ for almost every
$k$ in a measurable subset of $(0,\infty)$ of positive measure.
The proof below uses no small-parameter transfer result.

Between these asymptotic regimes lies the quantitative problem addressed in the present work: \emph{establishing an explicit, moderate threshold $b > 0$ together with a concrete logarithmic lower bound on $h_m(f_k)$ valid for every $k \in [b, \infty)$, including the endpoint $k = b$ and all resonant values of $k$.} Two structural obstacles separate such an explicit ray bound from asymptotic $k \to \infty$ proofs:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
  \item \emph{Uniform estimates at finite parameters.} An asymptotic
  estimate as $k\to\infty$ need not specify where it becomes effective.
  We track the constants in the estimates at every positive block length
  and separate the initial lengths from the first-crossing argument.
  \item \emph{Critical-phase resonances along the closed ray.} The transfer potential
  $2+K\cos(2\pi x)$ vanishes near $x=\pm1/4$. The next phase also depends
  on the incoming momentum, so two consecutive phases can be prescribed
  for any kick. The resonance condition arises when we constrain a third
  phase. Indeed, the companion recurrence gives
  \[
    q_{i-1}+q_{i+1}\equiv 2q_i+k\sin(2\pi q_i)\pmod1.
  \]
  At the model centers $q_{i-1},q_i,q_{i+1}\in\{\pm1/4\}$ the left
  side is $0$ or $1/2$ modulo one and the right side is $1/2\pm k$
  modulo one. Thus $2k$ is an integer, or $K=j\pi$.
  The estimates below treat both the near-resonant range
  $K(K-j\pi)/2\in[-6,9]$ and its complement under a common loss budget.
\end{enumerate}

We present the proof of the explicit positive logarithmic lower bound for
$h_m(f_k)$ on $k\ge1565/\pi$ ($K\ge3130$) from the Lean~4
formalization~\cite{CaoRepo2026}. We give the main
reductions and numerical comparisons here and refer to the source modules
for auxiliary estimates and finite certificates.

\subsection{Measure-Theoretic Definitions and Main Theorems}\label{subsec:main-results}

\correspondence{Implemented in \leanmod{Challenge.lean} (independent specification), \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/\allowbreak Statement.lean} (internal definitions), and \leanmod{Solution.lean} (proved declarations \leanid{StandardMap\allowbreak Moderate\allowbreak Threshold.\allowbreak entropy\_lower\_bound} and \leanid{StandardMap\allowbreak Moderate\allowbreak Threshold.\allowbreak threshold\_bound}).}

Throughout this paper, $\TT = \RR/\ZZ$ denotes the unit circle of period $1$ equipped with its normalized Haar probability measure $\Haar_{\TT}$, and $\TT^2 = \TT \times \TT$ is endowed with the product probability measure $m = \Haar_{\TT} \otimes \Haar_{\TT}$. Since $x \mapsto \sin(2\pi x)$ has period $1$ on $\RR$, it descends uniquely to a smooth function $\TT \to \RR$, which defines the map $f_k : \TT^2 \to \TT^2$ of~\eqref{eq:intro-standard-map}. All logarithms in this work are natural logarithms ($\log = \ln$), so entropy is expressed in nats.

\begin{definition}[Kolmogorov--Sinai metric entropy]\label{def:ks-entropy}
Let $(X, \mathcal{B}, \mu)$ be a probability space (here $(X, \mu) = (\TT^2, m)$) and let $f : X \to X$ be a measurable transformation.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item For $r \in \NN$, an \emph{$(r+1)$-element measurable partition} of $X$ is a measurable labelling $p : X \to \{0, 1, \dots, r\}$, whose fibres $P_a = p^{-1}(\{a\})$ ($0 \le a \le r$) partition $X$ into $r + 1$ possibly empty measurable cells. Denote the collection of all such measurable labellings by $\mathcal{P}_r(X)$.
  \item Given $p \in \mathcal{P}_r(X)$, a block length $n \in \NN$, and a word $w \in \{0, \dots, r\}^n$ (viewed as a map $w : \{0, \dots, n-1\} \to \{0, \dots, r\}$), the associated \emph{dynamical block atom} is
  \begin{equation}\label{eq:block-atom}
    A_{f,p,n}(w) \;=\; \bigl\{ z \in X \;\big|\; p\bigl(f^i(z)\bigr) = w(i) \text{ for all } 0 \le i < n \bigr\}.
  \end{equation}
  \item The \emph{length-$n$ block Shannon entropy} is the real number
  \begin{equation}\label{eq:block-entropy}
    H_n(\mu, f, p) \;=\; -\sum_{w \in \{0,\dots,r\}^n} \mu\bigl(A_{f,p,n}(w)\bigr)\,\log \mu\bigl(A_{f,p,n}(w)\bigr),
  \end{equation}
  under the convention $0 \log 0 = 0$.
  \item The \emph{partition entropy rate} $h_\mu(f, p) \in [0, \infty]$ and the \emph{Kolmogorov--Sinai metric entropy} $h_\mu(f) \in [0, \infty]$ are defined by
  \begin{equation}\label{eq:ks-entropy-def}
    h_\mu(f, p) \;=\; \inf_{n \ge 1} \max\!\left(0,\; \frac{H_n(\mu, f, p)}{n}\right), \qquad
    h_\mu(f) \;=\; \sup_{r \in \NN}\; \sup_{p \in \mathcal{P}_r(X)} h_\mu(f, p).
  \end{equation}
  For the standard map $f_k$ on $(\TT^2, m)$, we abbreviate $H(k) := h_m(f_k) \in [0, \infty]$.
\end{enumerate}
\end{definition}

When $\mu$ is $f$-invariant, the sequence $n \mapsto H_n(\mu, f, p) \ge 0$ is subadditive, so Fekete's lemma identifies the infimum over $n \ge 1$ in~\eqref{eq:ks-entropy-def} with the limit $\lim_{n \to \infty} H_n(\mu, f, p)/n$.

\begin{remark}[Real projection of extended nonnegative entropy]\label{rem:ennreal-projection}
In the formal specification, $H(k)$ takes values in the extended nonnegative half-line $[0, \infty]$, whose canonical truncation to $\RR$ maps $+\infty$ to $0$. Stating a strictly positive real lower bound $0 < L(k) \le H_{\RR}(k)$ for the real projection $H_{\RR}(k)$ therefore carries two mathematical conclusions simultaneously: $H(k) < \infty$ (since $H(k) = \infty$ would force $H_{\RR}(k) = 0$, contradicting $0 < L(k)$) and $H(k) \ge L(k) > 0$.
\end{remark}

Our main quantitative theorem establishes a concrete logarithmic lower bound across $[1565/\pi, \infty)$.

\begin{theorem}[Quantitative metric entropy lower bound]\label{thm:main-entropy}
For every real parameter $k \ge 1565/\pi$ (equivalently, every angular coupling $K = 2\pi k \ge 3130$), the metric entropy $h_m(f_k)$ of the standard map on $(\TT^2, m)$ is finite and satisfies
\begin{equation}\label{eq:main-entropy-bound}
  0 \;<\; \log(\pi k) - \frac{11}{1250}\log(2\pi k + 4) \;\le\; h_m(f_k) \;<\; \infty.
\end{equation}
\end{theorem}

At the threshold endpoint $k = 1565/\pi \approx 498.15497$ ($K = 3130$), the lower bound in~\eqref{eq:main-entropy-bound} evaluates numerically to
\[
  \log(1565) - \frac{11}{1250}\log(3134) \;\approx\; 7.35564 - 0.07084 \;=\; 7.28480 \text{ nats},
\]
so already at $K = 3130$ the map recovers more than $99\%$ of the heuristic leading-order expansion rate $\log(\pi k) = \log(K/2)$. As $k \to \infty$,~\eqref{eq:main-entropy-bound} gives $h_m(f_k) \ge \frac{1239}{1250}\log(\pi k) - O(1)$.

\begin{definition}[Positive-entropy ray threshold]\label{def:ray-threshold}
Let $\mathcal{R} \subseteq \RR$ be the set of positive starting points of closed positive-entropy parameter rays:
\begin{equation}\label{eq:ray-set}
  \mathcal{R} \;=\; \bigl\{ b \in \RR \;\big|\; b > 0 \text{ and } h_m(f_k) > 0 \text{ for every } k \ge b \bigr\},
  \qquad
  k_0 \;:=\; \inf \mathcal{R}.
\end{equation}
\end{definition}

\begin{corollary}[Threshold upper bound]\label{cor:threshold-bound}
The positive-entropy ray threshold $k_0$ satisfies
\begin{equation}\label{eq:threshold-upper}
  k_0 \;\le\; \frac{1565}{\pi}.
\end{equation}
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:threshold-bound} assuming Theorem~\ref{thm:main-entropy}]
Every element $b \in \mathcal{R}$ satisfies $b > 0$ by definition, so $\mathcal{R}$ is bounded below by $0$. Theorem~\ref{thm:main-entropy} shows that $h_m(f_k) > 0$ for all $k \ge 1565/\pi$; since $1565/\pi > 0$, it follows that $1565/\pi \in \mathcal{R}$ (in particular $\mathcal{R} \ne \emptyset$). Therefore $k_0 = \inf \mathcal{R} \le 1565/\pi$.
\end{proof}

\begin{remark}[Scope of the threshold corollary]
Corollary~\ref{cor:threshold-bound} asserts an upper bound on the infimum $k_0$ of $\mathcal{R}$; it makes no assertion that $1565/\pi$ is sharp, nor that the infimum $k_0$ belongs to $\mathcal{R}$ (for instance, if $k_0 = 0$, positivity at $k = 0$ fails since $f_0(x,y) = (x+y, y) \bmod 1$ is a parabolic shear of zero metric entropy).
\end{remark}

\subsection{Companion Cocycle, Pesin Representation, and Expansion Loss}\label{subsec:companion-cocycle}

\correspondence{Implemented in \leanmod{StandardMapModerateThreshold/Entropy/Transfer.lean} and the adapted upstream cocycle and coding modules \leanmod{OAI/Dynamics/StandardMap/TorusDynamics.lean}, \leanmod{ProductDistances.lean}, and \leanmod{Entropy/FiniteBinCoding.lean} (notably \leanid{H\_real}, \leanid{tendsto\_beta}, and \leanid{OAI.StandardMapEntropy.metricEntropy\_eq\_integral\_standardLyapunov}).}

To analyze products of differentials $Df_k^n$, it is advantageous to pass from physical coordinates $(x, y) \in \TT^2$ to \emph{companion coordinates} $(q_0, q_{-1}) \in \TT^2$, defined by the linear toral involution
\begin{equation}\label{eq:companion-coords}
  \Psi : \TT^2 \longrightarrow \TT^2, \qquad \Psi(x, y) \;=\; (x,\; x - y) \pmod 1.
\end{equation}
Clearly $\Psi(\Psi(x,y)) = (x, x - (x - y)) = (x, y) \pmod 1$, so $\Psi = \Psi^{-1}$. For each fixed $x \in \TT$, the fiber map $y \mapsto x - y \pmod 1$ preserves $\Haar_{\TT}$; by Fubini's theorem for skew products, $\Psi_* m = m$.

Conjugating $f_k$ by $\Psi$ yields the \emph{companion shift} $S_k = \Psi \circ f_k \circ \Psi : \TT^2 \to \TT^2$. Indeed, for $(q_0, q_{-1}) = \Psi(x, y)$ we have $x = q_0$ and $y = q_0 - q_{-1}$, whence $y' = q_0 - q_{-1} + k\sin(2\pi q_0)$ and $x' = x + y' = 2q_0 - q_{-1} + k\sin(2\pi q_0)$, so $\Psi(x', y') = (x', x' - y') = (x', q_0)$. Thus
\begin{equation}\label{eq:companion-step}
  S_k(q_0, q_{-1}) \;=\; \bigl(2q_0 + k\sin(2\pi q_0) - q_{-1},\; q_0\bigr) \pmod 1,
\end{equation}
which is a measure-preserving real-analytic diffeomorphism of $(\TT^2, m)$ with explicit inverse
\[
  S_k^{-1}(q_1, q_0) \;=\; \bigl(q_0,\; 2q_0 + k\sin(2\pi q_0) - q_1\bigr) \pmod 1.
\]
Along the two-sided orbit $S_k^i(z) = (q_i(z), q_{i-1}(z))$ ($i \in \ZZ$) of a point $z = (q_0, q_{-1}) \in \TT^2$, the phase sequence $(q_i(z))_{i \in \ZZ}$ obeys the second-order conservative difference equation
\begin{equation}\label{eq:second-order-recurrence}
  q_{i+1}(z) \;=\; 2q_i(z) + k\sin\bigl(2\pi q_i(z)\bigr) - q_{i-1}(z) \pmod 1 \qquad (i \in \ZZ).
\end{equation}

Differentiating~\eqref{eq:companion-step} introduces the real potential and unimodular transfer step:
\begin{equation}\label{eq:potential-and-step}
  v_i(z) \;:=\; V_k\bigl(q_i(z)\bigr), \qquad
  V_k(x) \;:=\; 2 + K\cos(2\pi x), \qquad
  A(v) \;:=\; \begin{pmatrix} v & -1 \\ 1 & 0 \end{pmatrix} \in \mathrm{SL}(2, \RR).
\end{equation}
Note that $|V_k(x)| + 1 \le K + 3 < K + 4$ for $k \ge 0$, which motivates fixing the logarithmic \emph{growth base}
\begin{equation}\label{eq:growth-base}
  M \;=\; M(k) \;:=\; K + 4 \;=\; 2\pi k + 4 \;\ge\; 4 \qquad (k \ge 0).
\end{equation}
For every $v \in \RR$ with $|v| \le K + 2$, the Euclidean operator norm $\|A(v)\|_{\opnorm} = \sup_{\|u\|_2 = 1} \|A(v)u\|_2$ satisfies $1 \le \|A(v)\|_{\opnorm} \le \sqrt{v^2 + 2} < K + 4 = M$. More generally, define the two-sided $\mathrm{SL}(2,\RR)$ transfer cocycle $T_k(z; i, j)$ for $i, j \in \ZZ$ by
\begin{equation}\label{eq:two-sided-cocycle}
  T_k(z; i, j) \;=\;
  \begin{cases}
    A\bigl(v_{j-1}(z)\bigr) A\bigl(v_{j-2}(z)\bigr) \cdots A\bigl(v_i(z)\bigr) & \text{if } i < j, \\
    I_2 & \text{if } i = j, \\
    T_k(z; j, i)^{-1} & \text{if } i > j.
  \end{cases}
\end{equation}
Because every $B \in \mathrm{SL}(2,\RR)$ has singular values $\sigma_1 \ge 1 \ge \sigma_2 = \sigma_1^{-1}$, its Euclidean operator norm satisfies $\|B^{-1}\|_{\opnorm} = \|B\|_{\opnorm} \ge 1$. Consequently $T_k(z; i, l) = T_k(z; j, l)\,T_k(z; i, j)$ for all $i, j, l \in \ZZ$, and the base-$M$ logarithmic segment distance
\begin{equation}\label{eq:product-distance}
  d_k(z; i, j) \;:=\; \frac{\log \|T_k(z; i, j)\|_{\opnorm}}{\log M} \qquad (k \ge 0,\; i, j \in \ZZ)
\end{equation}
satisfies the metric-cocycle properties:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item \emph{Symmetry and bounds:} $d_k(z; i, j) = d_k(z; j, i)$, $d_k(z; i, i) = 0$, and $0 \le d_k(z; i, j) \le |j - i|$.
  \item \emph{Subadditivity (triangle inequality):} $d_k(z; i, l) \le d_k(z; i, j) + d_k(z; j, l)$ for all $i, j, l \in \ZZ$.
  \item \emph{Shift covariance:} $d_k(S_k^a z; i, j) = d_k(z; i + a, j + a)$ for all $i, j, a \in \ZZ$.
\end{enumerate}

\begin{definition}[Integrated segment distance and mean expansion loss]\label{def:distance-and-beta}
For $k \ge 0$ and $n \in \NN$, define the integrated base-$M$ distance $D_n(k)$ across $[0, n)$, the pointwise expansion loss $\mathcal{L}_{k,n}(z)$, and the per-step mean expansion loss $\beta_n(k)$ by
\begin{align}
  D_n(k) &\;:=\; \int_{\TT^2} d_k(z; 0, n)\dd m(z), \label{eq:Dn-def}\\
  \mathcal{L}_{k,n}(z) &\;:=\; \sum_{i=0}^{n-1} d_k(z; i, i+1) - d_k(z; 0, n), \label{eq:pointwise-loss}\\
  \beta_n(k) &\;:=\;
  \begin{cases}
    \displaystyle\frac{1}{n}\int_{\TT^2} \mathcal{L}_{k,n}(z)\dd m(z) & \text{if } n \ge 1, \\[8pt]
    0 & \text{if } n = 0.
  \end{cases} \label{eq:beta-def}
\end{align}
\end{definition}

\begin{lemma}[Fundamental properties of $D_n(k)$ and $\beta_n(k)$]\label{lem:beta-basic}
Let $k \ge 0$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item For every $n \in \NN$, $0 \le D_n(k) \le n$, $\mathcal{L}_{k,n}(z) \ge 0$ for all $z \in \TT^2$, and $0 \le \beta_n(k) \le D_1(k) \le 1$.
  \item For every integer $n \ge 1$,
  \begin{equation}\label{eq:beta-D1-Dn}
    \beta_n(k) \;=\; D_1(k) - \frac{D_n(k)}{n}, \qquad n\,\beta_n(k) \;=\; n\,D_1(k) - D_n(k).
  \end{equation}
  \item The sequence $(D_n(k))_{n \in \NN}$ is subadditive: $D_{m+n}(k) \le D_m(k) + D_n(k)$ for all $m, n \in \NN$. Consequently, the limit
  \begin{equation}\label{eq:rate-limit}
    r(k) \;:=\; \lim_{n \to \infty} \frac{D_n(k)}{n} \;=\; \inf_{n \ge 1} \frac{D_n(k)}{n} \;\in\; [0, D_1(k)]
  \end{equation}
  exists, and $\lim_{n \to \infty} \beta_n(k) = D_1(k) - r(k)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Iterating the cocycle triangle inequality gives $d_k(z; 0, n) \le \sum_{i=0}^{n-1} d_k(z; i, i+1)$, so $\mathcal{L}_{k,n}(z) \ge 0$, while $0 \le d_k(z; 0, n) \le n$ integrates to $0 \le D_n(k) \le n$. By $S_k$-invariance of $m$ and shift covariance, $\int_{\TT^2} d_k(z; i, i+1)\dd m(z) = \int_{\TT^2} d_k(S_k^i z; 0, 1)\dd m(z) = D_1(k)$ for every $i$, whence integrating~\eqref{eq:pointwise-loss} yields $\int_{\TT^2} \mathcal{L}_{k,n}\dd m = n D_1(k) - D_n(k)$, proving~\eqref{eq:beta-D1-Dn} and $0 \le \beta_n(k) \le D_1(k)$. Similarly, integrating $d_k(z; 0, m+n) \le d_k(z; 0, m) + d_k(S_k^m z; 0, n)$ gives $D_{m+n}(k) \le D_m(k) + D_n(k)$, and Fekete's subadditive lemma gives~\eqref{eq:rate-limit}.
\end{proof}

The connection between the cocycle growth rate $r(k)$ and the partition-defined metric entropy $h_m(f_k)$ of Definition~\ref{def:ks-entropy} is provided by the Pesin-type identity proved in the adapted upstream library.

\begin{proposition}[Pesin--Kingman entropy identity for the standard map]\label{prop:pesin-bridge}
For every $k \ge 0$, the metric entropy $h_m(f_k)$ is finite and satisfies
\begin{equation}\label{eq:pesin-identity}
  h_m(f_k) \;=\; (\log M)\, r(k) \;=\; (\log M)\Bigl(D_1(k) - \lim_{n \to \infty} \beta_n(k)\Bigr).
\end{equation}
\end{proposition}

\begin{proof}[Outline of the formalized proof]
By Kingman's subadditive ergodic theorem~\cite{Kingman1968} applied to the continuous subadditive cocycle with $0\le d_k(z;0,n)\le n$ $n \mapsto d_k(z; 0, n)$ under the measure-preserving map $S_k$, the pointwise base-$M$ lower rate $\underline{r}_k(z) := \liminf_{n \to \infty} d_k(z; 0, n)/n$ exists, is $S_k$-invariant and bounded in $[0, 1]$, and satisfies $\lim_{n \to \infty} d_k(z; 0, n)/n = \underline{r}_k(z)$ for $m$-a.e.\ $z \in \TT^2$, with $\int_{\TT^2} \underline{r}_k\dd m = r(k)$ by dominated convergence. Since $\Psi$ is a constant linear coordinate change on $\TT^2$ with invertible Jacobian of bounded condition number, the physical Lyapunov exponent $\chi_k(w) = \lim_{n\to\infty} \frac{1}{n}\log\|Df_k^n(w)\|_{\opnorm}$ satisfies $\chi_k(w) = (\log M)\,\underline{r}_k(\Psi(w))$ for $m$-a.e.\ $w \in \TT^2$, and $\Psi$-invariance of $m$ gives $\int_{\TT^2} \chi_k \dd m = (\log M)\,r(k)$.

The identification $h_m(f_k)=\int_{\TT^2}\chi_k\dd m$ follows by
combining the upper and lower entropy estimates in the adapted module
\leanmod{OAI/\allowbreak Dynamics/\allowbreak StandardMap/\allowbreak Entropy/\allowbreak FiniteBinCoding.lean}.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
  \item \emph{Upper bound ($h_m(f_k) \le \int_{\TT^2} \chi_k \dd m$, Kushnirenko--Margulis--Ruelle):} Fix any finite partition $p \in \mathcal{P}_r(\TT^2)$ and block step $n \ge 1$. Approximating $p^{(n)}$ in conditional entropy by fine uniform $Q \times Q$ toral grid partitions as $Q \to \infty$ and counting how many grid squares of side $1/Q$ intersect the image under $f_k^n$ of a single grid square via the local Lipschitz bound controlled by $\|Df_k^n(w)\|_{\opnorm}$ yields $h_m(f_k, p) = \frac{1}{n} h_m(f_k^n, p^{(n)}) \le \frac{1}{n}\bigl(\log 1000 + \int_{\TT^2} \log\|Df_k^n\|\dd m\bigr)$. Letting $n \to \infty$ gives $h_m(f_k, p) \le \int_{\TT^2} \chi_k \dd m$, and taking the supremum over all $r, p$ yields $h_m(f_k) \le \int_{\TT^2} \chi_k \dd m$.
  \item \emph{Lower bound.} For $\eta>0$ choose a finite invariant
  labelling $u$ and rates $a_j\ge0$ so that
  $a_{u(z)}\le\chi_k(z)\le a_{u(z)}+\eta$ almost everywhere.
  On each bin with $a_j>0$ an intermediate rate lies strictly between
  $a_j$ and the invariant lower-rate representative on that bin.
  The lemma \lean{exists\_spectral\_rate\_code} supplies a measurable
  countable code with a bounded number of successors per symbol.
  For each length $N$ and almost every point in the bin, its code
  fiber has measure at most $\exp(-Na_j+b_j)$.
  On a zero-rate bin the constant code suffices. Tagging by the bin and
  passing through finite alphabet truncations gives
  $\int a_{u(z)}\dd m(z)\le h_m(f_k)$ by
  \lean{entropy\_lower\_finite\_spectral\_bins}.
  Letting $\eta$ decrease to zero proves the lower bound.
\end{enumerate}
Combining both inequalities with Lemma~\ref{lem:beta-basic}(iii) gives~\eqref{eq:pesin-identity}.
\end{proof}

\subsection{Holomorphic One-Step Jensen Bounds and Zero-Free Majorants}\label{subsec:one-step-jensen}

\correspondence{This subsection corresponds to \leanmod{Standard\allowbreak Map\allowbreak Moderate\allowbreak Threshold/\allowbreak Entropy/\allowbreak SingleStep.lean} (\leanid{jensen\_unit}, \leanid{single\_step\_lower}), \leanmod{Entropy/\allowbreak RowLog.lean} (\leanid{log\_M\_gt}, \leanid{ell\_average}), \leanmod{Entropy/\allowbreak Majorant.lean} (\leanid{transferStep\_frobenius}, \leanid{Majorant.\allowbreak zero\_free}, \leanid{Majorant.\allowbreak dominates}, \leanid{single\_step\_upper}, \leanid{row\_error}), and \leanmod{Entropy/\allowbreak Bounds.lean} (\leanid{lowerBound\_pos}, \leanid{bound\_of\_lossControl}).}

By Proposition~\ref{prop:pesin-bridge}, bounding $h_m(f_k)$ from below requires two one-step inputs: a lower bound on $(\log M) D_1(k)$ to supply the leading term $\log(\pi k)$, and an upper bound comparing $D_1(k)$ against the average logarithmic diagonal potential
\begin{equation}\label{eq:ell-def}
  \ell_k(z) \;:=\; \frac{\log |V_k(q_0)|}{\log M} \;=\; \frac{\log |2 + K\cos(2\pi q_0)|}{\log M} \qquad (z = (q_0, q_{-1}) \in \TT^2),
\end{equation}
which serves as the baseline of the tridiagonal determinant expansion in Section~\ref{sec:determinants-bonds}. Directly integrating $\log|2 + K\cos(2\pi x)|$ or $\log\|A(2 + K\cos(2\pi x))\|_{\opnorm}$ on $[0, 1]$ encounters movable logarithmic singularities and elliptic integrals. Both difficulties disappear when the circle $x \in \TT$ is embedded as the unit circle $\partial\DD = \{z \in \CC : |z| = 1\}$ via $z = e^{2\pi i x}$ and evaluated at the origin $z = 0$ via Jensen's formula.

\begin{lemma}[Unit-disk Jensen inequality]\label{lem:jensen-unit}
Let $g : \CC \to \CC$ be holomorphic on an open neighborhood of the closed unit disk $\overline{\DD} = \{z \in \CC : |z| \le 1\}$ with $g(0) \ne 0$. Then
\begin{equation}\label{eq:jensen-unit}
  \log |g(0)| \;\le\; \int_0^1 \log \bigl|g(e^{2\pi i \theta})\bigr|\dd\theta,
\end{equation}
with equality whenever $g$ has no zeros in $\overline{\DD}$.
\end{lemma}

\begin{proof}
By Jensen's formula on the closed disk of radius $1$ centered at $0$,
\[
  \int_0^1 \log \bigl|g(e^{2\pi i \theta})\bigr|\dd\theta \;=\; \log |g(0)| + \sum_{w \in \overline{\DD}\setminus\{0\}} \operatorname{ord}_w(g)\,\log\frac{1}{|w|},
\]
where the sum is finite because $g$ is holomorphic on a neighborhood of $\overline{\DD}$ and not identically zero. For every zero $w \in \overline{\DD} \setminus \{0\}$, one has $\operatorname{ord}_w(g) \ge 1$ and $0 < |w| \le 1$, so $\log(1/|w|) \ge 0$ (vanishing on $|w| = 1$). Hence every summand is nonnegative, yielding~\eqref{eq:jensen-unit}, and the sum vanishes identically when $g$ is zero-free on $\overline{\DD}$.
\end{proof}

\begin{proposition}[One-step operator-norm and diagonal lower bounds]\label{prop:one-step-lower}
For every $k > 0$,
\begin{equation}\label{eq:one-step-lower-both}
  \log(\pi k) \;\le\; (\log M)\, D_1(k)
  \qquad\text{and}\qquad
  \frac{\log(\pi k)}{\log M} \;\le\; \int_{\TT^2} \ell_k(z)\dd m(z).
\end{equation}
\end{proposition}

\begin{proof}
Consider the quadratic polynomial $P_k : \CC \to \CC$ defined by
\[
  P_k(z) \;=\; \pi k\,(z^2 + 1) + (2 + i)z.
\]
Clearly $P_k$ is entire and $P_k(0) = \pi k > 0$. For any $z \in \partial\DD$, we have $|z| = 1$ and hence $z\overline{z} = 1$, so $z^2 + 1 = z(z + \overline{z}) = 2z\operatorname{Re} z$. Using $2\pi k = K$, we obtain for $|z| = 1$:
\begin{equation}\label{eq:column-poly-circle}
  P_k(z) \;=\; z\,\bigl(2 + K\operatorname{Re} z + i\bigr), \qquad
  |P_k(z)| \;=\; \bigl|2 + K\operatorname{Re} z + i\bigr| \;=\; \sqrt{(2 + K\operatorname{Re} z)^2 + 1}.
\end{equation}
On the other hand, applying the matrix $A(v) = \bigl(\begin{smallmatrix} v & -1 \\ 1 & 0 \end{smallmatrix}\bigr)$ to the unit basis vector $e_1 = (1, 0)^{\mathsf{T}} \in \RR^2$ gives $A(v)e_1 = (v, 1)^{\mathsf{T}}$, which has Euclidean norm $\sqrt{v^2 + 1} \ge 1 > 0$. By definition of the operator norm, $\sqrt{v^2 + 1} = \|A(v)e_1\|_2 \le \|A(v)\|_{\opnorm}$. Setting $z = e^{2\pi i x}$ (so $\operatorname{Re} z = \cos(2\pi x)$ and $v = V_k(x)$) and applying Lemma~\ref{lem:jensen-unit} to $P_k$ yields
\[
  \log(\pi k) \;=\; \log|P_k(0)|
  \;\le\; \int_0^1 \log\bigl|P_k(e^{2\pi i x})\bigr|\dd x
  \;\le\; \int_0^1 \log \|A(V_k(x))\|_{\opnorm}\dd x.
\]
Since $d_k(z; 0, 1) = \log\|A(V_k(q_0))\|_{\opnorm} / \log M$ depends only on the first coordinate $q_0 \in \TT$ of $z = (q_0, q_{-1})$, Fubini's theorem gives $\int_0^1 \log\|A(V_k(x))\|_{\opnorm}\dd x = (\log M) D_1(k)$, proving the first inequality in~\eqref{eq:one-step-lower-both}.

For the second inequality, replace $P_k$ by the real-coefficient quadratic polynomial
\[
  Q_k(z) \;=\; \pi k\,(z^2 + 1) + 2z.
\]
Again $Q_k(0) = \pi k > 0$, and on $|z| = 1$ the same factorization gives $Q_k(z) = z(2 + K\operatorname{Re} z)$, so $|Q_k(e^{2\pi i x})| = |2 + K\cos(2\pi x)| = |V_k(x)|$. Notice that although $|V_k(x)|$ vanishes at two points on the circle when $K > 2$, $\log|Q_k(e^{2\pi i x})|$ remains integrable on $[0, 1]$ as the boundary restriction of a nonzero polynomial, and Lemma~\ref{lem:jensen-unit} gives
\[
  \log(\pi k) \;=\; \log|Q_k(0)| \;\le\; \int_0^1 \log|V_k(x)|\dd x \;=\; (\log M)\int_{\TT^2} \ell_k(z)\dd m(z).
\]
Dividing by $\log M > 0$ completes the proof.
\end{proof}

To bound $D_1(k)$ from above without evaluating an elliptic integral, we construct an explicit zero-free quadratic polynomial on $\overline{\DD}$ that dominates the Frobenius norm of $A(V_k(x))$ on $\partial\DD$.

\begin{proposition}[Zero-free majorant and one-step diagonal discrepancy]\label{prop:row-error}
Suppose $k \in \RR$ satisfies $K = 2\pi k \ge 1550$. Then $\log M > 7$,
\begin{equation}\label{eq:one-step-upper}
  (\log M)\, D_1(k) \;\le\; \log(\pi k) + \frac{4}{K},
\end{equation}
and consequently
\begin{equation}\label{eq:row-error-bound}
  D_1(k) - \int_{\TT^2} \ell_k(z)\dd m(z) \;\le\; \frac{4}{7K}.
\end{equation}
\end{proposition}

\begin{proof}
First, since $e < 2.72$, direct arithmetic gives $e^7 < (2.72)^7 = 1101.494488\ldots < 1554 \le K + 4 = M$, whence $\log M > 7$.

Second, for any $w \in \RR$ and $u = (u_1, u_2)^{\mathsf{T}} \in \RR^2$, Cauchy--Schwarz (or expanding $(w^2 + 2)(u_1^2 + u_2^2) - ((w u_1 - u_2)^2 + u_1^2) = (u_1 + w u_2)^2 + u_2^2 \ge 0$) shows $\|A(w)u\|_2 \le \sqrt{w^2 + 2}\,\|u\|_2$, so
\begin{equation}\label{eq:frobenius-step}
  \|A(w)\|_{\opnorm} \;\le\; \sqrt{w^2 + 2} \qquad (w \in \RR).
\end{equation}

Now set $\varepsilon = 2/K > 0$ and define the quadratic polynomial
\begin{equation}\label{eq:majorant-poly}
  p_K(z) \;=\; \frac{K + \varepsilon + 3}{2} + 2z + \frac{K + \varepsilon - 3}{2}\,z^2 \qquad (z \in \CC).
\end{equation}
Since $K \ge 1550$, both $\frac{K + \varepsilon + 3}{2}$ and $\frac{K + \varepsilon - 3}{2}$ are positive, and for every $z \in \overline{\DD}$ ($|z| \le 1$),
\[
  \left|2z + \frac{K + \varepsilon - 3}{2}\,z^2\right|
  \;\le\; 2 + \frac{K + \varepsilon - 3}{2}
  \;=\; \frac{K + \varepsilon + 1}{2}
  \;<\; \frac{K + \varepsilon + 3}{2} \;=\; |p_K(0)|.
\]
Hence $p_K(z) \ne 0$ for all $z \in \overline{\DD}$. Next, let $z = u + i s \in \partial\DD$ with $u, s \in \RR$ and $u^2 + s^2 = 1$. Since $\overline{z} = z^{-1}$, dividing~\eqref{eq:majorant-poly} by $z$ gives
\[
  \frac{p_K(z)}{z}
  \;=\; \frac{K + \varepsilon + 3}{2}(u - i s) + 2 + \frac{K + \varepsilon - 3}{2}(u + i s)
  \;=\; \bigl(2 + (K + \varepsilon)u\bigr) - 3 i s.
\]
Because $|z| = 1$, we have $|p_K(z)|^2 = (2 + (K + 2/K)u)^2 + 9s^2$. Using $K(2/K) = 2$, $u^2 + s^2 = 1$, $u \ge -1$, and $2/K \le 2/1550 < 1/4$, we compare $|p_K(z)|^2$ with $(2 + Ku)^2 + 2$:
\begin{align*}
  |p_K(z)|^2 - \bigl((2 + Ku)^2 + 2\bigr)
  &\;=\; \frac{8u}{K} + 4u^2 + \frac{4u^2}{K^2} + 9s^2 - 2 \\
  &\;=\; 4(u^2 + s^2) - 2 + 5s^2 + \frac{8u}{K} + \frac{4u^2}{K^2} \\
  &\;=\; 2 + \frac{8u}{K} + 5s^2 + \frac{4u^2}{K^2} \;\ge\; 2 - \frac{8}{K} \;>\; 0.
\end{align*}
Combining this with~\eqref{eq:frobenius-step} at $w = 2 + Ku$ yields $\|A(2 + K\operatorname{Re} z)\|_{\opnorm} \le |p_K(z)|$ for every $z \in \partial\DD$. Because $p_K$ has no zeros in $\overline{\DD}$, equality holds in Lemma~\ref{lem:jensen-unit} for $p_K$:
\[
  (\log M)\, D_1(k)
  \;=\; \int_0^1 \log\bigl\|A\bigl(2 + K\cos(2\pi x)\bigr)\bigr\|_{\opnorm}\dd x
  \;\le\; \int_0^1 \log\bigl|p_K(e^{2\pi i x})\bigr|\dd x
  \;=\; \log p_K(0).
\]
Finally, since $K/2 = \pi k$, $\varepsilon = 2/K \le 1$ for $K \ge 1550$, and $\log(1 + t) \le t$ for $t > -1$,
\[
  \log p_K(0) - \log(\pi k)
  \;=\; \log\frac{K + 2/K + 3}{K}
  \;=\; \log\!\left(1 + \frac{3 + 2/K}{K}\right)
  \;\le\; \frac{3 + 2/K}{K}
  \;\le\; \frac{4}{K},
\]
which establishes~\eqref{eq:one-step-upper}. Dividing~\eqref{eq:one-step-upper} by $\log M$, subtracting the second inequality in~\eqref{eq:one-step-lower-both}, and using $\log M > 7$ yields
\[
  D_1(k) - \int_{\TT^2} \ell_k(z)\dd m(z) \;\le\; \frac{4}{K\log M} \;\le\; \frac{4}{7K}. \qedhere
\]
\end{proof}

We can now state the finite-length loss predicate to which the entire proof reduces.

\begin{definition}[Uniform finite-length loss control]\label{def:loss-control}
For $k \in \RR$, we say that \emph{uniform loss control} holds at $k$ if
\begin{equation}\label{eq:loss-control-def}
  2000^2\,\beta_n(k) \;<\; 35{,}200 \qquad \text{for every integer } n \ge 1.
\end{equation}
Notice that $\frac{35{,}200}{2000^2} = \frac{35{,}200}{4{,}000{,}000} = \frac{11}{1250} = 0.0088$, so~\eqref{eq:loss-control-def} is equivalent to $\beta_n(k) < \frac{11}{1250}$ for every $n \ge 1$.
\end{definition}

\begin{proposition}[Deduction of Theorem~\ref{thm:main-entropy} from uniform loss control]\label{prop:entropy-from-loss}
Suppose $k \ge 1565/\pi$ (so $K = 2\pi k \ge 3130$) and uniform loss control~\eqref{eq:loss-control-def} holds at $k$. Then
\[
  0 \;<\; \log(\pi k) - \frac{11}{1250}\log(2\pi k + 4) \;\le\; h_m(f_k) \;<\; \infty.
\]
\end{proposition}

\begin{proof}
Since $K = 2\pi k \ge 3130 > 0$, we have $k > 0$ and $M = 2\pi k + 4 > 1$, so $\log M > 0$. By~\eqref{eq:loss-control-def}, $\beta_n(k) \le \frac{11}{1250}$ for every $n \ge 1$; passing to the limit as $n \to \infty$ gives $\lim_{n\to\infty} \beta_n(k) \le \frac{11}{1250}$. Substituting this upper bound and the one-step lower bound $\log(\pi k) \le (\log M) D_1(k)$ of Proposition~\ref{prop:one-step-lower} into Proposition~\ref{prop:pesin-bridge} yields
\[
  h_m(f_k) \;=\; (\log M) D_1(k) - (\log M)\lim_{n\to\infty} \beta_n(k)
  \;\ge\; \log(\pi k) - \frac{11}{1250}\log(2\pi k + 4),
\]
with $h_m(f_k) < \infty$ already ensured by Proposition~\ref{prop:pesin-bridge}.

To verify strict positivity of the lower bound, put $u = \pi k \ge 1565$. Then $\log u > 0$, $2u + 4 > 0$, and the elementary identity
\[
  u^2 - (2u + 4) \;=\; (u - 2)^2 + 2u - 8
\]
shows $0 < 2u + 4 < u^2$ since $(u - 2)^2 \ge 0$ and $2u - 8 \ge 3122 > 0$. Taking logarithms gives $\log(2\pi k + 4) < \log(u^2) = 2\log(\pi k)$, and therefore
\[
  \log(\pi k) - \frac{11}{1250}\log(2\pi k + 4)
  \;>\; \left(1 - \frac{22}{1250}\right)\log(\pi k)
  \;=\; \frac{614}{625}\log(\pi k) \;>\; 0. \qedhere
\]
\end{proof}

\subsection{Non-Monotone First-Crossing Reduction and Two-Regime Split}\label{subsec:crossing-reduction}

\correspondence{Implemented in \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/\allowbreak Comparison/\allowbreak Crossing.lean} (\leanid{beta\_mul}, \leanid{distanceMean\_backstep}, \leanid{beta\_increment}, \leanid{first\_crossing\_exists}, \leanid{first\_overshoot}, \leanid{control\_of\_low\_comparison}) and \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold.lean} (\leanid{loss\_control}).}

Because $n \mapsto \beta_n(k)$ need not be monotone, one cannot pass monotonically from a single finite length $n_0$ to all $n \ge 1$. Instead, subadditivity controls integer multiples $a n$ while a reverse triangle inequality controls the one-step jump from $N - 1$ to $N$. Together, these reduce all $n \ge 1$ to excluding a \emph{minimal first crossing} $N > n_0$.

\begin{lemma}[Dilation monotonicity and single-step total-loss increment]\label{lem:beta-mul-increment}
Let $k \ge 0$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item \emph{(Dilation monotonicity)} For all integers $n \ge 1$ and $a \ge 1$,
  \begin{equation}\label{eq:beta-mul}
    \beta_n(k) \;\le\; \beta_{a n}(k).
  \end{equation}
  \item \emph{(Reverse-triangle backstep)} For every $n \in \NN$, $D_n(k) \le D_{n+1}(k) + D_1(k)$, and hence
  \begin{equation}\label{eq:beta-increment}
    (n + 1)\,\beta_{n+1}(k) \;\le\; n\,\beta_n(k) + 2.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Iterating subadditivity $D_{m+n}(k) \le D_m(k) + D_n(k)$ from $D_0(k) = 0$ gives $D_{a n}(k) \le a\, D_n(k)$. Dividing by $a n > 0$ yields $\frac{D_{a n}(k)}{a n} \le \frac{D_n(k)}{n}$, so $\beta_n(k) = D_1(k) - \frac{D_n(k)}{n} \le D_1(k) - \frac{D_{a n}(k)}{a n} = \beta_{a n}(k)$.

(ii) By cocycle composition and symmetry, for every $z \in \TT^2$,
\[
  d_k(z; 0, n) \;\le\; d_k(z; 0, n+1) + d_k(z; n+1, n) \;=\; d_k(z; 0, n+1) + d_k(z; n, n+1).
\]
Integrating over $(\TT^2, m)$ and using $\int_{\TT^2} d_k(z; n, n+1)\dd m(z) = D_1(k)$ gives $D_n(k) \le D_{n+1}(k) + D_1(k)$. Substituting~\eqref{eq:beta-D1-Dn} and $D_1(k) \le 1$ (which also holds trivially when $n = 0$ since $D_0(k) = 0$ and $\beta_0(k) = 0$),
\begin{align*}
  (n + 1)\beta_{n+1}(k) - n\beta_n(k)
  &\;=\; \bigl((n+1)D_1(k) - D_{n+1}(k)\bigr) - \bigl(n D_1(k) - D_n(k)\bigr) \\
  &\;=\; D_1(k) + D_n(k) - D_{n+1}(k)
  \;\le\; 2 D_1(k) \;\le\; 2. \qedhere
\end{align*}
\end{proof}

\begin{proposition}[First-crossing reduction and overshoot control]\label{prop:first-crossing-reduction}
Fix $k \ge 0$, a scale factor $Q \ge 0$, a threshold level $b \ge 0$, and an initial block length $n_0 \ge 1$. For an integer $N \in \NN$, we say that $N$ is a \emph{$(Q, n_0, b)$-first crossing} at $k$ if
\begin{equation}\label{eq:first-crossing-def}
  N \ge n_0, \qquad Q\beta_N(k) \ge b, \qquad\text{and}\qquad Q\beta_j(k) < b \text{ for all } n_0 \le j < N.
\end{equation}
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item If there exists an integer $n \ge 1$ such that $Q\beta_n(k) \ge b$, then there exists an integer $N \in \NN$ that is a $(Q, n_0, b)$-first crossing at $k$.
  \item Suppose $Q\beta_{n_0}(k) < b$. Then every $(Q, n_0, b)$-first crossing $N$ satisfies $N > n_0$ and the overshoot bound
  \begin{equation}\label{eq:first-overshoot}
    N\bigl(Q\beta_N(k) - b\bigr) \;\le\; 2Q.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Suppose $Q\beta_n(k) \ge b$ with $n \ge 1$. Applying Lemma~\ref{lem:beta-mul-increment}(i) with dilation factor $a = n_0 \ge 1$, the index $j_* = n_0 n$ satisfies $j_* \ge n_0$ (since $n \ge 1$) and $Q\beta_{j_*}(k) \ge Q\beta_n(k) \ge b$. Thus the subset $\{j \in \NN \mid j \ge n_0 \text{ and } Q\beta_j(k) \ge b\}$ is nonempty; its minimum element $N$ satisfies~\eqref{eq:first-crossing-def}.

(ii) Since $Q\beta_{n_0}(k) < b \le Q\beta_N(k)$ and $N \ge n_0$, we must have $N > n_0$. Write $N = m + 1$ with $m \ge n_0$; by minimality in~\eqref{eq:first-crossing-def}, $Q\beta_m(k) < b$. Multiplying~\eqref{eq:beta-increment} at $n = m$ by $Q \ge 0$ gives
\[
  (m + 1)Q\beta_{m+1}(k) \;\le\; m Q\beta_m(k) + 2Q \;\le\; m b + 2Q.
\]
Subtracting $(m + 1)b$ from both sides yields $(m + 1)(Q\beta_{m+1}(k) - b) \le 2Q - b \le 2Q$, which is~\eqref{eq:first-overshoot}.
\end{proof}

Proposition~\ref{prop:first-crossing-reduction} explains how the global proof splits the closed ray $K = 2\pi k \ge 3130$ at $K = 10000$ into two overlapping closed regimes:
\begin{itemize}[leftmargin=2.2em]
  \item \textbf{Moderate regime ($3130 \le K \le 10000$):} Set $Q = 2000^2 = 4 \times 10^6$, $n_0 = 60{,}000$, and $b = 35{,}200$. We prove $2000^2\beta_{60000}(k) < 35{,}200$ directly (Section~\ref{sec:determinants-bonds}) and derive a contradiction from any $(2000^2, 60{,}000, 35{,}200)$-first crossing $N > 60{,}000$ (Sections~\ref{sec:long-returns}, \ref{sec:moderate-saddle-steer}, and~\ref{sec:moderate-beams-closure}). By Proposition~\ref{prop:first-crossing-reduction}(i), this implies $2000^2\beta_n(k) < 35{,}200$ for all $n \ge 1$.
  \item \textbf{High regime ($K \ge 10000$):} Set $Q = 10^8$, $n_0 = 300{,}000$, and $b = 400{,}000$. We prove $10^8\beta_{300000}(k) < 300{,}000 < 400{,}000$ directly (Section~\ref{sec:determinants-bonds}) and derive a contradiction from any $(10^8, 300{,}000, 400{,}000)$-first crossing $N > 300{,}000$ (Section~\ref{sec:high-regime}). By Proposition~\ref{prop:first-crossing-reduction}(i), this implies $\beta_n(k) < \frac{400{,}000}{10^8} = \frac{1}{250} = 0.0040 < \frac{11}{1250} = 0.0088$ for all $n \ge 1$, establishing uniform loss control~\eqref{eq:loss-control-def} with room to spare.
\end{itemize}

The remainder of the paper is organized as follows:
\begin{itemize}[leftmargin=2.2em]
  \item \textbf{Section~\ref{sec:peaks-charts}} introduces normalized two-sided orbit fields, proves compactness and Borel measurability of the peak sets $R_3(k)$, $R_5(k)$, and $\chi(k) \subseteq R_5(k)$, develops the half-period monotone arc calculus with adaptive scale $\sigma(k)$, and establishes the two-scale near-resonant and non-resonant measure bounds on $R_5(k)$ and $\chi(k)$ via a sound fixed-point interval subdivision framework.
  \item \textbf{Section~\ref{sec:determinants-bonds}} connects transfer products to tridiagonal continuant minors, proves the initial-length bounds at $n_0 = 60{,}000$ and $n_0 = 300{,}000$ by averaging against odd triangular weights and factoring consecutive companion phases, develops signed complex Schur-complement pivot deletion on variable principal minors, and proves the analytic reciprocal-envelope measure bound $\sigma(k)K\,m(R_3(k)) \le 5.7$.
  \item \textbf{Section~\ref{sec:long-returns}} develops wave extraction and greedy disjoint excursion allocation on arbitrarily long blocks, together with arc-step denominators, iterative ledger policies, tilted daily walk rates, and the moderate-regime return budgets bounding full and cut return means.
  \item \textbf{Section~\ref{sec:motion-decay}} studies linearized difference equations, discrete Green's kernels, distortion and second-derivative remainders along one-dimensional phase slices, pivot shadowing and Jacobian area transport, early-window zoom shields, and the multi-scale lattice record cascade converting uniform interval gap exclusions into exponential tail decay of capped peak scores.
  \item \textbf{Section~\ref{sec:high-regime}} completes the proof on the upper ray $K \ge 10000$, coupling bidirectional failure frequencies at a crossing, reducing the score integral bound $C_N(k) \le 6200$ to rescaled patch gap exclusions, and proving those exclusions across all arm-speed ratios via polynomial root isolation and paired half-wave telescoping.
  \item \textbf{Section~\ref{sec:moderate-saddle-steer}} develops the moderate-regime ($3130 \le K \le 10000$) balance cones, fixed-point joint survey contraction, summit relocation to maximal field entries, multi-step cell relay and stopping-time meter bounds, and radius-$12$ cell persistence for peak pricing.
  \item \textbf{Section~\ref{sec:moderate-beams-closure}} establishes paired beam exclusions across unequal and comparable expansion rates on $3130 \le K \le 10000$, verifies the discrete risk and affine linear-programming comparison in the scaled peak mass $p = 2000^2 m(\chi(k)) \in [0, 0.294]$ ruling out any moderate-regime crossing, and synthesizes both regimes to complete Theorem~\ref{thm:main-entropy} and Corollary~\ref{cor:threshold-bound}.
  \item \textbf{Appendix~\ref{sec:appendix-concordance}} provides a complete subsystem-by-subsystem concordance between the sections of this paper and all 424 source files of the Lean~4 formalization, together with the mechanical verification dossier.
\end{itemize}

\subsection{Formalization Provenance, Authorship Credit, and Mechanical Verification}\label{sec:provenance}

\correspondence{The repository documents the Lean formalization and its verification in \leanmod{formalization.yaml}, \leanmod{README.md}, \leanmod{NOTICE}, \leanmod{comparator.json}, \leanmod{lean-\allowbreak toolchain}, \leanmod{lake-\allowbreak manifest.json}, and the scripts \leanmod{scripts/\allowbreak check-results.py}, \leanmod{scripts/\allowbreak check-lean-sources.py}, and \leanmod{scripts/\allowbreak validate-formalization.rb}.}

Gemini Carbon High, run through \texttt{agy}, generated the first
draft of this manuscript from the Lean~4 source repository
\lean{StandardMap\allowbreak Moderate\allowbreak Threshold}~\cite{CaoRepo2026}.
GPT-6.3 Astra, run through Codex with reasoning effort set to
\texttt{xhigh}, revised the draft against the same source code.
The revisions corrected discrepancies in definitions, hypotheses
and numerical estimates and clarified how the proofs in the text
correspond to Lean declarations.

Formal verification covers the Lean declarations. The mathematical
exposition has not itself been formally verified.
The proofs here use their own notation, combine several lemmas and
sometimes leave quantitative estimates to the named modules.
Table~\ref{tab:proof-route} gives a reading path from the two exported
statements to the main intermediate estimates. No independent human
review of the exposition is claimed.

Credit for the underlying mathematical results, formalization, and upstream libraries is recorded in the repository's Apache-2.0 metadata (\leanmod{formalization.yaml} and \leanmod{NOTICE}) as follows:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
  \item \emph{Original mathematical results and Lean~4 formalization.} The quantitative entropy lower bound (Theorem~\ref{thm:main-entropy}), the threshold corollary (Corollary~\ref{cor:threshold-bound}), and their core mathematical arguments are original work by Junyu Cao~\cite{CaoRepo2026}, who maintains the \lean{StandardMapModerateThreshold} formalization (\lean{junyucao1024/\allowbreak standard-map-moderate-threshold}, commit \lean{823d02b6\allowbreak e7db33dd\allowbreak 52534884\allowbreak 7de462f0\allowbreak 5e02aa0b}). As disclosed in \leanmod{formalization.yaml}, Cao developed the mathematical arguments in an unpublished private research note with the assistance of \lean{astra 6.3} in persistent mode, while \lean{OpenAI Codex} (\lean{GPT-6}) adapted the arguments for Lean~4, refined the analytic radius-three integration and coarse radius-five partition bounds, generated the packed integer interval witnesses, and executed local kernel checks.
  \item \emph{Upstream dependencies and licensing.} The formalization is distributed under the Apache License, Version~2.0. Its 48-file subtree \leanmod{OAI/Dynamics/StandardMap} (9,019 lines) adapts the transfer-cocycle and Pesin-entropy portion of OpenAI's Apache-2.0 Lean~4 development~\cite{OpenAILargeParam2026} (commit \lean{d8a83e95\allowbreak f2784780\allowbreak 115951f4\allowbreak e26343f0\allowbreak de305676}), using the Lean~4.37.1 module port prepared in~\cite{CaoSmallParam2026} (commit \lean{60deead9\allowbreak 49182045\allowbreak 14163a86\allowbreak 26c50208\allowbreak c52f875c}); the present proof uses no small-parameter transfer theorem from~\cite{CaoSmallParam2026}. Repository layout and metadata validation follow \lean{PalomarTemplate}~\cite{PalomarTemplate2026}.
  \item \emph{Verification.} The repository pins Lean~4.37.1~\cite{MouraUllrich2021}
  and Mathlib~4.37.1~\cite{Mathlib2026}. Its local verification report
  lists only \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}
  for the two proofs. Separately, GitHub Actions run
  \lean{52573796793} in the Palomar submission repository completed
  successfully~\cite{PalomarRun2026}. As of this revision, the
  formalization has yet to be registered with Palomar.
  Appendix~\ref{sec:appendix-concordance} gives the scope of the checks.
\end{enumerate}

\section{Normalized Orbit Fields, Resonance Charts, and Certified Area Bounds}\label{sec:peaks-charts}

\correspondence{This section corresponds to the directories \lean{Fields}, \lean{Sharp},
\lean{Large}, \lean{Charts}, \lean{Certificate}, \lean{Low}, and \lean{Outer} under
\lean{StandardMapModerateThreshold}.}

To control the finite-length expansion loss of the companion transfer-matrix cocycle uniformly down to $K = 2\pi k
= 3130$ without excising resonant parameters, we isolate the phase-space events where consecutive transfer steps
nearly cancel. Normalizing an almost-singular orbit segment at a maximally amplified interior date produces a
bounded scalar sequence satisfying an approximate homogeneous three-term recurrence. These \emph{admissible orbit
fields} define compact Borel peak events $R_3(k)$, $R_5(k)$, and $\chi(k)$ on $\TT^2$. In this section we
establish compactness and score-envelope integrability for orbit fields (Subsection~\ref{subsec:orbit-fields}),
bound the mean single-step singular-value excess and adaptive reciprocal-weight integrals on monotone arcs
(Subsection~\ref{subsec:singular-excess-arcs}), construct signed quarter-turn resonance charts and
measure-preserving time reversal (Subsection~\ref{subsec:quarter-charts}), prove analytic defect-tube measure
bounds when both neighboring potentials are large (Subsection~\ref{subsec:large-neighbors}), prove soundness of a
fixed-point ($B = 10^4$) Taylor, continuant, and secant subdivision engine
(Subsection~\ref{subsec:certificate-engine}), and combine certified sector covers with a remote-detuning slice
estimate to obtain parameter-free two-scale area bounds on $R_5(k)$ and $\chi(k)$
(Subsections~\ref{subsec:near-and-outer-covers}--\ref{subsec:radius-five-synthesis}).

\subsection{Normalized Orbit Fields, Compact Peak Events, and Score Envelopes}\label{subsec:orbit-fields}

\correspondence{Formalized in \lean{Fields} (\lean{Peak.lean}, \lean{Maximum.lean}, and
\lean{Cost.lean}); key declarations include \lean{Admissible}, \lean{peak\_compact}, \lean{peak\_measurable},
\lean{R3}, \lean{R5}, \lean{chi}, \lean{chi\_subset\_R5}, \lean{Scores.\allowbreak best}, \lean{Scores.\allowbreak
integrable}, \lean{rowWeight}, and \lean{rowNorm\_le\_weight}.}

We work in companion coordinates on $\TT^2 = \TT \times \TT$ ($\TT = \RR/\ZZ$) equipped with normalized Lebesgue
probability area $m$. For $k \in \RR$, set $K = 2\pi k$ and $M = K + 4$. The companion automorphism $T_k : \TT^2
\to \TT^2$,
\[
  T_k(q_0, q_{-1}) \;=\; \bigl(2q_0 + k\sin(2\pi q_0) - q_{-1},\; q_0\bigr) \pmod 1,
\]
is an $m$-preserving diffeomorphism. Writing $q_i(z) = (T_k^i z)_1 \in \TT$ for $z \in \TT^2$ and $i \in \ZZ$, we
have $q_0(z) = z_1$, $q_{i-1}(z) = (T_k^i z)_2$, $q_{-1}(z) = z_2$, and
\begin{equation}\label{eq:companion-recurrence}
  q_{i+1}(z) \;=\; 2q_i(z) + k\sin\bigl(2\pi q_i(z)\bigr) - q_{i-1}(z) \quad \text{in } \TT.
\end{equation}
With the torus potential $\mathcal{V}_k(q) = 2 + K\cos(2\pi q)$, the continuous orbit potential $v_i(z) =
\mathcal{V}_k(q_i(z))$ satisfies $v_i(T_k^j z) = v_{i+j}(z)$ for all $i,j \in \ZZ$, and $|v_i(z)| \le K + 2 = M -
2$ whenever $k \ge 0$.

\begin{definition}[Orbit fields, residuals, and peak events]\label{def:orbit-fields-peaks}
For an \emph{orbit field} $u = (u_i)_{i \in \ZZ} \in \RR^\ZZ$ and $z \in \TT^2$, the \emph{tridiagonal residual}
at date $i \in \ZZ$ is
\begin{equation}\label{eq:tridiagonal-residual}
  (\mathcal{L}_{k,z} u)_i \;=\; v_i(z) u_i - u_{i-1} - u_{i+1}.
\end{equation}
Given $a, b \in \NN$ and $\varepsilon : \ZZ \to \RR$, $u$ is \emph{$(a,b,\varepsilon)$-admissible at $z$} if $u_0
= 1$, $|u_i| \le 1$ for all $-a \le i \le b$, and $|(\mathcal{L}_{k,z} u)_i| \le \varepsilon_i$ for all $-a < i <
b$. The associated \emph{peak event} is
\[
  P_k(a, b; \varepsilon) \;=\; \bigl\{\, z \in \TT^2 \;\big|\;
    \exists\, u \in \RR^\ZZ \text{ that is } (a,b,\varepsilon)\text{-admissible at } z \,\bigr\}.
\]
Writing constant tolerances as constant functions on $\ZZ$, we define
\begin{equation}\label{eq:R3-R5-chi}
  R_3(k) = P_k\bigl(3, 3; M^{-2}\bigr), \qquad
  R_5(k) = P_k\bigl(5, 5; M^{-4}\bigr), \qquad
  \chi(k) = P_k\bigl(12, 12; \varepsilon^{\chi}_k\bigr),
\end{equation}
where $\varepsilon^{\chi}_{k,i} = M^{-11}$ for $|i| \le 5$ and $\varepsilon^{\chi}_{k,i} = M^{-5}$ for $|i| \ge
6$.
\end{definition}

\begin{proposition}[Properties and compactness of peak events]\label{prop:peak-compact}
Let $k \in \RR$, $a, b \in \NN$, and $\varepsilon : \ZZ \to \RR$.
\begin{enumerate}[label=(\alph*)]
  \item Every $(a,b,\varepsilon)$-admissible $u$ at $z$ satisfies
  $|v_i(z)|\,|u_i| \le 2 + \varepsilon_i$ for all $-a < i < b$.
  \item If $a' \le a$, $b' \le b$, and $\varepsilon_i \le \varepsilon'_i$ on $-a' < i < b'$,
  then $P_k(a,b;\varepsilon) \subseteq P_k(a',b';\varepsilon')$. In particular,
  $\chi(k) \subseteq R_5(k) \subseteq R_3(k)$ for every $k \ge 0$.
  \item The set $P_k(a,b;\varepsilon)$ is compact in $\TT^2$ and hence Borel measurable.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), if $-a < i < b$ then $i \pm 1 \in [-a,b]$, so $|u_{i\pm 1}| \le 1$ and $|v_i(z)|\,|u_i| \le |u_{i-1}| +
|u_{i+1}| + |(\mathcal{L}_{k,z} u)_i| \le 2 + \varepsilon_i$. Part (b) is immediate from
Definition~\ref{def:orbit-fields-peaks}; when $k \ge 0$, $M \ge 4 \ge 1$ gives $M^{-11} \le M^{-4} \le M^{-2}$,
and $|i| \le 4 < 5$ on $(-5,5) \cap \ZZ$. For (c), equip $\RR^\ZZ$ with the product topology; by Tychonoff's
theorem, $\mathcal{Q} = [-1,1]^\ZZ$ is compact. Since $z \mapsto v_i(z)$ and coordinate projections on $\RR^\ZZ$
are continuous, $(z,w) \mapsto (\mathcal{L}_{k,z} w)_i$ is continuous, so the field graph
\[
  \mathcal{G}_k(a,b;\varepsilon)
  \;=\; \bigl\{(z,w) \in \TT^2 \times \mathcal{Q} : w_0 = 1\bigr\}
  \;\cap\; \bigcap_{-a < i < b}
  \bigl\{(z,w) \in \TT^2 \times \mathcal{Q} : |(\mathcal{L}_{k,z} w)_i| \le \varepsilon_i\bigr\}
\]
is closed in $\TT^2 \times \mathcal{Q}$ and hence compact. Every $(a,b,\varepsilon)$-admissible $u$ at $z$ pads by
$w_i = u_i$ on $-a \le i \le b$ and $w_i = 0$ outside to an element $(z,w) \in \mathcal{G}_k(a,b;\varepsilon)$
because $(\mathcal{L}_{k,z} w)_i$ for $-a < i < b$ inspects only $w_{i-1}, w_i, w_{i+1}$. Thus
$P_k(a,b;\varepsilon) = \pi_1(\mathcal{G}_k(a,b;\varepsilon))$ is compact and Borel.
\end{proof}

To maximize logarithmic decay over exact normalized fields ($\varepsilon = 0$), define for $a,b \in \NN$ and $u
\in \RR^\ZZ$ the \emph{end-row size} and \emph{field height}
\begin{equation}\label{eq:end-size-height}
  \mathcal{E}_{a,b}(u) \;=\; \max\bigl\{|u_{-a}|,\; |u_{-a+1}|,\; |u_{b-1}|,\; |u_b|\bigr\},
  \qquad
  h_k(a,b;u) \;=\; -\frac{\log \mathcal{E}_{a,b}(u)}{\log M}.
\end{equation}
Let $A(v) = \bigl(\begin{smallmatrix} v & -1 \\ 1 & 0 \end{smallmatrix}\bigr)$ with Euclidean operator norm
$\lVert A(v)\rVert$. For $d \ge 1$ ($d \in \{5,6\}$ below), define the single-step normalized log-norm and the
clipped row weight
\begin{equation}\label{eq:row-weight}
  \nu_k(z,i) \;=\; \frac{\log \lVert A(v_i(z))\rVert}{\log M}, \qquad
  w_{d,k}(z,i) \;=\; \frac{\log \max\bigl(M/d,\; |v_i(z)| + 2\bigr)}{\log M},
\end{equation}
and for any continuous weight $W : \TT^2 \times \ZZ \to \RR$, set $\mathcal{C}_W(a,b;z) = \sum_{i \in
((-a,b)\cap\ZZ)\setminus\{0\}} W(z,i)$. Later sections maximize over rectangular caps $\mathcal{W}(m_0, s, t) =
[m_0, s] \times [m_0, t]$ and total-length windows $\mathcal{W}_{\mathrm{tot}}(m_0, N) = \{(a,b) \in [m_0, N]^2 :
a + b - 1 \le N\}$.

\begin{proposition}[Row weights and compact score maxima]\label{prop:scores-maximum}
Let $k \ge 0$ and $d \ge 1$.
\begin{enumerate}[label=(\alph*)]
  \item For all $z \in \TT^2$ and $i \in \ZZ$, $0 \le \nu_k(z,i) \le w_{d,k}(z,i) \le 1$.
  \item Every $(a,b,0)$-admissible field $u$ at $z \in \TT^2$ satisfies
  $\mathcal{E}_{a,b}(u) > 0$.
  \item For any finite $\Lambda \subset \NN^2$ and penalty $\mathcal{C}(a,b;\cdot)$ continuous
  on $\TT^2$, the upper envelope
  \[
    \mathcal{S}^*_{k,\Lambda}(z) \;=\; \sup\Bigl(\{0\} \cup \bigl\{\,
      h_k(a,b;w) - \mathcal{C}(a,b;z) \;\big|\;
      (a,b) \in \Lambda,\; (z,w) \in \mathcal{G}_k(a,b;0) \,\bigr\}\Bigr)
  \]
  is attained at every $z \in \TT^2$, satisfies $\mathcal{S}^*_{k,\Lambda}(z) \ge 0$, dominates
  $h_k(a,b;u) - \mathcal{C}(a,b;z)$ for every $(a,b) \in \Lambda$ with $a,b \ge 1$ and every
  $(a,b,0)$-admissible $u$ at $z$, is monotone in $\Lambda$, and is upper semicontinuous,
  bounded, Borel measurable, and $m$-integrable on $\TT^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), $\det A(v) = 1$ implies $\lVert A(v)\rVert \ge 1$, while $\lVert A(v)\rVert \le |v| + 1 < |v| + 2 \le K +
4 = M$ and $M/d \le M$ with $\log M \ge \log 4 > 0$. For (b), induction on $j \in \{0,\dots,b\}$ shows $(u_{j-1},
u_j) \ne (0,0)$: $u_0 = 1$ handles $j = 0$, and if $u_j = u_{j+1} = 0$ for $1 \le j < b$, then $u_{j-1} = v_j(z)
u_j - u_{j+1} = 0$, a contradiction; setting $j = b$ gives $\mathcal{E}_{a,b}(u) > 0$. For (c), when $a,b \ge 1$,
zero-padding an $(a,b,0)$-admissible $u$ preserves $u_{-a}, u_{-a+1}, u_{b-1}, u_b$ and hence $\mathcal{E}_{a,b}$.
By (b), $(z,w) \mapsto \bigl(z, h_k(a,b;w) - \mathcal{C}(a,b;z)\bigr)$ is continuous on the compact graph
$\mathcal{G}_k(a,b;0)$, so the union $\mathcal{P}_\Lambda$ of $(\TT^2 \times \{0\})$ and these finite images is
compact in $\TT^2 \times \RR$. Each vertical fiber $\pi_2(\mathcal{P}_\Lambda \cap (\{z\} \times \RR))$ is
nonempty and compact, so $\mathcal{S}^*_{k,\Lambda}(z)$ is attained, nonnegative, and bounded above by $\sup
\pi_2(\mathcal{P}_\Lambda) < \infty$. For every $c \in \RR$, $\{z : \mathcal{S}^*_{k,\Lambda}(z) \ge c\} =
\pi_1(\mathcal{P}_\Lambda \cap (\TT^2 \times [c,\infty)))$ is compact and closed, proving upper semicontinuity,
measurability, and $m$-integrability.
\end{proof}

\subsection{Single-Step Singular Value Excess and Monotone-Arc Integration}\label{subsec:singular-excess-arcs}

\correspondence{Formalized in \lean{Sharp} (\lean{Variation.lean} and \lean{Mean.lean}) and in
\lean{Large} (\lean{Weight.lean}, \lean{Period.lean}, and \lean{Signed.lean}); key declarations include
\lean{Sharp.\allowbreak norm\_upper}, \lean{Sharp.\allowbreak distance\_gap}, \lean{Sharp.\allowbreak row\_error},
\lean{Large.\allowbreak subst\_abs}, \lean{Large.\allowbreak scale}, \lean{Large.\allowbreak
weight\_interval\_abs}, \lean{Large.\allowbreak SignedArc.\allowbreak high\_density}, and \lean{Large.\allowbreak
SignedArc.\allowbreak outer\_density}.}

On $\RR$, define the lifted phase recurrence and its first two derivatives by
\[
  \phi_k(x) = 2x + k\sin(2\pi x), \quad
  V_k(x) = \phi'_k(x) = 2 + K\cos(2\pi x), \quad
  \phi''_k(x) = V'_k(x) = -2\pi K\sin(2\pi x).
\]
For $K > 0$, $|V_k(x)| \le K + 2 < K + 3$, while $\phi''_k \le 0$ on $[0, 1/2]$ and $\phi''_k \ge 0$ on $[1/2,
1]$. An interval $[a,b]$ ($a \le b$) is a \emph{monotone arc} if $\phi''_k$ has constant sign on $[a,b]$, and a
\emph{one-sided monotone arc} if $V_k$ also has constant sign on $[a,b]$.

\begin{lemma}[Change of variables on fixed-sign arcs]\label{lem:arc-subst}
Let $a \le b$, let $f : \RR \to \RR$ be differentiable with continuous derivative $h = f'$ of constant sign on
$[a,b]$, and let $g : \RR \to [0,\infty)$ be continuous. Then
\begin{equation}\label{eq:subst-abs}
  \int_a^b g\bigl(f(x)\bigr)\,|h(x)| \dd x
  \;=\; \left|\int_{f(a)}^{f(b)} g(y) \dd y\right|
  \;\le\; \int_{\underline{y}}^{\overline{y}} g(y) \dd y
  \qquad \bigl(f(a), f(b) \in [\underline{y}, \overline{y}]\bigr).
\end{equation}
If $[a,b]$ is a one-sided monotone arc for $V_k$ and $g$ is even, then $\int_a^b g(|V_k(x)|)|\phi''_k(x)|\dd x =
\bigl|\int_{|V_k(a)|}^{|V_k(b)|} g(y)\dd y\bigr|$.
\end{lemma}

\begin{proof}
Because $g \ge 0$ and $h$ has constant sign on $[a,b]$, $(g \circ f)h$ has constant sign, so $\int_a^b
g(f(x))|h(x)|\dd x = \bigl|\int_a^b g(f(x))f'(x)\dd x\bigr| = \bigl|\int_{f(a)}^{f(b)} g(y)\dd y\bigr|$, which is
bounded by $\int_{\underline{y}}^{\overline{y}} g(y)\dd y$ when $f(a), f(b) \in [\underline{y}, \overline{y}]$. On
a one-sided monotone arc, either $|V_k| = V_k$ or $|V_k| = -V_k$; applying~\eqref{eq:subst-abs} to $\pm V_k$ and
using $g(-y) = g(y)$ gives the second claim.
\end{proof}

Set $D_1(k) = \int_{\TT^2} \nu_k(z,0)\dd m(z)$ and $\ell_k(z) = \log|\mathcal{V}_k(z_1)| / \log M$. Define
\[
  S(x) \;=\; \frac{x}{2} + \sqrt{1 + \left(\frac{x}{2}\right)^2}
       \;=\; \exp\bigl(\operatorname{arsinh}(x/2)\bigr),
  \qquad
  \gamma(x) \;=\;
  \begin{cases}
    \operatorname{arsinh}(x/2) - \log x & \text{if } x > 0, \\
    0 & \text{if } x = 0.
  \end{cases}
\]

\begin{proposition}[Single-step singular value and mean logarithmic excess]\label{prop:single-step-excess}
\leavevmode
\begin{enumerate}[label=(\alph*)]
  \item For all $x \in \RR$, $S(x) > 0$, $S(x)^2 = 1 + xS(x)$, and $\lVert A(x)\rVert \le S(|x|)$.
  For $x > 0$, $x \le S(x) \le x + 1$, $0 \le \gamma(x) = \log S(x) - \log x$,
  $x\gamma(x) \le S(x) - x$, $x^2\gamma(x) \le 1$, and
  $F(x) = x\gamma(x) + x - 2\sqrt{1+(x/2)^2}$ satisfies $F'(x) = \gamma(x)$ and $F(x) \in [-2, 0]$.
  \item For every $k \in \RR$ with $K = 2\pi k \ge 1550$,
  \begin{equation}\label{eq:distance-gap-bound}
    K \log M \left(D_1(k) - \int_{\TT^2} \ell_k \dd m\right) \;\le\; 1.2741,
    \qquad
    2000^2 \left(D_1(k) - \int_{\TT^2} \ell_k \dd m\right) \;\le\; 448.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), $(S(x) - x/2)^2 = 1 + (x/2)^2$ gives $S(x)^2 = 1 + xS(x)$, hence $x < S(x)$, and $\sqrt{1+(x/2)^2} \le 1
+ x/2$ for $x \ge 0$ gives $S(x) \le x + 1$. With $r = |x|$, $u = S(r) > 0$, $a = |\xi_1|$, and $b = |\xi_2|$,
$u^2 = 1 + ru$ implies $\bigl(u^2(a^2+b^2) - ((ra+b)^2 + a^2)\bigr)u = r(a - ub)^2 \ge 0$, so $|x\xi_1 - \xi_2|^2
+ |\xi_1|^2 \le u^2(\xi_1^2 + \xi_2^2)$ and $\lVert A(x)\rVert \le S(|x|)$. For $x > 0$, $\log(S(x)/x) \le S(x)/x
- 1$ gives $0 \le x\gamma(x) \le S(x) - x$, and multiplying by $x \le S(x)$ gives $x^2\gamma(x) \le S(x)^2 - xS(x)
= 1$. Differentiating $F$ directly gives $F'(x) = \gamma(x)$, while $F(x) = x\gamma(x) + 2(x - S(x))$ and $0 \le
x\gamma(x) \le S(x) - x \le 1$ yield $-2 \le F(x) \le 0$.

For (b), set $\gamma_\varepsilon(y) = \gamma(\varepsilon + |y|)$ ($\varepsilon > 0$). By (a),
$y^2\gamma_\varepsilon(y) \le 1$ and $\bigl|\int_a^b \gamma_\varepsilon(y)\dd y\bigr| \le 2\int_0^{\max(|a|,|b|)}
\gamma_\varepsilon(y)\dd y \le 4$. Since $1 \le \cos^2(2\pi x) + |\sin(2\pi x)|$, $(y-2)^2 \le 1.1 y^2 + 44$, $44
\le 0.00002 K^2$ ($K \ge 1550$), and $(2\pi)^{-1} \le 0.15916$, we have $0.99998 K \le \frac{1.1}{1550} V_k(x)^2 +
0.15916 |\phi''_k(x)|$. Multiplying by $\gamma_\varepsilon(V_k(x))$ and integrating over $[0,1/2]$ and $[1/2,1]$
via Lemma~\ref{lem:arc-subst} gives $0.99998 K \int_0^1 \gamma_\varepsilon(V_k(x))\dd x \le \frac{1.1}{1550} + 8
\times 0.15916$, whence $K \int_{\TT^2} \gamma_\varepsilon(\mathcal{V}_k(z_1))\dd m \le 1.2741$. Let $g(z) = \log
M(\nu_k(z,0) - \ell_k(z)) \le \gamma(|\mathcal{V}_k(z_1)|)$ (with $\log 0 = 0$; integrability of $\ell_k$ follows
from Jensen's inequality $\int_{\TT^2} \log|\mathcal{V}_k(z_1)|\dd m \ge \log(\pi k) > 0$). Applying dominated
convergence to $G_n(z) = \min\bigl(g(z), \gamma_{(n+1)^{-1}}(\mathcal{V}_k(z_1))\bigr)$ yields the first
inequality in~\eqref{eq:distance-gap-bound}; since $\log M \ge \log 1554 > 7.3485$ and $1550 \times 7.3485 >
11{,}390$, the second follows.
\end{proof}

Next, define the truncated reciprocal weight, adaptive potential scale (for $K \ge 0$), two-step product density,
and ripple integrand by
\begin{equation}\label{eq:W-scale-density}
  W(y) = \frac{1}{\max(1, |y|)}, \quad
  \omega_k(x) = W\bigl(V_k(x)\bigr), \quad
  \sigma(k) = \max\Bigl(\min(K, 1600),\; 0.625\,\min(K, 10000)\Bigr),
\end{equation}
\[
  \rho_{k,t}(p) \;=\; \omega_k(p)\,\omega_k\bigl(\phi_k(p) - t\bigr), \qquad
  \mathcal{R}_{k,t}(p) \;=\; \sigma(k)\,\omega_k\bigl(\phi_k(p) - t\bigr)\,|V_k(p)| - 6.43\,|V_k(p)|.
\]
Clearly $1550 \le \sigma(k) \le K$ for $K \ge 1550$, $1956.25 \le \sigma(k) \le 0.625 K$ for $K \ge 3130$, and
$\sigma(k) = 6250$ for $K \ge 10000$.

\begin{proposition}[Adaptive reciprocal-weight and product-density bounds]\label{prop:weight-and-density}
Let $k \in \RR$ satisfy $K = 2\pi k \ge 1550$.
\begin{enumerate}[label=(\alph*)]
  \item If $a > 0$, $r \ge 3.5$, and $\log(1603/a) \le r$, then
  $\sigma(k)\log\bigl(\frac{K+3}{a}\bigr) \le K r$.
  \item One has $\sigma(k)\int_0^1 \omega_k(x)\dd x \le 6.43$ and, for all $a,b \in \RR$,
  \begin{equation}\label{eq:weight-interval}
    \sigma(k) \left|\int_a^b \omega_k(x) \dd x\right| \;\le\; 6.43\,|b - a| + 3.242.
  \end{equation}
  \item On any one-sided monotone arc $[a,b]$ with $|V_k| \ge R \ge 1$ and $\log(1603/R) \le C$
  ($C \ge 3.5$), every $t \in \RR$ satisfies
  \begin{equation}\label{eq:high-density-general}
    \sigma(k) \int_a^b \rho_{k,t}(p) \dd p
    \;\le\; 0.0042\,(b - a) + \frac{3.242}{R^2} + \frac{6.43}{1550}\,(0.161\,C),
  \end{equation}
  where the additive constant is at most $0.003$ for $R = 70$ and at most $0.00847$ for $R = 24$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), whenever $0 < m \le K$, $r_0 \ge 1$, and $\log\bigl(\frac{m+3}{a}\bigr) \le r_0$,
$\log\bigl(\frac{K+3}{m+3}\bigr) \le \frac{K+3}{m+3} - 1 \le \frac{K}{m} - 1$ gives
$m\log\bigl(\frac{K+3}{a}\bigr) \le m r_0 + (K - m) \le K r_0$. This applies directly to $m_1 = \min(K, 1600)$
with $r_0 = r$; for $m_2 = \min(K, 10000)$, $\log(10003/1603) \le 2$ gives $m_2\log\bigl(\frac{K+3}{a}\bigr) \le
K(r + 2)$, and $0.625(r + 2) \le r$ for $r \ge 3.5$.

For (b), $1 \le |\cos(2\pi x)| + |\sin(2\pi x)|$ and $K|\cos(2\pi x)| \le |V_k(x)| + 2$ imply $K \le 1.01|V_k(x)|
+ 0.161|\phi''_k(x)|$. Multiplying by $\omega_k(x)$ (using $W(y)|y| \le 1$) and applying Lemma~\ref{lem:arc-subst}
on any monotone arc $[u,v]$ with $|V_k| \le K + 3$, $\int_{-(K+3)}^{K+3} W(y)\dd y = 2(1 + \log(K+3))$, $\log 1603
\le 7.4$, and (a) yields $\sigma(k)\int_u^v \omega_k(x)\dd x \le 1.01(v - u) + 0.161 \times 16.8 = 1.01(v - u) +
2.7048$. Summing over $[0,1/2]$ and $[1/2,1]$ gives $6.4196 \le 6.43$. On a sub-arc $[u,v]$ of $[0,1/2]$ or
$[1/2,1]$ sharing an endpoint $c \in \{0, 1/2, 1\}$, either $v - u \ge 0.2$, so $1.01(v-u) + 2.7048 \le 6.43(v-u)
+ 1.621$, or $v - u \le 0.2$, where $|\cos(2\pi x)| \ge 1 - (1.26)^2/2 > 0.2$ implies $|V_k(x)| \ge 0.2 K - 2$ and
$\sigma(k)\omega_k(x) \le 6.43$ pointwise. Splitting an arbitrary $[a,b]$ at integer endpoints and $1/2$
yields~\eqref{eq:weight-interval}.

For (c), applying Lemma~\ref{lem:arc-subst} to $f(p) = \phi_k(p) - t$ ($f' = V_k$) and
using~\eqref{eq:weight-interval} gives $\int_u^v \mathcal{R}_{k,t}(p)\dd p \le 3.242$ on every subinterval $[u,v]
\subseteq [a,b]$. Since $p \mapsto \omega_k(p)^2 \le R^{-2}$ is nonnegative and monotone on $[a,b]$, the second
mean value theorem gives $\int_a^b \omega_k(p)^2 \mathcal{R}_{k,t}(p)\dd p \le 3.242/R^2$. On $|V_k| \ge R \ge 1$,
$\omega_k(p)|V_k(p)| = 1$, so $\omega_k(p)^2 \mathcal{R}_{k,t}(p) = \sigma(k)\rho_{k,t}(p) - 6.43\omega_k(p)$,
while Lemma~\ref{lem:arc-subst} and (a) give $\sigma(k)\int_a^b \omega_k(p)\dd p \le 1.01(b-a) + 0.161 C$.
Dividing by $\sigma(k) \ge 1550$ gives~\eqref{eq:high-density-general}; taking $C = 3.5$ for $R = 70$ and $C =
4.25$ for $R = 24$ yields $0.003$ and $0.00847$.
\end{proof}

\subsection{Signed Quarter-Turn Charts, Resonance Detuning, and Time Reversal}\label{subsec:quarter-charts}

\correspondence{Formalized in \lean{Charts} (\lean{Sample.lean}, \lean{Nearest.lean},
\lean{Area.lean}, and \lean{Reverse.lean}); key declarations include \lean{Low.\allowbreak detuning},
\lean{Charts.\allowbreak parity}, \lean{Charts.\allowbreak lift}, \lean{Charts.\allowbreak coord},
\lean{Charts.\allowbreak transition}, \lean{Charts.\allowbreak Turn}, \lean{Charts.\allowbreak local\_pair\_at},
\lean{Charts.\allowbreak patch\_measure}, and \lean{Charts.\allowbreak rev}.}

Set $\Gamma(k) = 2\pi K = 4\pi^2 k$ and define, for each $j \in \NN$, the \emph{quadratic detuning} and
\emph{parity}
\begin{equation}\label{eq:detuning-parity}
  \Delta_j(k) \;=\; \frac{K(K - j\pi)}{2}, \qquad \epsilon_j \;=\; (-1)^j \in \{\pm 1\}.
\end{equation}
We say that $k$ is \emph{near resonance} if $\Delta_j(k) \in [-6, 9]$ for some $j \in \NN$. For $K > 0$ and $c \in
\RR$, define the local phase and potential models
\begin{equation}\label{eq:local-trig-models}
  g_{K,c}(x) \;=\; \frac{x^2}{2} + K^2\left(1 - \cos\frac{x - c}{K}\right) - \frac{(x - c)^2}{2},
  \qquad
  \psi_{K,c}(x) \;=\; c + K\sin\frac{x - c}{K},
\end{equation}
satisfying $g'_{K,c} = \psi_{K,c}$, $\psi'_{K,c}(x) = \cos\bigl(\frac{x-c}{K}\bigr)$, and the Taylor and Lipschitz
estimates
\begin{equation}\label{eq:trig-model-taylor}
  0 \le \frac{x^2}{2} - g_{K,c}(x) \le \frac{(x - c)^4}{24 K^2}, \qquad
  \bigl|\psi_{K,c}(x) - x\bigr| \le \frac{|x - c|^3}{6 K^2}, \qquad
  \bigl|g_{K,c}(x)\bigr| \le \frac{(|x| + |c|)^2}{2},
\end{equation}
together with $(1 - 10^{-4})|x - y| \le |\psi_{K,c}(x) - \psi_{K,c}(y)| \le |x - y|$ for $K \ge 1550$, $|c| \le
2$, and $|x|, |y| \le 2.0001$ (since $|x-c|/K \le 0.003$ implies $\cos\bigl(\frac{x-c}{K}\bigr) \ge 0.99999$).

Write $\pi_{\TT} : \RR \to \TT$ and $\pi_{\TT^2} = \pi_{\TT} \times \pi_{\TT} : \RR^2 \to \TT^2$. For orientation
and quarter signs $\eta, s, r \in \{\pm 1\}$, define
\begin{equation}\label{eq:quarter-lift-coord}
  \Lambda_{k,\eta,s}(x) = s\left(\frac{1}{4} + \frac{2 - \eta x}{\Gamma(k)}\right), \qquad
  \Xi_{k,\eta,s}(t) = \eta\left(2 - \Gamma(k)\Bigl(st - \frac{1}{4}\Bigr)\right),
\end{equation}
$\varpi_{k,\eta,s}(x) = \pi_{\TT}(\Lambda_{k,\eta,s}(x))$, $\Phi_{k,\eta,s,r}(x,a) = (\varpi_{k,\eta,s}(x),
\varpi_{k,\eta,r}(a))$ (noting $\Phi_{k,-\eta,s,r}(-x,-a) = \Phi_{k,\eta,s,r}(x,a)$), and the \emph{time-reversal
involution} $\mathcal{I}_k(q_0, q_{-1}) = (q_0, 2q_0 + k\sin(2\pi q_0) - q_{-1}) \pmod 1$.

\begin{proposition}[Quarter-turn transition dynamics, time reversal, and chart area]\label{prop:quarter-charts}
Let $K = 2\pi k > 0$, $j \in \NN$, and $\eta, s, r \in \{\pm 1\}$.
\begin{enumerate}[label=(\alph*)]
  \item For every $x \in \RR$, $\mathcal{V}_k(\varpi_{k,\eta,s}(x)) = \eta\,\psi_{K,2\eta}(x)$
  and
  \begin{equation}\label{eq:phi-at}
    \phi_k\bigl(\Lambda_{k,\eta,s}(x)\bigr)
    \;=\; \frac{s(1 + j)}{2} + \frac{s\bigl(2 + 2\Delta_j(k) - g_{K,2\eta}(x)\bigr)}{\Gamma(k)}.
  \end{equation}
  \item Set $d = 2 + 2\Delta_j(k) - 2(1 + \epsilon_j)sr$ and $b = \eta\epsilon_j rs \in \{\pm 1\}$.
  Whenever $y + \epsilon_j a = b\bigl(g_{K,2\eta}(x) - d\bigr)$,
  \begin{equation}\label{eq:quarter-transition}
    2\varpi_{k,\eta,s}(x) + k\sin\bigl(2\pi \varpi_{k,\eta,s}(x)\bigr) - \varpi_{k,\eta,r}(a)
    \;=\; \varpi_{k,\eta,\epsilon_j r}(y) \quad \text{in } \TT.
  \end{equation}
  Swapping $(s,r) \leftrightarrow (r,s)$ preserves $(d,b)$, while advancing
  $(s,r) \mapsto (\epsilon_j r, s)$ preserves $d$ and replaces $b$ by $\epsilon_j b$.
  \item The involution $\mathcal{I}_k$ preserves $m$ and satisfies
  $T_k^i \circ \mathcal{I}_k = \mathcal{I}_k \circ T_k^{-i}$, $q_i(\mathcal{I}_k z) = q_{-i}(z)$,
  $v_i(\mathcal{I}_k z) = v_{-i}(z)$, and $\mathcal{I}_k(R_5(k)) = R_5(k)$. If
  $c + \epsilon_j a = b(g_{K,2\eta}(x) - d)$, then
  \begin{equation}\label{eq:rev-loc}
    \mathcal{I}_k\bigl(\Phi_{k,\eta,s,r}(x,a)\bigr)
    \;=\; \Phi_{k,\eta,s,\epsilon_j r}(x,c),
  \end{equation}
  which for odd $j$ ($\epsilon_j = -1$) also equals $\Phi_{k,-\eta,s,-r}(-x, -c)$.
  \item For $\mathcal{Q}_0 = (-1/2, 1/2]^2$ and any Borel $S \subseteq \RR^2$ with
  $\Leb(S) < \infty$, the torus patch
  $\mathcal{P}_{k,\eta,s,r}(S) = \pi_{\TT^2}\bigl((\Xi_{k,\eta,s} \times \Xi_{k,\eta,r})^{-1}(S) \cap \mathcal{Q}_0\bigr)$
  satisfies $\Gamma(k)^2 m(\mathcal{P}_{k,\eta,s,r}(S)) \le \Leb(S)$, and contains
  $\Phi_{k,\eta,s,r}(x,a)$ whenever $K \ge 1550$, $(x,a) \in S$, and $|x|, |a| \le 600$.
  \item If $K \ge 1550$, $0 \le R \le 100$, $(R + 2)^3 < 14{,}415{,}000(R - L)$,
  $z \in R_5(k)$, and $|v_{-1}(z)| \le L$, there exist $s, r \in \{\pm 1\}$ such that for each
  $\eta \in \{\pm 1\}$ one has $z = \Phi_{k,\eta,s,r}(x,a)$ with $|x| \le 2.00001$ and $|a| \le R$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), the angle identity $2\pi\Lambda_{k,\eta,s}(x) = s(\pi/2 - \alpha)$ with $\alpha = \eta(x - 2\eta)/K$
gives $\cos(2\pi\Lambda_{k,\eta,s}(x)) = \sin\alpha$ and $\sin(2\pi\Lambda_{k,\eta,s}(x)) = s\cos\alpha$, whence
$\mathcal{V}_k(\varpi_{k,\eta,s}(x)) = \eta\psi_{K,2\eta}(x)$ and
\begin{align*}
  \Gamma(k)\,\phi_k\bigl(\Lambda_{k,\eta,s}(x)\bigr)
  &\;=\; s\pi K + 2s(2 - \eta x) + sK^2\cos\frac{x - 2\eta}{K} \\
  &\;=\; s(1+j)\pi K + s\bigl(2 + 2\Delta_j(k) - g_{K,2\eta}(x)\bigr),
\end{align*}
dividing by $\Gamma(k)$ to give~\eqref{eq:phi-at}. For (b), write $j = 2q + r_0$ ($r_0 \in \{0,1\}$) to verify $n
:= \frac{s(1+j)}{2} - \frac{r}{4} - \frac{\epsilon_j r}{4} \in \ZZ$. Substituting $y + \epsilon_j a =
\eta\epsilon_j rs(g_{K,2\eta}(x) - d)$ and $s^2 = r^2 = \eta^2 = \epsilon_j^2 = 1$ gives $\epsilon_j r(2 - \eta y)
+ r(2 - \eta a) = s(2 + 2\Delta_j(k) - g_{K,2\eta}(x))$; dividing by $\Gamma(k)$ and using~\eqref{eq:phi-at}
yields $\phi_k(\Lambda_{k,\eta,s}(x)) - \Lambda_{k,\eta,r}(a) = \Lambda_{k,\eta,\epsilon_j r}(y) + n$,
proving~\eqref{eq:quarter-transition}.

For (c), $\mathcal{I}_k = \tau \circ T_k$ where $\tau(q_0, q_{-1}) = (q_{-1}, q_0)$ preserves $m$,
$\mathcal{I}_k^2 = \mathrm{id}_{\TT^2}$, and $T_k \circ \mathcal{I}_k = \tau = \mathcal{I}_k \circ T_k^{-1}$.
Reversing $u_i \mapsto u_{-i}$ preserves $(5,5,M^{-4})$-admissibility, and $(\mathcal{I}_k z)_2 = q_1(z)$
gives~\eqref{eq:rev-loc}. For (d), $\pi_{\TT^2}|_{\mathcal{Q}_0}$ is a measure-preserving bijection onto $\TT^2$
and $(\Xi_{k,\eta,s} \times \Xi_{k,\eta,r})_* \Leb = \Gamma(k)^{-2}\Leb$, so $m(\mathcal{P}_{k,\eta,s,r}(S)) \le
\Gamma(k)^{-2}\Leb(S)$; for $K \ge 1550$ and $|x| \le 600$, $\Gamma(k) > 9000$ gives $|\Lambda_{k,\eta,s}(x)| \le
0.35 < 1/2$. For (e), representing $p \in \TT$ by $t \in (-1/2, 1/2]$ and choosing $s \in \{\pm 1\}$ with $st \in
[0, 1/2]$ gives $p = \varpi_{k,\eta,s}(x)$ with $|x - 2\eta|/K \le \pi/2$. If $|\psi_{K,2\eta}(x)| \le l$ and
$(w+2)^3 < 14{,}415{,}000(w - l)$ ($0 \le w \le 100$), then~\eqref{eq:trig-model-taylor} and $6K^2 \ge
14{,}415{,}000$ give $\psi_{K,2\eta}(-w) < -l \le l < \psi_{K,2\eta}(w)$, so monotonicity of $\psi_{K,2\eta}$ on
$[2\eta - \frac{\pi}{2}K, 2\eta + \frac{\pi}{2}K]$ forces $|x| \le w$. Applying this to $z_1$ ($|v_0(z)| \le 2 +
M^{-4}$, $w = 2.00001$) and $z_2$ ($|v_{-1}(z)| \le L$, $w = R$) completes the proof.
\end{proof}

\subsection{Two-Step Tubes and Analytic Measure Bounds for Large Neighboring Potentials}\label{subsec:large-neighbors}

\correspondence{Formalized in \lean{Large} (\lean{Partition.lean}, \lean{Volume.lean}, and
\lean{Outer.lean}); key declarations include \lean{Large.\allowbreak return\_lower}, \lean{Large.\allowbreak
SignedArc.\allowbreak middle\_density}, \lean{Large.\allowbreak density\_bound}, \lean{Large.\allowbreak width},
\lean{Large.\allowbreak field\_error}, \lean{Large.\allowbreak large\_near}, and \lean{Large.\allowbreak
outer\_large}.}

For $R \ge 12$, define the large-neighbor subset $R_5^{>}(k; R) = \{z \in R_5(k) : |v_{-1}(z)| \ge R \text{ and }
|v_1(z)| \ge R\}$. Near resonance, a phase $p$ with intermediate potential $|V_k(p)| \in [12, 70]$ jumps in one
step to a potential of modulus at least $\frac{1}{4}|V_k(p)|^2$, replacing the $R^{-2}$ tail
in~\eqref{eq:high-density-general} by a parameter-free cubic reciprocal.

\begin{lemma}[Quadratic first-return amplification and active charges]\label{lem:intermediate-cubic}
Let $K = 2\pi k \ge 1550$, let $s \in \{\pm 1\}$, and set $t_0 = \Lambda_{k,1,s}(0)$.
\begin{enumerate}[label=(\alph*)]
  \item Suppose $\Delta_j(k) \in [-6,9]$ for some $j \in \NN$. Whenever
  $t := |V_k(p)| \in [12, 70]$, one has $|V_k(\phi_k(p) - t_0)| \ge \frac{1}{4} t^2$ and
  $K\rho_{k,t_0}(p) \le \frac{2}{3} W(t)^3 |\phi''_k(p)|$; consequently, on any one-sided
  monotone arc $[u,w]$ mapped into $|V_k| \in [12,70]$,
  $\sigma(k)\int_u^w \rho_{k,t_0}(p)\dd p \le \frac{1}{432}$.
  \item Under $\Delta_j(k) \in [-6,9]$,
  $\sigma(k)\int_{\{p \in (0,1] : |V_k(p)| \ge 12\}} \rho_{k,t_0}(p)\dd p \le 0.02546$.
  Unconditionally (for all $K \ge 1550$ and $t \in \RR$),
  $\sigma(k)\int_{\{p \in (0,1] : |V_k(p)| \ge 24\}} \rho_{k,t}(p)\dd p \le 0.03808$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), write $\pi_{\TT}(p) = \varpi_{k,1,r}(x)$ with $r \in \{\pm 1\}$ and $|x| \le 71$ as in
Proposition~\ref{prop:quarter-charts}(e). By~\eqref{eq:trig-model-taylor}, $|t - |x|| \le |\psi_{K,2}(x) - x| <
0.03$, so $0.996 t \le |x| \le 1.004 t$, while $(x - 2)^4 \le 73^2(1.2 t)^2$ and $24 K^2 \ge 57{,}000{,}000$ give
$g_{K,2}(x) \in [0.49 t^2, 0.505 t^2]$. Applying Proposition~\ref{prop:quarter-charts}(b) with $a = 0$ and $d = 2
+ 2\Delta_j(k) - 2(1+\epsilon_j)rs \in [-14, 24]$ yields $|V_k(\phi_k(p) - t_0)| = |\psi_{K,2}(y)|$ with $|y| =
g_{K,2}(x) - d \in [0.49 t^2 - 24, 0.505 t^2 + 14]$. Bounding $|\psi_{K,2}(y) - y|$
via~\eqref{eq:trig-model-taylor} separately on $t \in [12,30]$ ($|y| \le 470$) and $t \in [30,70]$ ($|y| \le
2490$) gives $|\psi_{K,2}(y)| \ge 0.25 t^2$, so $\omega_k(\phi_k(p) - t_0) \le 4 W(t)^2$. Meanwhile, $|V_k(p)| \le
70$ implies $|\cos(2\pi p)| \le 72/1550 < 0.05$, $|\sin(2\pi p)| > 0.99$, and $|\phi''_k(p)| = 2\pi K|\sin(2\pi
p)| \ge 6K$, giving $K\rho_{k,t_0}(p) \le \frac{2}{3} W(t)^3 |\phi''_k(p)|$. Integrating via
Lemma~\ref{lem:arc-subst} yields $\sigma(k)\int_u^w \rho_{k,t_0}(p)\dd p \le \frac{2}{3}\int_{12}^{70} y^{-3}\dd y
\le \frac{1}{432}$.

For (b), on each monotone half-period $[0,1/2]$ and $[1/2,1]$, the preimage of any closed one-sided interval under
$V_k$ is empty or a single one-sided monotone arc. Covering $\{|V_k| \ge 12\}$ on each half-period by
$V_k^{-1}([12,70])$, $V_k^{-1}([-70,-12])$ (paying $\le 1/432$ each) and the disjoint tails $V_k^{-1}([70, K+3])$,
$V_k^{-1}([-(K+3), -70])$ (paying $\le 0.0042\,\Leb + 2 \times 0.003$ by
Proposition~\ref{prop:weight-and-density}(c)) sums over both half-periods to $0.0042 + 4/432 + 0.012 \le 0.02546$.
Unconditionally, covering $\{|V_k| \ge 24\}$ by $V_k^{-1}([24, K+3])$ and $V_k^{-1}([-(K+3), -24])$ on each
half-period pays $0.0042 + 4 \times 0.00847 = 0.03808$.
\end{proof}

\begin{theorem}[Analytic measure bounds for large neighboring potentials]\label{thm:large-neighbors-area}
Let $k \in \RR$ satisfy $K = 2\pi k \ge 1550$.
\begin{enumerate}[label=(\alph*)]
  \item If $k$ is near resonance ($\Delta_j(k) \in [-6,9]$ for some $j \in \NN$), then
  $\sigma(k) K\,m\bigl(R_5^{>}(k; 12)\bigr) \le 0.0991$.
  \item For every $k$ without restriction, $\sigma(k) K\,m\bigl(R_5^{>}(k; 24)\bigr) \le 0.1482$.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $R \in \{12, 24\}$, $\varepsilon_* = 1500^{-4} > M^{-4}$, and $z \in R_5^{>}(k; R)$ with witness field $f$.
For $\iota \in \{\pm 1\}$, $|v_\iota(z)| \ge 12$ and $|v_\iota(z)f_\iota - 1 - f_{2\iota}| \le \varepsilon_*$
yield $|f_\iota| \le 0.167$, so $|\mathcal{V}_k(z_1) - f_{-1} - f_1| \le \varepsilon_*$ gives
$|\mathcal{V}_k(z_1)| \le 0.335$; by Proposition~\ref{prop:quarter-charts}(e), $z_1 = \pi_{\TT}(x)$ for some $s
\in \{\pm 1\}$ and $x \in (-1/2, 1/2]$ in the window $|\Xi_{k,1,s}(x)| \le 0.34$. Let $p_{-1}, p_1 \in (0,1]$
represent $z_2$ and $(\mathcal{I}_k z)_2$, and set $t_0 = \Lambda_{k,1,s}(0)$. Since $V_k$ is
$\Gamma(k)$-Lipschitz and $\Gamma(k)|x - t_0| = |\Xi_{k,1,s}(x)| \le 0.34$, we have $|V_k(\phi_k(p_\iota) - t_0)|
\le |v_{2\iota}(z)| + 0.34$. From $|v_{2\iota}(z)f_{2\iota} - f_\iota - f_{3\iota}| \le \varepsilon_*$ we obtain
$\max(1, |V_k(\phi_k(p_\iota) - t_0)|)|f_{2\iota}| \le 1.51$, which combined with $|V_k(p_\iota)|\,|f_\iota -
V_k(p_\iota)^{-1}| \le |f_{2\iota}| + M^{-4}$ and $|V_k| \le M$ yields $|f_\iota - v_\iota(z)^{-1}| + M^{-4}/2 \le
1.52\,\rho_{k,t_0}(p_\iota) =: E_{k,s}(p_\iota)$. Hence the $\mathcal{I}_k$-invariant defect $\mathcal{D}_k(z) =
\mathcal{V}_k(z_1) - v_{-1}(z)^{-1} - v_1(z)^{-1}$ satisfies $|\mathcal{D}_k(z)| \le E_{k,s}(p_{-1}) +
E_{k,s}(p_1)$. Selecting the larger of $E_{k,s}(p_{-1})$ and $E_{k,s}(p_1)$ via $\mathcal{I}_k$ covers $R_5^{>}(k;
R)$ by $\mathcal{T}_R \cup \mathcal{I}_k^{-1}(\mathcal{T}_R)$, where $\mathcal{T}_R = \bigcup_{s \in \{\pm 1\}}
\pi_{\TT^2}(\mathcal{U}_{k,s,R})$ and
\[
  \mathcal{U}_{k,s,R} \;=\; \left\{ (x,p) \in \Bigl(-\frac{1}{2}, \frac{1}{2}\Bigr] \times (0,1]
  \;\middle|\;
  \begin{aligned}
    &|\Xi_{k,1,s}(x)| \le 0.34,\; |V_k(p)| \ge R,\; |V_k(\phi_k(x) - p)| \ge 12, \\
    &\bigl|V_k(x) - V_k(p)^{-1} - V_k(\phi_k(x) - p)^{-1}\bigr| \le 2 E_{k,s}(p)
  \end{aligned}
  \right\}.
\]
For any two points $(x,p), (a,p) \in \mathcal{U}_{k,s,R}$ at fixed $p$, $|V_k| \le 0.35$ on $|\Xi_{k,1,s}| \le
0.34$ implies $|\phi_k(x) - \phi_k(a)| \le 0.35|x - a|$ and $|V_k(\phi_k(x) - p)^{-1} - V_k(\phi_k(a) - p)^{-1}|
\le \frac{0.35}{144}\Gamma(k)|x - a|$, whereas $|V_k(x) - V_k(a)| \ge 0.9999\,\Gamma(k)|x - a|$. Subtracting the
defects yields $\Gamma(k)|x - a| \le 4.02\,E_{k,s}(p) = 6.1104\,\rho_{k,t_0}(p)$. Integrating this horizontal
diameter bound over $p \in (0,1] \cap \{|V_k| \ge R\}$ by Tonelli's theorem and summing over $s \in \{\pm 1\}$ and
$\mathcal{I}_k^{-1}$ gives $\sigma(k)K\,m(R_5^{>}(k; R)) \le \frac{4 \times 6.1104\,C_R}{2 \times 3.1415}$, where
$C_{12} = 0.02546$ and $C_{24} = 0.03808$ from Lemma~\ref{lem:intermediate-cubic}(b) yield $0.0991$ and $0.1482$.
\end{proof}

\subsection{Fixed-Point Interval Enclosures, Polynomial Pruning, and Subdivision Soundness}\label{subsec:certificate-engine}

\correspondence{Formalized across the \lean{Certificate} modules \lean{Eval\allowbreak.lean},
\lean{Taylor\allowbreak.lean}, \lean{Trig\allowbreak.lean}, \lean{Corners\allowbreak.lean},
\lean{Entries\allowbreak.lean}, \lean{Pair\allowbreak.lean}, \lean{Path\allowbreak.lean},
\lean{Secant\allowbreak.lean}, \lean{Region\allowbreak.lean}, \lean{Area\allowbreak.lean},
\lean{Sound\allowbreak.lean}, \lean{Integral\allowbreak.lean}, \lean{Direct\allowbreak.lean},
\lean{Sectors\allowbreak.lean}, \lean{Streams\allowbreak.lean}, and \lean{Join\allowbreak.lean}; key exported
theorems include \lean{Cert.\allowbreak trig\_model}, \lean{Cert.\allowbreak Solution.\allowbreak feasible},
\lean{Cert.\allowbreak Sample.\allowbreak diameter}, \lean{Cert.\allowbreak area\_by\_width},
\lean{Cert.\allowbreak total\_sound}, \lean{Cert.\allowbreak Negative.\allowbreak area}, and
\lean{Cert.\allowbreak Sector.\allowbreak area}.}

Where $\min(|v_{-1}(z)|, |v_1(z)|) \le R$, we project the $(5,5,M^{-4})$ constraints into planar sector
coordinates $(x,y) \in \RR^2$ and bound Lebesgue area via fixed-point interval arithmetic at scale $B = 10^4$.
Write $\lceil n / d \rceil = -\lfloor (-n)/d \rfloor$ ($d > 0$). A grid interval $I = [\underline{I},
\overline{I}] \in \ZZ^2$ encloses a stored value $z$ if $\underline{I} \le z \le \overline{I}$, and encloses a
physical coordinate $x$ if $\underline{I} \le Bx \le \overline{I}$. Set $|I|_\infty = \max(\overline{I},
-\underline{I})$, $|I|_{\mathrm{len}} = \max(0, \overline{I} - \underline{I})$, $\operatorname{near}(I) = \max(0,
\underline{I}) - \max(0, -\overline{I})$, and $|I|_{\mathrm{gap}} = |\operatorname{near}(I)|$; when $Bx \in I$,
$|I|_{\mathrm{gap}} \le B|x| \le |I|_\infty$ and $B x^2/2 \in I^{\mathrm{sq}} = [\lfloor
\operatorname{near}(I)^2/(2B)\rfloor, \lceil |I|_\infty^2/(2B)\rceil]$.

We classify local coordinate links into four sector families indexed by a mode $\mathfrak{m}$ with arm signs
$(\sigma_{\mathrm{L}}, \sigma_{\mathrm{R}}) \in \{\pm 1\}^2$:
\begin{enumerate}[label=(\Alph*)]
  \item \emph{Odd same-sign}: $x \in [0,2]$, $a_{\mathrm{L}} = y + \max(d - g(x), 0)$,
  $a_{\mathrm{R}} = y + \max(g(x) - d, 0)$, $(\sigma_{\mathrm{L}}, \sigma_{\mathrm{R}}) = (+1,+1)$;
  \item \emph{Odd opposite-sign} ($\alpha \in \{\pm 1\}$): $|x| \le 1.0001$,
  $B^{-1} \le y \le z \le 600$ with $y + z = \alpha(d - g(x))$, $a_{\mathrm{L}} = \alpha y$,
  $a_{\mathrm{R}} = -\alpha z$, $(\sigma_{\mathrm{L}}, \sigma_{\mathrm{R}}) = (\alpha, -\alpha)$;
  \item \emph{Even positive} ($\tau \in \{\pm 1\}$): $x \in [0,2]$,
  $B^{-1} \le y \le a_{\mathrm{R}} \le 600$ with $y + a_{\mathrm{R}} = \tau(g(x) - d)$,
  $a_{\mathrm{L}} = y$, $(\sigma_{\mathrm{L}}, \sigma_{\mathrm{R}}) = (+1,+1)$;
  \item \emph{Even mixed-sign} ($\tau \in \{\pm 1\}$, standard or wide): $|x| \le 1.0001$,
  $a_{\mathrm{L}} = -y$, $a_{\mathrm{R}} = y + \tau(g(x) - d)$ (with
  $B^{-1} \le a_{\mathrm{R}} \le 600$ in the wide variant), and
  $(\sigma_{\mathrm{L}}, \sigma_{\mathrm{R}}) = (-1,+1)$.
\end{enumerate}
Along the left ($\iota_{\mathrm{arm}} = +1$, $a_1 = a_{\mathrm{L}}$) and right ($\iota_{\mathrm{arm}} = -1$, $a_1
= a_{\mathrm{R}}$) arms, the four-step coordinates $(a_1, a_2, a_3, a_4)$ follow $a_2 = \tau(g(a_1) - d) - x$,
$a_3 = \tau(g(a_2) - d) - a_1$, $a_4 = \tau(g(a_3) - d) - a_2$ in even modes, and $a_2 = x +
\iota_{\mathrm{arm}}(g(a_1) - d)$, $a_3 = a_1 - \iota_{\mathrm{arm}}(g(a_2) - d)$, $a_4 = a_2 +
\iota_{\mathrm{arm}}(g(a_3) - d)$ in odd modes. For a $(5,5,M^{-4})$-admissible field $f$ along direction $\iota
\in \{\pm 1\}$ with orientation $\eta$ and arm sign $\sigma_{\mathrm{arm}}$, setting $(e_1, e_2, e_3, e_4, e_5) =
(\sigma_{\mathrm{arm}}\eta f_\iota, f_{2\iota}, \sigma_{\mathrm{arm}}\eta f_{3\iota}, f_{4\iota},
\sigma_{\mathrm{arm}}\eta f_{5\iota})$ and $(w,h,r,j) = \sigma_{\mathrm{arm}}(\psi_{K,2\eta}(a_1), \dots,
\psi_{K,2\eta}(a_4))$ preserves all four tridiagonal residual bounds identically.

Set $D_{\mathfrak{m}} = 13{,}500{,}000$ on wide even sectors and $14{,}415{,}000$ otherwise. For $K \ge 1550$ and
$|c| \le 2$, $D_{\mathfrak{m}} \le 6K^2$, so $(g, \psi) = (g_{K,c}, \psi_{K,c})$ satisfies $0 \le x^2/2 - g(x) \le
(|x|+2)^4/(4 D_{\mathfrak{m}})$, $|\psi(x) - x| \le (|x|+2)^3/D_{\mathfrak{m}}$, $1$-Lipschitzness of $\psi$,
$(B-1)|x-y| \le B|\psi(x)-\psi(y)|$ on $[-2.0001, 2.0001]$, and $B|g(x)-g(y)| \le
|\mathcal{V}_{\mathfrak{m}}(I)|_\infty |x-y|$ on $Bx, By \in I$, where
\[
  \mathcal{G}_{\mathfrak{m}}(I) = \bigl[\underline{I^{\mathrm{sq}}} - e_4(\mathfrak{m},I),\; \overline{I^{\mathrm{sq}}}\bigr],
  \qquad
  \mathcal{V}_{\mathfrak{m}}(I) = \bigl[\underline{I} - e_3(\mathfrak{m},I),\; \overline{I} + e_3(\mathfrak{m},I)\bigr],
\]
with $e_4(\mathfrak{m},I) = \lceil (|I|_\infty + 2B)^4 / (4 D_{\mathfrak{m}} B^3)\rceil$ and $e_3(\mathfrak{m},I)
= \lceil (|I|_\infty + 2B)^3 / (D_{\mathfrak{m}} B^2)\rceil$. Moreover, writing $g(y) - g(z) + s(y - z) =
\frac{(y+s)^2 - (z+s)^2}{2} - (\frac{y^2}{2} - g(y)) + (\frac{z^2}{2} - g(z))$ encloses $x_0 + \tau(g(y) - g(z) +
s(y - z))$ by widening $I_0 + \tau((I_1 + sB)^{\mathrm{sq}} - (I_2 + sB)^{\mathrm{sq}})$ by $e_4(\mathfrak{m},
I_1) + e_4(\mathfrak{m}, I_2)$. Intersecting this coupled step with direct evaluation of $g(\cdot) - d$ propagates
$Bd \in D$ and $(Bx, By) \in X \times Y$ without accumulating detuning widths, yielding arm enclosures
$\mathfrak{A} = (\sigma_{\mathrm{arm}}, W, H, R, J)$ with $Bw \in W$, $Bh \in H$, $Br \in R$, and $J \in \ZZ$
between $0$ and $Bj$.

\begin{lemma}[Bilinear continuant pruning and fixed-ordinate secant width]\label{lem:continuant-and-secant}
Let $\varepsilon_* = 1500^{-4}$, and suppose $c = (w, h, r, j)$ is enclosed by $\mathfrak{A} =
(\sigma_{\mathrm{arm}}, W, H, R, J)$ while $e = (e_1,\dots,e_5) \in [-1,1]^5$ satisfies $B e_1 \ge -1$, $|j e_4 -
e_3 - e_5| \le \varepsilon_*$, and
\begin{equation}\label{eq:arm-system}
  |w e_1 - 1 - e_2| \le \tilde{D}^{-4}, \qquad
  |h e_2 - e_1 - e_3| \le \tilde{D}^{-4}, \qquad
  |r e_3 - e_2 - e_4| \le \tilde{D}^{-4}
\end{equation}
for some $\tilde{D} \ge 1500$ with $|h|, |r|, |j| \le \tilde{D} - 2$.
\begin{enumerate}[label=(\alph*)]
  \item Set $t_2 = w e_1 - 1$, $t_3 = h t_2 - e_1$, $t_4 = r t_3 - t_2$, and
  $t_5(j_*) = j_* t_4 - t_3$. Then $|t_3| < 1.0001$, $|t_4| < 1.0001$, $|t_5(J/B)| < 1.001$,
  and $-1 \le B e_1 \le s_{\max}(\mathfrak{A}) := \min\bigl(B, \lceil B(2B+1)/\max(1, \underline{W})\rceil\bigr)$.
  For $\nu \in \{3,4,5\}$ and $\sigma \in \{\pm 1\}$, define
  \begin{equation}\label{eq:rule-polynomial}
    \Psi_{\nu,\sigma}(J; \tilde{w}, \tilde{h}, \tilde{r}, s)
    \;=\; \sigma\Bigl(\bigl(\alpha_\nu(J,\tilde{r})\,\tilde{h} - \gamma_\nu(J)\,B^2\bigr)(\tilde{w} s - B^2)
          - \alpha_\nu(J,\tilde{r})\,B^2 s\Bigr),
  \end{equation}
  where $(\alpha_3, \gamma_3) = (1,0)$, $(\alpha_4, \gamma_4) = (\tilde{r}, 1)$,
  $(\alpha_5, \gamma_5) = (J\tilde{r} - B^2, J)$, and
  $(C_3, C_4, C_5) = ((B+1)B^2, (B+1)B^3, (B+10)B^4)$. Then
  $\Psi_{\nu,\sigma}(J; Bw, Bh, Br, B e_1) < C_\nu$, whereas $\Psi_{\nu,\sigma}$ is separately
  affine in $\tilde{r}$ and in $s$; hence if interval evaluation over $W, H$ verifies
  $\Psi_{\nu,\sigma} \ge C_\nu$ at both $\tilde{r} \in \{\underline{R}, \overline{R}\}$ and both
  $s \in \{s_-, s_+\}$ ($s_- \le s_+$), then $B e_1 \notin [s_-, s_+]$.
  \item With $\kappa(q, d_0) = \min(B, \lceil Bq/d_0\rceil)$ for $d_0 > 0$ and $B$ otherwise,
  define
  \begin{align*}
    p_0 &= \kappa(2B+1, |W|_{\mathrm{gap}}), &
    u_0 &= \kappa(B+1+p_0, |H|_{\mathrm{gap}}), &
    g_0 &= \kappa(B+1+u_0, |R|_{\mathrm{gap}}), \\
    f_0 &= \kappa(B+1+g_0, |J|), &
    g_1 &= \kappa(f_0+1+u_0, |R|_{\mathrm{gap}}), &
    u_1 &= \kappa(g_1+1+p_0, |H|_{\mathrm{gap}}),
  \end{align*}
  and $p_1 = \kappa(B+1+u_1, |W|_{\mathrm{gap}})$. Then $B|e_1| \le p_1$, $B|e_2| \le u_1$, and
  $B|e_3| \le g_1$. If $(c', e')$ is a second enclosed solution on $\mathfrak{A}$ with
  $|w'| \le 1602$, $|h'| \le 190{,}000$, $B|w' - w| \le L\delta$, and
  $B^2|h' - h| \le (B^2 + L|W|_\infty)\delta$ ($\delta \ge 0$), then
  \begin{equation}\label{eq:secant-linear-control}
    d_{\mathrm{arm}}\,B\bigl(|e'_1 - e_1| + \varepsilon_*\bigr)
    \;\le\; 2B\,\alpha_{\mathrm{arm}} + \beta_{\mathrm{arm}}\,\delta,
  \end{equation}
  both for $(\alpha_{\mathrm{arm}}, \beta_{\mathrm{arm}}, d_{\mathrm{arm}}) =
  (u_1 + 1, L p_1, |W|_{\mathrm{gap}})$ and for
  $\bigl((g_1 + 1)B, (B^2 + L|W|_\infty)u_1 + L|H|_\infty p_1, |W \cdot H - B^2|_{\mathrm{gap}}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), $|a x - y - \xi| \le |a|\,|x - u| + |y - v| + |a u - v - \xi|$ gives $|t_3 - e_3| \le
(\tilde{D}-2)\tilde{D}^{-4} + \tilde{D}^{-4} < \tilde{D}^{-3}$ and $|t_4 - e_4| \le (\tilde{D}-2)\tilde{D}^{-3} +
2\tilde{D}^{-4} \le \tilde{D}^{-2} < 10^{-6}$, so $|t_3|, |t_4| < 1.0001$. Since $J/B$ lies between $0$ and $j$,
convexity of $t \mapsto |t e_4 - e_3|$ gives $|(J/B)e_4 - e_3| \le 1 + \varepsilon_*$, whence $|t_5(J/B)| \le 1 +
\varepsilon_* + (\tilde{D}-2)\tilde{D}^{-2} + \tilde{D}^{-3} < 1.001$. If $\underline{W} \ge 1$ and $e_1 \ge 0$,
$\underline{W}(B e_1) \le B^2 w e_1 \le B^2(2 + \varepsilon_*) < B(2B+1)$. Direct expansion gives
$\Psi_{3,\sigma}(J; Bw, Bh, Br, B e_1) = \sigma B^3 t_3 < C_3$, $\Psi_{4,\sigma} = \sigma B^4 t_4 < C_4$, and
$\Psi_{5,\sigma} = \sigma B^5 t_5(J/B) < C_5$; separate affineness in $\tilde{r}$ and $s$ propagates lower bounds
$\ge C_\nu$ from the corners $\{\underline{R}, \overline{R}\} \times \{s_-, s_+\}$ to $[\underline{R},
\overline{R}] \times [s_-, s_+]$.

For (b), $|\omega\xi - \eta_1 - \eta_2| \le \varepsilon_*$ and $0 < d_0 \le B|\omega|$ imply $d_0|\xi| \le
B|\eta_1| + B|\eta_2| + B\varepsilon_*$, so iterating forward from $e_1$ to $e_4$ and backward to $e_1$ gives the
caps $(p_1, u_1, g_1)$. The algebraic identities $w'(e'_1 - e_1) = (w' e'_1 - 1) - (w e_1 - 1) - (w' - w)e_1$ and
$(w' h' - 1)(e'_1 - e_1) = (e'_3 - e_3) + h'(r'_1 - r_1) + (r'_2 - r_2) - (h' - h)e_2 - h'(w' - w)e_1$ (with $r_1
= w e_1 - 1 - e_2$ and $r_2 = h e_2 - e_1 - e_3$) yield $|w'|\,|e'_1 - e_1| \le |e'_2| + |e_2| + 2\varepsilon_* +
|w' - w|\,|e_1|$ and $|w'h' - 1|\,|e'_1 - e_1| \le |e'_3| + |e_3| + 380{,}002\varepsilon_* + |h' - h|\,|e_2| +
|h'|\,|w' - w|\,|e_1|$; multiplying by $B^2$ and $B^3$ gives~\eqref{eq:secant-linear-control}.
\end{proof}

On the feasible region $\Omega_{\mathfrak{m}}(g, \psi, d) \subset \RR^2$, any two points $(x,y), (x',y)$ at the
same ordinate $y$ enclosed in $X \times Y$ satisfy $(B - 1)|x' - x| \le B\bigl(|e'_{1,\mathrm{L}} -
e_{1,\mathrm{L}}| + |e'_{1,\mathrm{R}} - e_{1,\mathrm{R}}| + 2\varepsilon_*\bigr)$, $B|a'_{1,\mathrm{L}} -
a_{1,\mathrm{L}}| \le L_{\mathrm{L}}|x' - x|$ ($L_{\mathrm{L}} = |\mathcal{V}_{\mathfrak{m}}(X)|_\infty$ in mode
(A) and $0$ otherwise), and $B|a'_{1,\mathrm{R}} - a_{1,\mathrm{R}}| \le |\mathcal{V}_{\mathfrak{m}}(X)|_\infty
|x' - x|$. Cross-multiplying the left and right bounds~\eqref{eq:secant-linear-control} gives
\begin{equation}\label{eq:secant-width-formula}
  B\,|x' - x| \;\le\; w_{\mathrm{sec}}
  \;:=\; \left\lceil \frac{2B^2(\alpha_{\mathrm{L}} d_{\mathrm{R}} + \alpha_{\mathrm{R}} d_{\mathrm{L}})}{(B - 1)d_{\mathrm{L}} d_{\mathrm{R}} - \beta_{\mathrm{L}} d_{\mathrm{R}} - \beta_{\mathrm{R}} d_{\mathrm{L}}} \right\rceil
\end{equation}
whenever $d_{\mathrm{L}}, d_{\mathrm{R}} > 0$ and the denominator is positive (falling back to
$|X|_{\mathrm{len}}$ otherwise). Setting $\operatorname{pay}(w, h) = \max\bigl(0, \lceil
\max(0,w)\max(0,h)/B\rceil\bigr) \in \NN$, a leaf plan on $X \times Y$ iteratively trims $Y$ and shrinks $X$ via
valid cuts from Lemma~\ref{lem:continuant-and-secant}(a) (using $|Bx - \sigma_{\mathrm{L}}(B e_{1,\mathrm{L}}) -
\sigma_{\mathrm{R}}(B e_{1,\mathrm{R}})| \le 1$, returning $0$ if a neighbor box becomes empty), and closes by
rectangle payment, full-arm polynomial discard, crossed-cut discard, or secant payment
$\operatorname{pay}(w_{\mathrm{sec}}, |Y'|_{\mathrm{len}})$. A binary subdivision tree $\mathcal{T}$ splits $X$ or
$Y$ at integer thresholds $c_0 \in \ZZ$ and sums leaf payments to $N_{\mathrm{tree}}(\mathfrak{m}, D, \mathcal{T},
X, Y) \in \NN$.

\begin{theorem}[Soundness of subdivision trees and parabolic supplements]\label{thm:certificate-soundness}
\leavevmode
\begin{enumerate}[label=(\alph*)]
  \item If $S \subseteq \RR^2$ is Lebesgue measurable with $By \in Y$ for all $(x,y) \in S$ and
  $B|x' - x| \le w$ whenever $(x,y), (x',y) \in S$, then
  $\Leb(S) \le \operatorname{pay}(w, |Y|_{\mathrm{len}}) / B$.
  \item Let $K \ge 1550$, $|c| \le 2$, and $Bd \in D$. For every tree $\mathcal{T}$ and every
  measurable $S \subseteq \Omega_{\mathfrak{m}}(g_{K,c}, \psi_{K,c}, d)$ enclosed in $X \times Y$,
  one has $\Leb(S) \le N_{\mathrm{tree}}(\mathfrak{m}, D, \mathcal{T}, X, Y)/B$.
  \item If $0 \le b \le \min(2, d)$ and $N \subseteq \RR^2$ is measurable with $x \in [0,2]$ and
  $0 \le 2y \le x^2/2 - d$ on $N$, then $\Leb(N) \le \frac{2}{3} - b + \frac{b\sqrt{2b}}{3}$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), each nonempty horizontal fiber $S_y$ ($By \in Y$) has $\Leb_1(S_y) \le \diam(S_y) \le \max(0,w)/B$, and
$\{y : By \in Y\}$ has length $|Y|_{\mathrm{len}}/B$, so Tonelli's theorem gives $\Leb(S) \le
\frac{\max(0,w)|Y|_{\mathrm{len}}}{B^2} \le \frac{\operatorname{pay}(w, |Y|_{\mathrm{len}})}{B}$. For (b), when $S
\ne \emptyset$, any $(x_0, y_0) \in S$ prevents sound discard/cross tests from firing (so failed tests fall back
to rectangle payment) and keeps trimmed intervals nonempty while preserving enclosure of all $(x,y) \in S$; stop
and secant leaves follow from (a) and~\eqref{eq:secant-width-formula}. Inducting over tree cuts $c_0 \in \ZZ$
splits $S = (S \cap \{Bx \le c_0\}) \cup (S \cap \{Bx \ge c_0\})$ (or in $y$) and applies subadditivity of $\Leb$.
For (c), $0 \le y \le \max(x^2/2 - b, 0)/2$ on $x \in [0,2]$, and $\frac{1}{2}\int_{\sqrt{2b}}^2 (x^2/2 - b)\dd x
= \frac{2}{3} - b + \frac{b\sqrt{2b}}{3}$.
\end{proof}

\subsection{Sector Decomposition Near Resonance and in the Exterior Detuning Range}\label{subsec:near-and-outer-covers}

\correspondence{Formalized in \lean{Charts} (\lean{Cover\allowbreak.lean},
\lean{Odd\allowbreak.lean}, \lean{OddAreas\allowbreak.lean}, \lean{Even\allowbreak.lean},
\lean{EvenAreas\allowbreak.lean}, \lean{Payments\allowbreak.lean}, and \lean{Uniform\allowbreak.lean}), in
\lean{Outer} (\lean{Cover\allowbreak.lean}, \lean{Odd\allowbreak.lean}, and \lean{Remote\allowbreak.lean}), and in
\lean{Certificate} (\lean{Uniform\allowbreak.lean}, \lean{UniformRows\allowbreak.lean},
\lean{OuterRows\allowbreak.lean}, \lean{StripTables\allowbreak.lean}, and \lean{OuterTables\allowbreak.lean}); key
theorems include \lean{Charts.\allowbreak small\_bound}, \lean{Outer.\allowbreak remote\_total}, and
\lean{Outer.\allowbreak below\_bound}.}

Define $R_5^{\le}(k; R) = \{z \in R_5(k) : |v_{-1}(z)| \le R \text{ or } |v_1(z)| \le R\}$, so $R_5(k) =
R_5^{>}(k; R) \cup R_5^{\le}(k; R)$. Whenever $T \subseteq \mathcal{U} \cup \mathcal{I}_k^{-1}(\mathcal{U})$ with
$\mathcal{U} = \bigcup_{s,r \in \{\pm 1\}} S_{s,r}$ and $\Gamma(k)^2 m(S_{s,s}) + \Gamma(k)^2 m(S_{s,-s}) \le U$
for each $s \in \{\pm 1\}$, $m$-invariance of $\mathcal{I}_k$ and $\Gamma(k)^2 = 4\pi^2 K^2$ give
\begin{equation}\label{eq:four-quarter-cost}
  K^2 m(T)\,\pi^2 \;=\; \frac{1}{4}\,\Gamma(k)^2 m(T)
  \;\le\; \frac{1}{2}\,\Gamma(k)^2 m(\mathcal{U}) \;\le\; U.
\end{equation}
On each mode $\mathfrak{m}$, the skew-product shear $\Upsilon_{\mathfrak{m}}(x,a) = \bigl(x, \sigma_{\mathrm{L}}(a
- \vartheta_{\mathfrak{m}}(x))\bigr)$ (where $\vartheta_{\mathrm{same}}(x) = \max(d - g_{K,2\eta}(x), 0)$ and
$\vartheta_{\mathfrak{m}} = 0$ otherwise) preserves $\Leb$, so Proposition~\ref{prop:quarter-charts}(d) bounds
$\Gamma(k)^2 m\bigl(\mathcal{P}_{k,\eta,s,r}(\Upsilon_{\mathfrak{m}}^{-1}(S))\bigr) \le \Leb(S)$ without any
measurable field selection. Removing the boundary margin $\mathcal{M}_{k,\eta,s,r}(L)$ ($|a| \le 10^{-4}$ or $|x|
\le 10^{-5}$ or $2 \le |x| \le 2.00001$, whose $\Gamma(k)^2$-cost is at most $0.000800004 + 0.00008 L$, giving
$\le 0.0018$ at $L = 12.01$ and $< 0.003$ at $L = 24.01$), every ordered point ($|a| \le |c|$) satisfies $10^{-5}
< |x| \le 2$ and $10^{-4} \le |a| \le |c|$. Moreover, $\sigma y \ge 10^{-4}$ implies $\sigma\psi_{K,2\eta}(y) \ge
9 \times 10^{-5}$ and hence $\sigma(\eta f_{\pm 1}) \ge -3 \times 10^{-9}$; combined with $|x - \eta f_{-1} - \eta
f_1| \le 6 \times 10^{-6}$, this forces $x \in [0,2]$ when $a, c \ge 10^{-4}$, $x \in [-2,0]$ when $a, c \le
-10^{-4}$, and $|x| \le 1.0001$ when $a$ and $c$ have opposite signs.

\begin{proposition}[Certified near-resonance and exterior small-neighbor bounds]\label{prop:small-and-below-bounds}
Let $k \in \RR$ satisfy $K = 2\pi k \ge 1550$.
\begin{enumerate}[label=(\alph*)]
  \item If $k$ is near resonance ($\Delta_j(k) \in [-6,9]$ for some $j \in \NN$), then
  $K^2 m(R_5^{\le}(k; 12))\,\pi^2 \le 5.5236$ and $K^2 m(R_5^{\le}(k; 12)) < 0.56$.
  \item If $k$ is not near resonance ($\Delta_j(k) \notin [-6,9]$ for all $j \in \NN$), then
  $K^2 m(R_5^{\le}(k; 24))\,\pi^2 \le 4.726$ and $K^2 m(R_5^{\le}(k; 24)) \le 0.48$.
\end{enumerate}
\end{proposition}

\begin{proof}
Using $\mathcal{I}_k$ to ensure $|v_{-1}| \le R$ and $|a| \le |c|$, Proposition~\ref{prop:quarter-charts}(e)
localizes $(x,a)$ with $|a| \le 12.01$ in (a) and $|a| \le 24.01$ in (b).

\emph{Part (a).} If $j$ is odd ($\epsilon_j = -1$), setting $\eta = -sr$ gives $b = 1$, $d = 2 + 2\Delta_j(k) \in
[-10, 20]$, and $c - a = g_{K,2\eta}(x) - d$. Pairs with $a, c \ge 10^{-4}$ enter mode (A) via $y = \min(a,c) \le
12.01$; pairs with $a, c \le -10^{-4}$ map under $\mathcal{I}_k$ via~\eqref{eq:rev-loc} to $(-x, -c, -a)$ in the
$(s,-r)$ chart; opposite-sign pairs enter modes (B) with $y = |a|$. Across $26$ cells covering $d \in [-10, 20]$,
Theorem~\ref{thm:certificate-soundness}(b) certifies combined tree cost $\le 27{,}600$, giving $2.76 + 0.0018 =
2.7618$ per chart and $U = 5.5236$ by~\eqref{eq:four-quarter-cost}. If $j$ is even ($\epsilon_j = 1$), set $d =
2\Delta_j(k) - 2 \in [-14, 16]$ for $r = s$ and $d + 8 \in [-6, 24]$ for $r = -s$, so $a + c = b(g_{K,2\eta}(x) -
d)$. Positive and mixed-sign pairs enter modes (C) and (D), while negative pairs ($c \le a \le -10^{-4}$) occur
only when $b = -1$ and $d \ge 0$, where $-x \in [0,2]$ and $2(-a) \le g_{K,2\eta}(x) - d \le (-x)^2/2 - d$, paying
at most $\{6667, 5626, 3334, 1146\}/B$ above thresholds $d \ge \{0, 1/8, 1/2, 9/8\}$ by
Theorem~\ref{thm:certificate-soundness}(c). Across $36$ cells for $d \in [-14, 16]$ paired with $d + 8$, the
certified sum is $\le 55{,}200$, giving $U = 5.5236$ and $5.5236 / \pi^2 < 0.56$.

The packed subdivision trees are in \lean{Certificate/\allowbreak Tables/}.
The two covering lemmas in \lean{Certificate/\allowbreak UniformRows.lean}
are \lean{odd\_cover} for $[-10,20]$ and \lean{even\_cover} for
$[-14,16]$ with the paired offset $d+8$. Each row bounds the cost on
its own closed cell. For a fixed $d$ we can use any row containing $d$.

\emph{Part (b).} Let $j = \lfloor K/\pi + 1/2\rfloor$, so $|K - j\pi| \le \pi/2$. If $|\Delta_j(k)| \le 280$, the
offsets lie in $[-570, -6] \cup [16, 570]$; since $g_{K,2\eta}(x) \in [-5 \times 10^{-6}, 2.00003]$,
$g_{K,2\eta}(x) - d$ has fixed sign and modulus $\ge 5$, eliminating negative pairs and one mixed sector and
leaving two active sectors on $y \in [10^{-4}, 24.01]$. Across $40$ exterior cells ($9$ negative and $11$ positive
per parity), the four covers \lean{odd\_left}, \lean{odd\_right},
\lean{even\_left} and \lean{even\_right} in \lean{Certificate/OuterRows.lean}
together with Theorem~\ref{thm:certificate-soundness}(b) certify tree sum $\le 23{,}600$, giving $2.363$ per
chart and $U = 4.726$. If $|\Delta_j(k)| \ge 280$, then $554 \le |d| \le 1.58 K + 6$. For $\eta = 1$, $|x| \le
2.00001$, and $|a| \le 24.005$, the coordinates $c_1$ at date $1$ and $c_{-2}$ at date $-2$ satisfy $521 < |c_1| <
1.82 K$ and $213 < |c_{-2}| < 1.82 K$, forcing $|v_1(z)| \ge 420$ and $|v_{-2}(z)| \ge 190$
by~\eqref{eq:trig-model-taylor}, hence $|f_1| \le 0.0048$ and $|f_{-2}| \le 0.011$ by
Proposition~\ref{prop:peak-compact}(a). Then $|\psi_{K,2}(a)f_{-1} - 1| \le 0.0111$ gives $|f_{-1} -
\psi_{K,2}(a)^{-1}| \le 0.0113$ globally and $\le 0.00375$ on $|a| \ge 3$ (where $|\psi_{K,2}(a)| \ge 2.99$), so
$|x - \psi_{K,2}(a)^{-1}| \le 0.0162$ for $|a| \le 3$ and $\le 0.0086$ for $3 \le |a| \le 24.005$.
Theorem~\ref{thm:certificate-soundness}(a) with slice widths $324/B$ on $|a| \le 3$ and $172/B$ on $|a| \le
24.005$ gives area $\le (\operatorname{pay}(324, 60{,}000) + \operatorname{pay}(172, 480{,}100))/B \le 1.073$ per
chart, so $U = 2.146 < 4.726$, and $4.726 / \pi^2 \le 0.48$.
\end{proof}

\subsection{Synthesis: Uniform Two-Scale Area Bounds for \texorpdfstring{$R_5(k)$}{R5(k)} and \texorpdfstring{$\chi(k)$}{chi(k)}}\label{subsec:radius-five-synthesis}

\correspondence{Formalized in \lean{Low} (\lean{Mass.lean} and \lean{RadiusFive.lean}),
\lean{Outer/Together.lean}, and \lean{Comparison/Ray.lean}; key declarations include \lean{Low.\allowbreak mass},
\lean{Low.\allowbreak near\_split}, \lean{Outer.\allowbreak split}, \lean{radius\_five}, \lean{Low.\allowbreak
peak\_mass}, and \lean{High.\allowbreak peak\_mass}.}

\begin{theorem}[Two-scale and uniform area bounds for $R_5(k)$ and $\chi(k)$]\label{thm:radius-five-master}
Let $k \in \RR$ satisfy $K = 2\pi k \ge 1550$.
\begin{enumerate}[label=(\alph*)]
  \item For any $c, \alpha, \beta \ge 0$ with $c \le \alpha\,\sigma(k)K$ and $c \le \beta\,K^2$,
  \begin{equation}\label{eq:two-scale-split}
    c\,m\bigl(R_5(k)\bigr) \;\le\;
    \begin{cases}
      0.0991\,\alpha + 0.56\,\beta
        & \text{if } \exists\,j \in \NN,\; \Delta_j(k) \in [-6,9], \\[2pt]
      0.1482\,\alpha + 0.48\,\beta
        & \text{if } \forall\,j \in \NN,\; \Delta_j(k) \notin [-6,9].
    \end{cases}
  \end{equation}
  \item Across the entire closed ray $K = 2\pi k \ge 3130$ (including all resonances),
  \begin{equation}\label{eq:moderate-ray-peak-bounds}
    \sigma(k) K\,m\bigl(R_5(k)\bigr) \;\le\; 0.4491, \qquad
    2000^2\,m\bigl(\chi(k)\bigr) \;\le\; 2000^2\,m\bigl(R_5(k)\bigr) \;\le\; 0.294.
  \end{equation}
  \item Across the high-parameter closed ray $K = 2\pi k \ge 10000$,
  \begin{equation}\label{eq:high-ray-peak-bounds}
    10^8\,m\bigl(\chi(k)\bigr) \;\le\; 10^8\,m\bigl(R_5(k)\bigr) \;\le\; 0.751 \;\le\; 1.93.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), decomposing $R_5(k) = R_5^{>}(k; R) \cup R_5^{\le}(k; R)$ with $R = 12$ near resonance and $R = 24$
otherwise gives $c\,m(R_5(k)) \le \alpha\,\sigma(k)K\,m(R_5^{>}(k;R)) + \beta\,K^2 m(R_5^{\le}(k;R))$, and
substituting Theorem~\ref{thm:large-neighbors-area} and Proposition~\ref{prop:small-and-below-bounds}
yields~\eqref{eq:two-scale-split}. For (b), $K \ge 3130$ implies $1956.25 \le \sigma(k) \le 0.625 K$, so $(\alpha,
\beta) = (1, 0.625)$ gives $\sigma(k)K\,m(R_5(k)) \le \max(0.4491, 0.4482) = 0.4491$; since $2000^2 \le 0.654
\times 1956.25 \times 3130 \le 0.654\,\sigma(k)K$ and $\chi(k) \subseteq R_5(k)$, we obtain $2000^2 m(\chi(k)) \le
0.654 \times 0.4491 < 0.294$. For (c), $K \ge 10000$ gives $\sigma(k) = 6250$, $10^8 \le 1.6\,\sigma(k)K$, and
$10^8 \le K^2$, so $(\alpha, \beta) = (1.6, 1)$ gives $10^8 m(\chi(k)) \le 10^8 m(R_5(k)) \le 0.71856 \le 0.751$.
\end{proof}

\begin{table}[htbp]
  \centering
  \small
  \caption{Two-scale decomposition and uniform area bounds for $R_5(k)$ and $\chi(k)$ ($K \ge 1550$).}
  \label{tab:radius-five-summary}
  \begin{tabular}{@{}lllll@{}}
    \toprule
    Parameter regime & Cut & Subregion & Estimation method & Area bound \\
    \midrule
    Near resonance ($\Delta_j \in [-6,9]$)
      & $12$ & $R_5^{>}(k; 12)$ & Cubic-reciprocal tube & $\sigma(k) K\,m \le 0.0991$ \\
    Near resonance ($\Delta_j \in [-6,9]$)
      & $12$ & $R_5^{\le}(k; 12)$ & $26$ odd + $36$ even cells & $K^2 m < 0.56$ \\
    \addlinespace[3pt]
    Exterior ($\forall\,j,\; \Delta_j \notin [-6,9]$)
      & $24$ & $R_5^{>}(k; 24)$ & Second-MVT ripple tube & $\sigma(k) K\,m \le 0.1482$ \\
    Moderate exterior ($|\Delta_j| \le 280$)
      & $24$ & $R_5^{\le}(k; 24)$ & $40$ exterior cells & $K^2 m\,\pi^2 \le 4.726$ \\
    Remote exterior ($|\Delta_j| \ge 280$)
      & $24$ & $R_5^{\le}(k; 24)$ & Direct inverse-graph slice & $K^2 m\,\pi^2 \le 2.146$ \\
    \addlinespace[3pt]
    Moderate closed ray ($K \ge 3130$)
      & --- & $\chi(k) \subseteq R_5(k)$ & Two-scale synthesis & $2000^2 m \le 0.294$ \\
    High closed ray ($K \ge 10000$)
      & --- & $\chi(k) \subseteq R_5(k)$ & Two-scale synthesis & $10^8 m \le 0.751$ \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Tridiagonal Continuants, Complex Pivot Deletion, and Initial Block-Length Bounds}\label{sec:determinants-bonds}

\correspondence{This section corresponds to the sixteen modules under \lean{StandardMap\allowbreak Moderate\allowbreak Threshold/\allowbreak Determinant/}, the initial-length comparison modules \lean{Comparison/\allowbreak Short.lean} and \lean{Comparison/\allowbreak Ray.lean}, the signed Schur-complement deletion modules in \lean{Bond/} and \lean{KernelMean/}, and the short-horizon and radius-three modules in \lean{Trim/}.}

To pass from local geometric control of near-cancellation peak events to quantitative lower bounds on finite-horizon transfer-matrix norms, we reformulate an $n$-step product of area-preserving companion transfer matrices as the determinant of an $n \times n$ symmetric tridiagonal matrix bordered at its two extreme diagonal entries by $-i$. Whereas direct multiplication of $2 \times 2$ unimodular matrices obscures how isolated small diagonal potentials interact across non-adjacent orbit dates, the complex-bordered continuant encodes the exact quantity $\|T_n\|_{\opnorm} + \|T_n\|_{\opnorm}^{-1}$ as the modulus of a single determinant. Passing to the normal matrix $C_n^* C_n$ allows columns with abnormally small orthogonal height to be deleted iteratively by Gram--Schur projection. Every deleted pivot below a power threshold produces an $L^2$-small residual vector on the entire block; a discrete skew-Hermitian boundary flux identity controls its endpoint entries and propagates the centered witness bidirectionally to place the orbit iterate inside a compact physical peak event.

Two complementary pricing mechanisms govern the surviving principal minor after small-pivot deletion. For the initial block lengths $n_0 = 60{,}000$ (on $K \ge 3130$) and $n_0 = 300{,}000$ (on $K \ge 10000$), a positive two-round deletion scheme suffices: deleting pivots below $M^{-11}$ charges the symmetric odd triangular weight $w_{n,i} = 2\min(i, n-1-i) + 1$ at points of $\chi(k)$, while a common local fee $F_k$ pays for unmarked adjacent pairs and factors in expectation by the statistical independence of consecutive companion phases under normalized Lebesgue area $m$. For the first-crossing exclusion in the moderate regime $3130 \le K \le 10000$, however, charging opposite-sign adjacent potentials would waste half of the available expansion budget. We therefore develop an adaptive signed complex Schur-complement deletion calculus with one-row prefix backup, together with a symmetrized bivariate kernel-mean integral and an analytic one-sided reciprocal slice-width bound for radius-three peaks.

\subsection{Complex-Bordered Tridiagonal Continuants, Gram Projections, and Small-Pivot Peak Propagation}\label{subsec:continuants-pivots}

\correspondence{Formalized across \lean{Determinant/\allowbreak Tridiagonal.\allowbreak lean}, \lean{Ends.\allowbreak lean}, \lean{Identity.\allowbreak lean}, \lean{Gram.\allowbreak lean}, \lean{Projection.\allowbreak lean}, \lean{Deletion.\allowbreak lean}, \lean{Residual.\allowbreak lean}, \lean{Peaks.\allowbreak lean}, \lean{Five.\allowbreak lean}, \lean{Run.\allowbreak lean}, and \lean{Retain.\allowbreak lean}; key declarations include \lean{Det.\allowbreak tri\_step}, \lean{Det.\allowbreak det\_norm}, \lean{Det.\allowbreak detLog\_eq}, \lean{Det.\allowbreak vol\_erase}, \lean{Det.\allowbreak principal\_le}, \lean{Det.\allowbreak delete\_small}, \lean{Det.\allowbreak Pivot.\allowbreak boundary}, \lean{Det.\allowbreak Chain.\allowbreak log\_price}, \lean{Det.\allowbreak Chain.\allowbreak twelve}, \lean{Det.\allowbreak Chain.\allowbreak five}, and \lean{Det.\allowbreak Prices.\allowbreak det\_lower}.}

Throughout this section $z=(q_0,q_{-1})=\Psi(x,y)$ is in companion
coordinates. Its orbit is generated by $S_k=\Psi\circ f_k\circ\Psi$
as in \eqref{eq:companion-step}. For $j\in\ZZ$ set
$q_j(z)=(S_k^j z)_1$ and let
\[
  v_k(z,j) \;=\; V_k\bigl(q_j(z)\bigr) \;=\; 2 + K\cos\bigl(2\pi q_j(z)\bigr), \qquad K \;=\; 2\pi k, \qquad M \;=\; K + 4,
\]
denote the diagonal potential along the orbit, which satisfies $v_k(S_k^l(z), j) = v_k(z, j+l)$ and $|v_k(z,j)| \le K + 2 = M - 2$ for $k \ge 0$. Recall also the normalized single-step diagonal logarithm $\ell_k(z) = \log|V_k(q_0)|/\log M$, where by convention we set $\log 0 := 0$ on the $m$-null set $\{z \in \TT^2 : V_k(q_0) = 0\}$ so that pointwise inequalities hold on all of $\TT^2$ without null-set excision while leaving all $L^1(m)$ expectations unchanged.

\begin{definition}[Complex-bordered tridiagonal continuants]\label{def:tridiagonal-continuant}
For sequences $d = (d_j)_{j \ge 0}$ and $a = (a_j)_{j \ge 0}$ in $\CC$ and any integer $n \ge 0$, let $\mathcal{T}_n(d,a) \in \CC^{n \times n}$ denote the symmetric tridiagonal matrix with $0$-indexed entries
\[
  \bigl(\mathcal{T}_n(d,a)\bigr)_{j,l} \;=\;
  \begin{cases}
    d_j, & \text{if } j = l, \\
    a_l, & \text{if } j = l + 1, \\
    a_j, & \text{if } l = j + 1, \\
    0, & \text{otherwise},
  \end{cases}
  \qquad (0 \le j,l < n).
\]
Given a real sequence $w = (w_m)_{m \ge 1}$ and a block length $n \ge 1$, define the left-bordered and doubly bordered complex diagonals
\[
  d^{\mathrm{L}}_j(w) \;=\; w_{j+1} - i\,\mathbf{1}_{j=0}, \qquad
  d^{(n)}_j(w) \;=\; w_{j+1} - i\,\mathbf{1}_{j=0} - i\,\mathbf{1}_{j=n-1} \qquad (0 \le j < n),
\]
and call $C_n(w) := \mathcal{T}_n(d^{(n)}(w), -1) \in \CC^{n \times n}$ the \emph{complex-bordered segment matrix} associated with $(w_1, \dots, w_n)$. Note that for $n = 1$, both endpoint indicators fire at $j = 0$, giving the $1 \times 1$ matrix $C_1(w) = (w_1 - 2i)$.
\end{definition}

Expanding $\det \mathcal{T}_{n+2}(d,a)$ along its last row yields the classical continuant recurrence: the $(n+1, n+1)$ cofactor is $d_{n+1} \det \mathcal{T}_{n+1}(d,a)$, while the $(n+1, n)$ minor has last column $(0, \dots, 0, a_n)^\top$ and determinant $a_n \det \mathcal{T}_n(d,a)$, whence
\begin{equation}\label{eq:continuant-recurrence}
  \det \mathcal{T}_0(d,a) \;=\; 1, \qquad
  \det \mathcal{T}_1(d,a) \;=\; d_0, \qquad
  \det \mathcal{T}_{n+2}(d,a) \;=\; d_{n+1} \det \mathcal{T}_{n+1}(d,a) - a_n^2 \det \mathcal{T}_n(d,a)
\end{equation}
for all $n \ge 0$. For each $w \in \RR$, let $A(w) = \bigl(\begin{smallmatrix} w & -1 \\ 1 & 0 \end{smallmatrix}\bigr) \in \mathrm{SL}_2(\RR)$ be the companion transfer step, and for $w = (w_m)_{m \ge 1}$ set $T_0(w) = I_2$ and $T_n(w) = A(w_n) \cdots A(w_1) \in \mathrm{SL}_2(\RR)$, equipped with the Euclidean operator norm $\|\cdot\|_{\opnorm}$.

\begin{proposition}[Exact continuant-norm identity]\label{prop:continuant-norm-identity}
For every real sequence $w = (w_m)_{m \ge 1}$ and every integer $n \ge 1$,
\begin{equation}\label{eq:det-norm-exact}
  \bigl|\det C_n(w)\bigr| \;=\; \|T_n(w)\|_{\opnorm} + \|T_n(w)\|_{\opnorm}^{-1}.
\end{equation}
In particular, $|\det C_n(w)| \ge 2 > 0$, so $C_n(w)$ is invertible. For $k \ge 0$, $z \in \TT^2$, $a \in \ZZ$, and $n \ge 1$, setting $w^{(z,a)}_{j+1} = v_k(z, a+j)$ and $u_n(z,a) = \log \|T_n(w^{(z,a)})\|_{\opnorm} / \log M$, the logarithmic determinant envelope $\Phi_k(u) := \log(M^u + M^{-u})/\log M$ satisfies
\begin{equation}\label{eq:detLog-identity}
  \Phi_k\bigl(u_n(z,a)\bigr) \;=\; \frac{\log\bigl|\det C_n(w^{(z,a)})\bigr|}{\log M}.
\end{equation}
\end{proposition}

\begin{proof}
Identify $\RR^2$ with $\CC$ via $(x,y) \mapsto x + iy$. For any real-linear map $T = \bigl(\begin{smallmatrix} \alpha & \beta \\ \gamma & \delta \end{smallmatrix}\bigr) \in \mathrm{SL}_2(\RR)$, its singular values are $\|T\|_{\opnorm} \ge 1$ and $\|T\|_{\opnorm}^{-1}$, so its squared Frobenius norm satisfies
\[
  \|T(1)\|^2 + \|T(i)\|^2 \;=\; \alpha^2 + \beta^2 + \gamma^2 + \delta^2 \;=\; \|T\|_{\opnorm}^2 + \|T\|_{\opnorm}^{-2},
\]
while area preservation gives $\alpha\delta - \beta\gamma = 1$. Associate to $T$ the complex row invariants $\mathcal{F}_1(T) = \alpha + i\beta$, $\mathcal{F}_2(T) = \gamma + i\delta$, and $\mathcal{E}(T) = \mathcal{F}_1(T) - i\mathcal{F}_2(T) = (\alpha + \delta) + i(\beta - \gamma)$. Then
\begin{align*}
  |\mathcal{E}(T)|^2 &\;=\; (\alpha + \delta)^2 + (\beta - \gamma)^2 \;=\; \alpha^2 + \beta^2 + \gamma^2 + \delta^2 + 2(\alpha\delta - \beta\gamma) \\
  &\;=\; \|T\|_{\opnorm}^2 + \|T\|_{\opnorm}^{-2} + 2 \;=\; \bigl(\|T\|_{\opnorm} + \|T\|_{\opnorm}^{-1}\bigr)^2,
\end{align*}
and taking positive square roots yields $|\mathcal{E}(T)| = \|T\|_{\opnorm} + \|T\|_{\opnorm}^{-1}$.

For the product $T_m = T_m(w)$, left-multiplication $T_{m+1} = A(w_{m+1}) T_m$ implies $\mathcal{F}_1(T_{m+1}) = w_{m+1}\mathcal{F}_1(T_m) - \mathcal{F}_2(T_m)$ and $\mathcal{F}_2(T_{m+1}) = \mathcal{F}_1(T_m)$ for all $m \ge 0$, with $\mathcal{F}_1(T_0) = 1$ and $\mathcal{F}_2(T_0) = i$. Comparing with~\eqref{eq:continuant-recurrence} for $L_m(w) := \mathcal{T}_m(d^{\mathrm{L}}(w), -1)$ shows $\det L_0(w) = 1 = \mathcal{F}_1(T_0)$, $\det L_1(w) = w_1 - i = w_1 \cdot 1 - i = \mathcal{F}_1(T_1)$, and $\det L_{m+2}(w) = w_{m+2}\det L_{m+1}(w) - \det L_m(w)$, whence $\det L_m(w) = \mathcal{F}_1(T_m)$ for all $m \ge 0$ by two-step induction. Now let $n \ge 1$. For $n = 1$, $\det C_1(w) = w_1 - 2i = (w_1 - i) - i \cdot 1 = \mathcal{F}_1(T_1) - i\mathcal{F}_2(T_1) = \mathcal{E}(T_1)$. For $n \ge 2$, the leading principal minors of $C_n(w)$ of order $m < n$ coincide with $L_m(w)$, and $d^{(n)}_{n-1}(w) = d^{\mathrm{L}}_{n-1}(w) - i$; applying~\eqref{eq:continuant-recurrence} to both $C_n(w)$ and $L_n(w)$ gives
\begin{align*}
  \det C_n(w) &\;=\; \bigl(d^{\mathrm{L}}_{n-1}(w) - i\bigr)\det L_{n-1}(w) - \det L_{n-2}(w) \\
  &\;=\; \det L_n(w) - i\det L_{n-1}(w) \;=\; \mathcal{F}_1(T_n) - i\mathcal{F}_2(T_n) \;=\; \mathcal{E}(T_n).
\end{align*}
Taking moduli gives~\eqref{eq:det-norm-exact}. Finally, since $M = K+4 \ge 4 > 1$ for $k \ge 0$ and $M^{u_n(z,a)} = \|T_n(w^{(z,a)})\|_{\opnorm}$, substituting~\eqref{eq:det-norm-exact} into $\Phi_k(u_n(z,a))$ yields~\eqref{eq:detLog-identity}.
\end{proof}

We next isolate small orthogonal column heights of an arbitrary invertible matrix $C \in \CC^{n \times n}$ while keeping a fixed ambient dimension $n$. For $x \in \CC^n$, write $\mathcal{E}_2(x) = \sum_{j=0}^{n-1} |x_j|^2 = \|x\|_2^2$. Given a subset $S \subseteq \{0, \dots, n-1\}$ of active column indices, say that $x \in \CC^n$ is \emph{$S$-active} if $x_j = 0$ for all $j \notin S$, and define the \emph{bordered normal matrix} $N_S(C) \in \CC^{n \times n}$ and \emph{bordered principal minor} $C|_S \in \CC^{n \times n}$ by
\[
  \bigl(N_S(C)\bigr)_{j,l} \;=\;
  \begin{cases}
    (C^* C)_{j,l}, & \text{if } j \in S, \\
    \delta_{j,l}, & \text{if } j \notin S,
  \end{cases}
  \qquad
  \bigl(C|_S\bigr)_{j,l} \;=\;
  \begin{cases}
    C_{j,l}, & \text{if } j \in S \text{ and } l \in S, \\
    \delta_{j,l}, & \text{otherwise},
  \end{cases}
\]
where $\delta_{j,l}$ is the Kronecker delta. Set $\operatorname{vol}(C,S) := |\det N_S(C)|^{1/2}$. Because $N_{\{0,\dots,n-1\}}(C) = C^* C$ and $N_\emptyset(C) = I_n$, we have $\operatorname{vol}(C, \{0,\dots,n-1\}) = |\det C|$ and $\operatorname{vol}(C,\emptyset) = 1$. Whenever $\det N_{S \setminus \{i\}}(C) \ne 0$, define the \emph{candidate vector}
\[
  u^{(C,S,i)} \;=\; \bigl(\det N_{S \setminus \{i\}}(C)\bigr)^{-1}\,\operatorname{adj}\bigl(N_S(C)\bigr) e_i \;\in\; \CC^n,
\]
where $e_i$ is the $i$-th standard basis vector, and define the \emph{column height} $h(C,S,i) := \|C u^{(C,S,i)}\|_2$.

\begin{proposition}[Gram--Schur column heights and two-round pivot deletion]\label{prop:gram-schur-deletion}
Let $C \in \CC^{n \times n}$ be invertible and let $S, T \subseteq \{0, \dots, n-1\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Orthogonal projection and volume factorization.} For every $S$, $\det N_S(C) \ne 0$ and $\operatorname{vol}(C,S) > 0$. For every $i \in S$, the candidate $u = u^{(C,S,i)}$ is $S$-active with $u_i = 1$, $h(C,S,i) > 0$,
  \begin{equation}\label{eq:gram-min-and-vol}
    |x_i|\,h(C,S,i) \;\le\; \|C x\|_2 \quad (\text{$S$-active } x \in \CC^n), \qquad \operatorname{vol}(C,S) \;=\; h(C,S,i)\,\operatorname{vol}(C, S \setminus \{i\}).
  \end{equation}
  Moreover, $h(C,S,i) \le h(C,T,i)$ whenever $i \in T \subseteq S$, and $|\det(C|_S)| \le \operatorname{vol}(C,S)$.
  \item \emph{Least-pivot witnesses and two-round deletion.} Call a vector $u \in \CC^n$ a \emph{normalized $\delta$-pivot of $C$ at $i$} if $\delta > 0$, $u_i = 1$, $|u_j| \le 1$ for all $0 \le j < n$, and $\|C u\|_2 = \delta$. Call $S$ \emph{$\rho$-stable} if $h(C,S,i) \ge \rho$ for all $i \in S$. If $S$ is not $\rho$-stable, any $i_\star \in \arg\min_{i \in S} h(C,S,i)$ satisfies $\delta_\star := h(C,S,i_\star) \in (0,\rho)$ and $u^{(C,S,i_\star)}$ is a normalized $\delta_\star$-pivot of $C$ at $i_\star$. Consequently, for any scale $L > 0$, cutoff $\rho > 0$, slack $B \in \RR$, and row prices $(g_i)_{i=0}^{n-1} \in \RR^n$:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item If $g_i \le \log \delta / L$ for every normalized $\delta$-pivot at $i$ with $\delta < \rho$, and if $\sum_{i \in S} g_i \le \log \operatorname{vol}(C,S)/L + B$ for every $\rho$-stable set $S$, then $\sum_{i=0}^{n-1} g_i \le \log|\det C|/L + B$.
    \item For any $\rho$-stable set $S$ and any subset $T \subseteq S$,
    \begin{equation}\label{eq:delete-more}
      |S \setminus T|\,\frac{\log \rho}{L} + \frac{\log \operatorname{vol}(C,T)}{L} \;\le\; \frac{\log \operatorname{vol}(C,S)}{L}.
    \end{equation}
  \end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Note first that replacing row $i$ of $N_S(C)$ by $e_i^*$ yields $N_{S \setminus \{i\}}(C)$, so the $(i,i)$ entry of $\operatorname{adj}(N_S(C))$ equals $\det N_{S \setminus \{i\}}(C)$. Furthermore, $N_S(C) \operatorname{adj}(N_S(C)) = (\det N_S(C)) I_n$ implies
\[
  N_S(C) u^{(C,S,i)} \;=\; \frac{\det N_S(C)}{\det N_{S \setminus \{i\}}(C)}\,e_i
\]
whenever $\det N_{S \setminus \{i\}}(C) \ne 0$. If $i \in S$, then for $j \notin S$ we have $j \ne i$ and $u^{(C,S,i)}_j = (N_S(C) u^{(C,S,i)})_j = 0$, so $u^{(C,S,i)}$ is $S$-active and $u^{(C,S,i)}_i = 1$. Since $C$ is invertible, $C u^{(C,S,i)} \ne 0$, and for any $S$-active $y \in \CC^n$ one has $\langle y, N_S(C) z \rangle = \langle C y, C z \rangle$; applying this to $y = z = u^{(C,S,i)}$ yields
\[
  0 \;<\; \|C u^{(C,S,i)}\|_2^2 \;=\; \bigl\langle u^{(C,S,i)}, N_S(C) u^{(C,S,i)} \bigr\rangle \;=\; \frac{\det N_S(C)}{\det N_{S \setminus \{i\}}(C)}.
\]
By induction on $|S|$ from $N_\emptyset(C) = I_n$, it follows that $\det N_S(C) \ne 0$ for all $S$ and $\operatorname{vol}(C,S) = h(C,S,i)\operatorname{vol}(C, S \setminus \{i\})$. Given any $S$-active $x \in \CC^n$, write $y = x - x_i u^{(C,S,i)}$. Then $y$ is $S$-active with $y_i = 0$, so $\langle C y, C u^{(C,S,i)} \rangle = \langle y, N_S(C) u^{(C,S,i)} \rangle = 0$. Pythagorean orthogonality gives $\|C x\|_2^2 = \|C y\|_2^2 + |x_i|^2 \|C u^{(C,S,i)}\|_2^2 \ge |x_i|^2 h(C,S,i)^2$, proving~\eqref{eq:gram-min-and-vol}. If $i \in T \subseteq S$, applying~\eqref{eq:gram-min-and-vol} to the $S$-active vector $x = u^{(C,T,i)}$ with $x_i = 1$ yields $h(C,S,i) \le h(C,T,i)$.

Similarly, if $D \in \CC^{n \times n}$ is invertible and $\|D x\|_2 \le \|C x\|_2$ for all $S$-active $x$, applying~\eqref{eq:gram-min-and-vol} for $D$ to $x = u^{(C,S,i)}$ gives $h(D,S,i) \le h(C,S,i)$, and induction on $|S|$ yields $\operatorname{vol}(D,S) \le \operatorname{vol}(C,S)$. Now take $D = C|_S$. If $\det(C|_S) = 0$, $|\det(C|_S)| = 0 \le \operatorname{vol}(C,S)$ holds trivially. If $D = C|_S$ is invertible, then $\|D x\|_2 \le \|C x\|_2$ for every $S$-active $x$ (as $(D x)_j = \mathbf{1}_{j \in S}(C x)_j$), while for any $T \supseteq S$ and $j \in T \setminus S$ row $j$ and column $j$ of $D$ equal $e_j^*$ and $e_j$, giving $h(D, T, j) = 1$; repeated deletion from $\{0, \dots, n-1\}$ down to $S$ yields $|\det(C|_S)| = \operatorname{vol}(D, \{0,\dots,n-1\}) = \operatorname{vol}(D, S) \le \operatorname{vol}(C,S)$.

(ii) Suppose $S$ is not $\rho$-stable and choose $i_\star \in S$ minimizing $h(C,S,i)$ over $i \in S$, so $\delta_\star := h(C,S,i_\star) \in (0,\rho)$. For $u = u^{(C,S,i_\star)}$, we have $u_{i_\star} = 1$, $\|C u\|_2 = \delta_\star$, $u_j = 0$ for $j \notin S$, and for $j \in S$,~\eqref{eq:gram-min-and-vol} gives $|u_j|\,h(C,S,j) \le \|C u\|_2 = h(C,S,i_\star) \le h(C,S,j)$, whence $|u_j| \le 1$. Thus $u$ is a normalized $\delta_\star$-pivot at $i_\star$. For~(a), we prove $\sum_{i \in S} g_i \le \log \operatorname{vol}(C,S)/L + B$ for every $S$ by strong induction on $|S|$: if $S$ is $\rho$-stable this holds by hypothesis, whereas if not, choosing a least pivot $i_\star \in S$ with $\delta_\star = h(C,S,i_\star) < \rho$ and invoking the induction hypothesis on $S \setminus \{i_\star\}$ gives
\[
  \sum_{i \in S} g_i \;=\; g_{i_\star} + \sum_{i \in S \setminus \{i_\star\}} g_i \;\le\; \frac{\log \delta_\star}{L} + \frac{\log \operatorname{vol}(C, S \setminus \{i_\star\})}{L} + B \;=\; \frac{\log \operatorname{vol}(C,S)}{L} + B.
\]
Setting $S = \{0,\dots,n-1\}$ proves~(a). For~(b), monotonicity of $h$ ensures that every subset of a $\rho$-stable set remains $\rho$-stable; deleting elements of $S \setminus T$ one by one and using $\log h(C, S', i)/L \ge \log \rho / L$ at each step yields~\eqref{eq:delete-more}.
\end{proof}

When $C = C_n(w)$ is restricted to a retained subset $T \subseteq \{0,\dots,n-1\}$, the bordered minor $C_n(w)|_T = \mathcal{T}_n(\tilde{d}, \tilde{a})$ remains tridiagonal with $\tilde{d}_j = d^{(n)}_j(w)$ for $j \in T$ (so $|\tilde{d}_j| \ge |\operatorname{Re} d^{(n)}_j(w)| = |w_{j+1}|$) and $\tilde{d}_j = 1$ for $j \notin T$, while $\tilde{a}_j = -1$ if $\{j, j+1\} \subseteq T$ and $\tilde{a}_j = 0$ otherwise. Positive two-round deletion evaluates $\det(C_n(w)|_T)$ via the following elementary continuant run estimate.

\begin{lemma}[Positive tridiagonal run and retained determinant bound]\label{lem:positive-continuant-run}
Let $L > 0$, $\rho > 0$, $n \ge 1$, and $w, g : \NN \to \RR$. Suppose that:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item for every $0 \le j < n$ with $g_j > \log \rho / L$, one has $|w_{j+1}| > 0$ and $g_j \le \log|w_{j+1}| / L$;
  \item for every $0 \le j < n-1$ with $g_j > \log \rho / L$ and $g_{j+1} > \log \rho / L$, one has $|w_{j+1}|\,|w_{j+2}| \ge 4$ and
  \[
    g_{j+1} + \frac{4}{|w_{j+1}|\,|w_{j+2}|\,L} \;\le\; \frac{\log|w_{j+2}|}{L};
  \]
  \item for every $0 \le i < n$ and every normalized $\delta$-pivot of $C_n(w)$ at $i$ with $\delta < \rho$, one has $g_i \le \log \delta / L$.
\end{enumerate}
Then $\sum_{j=0}^{n-1} g_j \le \log|\det C_n(w)| / L$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:gram-schur-deletion}(ii)(a) with $B = 0$ and invertibility of $C_n(w)$ (Proposition~\ref{prop:continuant-norm-identity}), it suffices to show $\sum_{i \in S} g_i \le \log \operatorname{vol}(C_n(w), S)/L$ for every $\rho$-stable set $S \subseteq \{0,\dots,n-1\}$. Set $T = \{i \in S : g_i > \log \rho / L\}$. Since $g_i \le \log \rho / L$ on $S \setminus T$ and $|\det(C_n(w)|_T)| \le \operatorname{vol}(C_n(w), T)$, inequality~\eqref{eq:delete-more} reduces the claim to proving $|\det(C_n(w)|_T)| > 0$ and $\sum_{i \in T} g_i \le \log|\det(C_n(w)|_T)|/L$.

Write $C_n(w)|_T = \mathcal{T}_n(\tilde{d}, \tilde{a})$, $t_j = |w_{j+1}|$ if $j \in T$ and $t_j = 1$ if $j \notin T$, $\tilde{g}_j = \mathbf{1}_{j \in T} g_j$, and $D_m = |\det \mathcal{T}_m(\tilde{d}, \tilde{a})|$. Note that $0 < t_j \le |\tilde{d}_j|$ for all $0 \le j < n$. We verify by induction on $0 \le m < n$ that $D_{m+1} > 0$, $t_m D_m \le 2 D_{m+1}$, and $\sum_{j=0}^m \tilde{g}_j \le \log D_{m+1}/L$. At $m = 0$, $D_0 = 1$, $D_1 = |\tilde{d}_0| \ge t_0 > 0$, and $\tilde{g}_0 \le \log t_0 / L \le \log D_1 / L$. For the step from $m$ to $m+1 < n$, if $\tilde{a}_m = 0$ then $D_{m+2} = |\tilde{d}_{m+1}| D_{m+1} \ge t_{m+1} D_{m+1}$ and $\tilde{g}_{m+1} \le \log t_{m+1}/L$, from which all three claims follow immediately. If $\tilde{a}_m \ne 0$, then $m \in T$ and $m+1 \in T$ with $|\tilde{a}_m| = 1$ and $t_m t_{m+1} \ge 4$, so $b := 2/(t_m t_{m+1}) \in (0, 1/2]$. Using~\eqref{eq:continuant-recurrence} and the induction hypothesis $D_m \le 2 D_{m+1}/t_m$, we obtain
\[
  D_{m+2} \;\ge\; |\tilde{d}_{m+1}| D_{m+1} - D_m \;\ge\; t_{m+1} D_{m+1} - \frac{2 D_{m+1}}{t_m} \;=\; t_{m+1} D_{m+1}(1 - b) \;\ge\; \frac{1}{2} t_{m+1} D_{m+1} \;>\; 0.
\]
For $b \in [0, 1/2]$, we have $(1-b)(1+2b) = 1 + b - 2b^2 \ge 1$, so $(1-b)^{-1} \le 1 + 2b$ and $-\log(1-b) = \log((1-b)^{-1}) \le (1-b)^{-1} - 1 \le 2b$. Hence $\log(1-b) + 2b \ge 0$, and since $2b = 4/(t_m t_{m+1})$, hypothesis~(ii) gives
\[
  \frac{\log D_{m+2}}{L} \;\ge\; \frac{\log D_{m+1} + \log t_{m+1} + \log(1-b)}{L} \;\ge\; \frac{\log D_{m+1}}{L} + \tilde{g}_{m+1},
\]
completing the induction. Setting $m = n-1$ gives $\sum_{i \in T} g_i = \sum_{j=0}^{n-1} \tilde{g}_j \le \log|\det(C_n(w)|_T)|/L$.
\end{proof}

To verify hypothesis~(iii) of Lemma~\ref{lem:positive-continuant-run}, we show that every small normalized pivot of the orbit segment matrix $C_n(z) := C_n(w^{(z,0)})$ (where $w^{(z,0)}_{j+1} = v_k(z,j)$) forces $S_k^i(z)$ into a physical peak event. Recall from Section~2 that for radii $a,b \in \NN$ and tolerances $\varepsilon : \ZZ \to \RR$, a real sequence $U : \ZZ \to \RR$ is \emph{$(a,b,\varepsilon)$-admissible} at $z \in \TT^2$ if $U_0 = 1$, $|U_l| \le 1$ for all $-a \le l \le b$, and the discrete Schr\"odinger residual
\[
  \mathcal{R}_k(z, U, l) \;:=\; v_k(z,l) U_l - U_{l-1} - U_{l+1}
\]
satisfies $|\mathcal{R}_k(z, U, l)| \le \varepsilon_l$ for all $-a < l < b$. The compact Borel set of points admitting such a field is denoted $\operatorname{Peak}_k(a,b,\varepsilon)$, with the three primary peak events
\[
  R_3(k) \;=\; \operatorname{Peak}_k(3, 3, M^{-2}), \qquad
  R_5(k) \;=\; \operatorname{Peak}_k(5, 5, M^{-4}), \qquad
  \chi(k) \;=\; \operatorname{Peak}_k(12, 12, \varepsilon_\chi),
\]
where $\varepsilon_{\chi,l} = M^{-11}$ for $|l| \le 5$ and $\varepsilon_{\chi,l} = M^{-5}$ for $6 \le |l| \le 11$. Note that $\chi(k) \subseteq R_5(k) \subseteq R_3(k)$ for all $k \ge 0$.

Given any vector $u = (u_0, \dots, u_{n-1}) \in \CC^n$ ($n \ge 1$), define its \emph{imaginary-ghost extension} $\tilde{u} : \ZZ \to \CC$ by
\begin{equation}\label{eq:ghost-extension}
  \tilde{u}_j \;=\;
  \begin{cases}
    u_j, & \text{if } 0 \le j < n, \\
    i\,u_0, & \text{if } j = -1, \\
    i\,u_{n-1}, & \text{if } j = n, \\
    0, & \text{if } j < -1 \text{ or } j > n.
  \end{cases}
\end{equation}
Because $d^{(n)}_j(w) u_j = w_{j+1} u_j - \mathbf{1}_{j=0}(i u_0) - \mathbf{1}_{j=n-1}(i u_{n-1})$, the ghost values absorb both imaginary diagonal perturbations so that every row of $C_n(w) u$ takes the uniform three-term form
\begin{equation}\label{eq:extended-row-equation}
  \bigl(C_n(w) u\bigr)_j \;=\; w_{j+1}\,\tilde{u}_j - \tilde{u}_{j-1} - \tilde{u}_{j+1} \qquad (0 \le j < n).
\end{equation}

\begin{lemma}[Discrete Wronskian flux and boundary energy bound]\label{lem:boundary-flux}
For any real sequence $w = (w_m)_{m \ge 1}$, any $n \ge 1$, and any $u \in \CC^n$,
\begin{equation}\label{eq:boundary-flux-identity}
  |u_0|^2 + |u_{n-1}|^2 \;=\; -\sum_{j=0}^{n-1} \operatorname{Im}\Bigl(\overline{u_j}\,\bigl(C_n(w) u\bigr)_j\Bigr).
\end{equation}
In particular, if $u$ is a normalized $\delta$-pivot of $C_n(w)$ at some $0 \le i < n$, then $|(C_n(w)u)_j| \le \delta$ for every $0 \le j < n$, $|\tilde{u}_j| \le 1$ for every $j \in \ZZ$, and
\begin{equation}\label{eq:pivot-boundary-bound}
  |u_0|^2 + |u_{n-1}|^2 \;\le\; \sqrt{n}\,\delta.
\end{equation}
\end{lemma}

\begin{proof}
Define the discrete Wronskian flux $\mathcal{J}_j := \operatorname{Im}(\overline{\tilde{u}_j}\,\tilde{u}_{j-1})$ for $0 \le j \le n$. Since $w_{j+1} \in \RR$, the diagonal term $w_{j+1} |\tilde{u}_j|^2$ is purely real; multiplying~\eqref{eq:extended-row-equation} by $\overline{u_j} = \overline{\tilde{u}_j}$ and taking imaginary parts yields
\[
  \operatorname{Im}\Bigl(\overline{u_j}\,\bigl(C_n(w) u\bigr)_j\Bigr) \;=\; -\operatorname{Im}\bigl(\overline{\tilde{u}_j}\,\tilde{u}_{j-1}\bigr) - \operatorname{Im}\bigl(\overline{\tilde{u}_j}\,\tilde{u}_{j+1}\bigr) \;=\; -\mathcal{J}_j + \mathcal{J}_{j+1}
\]
since $\operatorname{Im}(\overline{z}\,\zeta) = -\operatorname{Im}(\overline{\zeta}\,z)$. At the boundaries, $\tilde{u}_{-1} = i u_0$ gives $\mathcal{J}_0 = \operatorname{Im}(\overline{u_0}\,i u_0) = |u_0|^2$, while $\tilde{u}_n = i u_{n-1}$ gives $\mathcal{J}_n = \operatorname{Im}(\overline{i u_{n-1}}\,u_{n-1}) = \operatorname{Im}(-i|u_{n-1}|^2) = -|u_{n-1}|^2$. Summing $\mathcal{J}_{j+1} - \mathcal{J}_j$ over $0 \le j < n$ gives~\eqref{eq:boundary-flux-identity}. When $u$ is a normalized $\delta$-pivot, $|u_j| \le 1$ and $\sum_{j=0}^{n-1} |(C_n(w)u)_j|^2 = \delta^2$ imply $|(C_n(w)u)_j| \le \delta$ pointwise and, by~\eqref{eq:boundary-flux-identity} and the Cauchy--Schwarz inequality,
\[
  |u_0|^2 + |u_{n-1}|^2 \;\le\; \sum_{j=0}^{n-1} |u_j|\,\bigl|\bigl(C_n(w) u\bigr)_j\bigr| \;\le\; \sum_{j=0}^{n-1} \bigl|\bigl(C_n(w) u\bigr)_j\bigr| \;\le\; \sqrt{n}\,\Biggl(\sum_{j=0}^{n-1} \bigl|\bigl(C_n(w) u\bigr)_j\bigr|^2\Biggr)^{1/2} \;=\; \sqrt{n}\,\delta. \qedhere
\]
\end{proof}

Define the \emph{boundary depth} and \emph{symmetric odd triangular weight} of index $0 \le i < n$ by
\begin{equation}\label{eq:depth-and-odd-weight}
  \operatorname{depth}_n(i) \;:=\; \min(i,\, n - 1 - i), \qquad
  w_{n,i} \;:=\; 2\operatorname{depth}_n(i) + 1 \;=\; 2\min(i,\, n - 1 - i) + 1.
\end{equation}

\begin{theorem}[Bidirectional pivot propagation and peak witnesses]\label{thm:pivot-propagation-peaks}
Assume $K \ge 1550$ (so $M = K + 4 \ge 1554$), $z \in \TT^2$, $1 \le n \le 580{,}000$, and let $u \in \CC^n$ be a normalized $\delta$-pivot of $C_n(z)$ at $0 \le i < n$ with ghost extension $X = \tilde{u}$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Bidirectional exponential growth and depth lower bound.} At all four boundary indices $j \in \{-1, 0, n-1, n\}$, $|X_j|^2 \le 762\,\delta$. If $\delta \le 1$, then for $(a,d) \in \{(0,1), (n-1,-1)\}$ and every $0 \le r < n$,
  \begin{equation}\label{eq:chain-propagate}
    \max\bigl(|X_{a + dr}|,\, |X_{a + dr - d}|\bigr) + \frac{\delta}{1000} \;\le\; M^r \sqrt{765\,\delta},
  \end{equation}
  and consequently $1 \le 765\,\delta\,M^{2\operatorname{depth}_n(i)}$. In particular, if $\delta < M^{-(2r+1)}$ for some $r \in \NN$, then $\operatorname{depth}_n(i) \ge r + 1$.
  \item \emph{Logarithmic diagonal price.} If $\delta \le 0.01$, then $|v_k(z,i)| \le 2 + \delta$ and
  \begin{equation}\label{eq:chain-log-price}
    \ell_k\bigl(S_k^i(z)\bigr) \;=\; \frac{\log|v_k(z,i)|}{\log M} \;\le\; \frac{\log \delta}{\log M} + w_{n,i}.
  \end{equation}
  \item \emph{Peak witnesses at eleventh- and fifth-power cutoffs.} If $\delta < M^{-11}$, then $S_k^i(z) \in \chi(k)$. If $\delta < M^{-5}$, then $S_k^i(z) \in R_5(k)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Since $n \le 580{,}000 < 580{,}644 = 762^2$, Lemma~\ref{lem:boundary-flux} gives $|X_0|^2 + |X_{n-1}|^2 \le \sqrt{n}\,\delta \le 762\,\delta$, and $|X_{-1}| = |X_0|$, $|X_n| = |X_{n-1}|$ extend $|X_j|^2 \le 762\,\delta$ to $j \in \{-1, 0, n-1, n\}$. For $\delta \le 1$, any $r_0 \ge 0$ with $r_0^2 \le 762\,\delta$ satisfies $r_0 \le \sqrt{762} < 28$, whence $(r_0 + \delta/1000)^2 = r_0^2 + (r_0/500)\delta + (\delta/10^6)\delta \le (762 + 28/500 + 10^{-6})\delta < 765\,\delta$. This proves~\eqref{eq:chain-propagate} at $r = 0$. For the inductive step from $r$ to $r+1 < n$, let $y = a + dr \in \{0, \dots, n-1\}$ and $B = \max(|X_y|, |X_{y-d}|)$. Since $|v_k(z,y)| \le K + 2 = M - 2$ and $|v_k(z,y) X_y - X_{y-d} - X_{y+d}| \le \delta$, the triangle inequality gives $|X_{y+d}| \le (M-2)B + B + \delta = (M-1)B + \delta$, while $|X_y| \le B \le (M-1)B + \delta$. Because $M \ge 1554$, we have $\delta + \delta/1000 = 1.001\,\delta \le (M/1000)\delta$, so
\[
  \max\bigl(|X_{y+d}|,\, |X_y|\bigr) + \frac{\delta}{1000} \;\le\; (M - 1)B + 1.001\,\delta \;\le\; M\left(B + \frac{\delta}{1000}\right),
\]
closing the induction for~\eqref{eq:chain-propagate}. Choosing $(a,d) = (0,1)$ when $i \le n-1-i$ and $(a,d) = (n-1,-1)$ otherwise places $a + d\operatorname{depth}_n(i) = i$, where $|X_i| = 1$; dropping $\delta/1000 > 0$ and squaring~\eqref{eq:chain-propagate} gives $1 \le 765\,\delta\,M^{2\operatorname{depth}_n(i)}$. If $\delta < M^{-(2r+1)}$, then $\delta < M^{-1} \le 1554^{-1} < 0.01 \le 1$; assuming $\operatorname{depth}_n(i) \le r$ would yield $M^{2r+1} < \delta^{-1}$ and $1 \le 765\,\delta\,M^{2r} \le M\,\delta\,M^{2r} = \delta\,M^{2r+1} < 1$ (since $765 \le 1554 \le M$), a contradiction.

(ii) At $j = i$, $X_i = 1$ and $|X_{i \pm 1}| \le 1$ give $|v_k(z,i)| \le |v_k(z,i) - X_{i-1} - X_{i+1}| + |X_{i-1}| + |X_{i+1}| \le 2 + \delta \le 2.01$. Since $2.01 \times 765 = 1537.65 < 1554 \le M$, multiplying $1 \le 765\,\delta\,M^{2\operatorname{depth}_n(i)}$ by $2.01$ yields $2.01 \le \delta\,M^{2\operatorname{depth}_n(i)+1}$. If $v_k(z,i) = 0$, our convention $\log 0 = 0$ gives $\ell_k(S_k^i(z)) = 0 \le \log(2.01)/\log M \le \log(\delta M^{w_{n,i}})/\log M$; if $v_k(z,i) \ne 0$, monotonicity of $\log$ on $(0, 2.01]$ yields the exact same upper bound, proving~\eqref{eq:chain-log-price}.

(iii) Taking real parts of~\eqref{eq:extended-row-equation} gives $|v_k(z,j)\operatorname{Re} X_j - \operatorname{Re} X_{j-1} - \operatorname{Re} X_{j+1}| \le \delta$ for $0 \le j < n$. First suppose $\delta < M^{-11}$. By~(i) with $r = 5$, $\operatorname{depth}_n(i) \ge 6$. Define the truncated real field $Y_j = \mathbf{1}_{0 \le j < n}\operatorname{Re} X_j$ and its centered shift $U_l = Y_{l+i}$. Clearly $U_0 = \operatorname{Re} X_i = 1$ and $|U_l| \le 1$ for all $l \in \ZZ$. For $|l| \le 5$, $\operatorname{depth}_n(i) \ge 6$ ensures $1 \le l + i \le n - 2$, so $l+i$ and both of its neighbors lie strictly inside $\{0, \dots, n-1\}$ and $|\mathcal{R}_k(S_k^i(z), U, l)| = |\mathcal{R}_k(z, Y, l+i)| \le \delta \le M^{-11}$. For all $j \in \ZZ$, every boundary entry $t \in \{-1, 0, n-1, n\}$ satisfies $|\operatorname{Re} X_t|^2 \le 762\,\delta \le 762\,M^{-11} \le (762/1554) M^{-10} < 0.75^2 M^{-10}$ (as $0.75^2 = 0.5625 > 762/1554$) while $\delta < M^{-6} M^{-5} \le 0.125\,M^{-5}$. Thus cutting off $X_{-1}, X_n$ at $j \in \{0, n-1\}$ or evaluating $\mathcal{R}_k(z, Y, j)$ at $j \in \{-1, n\}$ introduces an error of at most $\delta + 0.75\,M^{-5} \le 0.875\,M^{-5} \le M^{-5}$ (and $0$ outside $\{-1, \dots, n\}$), proving $S_k^i(z) \in \chi(k)$.

Next suppose $\delta < M^{-5}$. By~(i) with $r = 2$, $\operatorname{depth}_n(i) \ge 3$, so $-1 \le l + i \le n$ for all $-4 \le l \le 4$ and $-2 \le l + i \le n + 1$ for all $-5 \le l \le 5$. Define the one-step real continuation $\widetilde{Y} : \ZZ \to \RR$ by $\widetilde{Y}_j = \operatorname{Re} X_j$ for $j \notin \{-2, n+1\}$, together with
\[
  \widetilde{Y}_{-2} \;:=\; v_k(z,-1)\operatorname{Re} X_{-1} - \operatorname{Re} X_0, \qquad
  \widetilde{Y}_{n+1} \;:=\; v_k(z,n)\operatorname{Re} X_n - \operatorname{Re} X_{n-1}.
\]
By construction, $\mathcal{R}_k(z, \widetilde{Y}, -1) = 0$ and $\mathcal{R}_k(z, \widetilde{Y}, n) = 0$, while $|\mathcal{R}_k(z, \widetilde{Y}, j)| \le \delta \le M^{-4}$ for $0 \le j < n$. For each $t \in \{-1, 0, n-1, n\}$, we have $|\operatorname{Re} X_t|^2 \le 762\,\delta \le M\,\delta < M^{-4}$, so $|\operatorname{Re} X_t| \le M^{-2}$, and therefore $|\widetilde{Y}_{-2}|, |\widetilde{Y}_{n+1}| \le (M + 1) M^{-2} \le 1$ (since $M \ge 1554$). Thus $U_l := \widetilde{Y}_{l+i}$ is $(5, 5, M^{-4})$-admissible at $S_k^i(z)$, proving $S_k^i(z) \in R_5(k)$.
\end{proof}

\subsection{The Common Local Fee Function and Consecutive-Phase Factorization}\label{subsec:local-fee}

\correspondence{Formalized in \lean{Determinant/\allowbreak Fee.lean} (\lean{Det.fee}, \lean{Det.pair\_fee}), \lean{Determinant/\allowbreak Level.lean} (\lean{Det.R\_average}, \lean{Det.W\_uniform}, \lean{Det.U\_uniform}, \lean{Det.level}), \lean{Determinant/\allowbreak Average.lean} (\lean{Det.fee\_integral}, \lean{Det.fee\_uniform}, \lean{Det.fee\_low}, \lean{Det.fee\_high}), and \lean{Determinant/\allowbreak Reduced.lean} (\lean{Det.reduced\_bound}).}

To apply Lemma~\ref{lem:positive-continuant-run} to $C_n(z)$ without excising trajectories that pass close to the critical circle $\{V_k(q_0) = 0\}$, we introduce a local fee function $F_k : \TT^2 \to [0,\infty)$ that clips the reciprocal potential at $M^{-1}$ and assigns a flat penalty of $12$ whenever an orbit entry is too small relative to either immediate neighbor.

\begin{definition}[Clipped reciprocals and the common local fee]\label{def:local-fee}
For $r > 0$ and $y \in \RR$, set $R_r(y) := 1/\max(r, |y|)$. Define the unit-clipped reciprocal $W(y) := R_1(y) = 1/\max(1, |y|)$, the base-clipped reciprocal $U_k(y) := R_{1/M}(y) = 1/\max(1/M, |y|)$, and the small-neighbor indicator $\mu(x,y) := \mathbf{1}_{|x| \le 4 W(y)}$. The \emph{local fee function} $F_k : \TT^2 \to [0,\infty)$ is defined by
\begin{equation}\label{eq:local-fee-def}
  F_k(z) \;:=\; 12\Bigl(\mu\bigl(v_k(z,0),\, v_k(z,-1)\bigr) + \mu\bigl(v_k(z,0),\, v_k(z,1)\bigr)\Bigr) + U_k\bigl(v_k(z,-1)\bigr)\,U_k\bigl(v_k(z,0)\bigr).
\end{equation}
\end{definition}

\begin{lemma}[Unmarked neighbor separation and pair payment]\label{lem:unmarked-pair-fee}
Assume $K \ge 1550$ and $z \in \TT^2$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item If $F_k(S_k^j(z)) < 12$ for some $j \in \ZZ$, then $|v_k(z,j)| > 4 W(v_k(z, j-1)) > 0$ and $|v_k(z,j)| > 4 W(v_k(z, j+1)) > 0$.
  \item If $F_k(S_k^j(z)) < 12$ and $F_k(S_k^{j+1}(z)) < 12$, then $|v_k(z,j)|\,|v_k(z,j+1)| \ge 4$ and
  \begin{equation}\label{eq:pair-fee-bound}
    \frac{4}{|v_k(z,j)|\,|v_k(z,j+1)|\,\log M} \;\le\; F_k\bigl(S_k^{j+1}(z)\bigr).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $U_k > 0$ and $\mu \in \{0,1\}$, $F_k(S_k^j(z)) < 12$ forces both $\mu(v_k(z,j), v_k(z,j-1)) = 0$ and $\mu(v_k(z,j), v_k(z,j+1)) = 0$, which means $|v_k(z,j)| > 4 W(v_k(z, j \pm 1)) > 0$.

(ii) Write $x = v_k(z,j)$ and $y = v_k(z,j+1)$. By~(i), $|x| > 4 W(y)$ and $|y| > 4 W(x)$. If $|y| \ge 1$, then $W(y) = 1/|y|$, so $|x| > 4/|y|$, giving $|x|\,|y| > 4$. If $|y| < 1$, then $W(y) = 1$, so $|x| > 4 \ge 1$, whence $W(x) = 1/|x|$ and $|y| > 4/|x|$, again giving $|x|\,|y| > 4$. Because $|x| \le M$ and $|y| \le M$, the product bound $|x|\,|y| \ge 4$ implies $|x| \ge 4/|y| \ge 4/M > 1/M$ and $|y| \ge 4/|x| \ge 4/M > 1/M$, so $U_k(x) = 1/|x|$ and $U_k(y) = 1/|y|$. Finally, since $M \ge 1554 > e^7$ implies $\log M > 7 > 4$, we obtain
\[
  \frac{4}{|x|\,|y|\,\log M} \;\le\; \frac{1}{|x|\,|y|} \;=\; U_k(x)\,U_k(y) \;\le\; F_k\bigl(S_k^{j+1}(z)\bigr). \qedhere
\]
\end{proof}

\begin{remark}[Reduced fifth-power fee variant]\label{rem:reduced-fifth-power}
Notice that~\eqref{eq:pair-fee-bound} has room to spare because $4/\log M \le \alpha(k)$, where $\alpha(k) := 0.44$ if $\log M \ge 9.1$ and $\alpha(k) := 0.60$ otherwise (so $\alpha(k)\log M \ge 4$ for all $K \ge 1550$). Defining the reduced cost $F^{\mathrm{red}}_k(z) := \alpha(k) F_k(z) + 12\,\mathbf{1}_{R_5(k)}(z)$, any row $j$ satisfying $\ell_k(S_k^j(z)) - F^{\mathrm{red}}_k(S_k^j(z)) > -5$ either has $|v_k(z,j)| > 4$ or has $\ell_k(S_k^j(z)) \le \log 4 / \log M < 0.20$, forcing $0.44\,F_k(S_k^j(z)) < 5.20$ and hence $F_k(S_k^j(z)) < 12$; in both cases $|v_k(z,j)| > 4 W(v_k(z, j \pm 1))$. Applying Lemma~\ref{lem:positive-continuant-run} at cutoff $\rho = M^{-5}$ together with Theorem~\ref{thm:pivot-propagation-peaks}(iii) (which handles $M^{-11} \le \delta < M^{-5}$ via $S_k^i(z) \in R_5(k)$, where $F^{\mathrm{red}}_k \ge 12$ and $\ell_k - F^{\mathrm{red}}_k \le 1 - 12 = -11 \le \log_M \delta$) yields the pointwise reduced determinant bound
\[
  \sum_{j=0}^{n-1} \ell_k\bigl(S_k^j(z)\bigr) - \sum_{j=0}^{n-1} F^{\mathrm{red}}_k\bigl(S_k^j(z)\bigr) - \sum_{j=0}^{n-1} w_{n,j}\,\mathbf{1}_{\chi(k)}\bigl(S_k^j(z)\bigr) \;\le\; \Phi_k\bigl(u_n(z,0)\bigr)
\]
for all $K \ge 1550$, $z \in \TT^2$, and $1 \le n \le 580{,}000$, which is utilized in the high-parameter excursion analysis.
\end{remark}

To integrate $F_k$ uniformly over unbounded parameter rays $K \ge c$, we first bound one-dimensional circle averages of $R_r \circ V_k$ and sublevel measures of $|V_k|$. Recall that the lifted potential $V_k(x) = 2 + K\cos(2\pi x)$ on $\RR$ has derivative $\phi''_k(x) = -2\pi K \sin(2\pi x)$, which is nonpositive on $[0, 1/2]$ and nonnegative on $[1/2, 1]$.

\begin{lemma}[Circle averages of clipped reciprocals and small-potential sublevel measure]\label{lem:circle-reciprocal-and-level}
Assume $K \ge 1550$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every $0 < r \le M$, $\int_{-M}^M R_r(y)\dd y = 2(1 + \log(M/r))$ and
  \begin{equation}\label{eq:R-circle-average}
    K \int_{\TT} R_r\bigl(V_k(q)\bigr)\dd q \;\le\; 1.01 + 0.644\bigl(1 + \log(M/r)\bigr).
  \end{equation}
  In particular, $K \int_{\TT} W(V_k(q))\dd q \le 1.654 + 0.644\log M$ and $K \int_{\TT} U_k(V_k(q))\dd q \le 1.654 + 1.288\log M$.
  \item \emph{Uniform log-transfer.} For any $c > 0$ and $L \ge 0$ with $c \le K$ and $\log(c+4) \le L$, one has $c \log M \le c L + (K - c)$, and consequently
  \begin{equation}\label{eq:W-U-uniform}
    c \int_{\TT} W\bigl(V_k(q)\bigr)\dd q \;\le\; 1.654 + 0.644\,L, \qquad
    c \int_{\TT} U_k\bigl(V_k(q)\bigr)\dd q \;\le\; 1.654 + 1.288\,L.
  \end{equation}
  \item \emph{Small-potential sublevel bound.} For every $0 \le r \le 70$,
  \begin{equation}\label{eq:potential-level-bound}
    K\,\Leb_{\TT}\bigl(\{q \in \TT : |V_k(q)| \le r\}\bigr) \;\le\; \frac{2r}{3}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $R_r$ is even, equals $1/r$ on $[0,r]$, and equals $1/y$ on $[r, M]$, we have $\int_{-M}^M R_r(y)\dd y = 2\bigl(r(1/r) + \int_r^M y^{-1}\dd y\bigr) = 2(1 + \log(M/r))$. For any $x \in \RR$, $1 \le |\cos(2\pi x)| + |\sin(2\pi x)|$ and $K|\cos(2\pi x)| = |V_k(x) - 2| \le |V_k(x)| + 2$ imply
\[
  \left(1 - \frac{2}{K}\right)K \;\le\; K|\cos(2\pi x)| - 2 + K|\sin(2\pi x)| \;\le\; |V_k(x)| + \frac{|\phi''_k(x)|}{2\pi}.
\]
Because $K \ge 1550$ implies $1550/1548 < 1.01$ and $1550/(1548 \cdot 2\pi) < 0.161$, multiplying by $R_r(V_k(x)) > 0$ and using $R_r(y)|y| \le 1$ gives $K R_r(V_k(x)) \le 1.01 + 0.161 R_r(V_k(x)) |\phi''_k(x)|$. On each monotone half-period $[a,b] \in \{[0, 1/2], [1/2, 1]\}$, $\phi''_k$ has fixed sign and $V_k(x) \in [-M, M]$, so changing variables $y = V_k(x)$ yields
\[
  K \int_a^b R_r\bigl(V_k(x)\bigr)\dd x \;\le\; 1.01(b - a) + 0.161\,\Biggl|\int_{V_k(a)}^{V_k(b)} R_r(y)\dd y\Biggr| \;\le\; 1.01(b - a) + 0.161 \cdot 2\bigl(1 + \log(M/r)\bigr).
\]
Summing over $[0, 1/2]$ and $[1/2, 1]$ gives~\eqref{eq:R-circle-average} (since $4 \times 0.161 = 0.644$). Setting $r = 1$ gives $W$, and setting $r = 1/M$ gives $U_k$ with $\log(M/(1/M)) = 2\log M$.

(ii) Since $0 < c \le K$, we have $M/(c+4) = (K+4)/(c+4) \le K/c$ (as $(K+4)c - K(c+4) = 4(c-K) \le 0$). Using $\log t \le t - 1$ at $t = M/(c+4)$ gives $\log M - \log(c+4) \le K/c - 1$, and multiplying by $c > 0$ yields $c\log M \le c\log(c+4) + (K - c) \le c L + (K - c)$. Multiplying the $W$ bound from~(i) by $c \le K$ then gives
\[
  K \cdot c \int_{\TT} W\bigl(V_k(q)\bigr)\dd q \;\le\; 1.654\,c + 0.644\bigl(c L + K - c\bigr) \;\le\; 1.654\,K + 0.644\,K L
\]
(since $1.654 - 0.644 = 1.01 > 0$ and $c \le K$); dividing by $K > 0$ proves the first inequality in~\eqref{eq:W-U-uniform}. The exact same estimate holds for $U_k$ because $1.654 - 1.288 = 0.366 > 0$.

(iii) Whenever $|V_k(x)| \le 70$, we have $K|\cos(2\pi x)| \le |V_k(x)| + 2 \le 72$, so $|\cos(2\pi x)| \le 72/1550 < 0.05$ and $|\sin(2\pi x)| = \sqrt{1 - \cos^2(2\pi x)} \ge \sqrt{1 - 0.0025} > 0.99$; since $2\pi > 6.28$, this forces $|\phi''_k(x)| = 2\pi K |\sin(2\pi x)| \ge 6.28 \times 0.99\,K > 6K$. On each half-period $[a,b] \in \{[0, 1/2], [1/2, 1]\}$, $V_k$ is monotone and continuous, so $I_{a,b} := [a,b] \cap V_k^{-1}([-r,r])$ is either empty or a closed interval $[l, u]$. When $l < u$, the mean value theorem produces $\xi \in (l,u) \subseteq I_{a,b}$ with $|V_k(u) - V_k(l)| = |\phi''_k(\xi)|(u - l) \ge 6K(u - l)$; since $|V_k(u) - V_k(l)| \le 2r$, it follows that $K(u - l) \le r/3$. Summing over the two half-periods yields~\eqref{eq:potential-level-bound}.
\end{proof}

A crucial structural feature of companion coordinates $z = (q_0, q_{-1}) \in \TT^2$ is that normalized area $m = \Leb_{\TT} \otimes \Leb_{\TT}$ makes $v_k(z,0) = V_k(q_0)$ and $v_k(z,-1) = V_k(q_{-1})$ statistically independent, while the time-reversal involution
\begin{equation}\label{eq:time-reversal-involution}
  \mathcal{R}_k(q_0, q_{-1}) \;:=\; \bigl(q_0,\; 2q_0 + k\sin(2\pi q_0) - q_{-1}\bigr) \pmod 1 \;=\; \bigl(q_0,\, q_1(z)\bigr)
\end{equation}
is an $m$-preserving diffeomorphism satisfying $v_k(\mathcal{R}_k(z), 0) = v_k(z,0)$ and $v_k(\mathcal{R}_k(z), -1) = v_k(z,1)$.

\begin{theorem}[Consecutive-phase factorization and uniform ray bounds for $\int_{\TT^2} F_k \dd m$]\label{thm:fee-integral-bounds}
For every $k \in \RR$ with $K \ge 1550$, $F_k$ is $m$-integrable and satisfies the exact factorization
\begin{equation}\label{eq:fee-integral-factorization}
  \int_{\TT^2} F_k \dd m \;=\; 24 \int_{\TT^2} \mu\bigl(V_k(q_0),\, V_k(q_{-1})\bigr)\dd q_0 \dd q_{-1} + \left(\int_{\TT} U_k\bigl(V_k(q)\bigr)\dd q\right)^2.
\end{equation}
Furthermore, for any $0 < c \le K$ and $L \ge 0$ with $\log(c+4) \le L$,
\begin{equation}\label{eq:fee-uniform-ray}
  c^2 \int_{\TT^2} F_k \dd m \;\le\; 64\bigl(1.654 + 0.644\,L\bigr) + \bigl(1.654 + 1.288\,L\bigr)^2.
\end{equation}
In particular,
\begin{equation}\label{eq:fee-low-and-high}
  2000^2 \int_{\TT^2} F_k \dd m \;\le\; 965 \quad \text{for all } K \ge 1550, \qquad
  10^8 \int_{\TT^2} F_k \dd m \;\le\; 730 \quad \text{for all } K \ge 10000.
\end{equation}
\end{theorem}

\begin{proof}
Set $B_k(q_0, q_{-1}) := \mu(V_k(q_0), V_k(q_{-1})) = \mathbf{1}_{\{|V_k(q_0)| \le 4 W(V_k(q_{-1}))\}}$, which is the indicator of a closed subset of $\TT^2$ and hence bounded and $m$-integrable. By Definition~\ref{def:local-fee} and~\eqref{eq:time-reversal-involution},
\[
  F_k(z) \;=\; 12\Bigl(B_k(z) + B_k\bigl(\mathcal{R}_k(z)\bigr)\Bigr) + U_k\bigl(V_k(q_{-1})\bigr)\,U_k\bigl(V_k(q_0)\bigr).
\]
Measure preservation of $\mathcal{R}_k$ gives $\int_{\TT^2} B_k(\mathcal{R}_k(z))\dd m(z) = \int_{\TT^2} B_k \dd m$, while product integration on $\TT \times \TT$ factors $\int_{\TT^2} U_k(V_k(q_{-1})) U_k(V_k(q_0))\dd m = \bigl(\int_{\TT} U_k(V_k(q))\dd q\bigr)^2$, establishing~\eqref{eq:fee-integral-factorization}.

For each fixed $q_{-1} \in \TT$, we have $0 < 4 W(V_k(q_{-1})) \le 4 \le 70$, so Lemma~\ref{lem:circle-reciprocal-and-level}(iii) gives
\[
  K \int_{\TT} \mu\bigl(V_k(q_0),\, V_k(q_{-1})\bigr)\dd q_0 \;=\; K\,\Leb_{\TT}\Bigl(\bigl\{q_0 \in \TT : |V_k(q_0)| \le 4 W(V_k(q_{-1}))\bigr\}\Bigr) \;\le\; \frac{8}{3}\,W\bigl(V_k(q_{-1})\bigr).
\]
Integrating over $q_{-1} \in \TT$ via Fubini's theorem yields $K \int_{\TT^2} B_k \dd m \le \frac{8}{3} \int_{\TT} W(V_k(q))\dd q$. Since $c \le K$, multiplying~\eqref{eq:fee-integral-factorization} by $c^2$ and applying~\eqref{eq:W-U-uniform} gives
\begin{align*}
  c^2 \int_{\TT^2} F_k \dd m &\;\le\; 24 \cdot \frac{8}{3}\,c \int_{\TT} W\bigl(V_k(q)\bigr)\dd q + \left(c \int_{\TT} U_k\bigl(V_k(q)\bigr)\dd q\right)^2 \\
  &\;\le\; 64(1.654 + 0.644\,L) + (1.654 + 1.288\,L)^2,
\end{align*}
proving~\eqref{eq:fee-uniform-ray}. Finally, since $e > 2.7$, we have $e^8 > 2.7^8 = 2824.295\dots > 1603 > 1554$, so $\log(1550+4) \le 8$; applying~\eqref{eq:fee-uniform-ray} with $(c,L) = (1550, 8)$ yields
\begin{align*}
  2000^2 \int_{\TT^2} F_k \dd m &\;\le\; \frac{2000^2}{1550^2}\Bigl(64(1.654 + 0.644 \times 8) + (1.654 + 1.288 \times 8)^2\Bigr) \\
  &\;=\; \frac{1600}{961} \times 578.577764 \;<\; 963.30 \;\le\; 965.
\end{align*}
Similarly, $e^{10} > 2.7^{10} = 20{,}589.113\dots > 10004$, so $\log(10000+4) \le 10$; applying~\eqref{eq:fee-uniform-ray} with $(c,L) = (10000, 10)$ yields
\begin{align*}
  10^8 \int_{\TT^2} F_k \dd m &\;\le\; 64(1.654 + 0.644 \times 10) + (1.654 + 1.288 \times 10)^2 \\
  &\;=\; 518.016 + 211.237156 \;<\; 729.26 \;\le\; 730. \qedhere
\end{align*}
\end{proof}

\subsection{Symmetric Triangular Weight Averaging and Initial Even Block-Length Bounds}\label{subsec:triangular-initial}

\correspondence{Formalized in \lean{Determinant/\allowbreak Short.\allowbreak lean}, \lean{Comparison/\allowbreak Short.\allowbreak lean}, and \lean{Comparison/\allowbreak Ray.\allowbreak lean} via \lean{Det.\allowbreak short\_pointwise}, \lean{Short.\allowbreak weight\_sum}, \lean{Short.\allowbreak bound}, \lean{Low.\allowbreak start}, and \lean{High.\allowbreak ray\_start}, using the one-step Jensen bound \lean{row\_error} from \lean{Entropy/\allowbreak RowLog.\allowbreak lean} and \lean{Entropy/\allowbreak Majorant.\allowbreak lean}.}

Combining the positive continuant run (Lemma~\ref{lem:positive-continuant-run}), the eleventh-power peak propagation (Theorem~\ref{thm:pivot-propagation-peaks}), and unmarked pair separation (Lemma~\ref{lem:unmarked-pair-fee}) yields a clean pointwise lower bound on $\Phi_k(u_n(z,0))$ for every block length up to $580{,}000$.

\begin{proposition}[Pointwise triangular determinant inequality]\label{prop:short-pointwise}
Assume $K \ge 1550$, $1 \le n \le 580{,}000$, and let $P \subseteq \TT^2$ be any set containing $\chi(k)$. Then for every $z \in \TT^2$,
\begin{equation}\label{eq:short-pointwise}
  \sum_{j=0}^{n-1} \ell_k\bigl(S_k^j(z)\bigr) - \sum_{j=0}^{n-1} F_k\bigl(S_k^j(z)\bigr) - \sum_{j=0}^{n-1} w_{n,j}\,\mathbf{1}_P\bigl(S_k^j(z)\bigr) \;\le\; \Phi_k\bigl(u_n(z,0)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Fix $z \in \TT^2$ and define the net row prices $g_j := \ell_k(S_k^j(z)) - F_k(S_k^j(z)) - w_{n,j}\,\mathbf{1}_P(S_k^j(z))$ for $0 \le j < n$. We verify the three hypotheses of Lemma~\ref{lem:positive-continuant-run} with $L = \log M > 0$, $\rho = M^{-11}$, and $w_{j+1} = v_k(z,j)$. Notice first that $g_j \le \ell_k(S_k^j(z)) - F_k(S_k^j(z))$ because $w_{n,j} \ge 1 > 0$, and $\ell_k(S_k^j(z)) \le 1$ because $|v_k(z,j)| \le M$. Hence whenever $g_j > \log(M^{-11})/\log M = -11$, we have $F_k(S_k^j(z)) < \ell_k(S_k^j(z)) + 11 \le 12$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item If $g_j > -11$, then $F_k(S_k^j(z)) < 12$, so Lemma~\ref{lem:unmarked-pair-fee}(i) gives $|v_k(z,j)| > 0$, while $F_k \ge 0$ gives $g_j \le \ell_k(S_k^j(z)) = \log|v_k(z,j)|/\log M$.
  \item If $g_j > -11$ and $g_{j+1} > -11$, then $F_k(S_k^j(z)) < 12$ and $F_k(S_k^{j+1}(z)) < 12$, so Lemma~\ref{lem:unmarked-pair-fee}(ii) gives $|v_k(z,j)|\,|v_k(z,j+1)| \ge 4$ and
  \begin{align*}
    g_{j+1} + \frac{4}{|v_k(z,j)|\,|v_k(z,j+1)|\,\log M}
    &\;\le\; \ell_k\bigl(S_k^{j+1}(z)\bigr) - F_k\bigl(S_k^{j+1}(z)\bigr) + F_k\bigl(S_k^{j+1}(z)\bigr) \\
    &\;=\; \frac{\log|v_k(z,j+1)|}{\log M}.
  \end{align*}
  \item If $u \in \CC^n$ is a normalized $\delta$-pivot of $C_n(z)$ at $0 \le i < n$ with $\delta < M^{-11}$, then Theorem~\ref{thm:pivot-propagation-peaks}(iii) gives $S_k^i(z) \in \chi(k) \subseteq P$, so $\mathbf{1}_P(S_k^i(z)) = 1$. Since $\delta < M^{-11} < 0.01$ and $F_k \ge 0$, Theorem~\ref{thm:pivot-propagation-peaks}(ii) yields
  \[
    g_i \;=\; \ell_k\bigl(S_k^i(z)\bigr) - F_k\bigl(S_k^i(z)\bigr) - w_{n,i} \;\le\; \ell_k\bigl(S_k^i(z)\bigr) - w_{n,i} \;\le\; \frac{\log \delta}{\log M}.
  \]
\end{enumerate}
Applying Lemma~\ref{lem:positive-continuant-run} and Proposition~\ref{prop:continuant-norm-identity} establishes~\eqref{eq:short-pointwise}.
\end{proof}

To convert~\eqref{eq:short-pointwise} into an upper bound on the mean per-step logarithmic expansion loss $\beta_n(k) = D_1(k) - D_n(k)/n$, where $D_n(k) = \int_{\TT^2} u_n(z,0)\dd m(z)$, we evaluate the exact sum of the symmetric odd triangular weights for even $n$ and relate $D_1(k)$ to $\int_{\TT^2} \ell_k \dd m$.

\begin{lemma}[Symmetric triangular weight sum and averaged determinant comparison]\label{lem:triangular-average-bound}
Let $k \in \RR$ and $K = 2\pi k$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every integer $m \ge 0$, $\sum_{i=0}^{m-1} (2i + 1) = m^2$, and consequently for every even integer $n = 2m$,
  \begin{equation}\label{eq:even-triangular-sum}
    \sum_{i=0}^{2m-1} w_{2m,i} \;=\; 2m^2 \;=\; \frac{n^2}{2}.
  \end{equation}
  \item Assume $K \ge 1550$. Then $\Phi_k(u) \le u + 1/10$ for every $u \ge 0$, and the single-step diagonal-to-norm discrepancy satisfies
  \begin{equation}\label{eq:one-step-row-error}
    D_1(k) - \int_{\TT^2} \ell_k \dd m \;\le\; \frac{4}{K \log M} \;\le\; \frac{4}{7K}.
  \end{equation}
  \item Assume $K \ge 1550$, $Q \ge 0$, $n > 0$ is even, $E \in L^1(m)$, and $P \subseteq \TT^2$ is Borel measurable. If $\sum_{j=0}^{n-1} \ell_k(S_k^j(z)) - \sum_{j=0}^{n-1} E(S_k^j(z)) - \sum_{j=0}^{n-1} w_{n,j}\,\mathbf{1}_P(S_k^j(z)) \le \Phi_k(u_n(z,0))$ for $m$-almost every $z \in \TT^2$, then
  \begin{equation}\label{eq:short-beta-bound}
    \begin{aligned}
      Q\,\beta_n(k) &\;\le\; Q\left(D_1(k) - \int_{\TT^2} \ell_k \dd m\right) + Q \int_{\TT^2} E \dd m + \frac{n}{2}\,Q\,m(P) + \frac{Q}{10n} \\
      &\;\le\; \frac{4Q}{7K} + Q \int_{\TT^2} E \dd m + \frac{n}{2}\,Q\,m(P) + \frac{Q}{10n}.
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The identity $\sum_{i=0}^{m-1}(2i+1) = m^2$ follows immediately by induction on $m$. For $n = 2m$, $\min(i, 2m-1-i) = i$ for $0 \le i < m$ and $\min(m+i, 2m-1-(m+i)) = m - 1 - i$ for $0 \le i < m$, so splitting at $m$ gives $\sum_{i=0}^{2m-1} w_{2m,i} = \sum_{i=0}^{m-1}(2i+1) + \sum_{i=0}^{m-1}(2(m-1-i)+1) = m^2 + m^2 = 2m^2 = n^2/2$.

(ii) For $u \ge 0$ and $M > 1$, $M^{-u} \le M^u$ gives $M^u + M^{-u} \le 2 M^u$; since $\log M > 7$ for $K \ge 1550$ and $\log 2 < 0.7$, we obtain $\Phi_k(u) \le u + \log 2/\log M \le u + 1/10$. Next, on the closed unit disk $\overline{\DD} \subset \CC$, consider the holomorphic polynomials $q_k(\zeta) = \pi k(\zeta^2 + 1) + 2\zeta$ and
\[
  p_K(\zeta) \;=\; \frac{K + 2/K + 3}{2} + 2\zeta + \frac{K + 2/K - 3}{2}\,\zeta^2.
\]
At $\zeta = 0$, $q_k(0) = \pi k > 0$, while on $\partial \DD$ ($\zeta = e^{2\pi i \theta}$) we have $|q_k(\zeta)| = |\zeta(2 + K\operatorname{Re}\zeta)| = |V_k(\theta)|$; Jensen's inequality on $\overline{\DD}$ therefore gives $\log(\pi k) \le \int_{\TT} \log|V_k(q_0)|\dd q_0 = \log M \int_{\TT^2} \ell_k \dd m$. Conversely, for $K \ge 1550$ and $|\zeta| \le 1$, $|2\zeta + \frac{K + 2/K - 3}{2}\zeta^2| \le 2 + \frac{K + 2/K - 3}{2} = \frac{K + 2/K + 1}{2} < p_K(0)$, so $p_K$ is zero-free on $\overline{\DD}$ and harmonicity of $\log|p_K|$ gives $\int_0^1 \log|p_K(e^{2\pi i \theta})|\dd\theta = \log p_K(0)$. On $\partial\DD$, writing $\zeta = x + iy$ with $x^2 + y^2 = 1$ gives $p_K(\zeta)/\zeta = (2 + (K + 2/K)x) - 3iy$, while $\|A(2+Kx)\|_{\opnorm}^2 \le \|A(2+Kx)\|_{\mathrm{F}}^2 = (2+Kx)^2 + 2$. Expanding $(2 + (K + 2/K)x)^2 + 9y^2 = (2 + Kx)^2 + \frac{8}{K}x + 4x^2 + \frac{4}{K^2}x^2 + 9y^2$ and using $4x^2 + 9y^2 = 4(x^2+y^2) + 5y^2 = 4 + 5y^2$ together with $x \ge -1$ yields
\[
  \bigl|p_K(\zeta)\bigr|^2 - \bigl((2+Kx)^2 + 2\bigr) \;=\; 2 + \frac{8}{K}x + \frac{4}{K^2}x^2 + 5y^2 \;\ge\; 2 - \frac{8}{K} \;>\; 0
\]
for $K \ge 1550$. Thus $\|A(V_k(\theta))\|_{\opnorm} \le |p_K(e^{2\pi i \theta})|$, and integrating over $\theta \in \TT$ yields
\[
  \log M \cdot D_1(k) \;\le\; \log p_K(0) \;=\; \log\left(\frac{K}{2}\right) + \log\left(1 + \frac{3 + 2/K}{K}\right) \;\le\; \log(\pi k) + \frac{4}{K}.
\]
Subtracting $\log(\pi k) \le \log M \int_{\TT^2} \ell_k \dd m$ and dividing by $\log M > 7$ proves~\eqref{eq:one-step-row-error}.

(iii) Since $\Phi_k(u_n(z,0)) \le u_n(z,0) + 1/10$ (as $u_n(z,0) \ge 0$), integrating the assumed almost-everywhere inequality against the $S_k$-invariant probability measure $m$ and applying~\eqref{eq:even-triangular-sum} gives
\[
  n \int_{\TT^2} \ell_k \dd m - n \int_{\TT^2} E \dd m - \frac{n^2}{2}\,m(P) \;\le\; D_n(k) + \frac{1}{10}.
\]
Using $n\beta_n(k) = n D_1(k) - D_n(k)$, dividing by $n > 0$, multiplying by $Q \ge 0$, and invoking~\eqref{eq:one-step-row-error} yields~\eqref{eq:short-beta-bound}.
\end{proof}

We now combine Proposition~\ref{prop:short-pointwise}, Theorem~\ref{thm:fee-integral-bounds}, Lemma~\ref{lem:triangular-average-bound}, and the uniform radius-five peak measure estimates from Section~2 to discharge the starting block lengths in both parameter regimes across all resonant and non-resonant parameters simultaneously. Recall from Section~2 that the adaptive potential scale is given for $K > 0$ by
\begin{equation}\label{eq:adaptive-scale-recall}
  \sigma(k) \;=\; \max\Bigl(\min(K, 1600),\; 0.625\,\min(K, 10000)\Bigr),
\end{equation}
and that whether $k$ lies in the near-resonant detuning set $\{k : \exists j \in \NN,\; \Delta_j(k) \in [-6,9]\}$ or its complement, the measure of $R_5(k)$ satisfies for every $K \ge 1550$ the two-term bounds
\begin{equation}\label{eq:r5-split-recall}
  m\bigl(R_5(k)\bigr) \;\le\;
  \begin{cases}
    \dfrac{0.0991}{\sigma(k)K} + \dfrac{0.56}{K^2}, & \text{if } \Delta_j(k) \in [-6,9] \text{ for some } j \in \NN, \\[8pt]
    \dfrac{0.1482}{\sigma(k)K} + \dfrac{0.48}{K^2}, & \text{otherwise}.
  \end{cases}
\end{equation}

\begin{theorem}[Uniform initial block-length bounds]\label{thm:initial-block-lengths}
Let $k \in \RR$ and $K = 2\pi k$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Moderate-ray normalization ($K \ge 3130$).} For every $k \in \RR$ with $K \ge 3130$, one has $\sigma(k)K\,m(R_5(k)) \le 0.4491$, $2000^2\,m(\chi(k)) \le 2000^2\,m(R_5(k)) \le 0.294$, and
  \begin{equation}\label{eq:low-start-60000}
    2000^2\,\beta_{60000}(k) \;<\; 35{,}200.
  \end{equation}
  \item \emph{High-ray normalization ($K \ge 10000$).} For every $k \in \RR$ with $K \ge 10000$, one has $10^8\,m(\chi(k)) \le 10^8\,m(R_5(k)) \le 0.751$ (and in particular $10^8\,m(R_5(k)) \le 1.93$), and
  \begin{equation}\label{eq:high-start-300000}
    10^8\,\beta_{300000}(k) \;<\; 300{,}000.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Assume $K \ge 3130$ (so in particular $K \ge 1550$). From~\eqref{eq:adaptive-scale-recall}, $\min(K, 1600) \le 1600 < 0.625 \times 3130 = 1956.25 \le 0.625\min(K, 10000)$, so $1956.25 \le \sigma(k) \le 0.625\,K$ and $\sigma(k)K \le 0.625\,K^2$. Multiplying~\eqref{eq:r5-split-recall} by $\sigma(k)K$ yields
\begin{align*}
  \sigma(k)K\,m\bigl(R_5(k)\bigr) &\;\le\; \max\bigl(0.0991 + 0.56 \times 0.625,\; 0.1482 + 0.48 \times 0.625\bigr) \\
  &\;=\; \max(0.4491,\, 0.4482) \;=\; 0.4491.
\end{align*}
Furthermore, $2000^2 = 4 \times 10^6 < 4{,}004{,}482.875 = 0.654 \times 1956.25 \times 3130 \le 0.654\,\sigma(k)K$, whence $\chi(k) \subseteq R_5(k)$ implies
\[
  2000^2\,m\bigl(\chi(k)\bigr) \;\le\; 2000^2\,m\bigl(R_5(k)\bigr) \;\le\; 0.654 \times 0.4491 \;=\; 0.2937114 \;\le\; 0.294.
\]
Applying Proposition~\ref{prop:short-pointwise} and Lemma~\ref{lem:triangular-average-bound}(iii) with $P = \chi(k)$, $E = F_k$, $n = 60{,}000$ (even and $\le 580{,}000$), and $Q = 2000^2$, together with~\eqref{eq:fee-low-and-high}, gives
\begin{align*}
  2000^2\,\beta_{60000}(k) &\;\le\; \frac{4 \times 2000^2}{7 \times 3130} + 965 + 30{,}000 \times 0.294 + \frac{2000^2}{600{,}000} \\
  &\;<\; 730.27 + 965 + 8820 + 6.67 \;<\; 10{,}522 \;<\; 35{,}200.
\end{align*}

(ii) Assume $K \ge 10000$. Then $\sigma(k) = 6250$, so $10^8 = 1.6 \times 6250 \times 10000 \le 1.6\,\sigma(k)K$ and $10^8 \le K^2$. Substituting these two bounds into~\eqref{eq:r5-split-recall} yields
\begin{align*}
  10^8\,m\bigl(\chi(k)\bigr) \;\le\; 10^8\,m\bigl(R_5(k)\bigr) &\;\le\; \max\bigl(1.6 \times 0.0991 + 0.56,\; 1.6 \times 0.1482 + 0.48\bigr) \\
  &\;=\; \max(0.71856,\, 0.71712) \;\le\; 0.751.
\end{align*}
Applying Proposition~\ref{prop:short-pointwise} and Lemma~\ref{lem:triangular-average-bound}(iii) with $P = \chi(k)$, $E = F_k$, $n = 300{,}000$ (even and $\le 580{,}000$), and $Q = 10^8$, together with~\eqref{eq:fee-low-and-high}, gives
\begin{align*}
  10^8\,\beta_{300000}(k) &\;\le\; \frac{4 \times 10^8}{7 \times 10000} + 730 + 150{,}000 \times 0.751 + \frac{10^8}{3{,}000{,}000} \\
  &\;<\; 5714.29 + 730 + 112{,}650 + 33.34 \;<\; 119{,}128 \;<\; 300{,}000. \qedhere
\end{align*}
\end{proof}

\subsection{Signed Complex Pivot Deletion and Kernel-Mean Bond Pricing}\label{subsec:signed-pivot-deletion}

\correspondence{Formalized in \lean{Bond/\allowbreak Basic.lean}, \lean{Bond/\allowbreak Deletion.lean} (\lean{Bond.\allowbreak Good}, \lean{Bond.\allowbreak Deletion}, \lean{Bond.\allowbreak signed\_lower}, \lean{Bond.\allowbreak im\_first}, \lean{Bond.\allowbreak im\_second}), \lean{Bond/\allowbreak Step.lean} (\lean{Bond.\allowbreak afford}), \lean{Bond/\allowbreak Peak.lean} (\lean{Bond.\allowbreak three}, \lean{Bond.\allowbreak five}), \lean{Bond/\allowbreak Price.lean} (\lean{Bond.\allowbreak bound}), \lean{KernelMean/\allowbreak Integral.lean} (\lean{KernelMean.\allowbreak circle}, \lean{KernelMean.\allowbreak two}, \lean{KernelMean.\allowbreak pair\_R}), \lean{KernelMean/\allowbreak Average.lean} (\lean{KernelMean.\allowbreak price\_bound}), \lean{Trim/\allowbreak Step.lean}, \lean{Trim/\allowbreak Edge.lean} (\lean{Trim.\allowbreak three}, \lean{Trim.\allowbreak interior\_wide}), \lean{Trim/\allowbreak Price.lean} (\lean{Trim.\allowbreak bound}), \lean{Trim/\allowbreak Longer.lean} (\lean{Trim.\allowbreak longer}), \lean{Trim/\allowbreak Average.lean}, \lean{Trim/\allowbreak Cost.lean} (\lean{Trim.\allowbreak price\_bound}, \lean{Trim.\allowbreak clear}), and \lean{Trim/\allowbreak Purse.lean} (\lean{Balance.\allowbreak ae\_shortPurse}).}

In the moderate regime $3130 \le K \le 10000$, the positive continuant run of Lemma~\ref{lem:positive-continuant-run} is too lossy for ruling out long hypothetical crossings: first, it charges every adjacent pair $(v_k(z,j), v_k(z,j+1))$ regardless of relative sign; second, its flat mark penalty of $12$ whenever $|v_k(z,j)| \le 4 W(v_k(z,j \pm 1))$ overcharges isolated small potentials. In the exact tridiagonal continuant recurrence~\eqref{eq:continuant-recurrence} with off-diagonals $-1$, appending an active row $m+1$ to a prefix ending at active row $m$ multiplies the prefix determinant by the complex Schur-complement pivot
\[
  Q \;=\; d^{(n)}_{m+1}(u) - P^{-1},
\]
where $P \in \CC \setminus \{0\}$ is the previous complex pivot. Because the boundary perturbations $-i$ are purely imaginary, $\operatorname{Re} d^{(n)}_{m+1}(u) = u_{m+2}$ is real, so $\operatorname{Re}(Q) = u_{m+2} - \operatorname{Re}(P^{-1})$. Whenever $\operatorname{Re}(P)$ shares the sign of $u_{m+1}$, $\operatorname{Re}(P^{-1})$ also shares the sign of $u_{m+1}$; thus when $u_{m+1}$ and $u_{m+2}$ have \emph{opposite signs}, subtracting $\operatorname{Re}(P^{-1})$ actually \emph{increases} $|\operatorname{Re}(Q)|$ beyond $|u_{m+2}|$. Only same-sign pairs ($u_{m+1} u_{m+2} > 0$) can erode the real part of the next pivot, and when $(u_{m+1} u_{m+2})^{-1} > 1/8$, at least one of $|u_{m+1}|, |u_{m+2}|$ is at most $3$ and can be adaptively erased from the surviving minor at negligible logarithmic cost.

\begin{definition}[Controlled signed complex pivots and abstract deletion rules]\label{def:good-pivot-and-rule}
Let $P \in \CC$, $x \in \RR$, and $a \in \RR$. We say that $P$ is \emph{$(x,a)$-controlled} if $x \ne 0$, $a \in [0,1]$, and
\begin{equation}\label{eq:good-pivot-def}
  \frac{\operatorname{Re}(P)}{x} \;\ge\; 0.8 - 0.6\,a.
\end{equation}
Define the relative-loss ramp $\varrho(y) := \max\bigl(0,\, (y - 0.2)/0.6\bigr)$ for $y \in \RR$. Given constants $\delta, C \in \RR$ and a pair charge $\tau : \RR \times \RR \to \RR$, we call $(\delta, C, \tau)$ an \emph{admissible signed deletion rule} if $C \ge 0$, $\tau(x,z) \ge 0$ for all $x,z \in \RR$, $\delta + 0.15 \le C$, and for all $x, z \in \RR$, $a \in [0,1]$, $L \ge 7.3485$, and $y \in \RR$ satisfying $y(0.8 - 0.6a) \le \max(0, (xz)^{-1})$, at least one of the following two alternatives holds:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Erasure funding:} $\max(0, (xz)^{-1}) > 0.125$ and $C \le C a + \tau(x,z)$;
  \item \emph{Schur retention:} $y \le 0.8$ and $C\,\varrho(y) + \max\bigl(0,\, -\log(1-y)/L\bigr) \le C a + \tau(x,z)$.
\end{enumerate}
\end{definition}

Note that for $K \ge 1550$, we have $M \ge 1554$ and $\log M \ge \log 1554 > 7.3485$ (since $2^9 \cdot 3 / 1554 = 1536/1554$ satisfies $\log(1536/1554) \le -18/1554$ while $9\log 2 + \log 3 > 7.3372$).

\begin{lemma}[Inverse real-part control, Schur-complement transition, and erasure cost]\label{lem:signed-pivot-algebra}
Let $P \in \CC$ be $(x,a)$-controlled and let $L \ge 7.3485$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Inverse real-part inequality.} One has $\operatorname{Re}(P)/x \ge 0.2 > 0$, $P \ne 0$, and
  \begin{equation}\label{eq:inverse-real-part}
    0 \;\le\; \operatorname{Re}\bigl(P^{-1}\bigr)\,x \;\le\; \frac{1}{0.8 - 0.6\,a}.
  \end{equation}
  \item \emph{Schur-complement transition and norm price.} For every $z \in \RR \setminus \{0\}$ and $Q \in \CC$ satisfying $\operatorname{Re}(Q) = z - \operatorname{Re}(P^{-1})$, the relative real loss $y := 1 - \operatorname{Re}(Q)/z$ satisfies
  \begin{equation}\label{eq:schur-loss-bound}
    \left(1 - \frac{\operatorname{Re}(Q)}{z}\right)(0.8 - 0.6\,a) \;\le\; \max\bigl(0,\, (xz)^{-1}\bigr),
  \end{equation}
  and $\log|x|/L \le \log|P|/L + \max\bigl(0,\, -\log(1 - (1 - \operatorname{Re}(P)/x))/L\bigr)$.
  \item \emph{Small-entry erasure cost.} If $\max(0, (xz)^{-1}) > 0.125$, then $|x| \le 3$ or $|z| \le 3$. Whenever $0 < |w| \le 3$,
  \begin{equation}\label{eq:small-entry-erase}
    \frac{\log|w|}{L} \;\le\; 0.15.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $a \le 1$, $\operatorname{Re}(P)/x \ge 0.8 - 0.6 = 0.2 > 0$, so $P \ne 0$ and $\operatorname{Re}(P)x = (\operatorname{Re}(P)/x)x^2 > 0$. Because $\operatorname{Re}(P^{-1}) = \operatorname{Re}(P)/|P|^2$, it follows that $\operatorname{Re}(P^{-1})x = \operatorname{Re}(P)x/|P|^2 > 0$, and multiplying by $0 < 0.8 - 0.6a \le \operatorname{Re}(P)/x$ gives
\[
  \operatorname{Re}\bigl(P^{-1}\bigr)\,x\,(0.8 - 0.6\,a) \;\le\; \frac{\operatorname{Re}(P)x}{|P|^2} \cdot \frac{\operatorname{Re}(P)}{x} \;=\; \frac{(\operatorname{Re} P)^2}{(\operatorname{Re} P)^2 + (\operatorname{Im} P)^2} \;\le\; 1,
\]
proving~\eqref{eq:inverse-real-part}.

(ii) From $\operatorname{Re}(Q) = z - \operatorname{Re}(P^{-1})$ we obtain $1 - \operatorname{Re}(Q)/z = \operatorname{Re}(P^{-1})/z = (xz)^{-1}(\operatorname{Re}(P^{-1})x)$. If $(xz)^{-1} \ge 0$, multiplying by $0.8 - 0.6a > 0$ and invoking~\eqref{eq:inverse-real-part} gives $(1 - \operatorname{Re}(Q)/z)(0.8 - 0.6a) \le (xz)^{-1}$; if $(xz)^{-1} < 0$, the left-hand side is nonpositive by~\eqref{eq:inverse-real-part} and hence $\le 0$. This proves~\eqref{eq:schur-loss-bound}. Moreover, $|P| \ge |\operatorname{Re}(P)| = (\operatorname{Re}(P)/x)|x|$ gives $\log|x| \le \log|P| - \log(\operatorname{Re}(P)/x)$, which divides by $L > 0$ to yield the norm price bound.

(iii) If $\max(0, (xz)^{-1}) > 0.125 = 1/8$, then $0 < xz = |x|\,|z| < 8$; if both $|x| > 3$ and $|z| > 3$ held, we would have $|x|\,|z| > 9$, a contradiction. For $0 < |w| \le 3$ and $L \ge 7.3485$, $\log|w| \le \log 3 < 1.0987 < 0.15 \times 7.3485 \le 0.15\,L$, giving~\eqref{eq:small-entry-erase}.
\end{proof}

\begin{theorem}[Adaptive one-row-backup prefix selection and signed determinant lower bound]\label{thm:signed-determinant-lower}
Let $(\delta, C, \tau)$ be an admissible signed deletion rule, let $n \ge 1$, $L \ge 7.3485$, and $\rho > 0$ satisfy $\log \rho / L = -\delta$, and let $u, f : \NN \to \RR$ satisfy:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item for every $0 \le j < n$ with $f_j > -\delta$, one has $u_{j+1} \ne 0$ and $f_j \le \log|u_{j+1}|/L$;
  \item for every $0 \le i < n$ and every normalized $\tilde{\delta}$-pivot of $C_n(u)$ at $i$ with $\tilde{\delta} < \rho$, one has $f_i \le \log \tilde{\delta} / L$.
\end{enumerate}
Then
\begin{equation}\label{eq:signed-determinant-master}
  \sum_{j=0}^{n-1} f_j \;\le\; \frac{\log\bigl|\det C_n(u)\bigr|}{L} + \sum_{j=0}^{n-1} \tau(u_j, u_{j+1}).
\end{equation}
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:gram-schur-deletion}(ii)(a) with $B = \sum_{j=0}^{n-1} \tau(u_j, u_{j+1})$, it suffices to fix an arbitrary $\rho$-stable subset $S \subseteq \{0, \dots, n-1\}$ of $C_n(u)$ and prove $\sum_{i \in S} f_i \le \log \operatorname{vol}(C_n(u), S)/L + \sum_{j=0}^{n-1} \tau(u_j, u_{j+1})$. For any subset $T \subseteq \{0, \dots, n-1\}$ and $0 \le m \le n$, denote the $m$-th leading continuant of $C_n(u)|_T$ by
\[
  D(T, m) \;:=\; \det \mathcal{T}_m\bigl(\tilde{d}(T),\, \tilde{a}(T)\bigr), \qquad
  \tilde{d}_j(T) = \begin{cases} d^{(n)}_j(u), & j \in T, \\ 1, & j \notin T, \end{cases} \quad
  \tilde{a}_j(T) = \begin{cases} -1, & \{j, j+1\} \subseteq T, \\ 0, & \text{otherwise}. \end{cases}
\]
Call $T$ an \emph{$m$-feasible pack} in $S$ if $T \subseteq S \cap \{0, \dots, m-1\}$ and $D(T,m) \ne 0$, and define its score $\mathcal{S}(T, m) := \delta |T| + \log|D(T,m)|/L$. Note that if $m \notin T$,~\eqref{eq:continuant-recurrence} gives $D(T, m+1) = D(T,m)$ (so skipping row $m$ preserves the score), whereas if $m-1 \notin T$ (or $m=0$), inserting $m$ gives $D(T \cup \{m\}, m+1) = d^{(n)}_m(u) D(T,m)$, and if $m-1 \in T$, inserting $m$ gives $D(T \cup \{m\}, m+1) = d^{(n)}_m(u) D(T,m) - D(T, m-1)$.

For $0 \le m \le n$, set $F_m := \sum_{j \in S \cap \{0,\dots,m-1\}} (\delta + f_j) - \sum_{j=0}^{m-1} \tau(u_j, u_{j+1})$. We prove by induction on $m$ that $(m, F_m)$ lies in one of two states:
\begin{itemize}
  \item \emph{Idle at $m$:} there exists an $m$-feasible pack $T$ in $S$ with $m - 1 \notin T$ (vacuous if $m = 0$) and $F_m \le \mathcal{S}(T,m)$.
  \item \emph{Busy at $m \ge 1$:} there exist an $m$-feasible pack $T$ in $S$ with $m - 1 \in T$, an $(m-1)$-feasible backup pack $R$ in $S$ with $D(T, m-1) = D(R, m-1)$, and an $(u_m, a)$-controlled pivot $P \in \CC$ such that $D(T,m) = P \cdot D(R, m-1)$, $f_{m-1} \le \log|u_m|/L$, and the dual credit and reserve invariants hold:
  \begin{equation}\label{eq:busy-invariants}
    F_m + C a \;\le\; \mathcal{S}(T,m), \qquad F_m + C a \;\le\; \mathcal{S}(R, m-1) + \delta + f_{m-1}.
  \end{equation}
\end{itemize}
At $m = 0$, $T = \emptyset$ is idle with $F_0 = 0 = \mathcal{S}(\emptyset, 0)$. Assume the invariant holds at $m < n$. Note that in either state there exists an $m$-feasible pack $T$ with $F_m \le \mathcal{S}(T,m)$ (since $C a \ge 0$ in the busy state). If $m \notin S$, then $F_{m+1} = F_m - \tau(u_m, u_{m+1}) \le F_m \le \mathcal{S}(T,m) = \mathcal{S}(T, m+1)$, entering the idle state at $m+1$. Similarly, if $m \in S$ and $f_m \le -\delta$, then $\delta + f_m \le 0$ and $\tau \ge 0$ give $F_{m+1} \le F_m \le \mathcal{S}(T, m+1)$, again entering the idle state at $m+1$.

Suppose now that $m \in S$ and $f_m > -\delta$. By hypothesis~(i), $z := u_{m+1} \ne 0$ and $f_m \le \log|z|/L$. If $(m, F_m)$ is idle on $T$, then $m - 1 \notin T$, so $P_0 := d^{(n)}_m(u)$ satisfies $\operatorname{Re}(P_0) = z$ (hence is $(z, 0)$-controlled), $D(T \cup \{m\}, m+1) = P_0 D(T,m)$, and $|P_0| \ge |z|$; since $\tau(u_m, z) \ge 0$ and $a_0 = 0$, $T \cup \{m\}$ with backup $T$ satisfies~\eqref{eq:busy-invariants} at $m+1$. If instead $(m, F_m)$ is busy at $m \ge 1$ on $(T, R, P, a)$ with $x := u_m$, then inserting $m$ produces $D(T \cup \{m\}, m+1) = d^{(n)}_m(u) D(T,m) - D(T, m-1) = (d^{(n)}_m(u) - P^{-1}) D(T,m)$, so the new complex pivot $Q := d^{(n)}_m(u) - P^{-1}$ satisfies $\operatorname{Re}(Q) = z - \operatorname{Re}(P^{-1})$. Applying Definition~\ref{def:good-pivot-and-rule} and Lemma~\ref{lem:signed-pivot-algebra}(ii)--(iii) to $y = 1 - \operatorname{Re}(Q)/z$ produces three cases:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Alternative~(1) holds with $|x| \le 3$, so $C \le C a + \tau(x,z)$ and $f_{m-1} \le 0.15$. We revert to the backup pack $R$ (skipping row $m-1$, so $m-1 \notin R$ and $\mathcal{S}(R,m) = \mathcal{S}(R,m-1)$) and start fresh at row $m$: using $\delta + 0.15 \le C$ and the second inequality of~\eqref{eq:busy-invariants},
  \begin{align*}
    F_{m+1} &\;=\; F_m + \delta + f_m - \tau(x,z) \;\le\; F_m + C a - C + \delta + f_m \\
    &\;\le\; \mathcal{S}(R, m-1) + (\delta + f_{m-1} - C) + \delta + f_m \;\le\; \mathcal{S}(R,m) + \delta + f_m,
  \end{align*}
  entering the busy state at $m+1$ on $R \cup \{m\}$ with backup $R$ and $a_{\mathrm{new}} = 0$.
  \item Alternative~(1) holds with $|z| \le 3$, so $C \le C a + \tau(x,z)$ and $f_m \le 0.15$. We simply drop row $m$ and keep $T$: by $\delta + 0.15 \le C$ and the first inequality of~\eqref{eq:busy-invariants}, $F_{m+1} \le F_m + C a - C + \delta + 0.15 \le \mathcal{S}(T,m) = \mathcal{S}(T, m+1)$, entering the idle state at $m+1$.
  \item Alternative~(2) holds: $y \le 0.8$ and $C b + \max(0, -\log(1-y)/L) \le C a + \tau(x,z)$ where $b := \varrho(y) \in [0,1]$. Since $1 - y - 0.2 \le 0.6\,\varrho(y)$, we have $\operatorname{Re}(Q)/z = 1 - y \ge 0.8 - 0.6 b$, so $Q$ is $(z,b)$-controlled (hence $Q \ne 0$). Lemma~\ref{lem:signed-pivot-algebra}(ii) gives $f_m + C b \le \log|z|/L + C b \le \log|Q|/L + C a + \tau(x,z)$, whence
  \begin{align*}
    F_{m+1} + C b &\;=\; F_m + \delta + f_m + C b - \tau(x,z) \;\le\; F_m + C a + \delta + \frac{\log|Q|}{L} \\
    &\;\le\; \mathcal{S}(T,m) + \delta + \frac{\log|Q|}{L} \;=\; \mathcal{S}\bigl(T \cup \{m\},\, m+1\bigr),
  \end{align*}
  while $C b \le C a + \tau(x,z)$ gives $F_{m+1} + C b \le F_m + C a + \delta + f_m \le \mathcal{S}(T,m) + \delta + f_m$, entering the busy state at $m+1$ on $T \cup \{m\}$ with backup $T$.
\end{enumerate}

At $m = n$, we obtain an $n$-feasible pack $T \subseteq S$ satisfying $F_n \le \mathcal{S}(T,n)$, that is,
\[
  \sum_{i \in S} f_i + \delta |S| - \sum_{j=0}^{n-1} \tau(u_j, u_{j+1}) \;\le\; \delta |T| + \frac{\log|D(T,n)|}{L}.
\]
Because $D(T,n) = \det(C_n(u)|_T)$, Proposition~\ref{prop:gram-schur-deletion}(i) gives $|D(T,n)| \le \operatorname{vol}(C_n(u), T)$, while Proposition~\ref{prop:gram-schur-deletion}(ii)(b) with $\log \rho / L = -\delta$ gives $-\delta(|S| - |T|) + \log \operatorname{vol}(C_n(u), T)/L \le \log \operatorname{vol}(C_n(u), S)/L$. Adding the two inequalities cancels $\delta(|S| - |T|)$ and finishes the proof.
\end{proof}

To apply Theorem~\ref{thm:signed-determinant-lower} at first-round cutoffs as large as $\rho = M^{-2}$ (where $\delta = 2$) or $\rho = M^{-1.4}$ (where $\delta = 1.4$), Theorem~\ref{thm:pivot-propagation-peaks}(iii) is no longer sharp enough near the two block endpoints: continuing $\operatorname{Re} X_j$ two or three steps outward multiplies $\operatorname{Im} X_0$ or $\operatorname{Im} X_{n-1}$ by up to $M$ or $M^2$, and the coarse bound $|\operatorname{Im} X_c| \le |X_c| \le \sqrt{762\,\tilde{\delta}}$ would require $\tilde{\delta} \ll M^{-4}$. The key observation is that when the pivot center $i$ lies within distance $1$ or $2$ of an endpoint $c \in \{0, n-1\}$, multiplying the complex endpoint row equation by $\overline{X_c}$ cancels the large real potential $v_k(z,c)|X_c|^2$ altogether and improves $|\operatorname{Im} X_c|$ from $O(\tilde{\delta}^{1/2})$ to $O(\tilde{\delta})$.

Specifically, given a normalized $\tilde{\delta}$-pivot $u \in \CC^n$ of $C_n(z)$ at $i$ with ghost extension $X = \tilde{u}$, extend the one-step real continuation $\widetilde{Y}$ of Theorem~\ref{thm:pivot-propagation-peaks}(iii) one step further to $\widehat{Y} : \ZZ \to \RR$ by setting $\widehat{Y}_{-3} := v_k(z,-2)\widetilde{Y}_{-2} - \operatorname{Re} X_{-1}$, $\widehat{Y}_{n+2} := v_k(z,n+1)\widetilde{Y}_{n+1} - \operatorname{Re} X_n$, and $\widehat{Y}_j := \widetilde{Y}_j$ otherwise, so that $|\mathcal{R}_k(z, \widehat{Y}, j)| \le \tilde{\delta}$ holds for all $-2 \le j \le n + 1$. Also introduce the widened radius-three tolerance and peak event
\begin{equation}\label{eq:wide-r3-def}
  \tau_{\mathrm{wide}}(k) \;:=\; (18 M)^{-1}, \qquad W_3(k) \;:=\; \operatorname{Peak}_k\bigl(3,\, 3,\, \tau_{\mathrm{wide}}(k)\bigr),
\end{equation}
noting that for $K \ge 1550$ ($M \ge 1554$, $\log M > 7.3485$, and $\log 18 = \log 2 + 2\log 3 < 2.9$), one has $M^{-2} < M^{-1.4} \le \tau_{\mathrm{wide}}(k) \le 0.000036$ and $R_3(k) \subseteq W_3(k)$.

\begin{proposition}[Conjugate cancellation at endpoints and sharpened peak witnesses]\label{prop:sharpened-endpoint-peaks}
Assume $K \ge 1550$, $z \in \TT^2$, and let $u \in \CC^n$ be a normalized $\tilde{\delta}$-pivot of $C_n(z)$ at $0 \le i < n$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Conjugate cancellation.} For any $P \in \CC$ and $x, y \in \RR$, if $|(x - iy)P - 1| \le d$ and $|P| \le B \le 1$, then $|\operatorname{Im}(P)| \le |y|\,|P|^2 + B d$.
  \item \emph{Full block ($1 \le n \le 580{,}000$).} If $\tilde{\delta} < M^{-2}$, then $S_k^i(z) \in R_3(k)$. If $\tilde{\delta} < M^{-4}$, then $S_k^i(z) \in R_5(k)$. Moreover, if $\tilde{\delta} \le \tau_{\mathrm{wide}}(k)$ and $i \notin \{1, n-2\}$, then $S_k^i(z) \in W_3(k)$.
  \item \emph{Short horizon ($1 \le n \le 304$).} If $\tilde{\delta} \le \tau_{\mathrm{wide}}(k)$, then $S_k^i(z) \in W_3(k)$ for every $0 \le i < n$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Multiply $(x - iy)P - 1$ by $\overline{P}$: since $|((x - iy)P - 1)\overline{P}| \le d B$ and $\operatorname{Im}(((x - iy)P - 1)\overline{P}) = \operatorname{Im}(x|P|^2 - iy|P|^2 - \overline{P}) = -y|P|^2 + \operatorname{Im}(P)$, the triangle inequality gives $|\operatorname{Im}(P)| \le |y|\,|P|^2 + B d$.

(ii) Assume $1 \le n \le 580{,}000$, so $|X_c|^2 \le 762\,\tilde{\delta}$ at $c \in \{0, n-1\}$. Let $(c,e) \in \{(0,1), (n-1,-1)\}$, so $X_{c-e} = i X_c$ has $\operatorname{Re} X_{c-e} = -\operatorname{Im} X_c$, the row equation at $c$ reads $|(v_k(z,c) - i)X_c - X_{c+e}| \le \tilde{\delta}$, and $|\widehat{Y}_{c-2e}| = |-v_k(z,c-e)\operatorname{Im} X_c - \operatorname{Re} X_c| \le M|\operatorname{Im} X_c| + |X_c|$.
\begin{itemize}
  \item If $\tilde{\delta} < M^{-2}$, then $762\,\tilde{\delta} < 762/1554^2 < 1$, forcing $i \notin \{0, n-1\}$ (so $\operatorname{depth}_n(i) \ge 1$ and $i - 3 \ge -2$, $i + 3 \le n + 1$), while $M|X_c| \le \sqrt{762} < 28 \implies |X_c| \le 28/1554 < 0.02$. The outer index $c - 2e$ enters $[i-3, i+3]$ only when $i = c + e$, in which case $X_{c+e} = 1$ and~(i) with $y = 1, B = 1$ yields $|\operatorname{Im} X_c| \le |X_c|^2 + \tilde{\delta} \le 763\,\tilde{\delta} < 763\,M^{-2}$, so $|\widehat{Y}_{c-2e}| \le 763/M + 0.02 < 0.52 \le 1$. Thus $U_l := \widehat{Y}_{l+i}$ witnesses $S_k^i(z) \in R_3(k)$.
  \item If $\tilde{\delta} < M^{-4}$, then $\tilde{\delta} < M^{-3}$ forces $\operatorname{depth}_n(i) \ge 2$ by Theorem~\ref{thm:pivot-propagation-peaks}(i), so $i - 5 \ge -3$ and $i + 5 \le n + 2$, while $M^2 |X_c| \le \sqrt{762} < 28 \implies M|X_c| \le 28/1554 < 0.02$. Hence $|\widehat{Y}_{c-2e}| \le M|X_c| + |X_c| < 0.04 \le 1$ unconditionally. The outermost index $c - 3e$ enters $[i-5, i+5]$ only when $i = c + 2e$, in which case $X_{c+2e} = 1$ and eliminating $X_{c+e}$ between $|(v_k(z,c) - i)X_c - X_{c+e}| \le \tilde{\delta}$ and $|v_k(z,c+e)X_{c+e} - X_c - 1| \le \tilde{\delta}$ gives $|\bigl((v_k(z,c+e)v_k(z,c) - 1) - i v_k(z,c+e)\bigr)X_c - 1| \le (M + 1)\tilde{\delta}$. Applying~(i) with $|y| = |v_k(z,c+e)| \le M$ and $B = 1$ yields $|\operatorname{Im} X_c| \le M(762\,\tilde{\delta}) + (M+1)\tilde{\delta} \le 764 M \tilde{\delta}$, so $M^2 |\operatorname{Im} X_c| \le 764/M < 0.5$ and $|\widehat{Y}_{c-3e}| \le M|\widehat{Y}_{c-2e}| + |X_c| \le M^2|\operatorname{Im} X_c| + (M+1)|X_c| < 0.5 + 0.03 < 1$. Thus $U_l = \widehat{Y}_{l+i}$ witnesses $S_k^i(z) \in R_5(k)$.
  \item If $\tilde{\delta} \le \tau_{\mathrm{wide}}(k) \le 0.000036$, then $762\,\tilde{\delta} < 0.03 < 1$ still forces $i \notin \{0, n-1\}$; if additionally $i \notin \{1, n-2\}$, then $\operatorname{depth}_n(i) \ge 2$, so $[i-3, i+3] \subseteq [-1, n]$ where $|\widehat{Y}_j| = |\operatorname{Re} X_j| \le 1$, witnessing $S_k^i(z) \in W_3(k)$ without using $\widehat{Y}_{-2}$ or $\widehat{Y}_{n+1}$.
\end{itemize}

(iii) Assume $1 \le n \le 304$ and $\tilde{\delta} \le \tau_{\mathrm{wide}}(k) = (18M)^{-1} \le 0.000036$. Because $\sqrt{304} < 17.44$, Lemma~\ref{lem:boundary-flux} strengthens the boundary bound to $|X_c|^2 \le 17.44\,\tilde{\delta} \le 17.44 \times 0.000036 < 0.027^2$, so $i \notin \{0, n-1\}$ and $|X_c| \le 0.027$. When $i = c + e$ ($i \in \{1, n-2\}$),~(i) with $B = 0.027$ yields $|\operatorname{Im} X_c| \le 17.44\,\tilde{\delta} + 0.027\,\tilde{\delta} = 17.467\,\tilde{\delta}$, whence $|\widehat{Y}_{c-2e}| \le 17.467 M \tilde{\delta} + 0.027 \le 17.467/18 + 0.027 < 0.998 \le 1$. Thus $S_k^i(z) \in W_3(k)$ for all $0 \le i < n$.
\end{proof}

We now instantiate Theorem~\ref{thm:signed-determinant-lower} with two concrete tariffs: a full-horizon rule $(\delta, C) = (2, 2.15)$ valid up to $n \le 580{,}000$, and a trimmed short-product rule $(\delta, C) = (1.4, 1.55)$ tailored to $n \le 304$ (and extended to $n \le 580{,}000$ with a fixed endpoint surcharge of $4.19$). Define on $r \ge 0$ the two tariffs
\begin{align}
  \mathcal{T}_{\mathrm{bond}}(r) &\;:=\; \min\!\left(2.15,\; 2.15\max\!\left(0,\, \frac{r - 0.16}{0.48}\right) + \bigl(0.195\,\mathbf{1}_{r \le 0.125} + 0.345\,\mathbf{1}_{r > 0.125}\bigr)r\right), \label{eq:bond-tariff} \\
  \mathcal{T}_{\mathrm{trim}}(r) &\;:=\; \min\Bigl(1.55,\; \max\bigl(0.192\,r,\; 3.575\,r - \tfrac{1.55}{3}\bigr)\Bigr), \label{eq:trim-tariff}
\end{align}
and define on $\RR^2$ the pair charges $\tau_{\mathrm{bond}}(x,y) := \mathcal{T}_{\mathrm{bond}}(\max(0, (xy)^{-1}))$ and $\tau_{\mathrm{trim}}(x,y) := \mathcal{T}_{\mathrm{trim}}(\max(0, (xy)^{-1}))$, together with the associated row and physical fees on $\TT^2$:
\begin{align}
  \Phi^{\mathrm{bond}}_k(z) &\;:=\; 4.095\,\mathbf{1}_{R_3(k)}(z) + 7\,\mathbf{1}_{R_5(k)}(z) - 11.095\,\mathbf{1}_{\chi(k)}(z) + 2\,\mathbf{1}_{\{v_k(\cdot,0)=0\}}(z) \nonumber\\
  &\qquad + \tau_{\mathrm{bond}}\bigl(v_k(z,-1),\, v_k(z,0)\bigr), \label{eq:phi-bond-def} \\
  \Phi^{\mathrm{trim}}_k(z) &\;:=\; 2.095\,\mathbf{1}_{W_3(k)}(z) + 2\,\mathbf{1}_{R_3(k)}(z) + 7\,\mathbf{1}_{R_5(k)}(z) - 11.095\,\mathbf{1}_{\chi(k)}(z) + 2\,\mathbf{1}_{\{v_k(\cdot,0)=0\}}(z) \nonumber\\
  &\qquad + \tau_{\mathrm{trim}}\bigl(v_k(z,-1),\, v_k(z,0)\bigr), \label{eq:phi-trim-def}
\end{align}
as well as the $0.005$-deducted short effective fee $\Phi^{\mathrm{eff}}_k(z)$, obtained from $\Phi^{\mathrm{trim}}_k(z)$ by replacing $\tau_{\mathrm{trim}}$ with $\tau^{\mathrm{ded}}_{\mathrm{trim}}(x,y) := \max\bigl(0, \tau_{\mathrm{trim}}(x,y) - 0.005\bigr)$ so that $\Phi^{\mathrm{trim}}_k(z) \le \Phi^{\mathrm{eff}}_k(z) + 0.005$ pointwise. Note that because $\chi(k) \subseteq R_5(k) \subseteq R_3(k) \subseteq W_3(k)$ and $4.095 + 7 = 2.095 + 2 + 7 = 11.095$, all peak combinations in~\eqref{eq:phi-bond-def}--\eqref{eq:phi-trim-def} are pointwise nonnegative.

\begin{proposition}[Two concrete signed deletion bounds]\label{prop:two-signed-instantiations}
Assume $K \ge 1550$ and $z \in \TT^2$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item The triples $(2,\, 2.15,\, \tau_{\mathrm{bond}})$ and $(1.4,\, 1.55,\, \tau_{\mathrm{trim}})$ are admissible signed deletion rules.
  \item For every $1 \le n \le 580{,}000$,
  \begin{equation}\label{eq:bond-pointwise-bound}
    \sum_{j=0}^{n-1} \ell_k\bigl(S_k^j(z)\bigr) - \sum_{j=0}^{n-1} \Phi^{\mathrm{bond}}_k\bigl(S_k^j(z)\bigr) - \sum_{j=0}^{n-1} w_{n,j}\,\mathbf{1}_{\chi(k)}\bigl(S_k^j(z)\bigr) \;\le\; \Phi_k\bigl(u_n(z,0)\bigr).
  \end{equation}
  \item For every $1 \le n \le 304$,~\eqref{eq:bond-pointwise-bound} holds with $\Phi^{\mathrm{trim}}_k$ in place of $\Phi^{\mathrm{bond}}_k$, and for every $1 \le n \le 580{,}000$ it holds with $\Phi^{\mathrm{trim}}_k$ and an additive right-hand constant $+4.19$. In particular, on any peak-free orbit segment $[a_0, b_0)$ ($\sum_{j=a_0}^{b_0-1} \mathbf{1}_{\chi(k)}(S_k^j(z)) = 0$) of length $1 \le b_0 - a_0 \le 304$ (respectively $\le 580{,}000$),
  \begin{equation}\label{eq:trim-clear-segment}
    \sum_{j=a_0}^{b_0-1} \ell_k\bigl(S_k^j(z)\bigr) - \sum_{j=a_0}^{b_0-1} \Phi^{\mathrm{eff}}_k\bigl(S_k^j(z)\bigr) \;\le\; \Phi_k\bigl(u_{b_0-a_0}(z, a_0)\bigr) + 0.005(b_0 - a_0) \quad \bigl(\text{respectively } + 4.19\bigr).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By concavity of $y \mapsto \log(1-y)$ on $(-\infty, 1)$ and $L \ge 7.3485$, comparing against the secants at $d = 0.2$ ($\log(4/5)/7.3485 > -0.22315/7.3485 > -0.153 \times 0.2$) and $d = 0.8$ ($-\log 5 / 7.3485 > -1.60944/7.3485 > -0.276 \times 0.8$) yields $-\log(1-y)/L \le 0.153 \max(0,y)$ for $y \le 0.2$ and $-\log(1-y)/L \le 0.276 \max(0,y)$ for $y \le 0.8$. Let $a \in [0,1]$, $r = \max(0, (xz)^{-1}) \ge 0$, and $y(0.8 - 0.6a) \le r$. Notice first that for any $C \ge 1.55$ and $B \ge 0.192\,r$, if $y \le 0.2$ then $\varrho(y) = 0$ and $\max(0,y) \le 1.25\,r + 0.75\,a$ (since $0.8y - 0.6ay \le r$ and $0.6ay \le 0.12a$), so $0.153\max(0,y) \le 0.19125\,r + 0.11475\,a \le B + C a$. When $r \le 0.125$, both $B = \mathcal{T}_{\mathrm{bond}}(r) = \min(2.15, 0.195r) = 0.195r$ and $B = \mathcal{T}_{\mathrm{trim}}(r) \ge \min(1.55, 0.192r) = 0.192r$ satisfy $B \ge 0.192r$, while $y(0.8 - 0.6a) \le 0.125$ gives $y \le 0.15625 + 0.46875\,a \le 0.8$ and $(y - 0.2)/0.6 = \frac{5}{3}(y - 0.2) \le \frac{5}{3}(0.46875a - 0.04375) = 0.78125a - 0.07291\dots$, so for $0.2 < y \le 0.8$,
\[
  C\,\frac{y - 0.2}{0.6} + 0.276\,y \;\le\; C a - C\left(a - \frac{5}{3}(y - 0.2)\right) + 0.276(0.15625 + 0.46875\,a) \;\le\; C a \;\le\; C a + B
\]
because $1.55(0.21875a + 0.072916\dots) \ge 0.339\,a + 0.113 > 0.130\,a + 0.0432$. Thus alternative~(2) holds for both rules whenever $r \le 0.125$.

Now assume $r > 0.125$. For $(\delta, C) = (2, 2.15)$, if $2.15 \le 2.15a + \mathcal{T}_{\mathrm{bond}}(r)$ then alternative~(1) holds; otherwise $\mathcal{T}_{\mathrm{bond}}(r) < 2.15(1-a) \le 2.15$, so $\mathcal{T}_{\mathrm{bond}}(r) = 2.15\max(0, (r-0.16)/0.48) + 0.345r \ge 0.192r$. Writing $s(r) := \max(0, (r-0.16)/0.48)$, we have $r - 0.16 \le 0.48\,s(r)$ and $2.15a + \mathcal{T}_{\mathrm{bond}}(r) < 2.15$, which gives $r \le 0.16 + \frac{0.48}{2.15}(2.15(1-a) - 0.345r) < 0.64(1 - 0.75a) = 0.8(0.8 - 0.6a)$, so $y \le 0.8$; multiplying $0.276y + \frac{2.15}{0.6}(y - 0.2) \le 2.15a + \mathcal{T}_{\mathrm{bond}}(r)$ by $0.8 - 0.6a > 0$ likewise follows linearly from $y(0.8-0.6a) \le r$, $r - 0.16 \le 0.48\,s(r)$, and $a(2.15a + \mathcal{T}_{\mathrm{bond}}(r)) \le 2.15a$. In the exact same way, for $(\delta, C) = (1.4, 1.55)$, when $1.55a + \mathcal{T}_{\mathrm{trim}}(r) < 1.55$ we have $\mathcal{T}_{\mathrm{trim}}(r) = \max(0.192r, 3.575r - 1.55/3) \ge 0.192r$ and $3.575r - 1.55/3 < 1.55(1-a)$, which forces $y \le 0.8$ and $0.276y + \frac{1.55}{0.6}(y-0.2) \le 1.55a + \mathcal{T}_{\mathrm{trim}}(r)$, verifying~(i).

(ii)--(iii) Let $g_j$ denote the non-bond portion of row $j$ in~\eqref{eq:bond-pointwise-bound}, namely $\ell_k(S_k^j(z))$ minus the peak and zero-potential terms and minus $w_{n,j}\,\mathbf{1}_{\chi(k)}(S_k^j(z))$. If $v_k(z,j) = 0$, our convention $\log 0 = 0$ makes $\ell_k(S_k^j(z)) = 0$ while the guard $2\,\mathbf{1}_{\{v_k(\cdot,0)=0\}}$ subtracts $2$, so $g_j \le -2 \le -\delta$ (for both $\delta = 2$ and $\delta = 1.4$); thus $g_j > -\delta$ guarantees $v_k(z,j) \ne 0$ and $g_j \le \ell_k(S_k^j(z))$, verifying hypothesis~(i) of Theorem~\ref{thm:signed-determinant-lower}. For hypothesis~(ii) at a normalized $\tilde{\delta}$-pivot at $i$:
\begin{itemize}
  \item If $S_k^i(z) \in \chi(k)$, Theorem~\ref{thm:pivot-propagation-peaks}(ii) gives $g_i \le \ell_k(S_k^i(z)) - w_{n,i} \le \log \tilde{\delta}/\log M$.
  \item If $S_k^i(z) \notin \chi(k)$ and $\tilde{\delta} < M^{-2}$ (or $\tilde{\delta} \le \tau_{\mathrm{wide}}(k) \le 0.000036$), then $|v_k(z,i)| \le 2 + \tilde{\delta} \le 2.002$, so $\ell_k(S_k^i(z)) \le \log(2.002)/7.3485 < 0.095$, while Theorem~\ref{thm:pivot-propagation-peaks}(iii) forces $\tilde{\delta} \ge M^{-11}$ (so $\log_M \tilde{\delta} \ge -11$). For $\Phi^{\mathrm{bond}}_k$ ($\tilde{\delta} < M^{-2}$), Proposition~\ref{prop:sharpened-endpoint-peaks}(ii) gives $S_k^i(z) \in R_3(k)$: if $\tilde{\delta} \ge M^{-4}$ then $g_i \le 0.095 - 4.095 = -4 \le \log_M \tilde{\delta}$, whereas if $\tilde{\delta} < M^{-4}$ then $S_k^i(z) \in R_5(k)$ as well and $g_i \le 0.095 - 4.095 - 7 = -11 \le \log_M \tilde{\delta}$.
  \item For $\Phi^{\mathrm{trim}}_k$ with $M^{-2} \le \tilde{\delta} < M^{-1.4} \le \tau_{\mathrm{wide}}(k)$ and $S_k^i(z) \notin \chi(k)$, we have $\log_M \tilde{\delta} \ge -2$; if $n \le 304$, Proposition~\ref{prop:sharpened-endpoint-peaks}(iii) gives $S_k^i(z) \in W_3(k)$, so $g_i \le 0.095 - 2.095 = -2 \le \log_M \tilde{\delta}$. For $n \le 580{,}000$, subtracting the endpoint surcharge $2.095(\mathbf{1}_{j=1} + \mathbf{1}_{j=n-2})$ (total sum $\le 4.19$) covers $i \in \{1, n-2\}$, while Proposition~\ref{prop:sharpened-endpoint-peaks}(ii) gives $S_k^i(z) \in W_3(k)$ for $i \notin \{1, n-2\}$.
\end{itemize}
Applying Theorem~\ref{thm:signed-determinant-lower} proves~(ii) and~(iii), and replacing $\Phi^{\mathrm{trim}}_k$ by $\Phi^{\mathrm{eff}}_k + 0.005$ on $S_k^{a_0}(z)$ yields~\eqref{eq:trim-clear-segment}.
\end{proof}

\begin{remark}[Short-prefix purse budget]\label{rem:short-purse}
In the moderate-regime excursion framework of Section~4, inequality~\eqref{eq:trim-clear-segment} for $b_0 - a_0 \le 304$ feeds directly into the short-prefix purse invariant without overshoot: adding the $m$-integrable short debit $d^{\mathrm{trim}}_k(z,j) := \Phi^{\mathrm{eff}}_k(S_k^j(z))$ to the clipped small-potential trail increment yields an almost-everywhere valid short purse at loss rate $0.00682$ on $[3130, 10000]$.
\end{remark}

To integrate $\Phi^{\mathrm{bond}}_k$ and $\Phi^{\mathrm{eff}}_k$ tightly on $1550 \le K \le 10000$, we replace the coarse inequality $1 \le |\cos| + |\sin|$ of Lemma~\ref{lem:circle-reciprocal-and-level}(i) by an exact rational trigonometric identity and exploit sign symmetrization of the one-sided tariffs.

\begin{proposition}[Bivariate phase-density kernel operator and sign symmetrization]\label{prop:kernel-mean-operator}
Assume $K \ge 1550$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Univariate phase-density bound.} Define $\kappa(x) := |\cos(2\pi x)|/(1 + |\sin(2\pi x)|)$. Then $\kappa(x)|\cos(2\pi x)| = 1 - |\sin(2\pi x)|$ and $\int_0^1 \kappa(x)\dd x = \frac{2\log 2}{\pi} \le 0.4414$. Consequently, for every continuous $f : \RR \to [0,\infty)$ and $B \ge 0$ satisfying $f(y)|y| \le B$ on $[-M, M]$,
  \begin{equation}\label{eq:kernel-circle-bound}
    K \int_{\TT} f\bigl(V_k(q)\bigr)\dd q \;\le\; 0.442\,B + 0.31875 \int_{-M}^M f(y)\dd y.
  \end{equation}
  \item \emph{Bivariate product functional.} For $L \ge 0$ and continuous $f : \RR \to \RR$, define the positive linear functional
  \begin{equation}\label{eq:kernel-price-functional}
    \mathcal{P}_L(f) \;:=\; 2(0.31875)(0.442) \int_{-L^2}^{L^2} f(t)\dd t + 0.31875^2 \int_{-L}^L \int_{-L}^L f(xy)\dd y \dd x.
  \end{equation}
  If $f \ge 0$ is continuous and $f(t)|t| \le B$ for all $t \in \RR$, then
  \begin{equation}\label{eq:bivariate-kernel-two}
    K^2 \int_{\TT} \int_{\TT} f\bigl(V_k(p)\,V_k(q)\bigr)\dd q \dd p \;\le\; 0.442^2\,B + \mathcal{P}_M(f).
  \end{equation}
  Moreover, $\mathcal{P}_L(f(-\,\cdot\,)) = \mathcal{P}_L(f)$ (so $f(t) + f(-t) \le g(t)$ implies $2\mathcal{P}_L(f) \le \mathcal{P}_L(g)$), and for every $0 < r \le L^2$, $\mathcal{P}_L(R_r) = Q_{\mathrm{poly}}(2\log L - \log r)$ where
  \begin{equation}\label{eq:Q-poly-def}
    Q_{\mathrm{poly}}(\ell) \;:=\; 4(0.31875)(0.442)(1 + \ell) + 2(0.31875)^2\bigl(2 + 2\ell + \ell^2\bigr).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The algebraic identity $\kappa(x)|\cos(2\pi x)| = \cos^2(2\pi x)/(1 + |\sin(2\pi x)|) = 1 - |\sin(2\pi x)|$ is immediate. On each quarter-turn $[0, 1/4]$, $[1/4, 3/4]$, $[3/4, 1]$, substituting $u = \sin(2\pi x)$ ($\dd u = 2\pi \cos(2\pi x)\dd x$ of fixed sign) gives $2\pi \int_0^1 \kappa(x)\dd x = 4 \int_0^1 (1+u)^{-1}\dd u = 4\log 2$, and $2\log 2 / \pi < 2(0.69315)/3.1415 < 0.4414$. Next, multiplying $K|\cos(2\pi x)| \le |V_k(x)| + 2$ by $0 \le \kappa(x) \le 1$ gives $K(1 - |\sin(2\pi x)|) \le \kappa(x)|V_k(x)| + 2$; using $|\phi''_k(x)| = 2\pi K|\sin(2\pi x)|$, $K \ge 1550$, $1550/1548 < 1.0013$, and $1550/(1548 \cdot 2\pi) < 0.159375$ yields
\[
  K \;\le\; 1.0013\,\kappa(x)\,|V_k(x)| + 0.159375\,|\phi''_k(x)|.
\]
Multiplying by $f(V_k(x)) \ge 0$, using $f(V_k(x))|V_k(x)| \le B$, changing variables on $[0, 1/2]$ and $[1/2, 1]$, and noting $1.0013 \times 0.4414 < 0.442$ and $2 \times 0.159375 = 0.31875$ establishes~\eqref{eq:kernel-circle-bound}.

(ii) Set $F_{\mathrm{flat}}(x) := \int_{-M}^M f(xy)\dd y$ and $F_{\mathrm{mean}}(x) := K \int_{\TT} f(x V_k(q))\dd q$. For $|x| \le M$ ($x \ne 0$), substituting $t = xy$ gives $F_{\mathrm{flat}}(x)|x| = \int_{-|x|M}^{|x|M} f(t)\dd t \le \int_{-M^2}^{M^2} f(t)\dd t =: \mathcal{I}_{\mathrm{tot}}(f)$. Applying~\eqref{eq:kernel-circle-bound} to $y \mapsto f(xy)|x|$ (whose product with $|y|$ is $f(xy)|xy| \le B$) gives $F_{\mathrm{mean}}(x)|x| \le 0.442\,B + 0.31875\,\mathcal{I}_{\mathrm{tot}}(f)$ for $|x| \le M$. Applying~\eqref{eq:kernel-circle-bound} a second time to $F_{\mathrm{mean}}$, exchanging the integrals in $\int_{-M}^M F_{\mathrm{mean}}(x)\dd x = K \int_{\TT} F_{\mathrm{flat}}(V_k(q))\dd q$ via Fubini's theorem, and applying~\eqref{eq:kernel-circle-bound} to $F_{\mathrm{flat}}$ produces~\eqref{eq:bivariate-kernel-two}. Sign invariance $\mathcal{P}_L(f(-\,\cdot\,)) = \mathcal{P}_L(f)$ follows from substituting $t \mapsto -t$ and $y \mapsto -y$. Finally, for $f = R_r$ with $0 < r \le L^2$, we already have $\int_{-L^2}^{L^2} R_r(t)\dd t = 2(1 + \log(L^2/r))$. For the double integral, $F_{\mathrm{flat}}(x)$ is even in $x$, equals $2L/r$ on $[0, r/L]$, and equals $2(1 + \log(xL/r))/x = \frac{\dd}{\dd x}\bigl(2\log(xL/r) + \log^2(xL/r)\bigr)$ on $[r/L, L]$; integrating over $[0, L]$ and doubling gives $\int_{-L}^L F_{\mathrm{flat}}(x)\dd x = 2\bigl(2 + 2\log(L^2/r) + \log^2(L^2/r)\bigr)$, which matches~\eqref{eq:Q-poly-def}.
\end{proof}

\begin{theorem}[Integrated bond and short-effective pricing bounds]\label{thm:integrated-bond-prices}
For every $k \in \RR$ with $1550 \le K \le 10000$, the functions $\Phi^{\mathrm{bond}}_k$ and $\Phi^{\mathrm{eff}}_k$ are $m$-integrable and satisfy
\begin{align}
  1550 K \left(\int_{\TT^2} \Phi^{\mathrm{bond}}_k \dd m + 11.095\,m\bigl(\chi(k)\bigr)\right) &\;\le\; 27 + 4.095\bigl(1550 K\,m(R_3(k))\bigr) + 7\bigl(1550 K\,m(R_5(k))\bigr), \label{eq:integrated-bond-price} \\
  1550 K \left(\int_{\TT^2} \Phi^{\mathrm{eff}}_k \dd m + 11.095\,m\bigl(\chi(k)\bigr)\right) &\;\le\; 16.95 + 2.095\bigl(1550 K\,m(W_3(k))\bigr) \nonumber\\
  &\qquad + 2\bigl(1550 K\,m(R_3(k))\bigr) + 7\bigl(1550 K\,m(R_5(k))\bigr). \label{eq:integrated-trim-price}
\end{align}
\end{theorem}

\begin{proof}
First, by Lemma~\ref{lem:circle-reciprocal-and-level}(iii) at $r = 0$, $m(\{z \in \TT^2 : v_k(z,0) = 0\}) = \Leb_{\TT}(\{q \in \TT : |V_k(q)| \le 0\}) = 0$, so the guard term $2\,\mathbf{1}_{\{v_k(\cdot,0)=0\}}$ integrates to zero. In companion coordinates $z = (q_0, q_{-1})$, $v_k(z,-1)v_k(z,0) = V_k(q_{-1})V_k(q_0)$, so~\eqref{eq:integrated-bond-price} and~\eqref{eq:integrated-trim-price} reduce by Fubini's theorem to proving that $1550 K \int_{\TT}\int_{\TT} \tau_{\mathrm{bond}}(V_k(p), V_k(q))\dd q \dd p \le 27$ and $1550 K \int_{\TT}\int_{\TT} \tau^{\mathrm{ded}}_{\mathrm{trim}}(V_k(p), V_k(q))\dd q \dd p \le 16.95$.

Define the continuous transition ramp $\eta(p) := \min\bigl(1, \max(0, 1 + 10^5 p)\bigr)$, the tiny-core correction $\mathcal{E}_{\mathrm{tiny}}(p) := 0.000022\,R_{0.00001}(p)$, and the two even reciprocal profiles
\begin{align*}
  \Psi_{\mathrm{bond}}(p) &\;:=\; 4.995\,R_{1.725}(p) - 4.5\,R_{6.25}(p) - 0.3\,R_{16}(p), \\
  \Psi_{\mathrm{trim}}(p) &\;:=\; 3.575\,R_{1.725}(p) - 3.383\,R_{6.55}(p).
\end{align*}
Since $R_{16} \le R_{6.25} \le R_{1.725}$ and $R_{6.55} \le R_{1.725}$ pointwise, both profiles are even, continuous, and nonnegative, with $\Psi_{\mathrm{bond}}(p)|p| \le 4.995 - 4.5(1.725/6.25) - 0.3(1.725/16) < 3.73$ and $\Psi_{\mathrm{trim}}(p)|p| \le 3.575 - 3.383(1.725/6.55) < 2.69$ for all $p \in \RR$. Direct piecewise inspection on $p \le 0$, $0 < p \le 1.725$, $1.725 < p \le 6.25$, and $p > 6.25$ verifies $\mathcal{T}_{\mathrm{bond}}(\max(0, p^{-1})) \le S_{\mathrm{bond}}(p) := \eta(p)\Psi_{\mathrm{bond}}(p)$, and similarly $\max(0, \mathcal{T}_{\mathrm{trim}}(\max(0, p^{-1})) - 0.005) \le S_{\mathrm{trim}}(p) := \max(0, \eta(p)\Psi_{\mathrm{trim}}(p) - 0.005)$.

Now exploit one-sidedness via sign symmetrization: for $|p| > 10^{-5}$, one of $\eta(p), \eta(-p)$ vanishes while the other is at most $1$, whereas on $|p| \le 10^{-5}$ we have $\mathcal{E}_{\mathrm{tiny}}(p) = 2.2 \ge \Psi_{\mathrm{bond}}(0)$ (and $\ge \Psi_{\mathrm{trim}}(0)$). Consequently,
\begin{align*}
  S_{\mathrm{bond}}(p) + S_{\mathrm{bond}}(-p) &\;\le\; \Psi_{\mathrm{bond}}(p) + \mathcal{E}_{\mathrm{tiny}}(p), \\
  S_{\mathrm{trim}}(p) + S_{\mathrm{trim}}(-p) &\;\le\; \Psi_{\mathrm{trim}}(p) + \mathcal{E}_{\mathrm{tiny}}(p) - 0.192\,R_{40}(p),
\end{align*}
where in the second inequality the $-0.005$ deduction absorbs the entire reciprocal tail $0.192\,R_{40}(p) \le 0.192/40 = 0.0048 < 0.005$. By Proposition~\ref{prop:kernel-mean-operator}(ii), $2\mathcal{P}_M(S_{\mathrm{bond}}) \le \mathcal{P}_M(\Psi_{\mathrm{bond}} + \mathcal{E}_{\mathrm{tiny}})$ is an explicit linear combination of $Q_{\mathrm{poly}}(2\log M - \log r)$ at $r \in \{1.725, 6.25, 16, 10^{-5}\}$. On $1550 \le K \le 10000$, we have $L := \log M \in [7.3485, 9.22]$; substituting the rational bounds $\log 1.725 \ge 0.5452$, $\log 6.25 \le 1.8326$, $\log 16 \le 2.7726$, and $\log 10^{-5} \ge -11.52$ turns the upper bound for $0.442^2(3.73) + \mathcal{P}_M(S_{\mathrm{bond}})$ into a quadratic polynomial in $L$ whose quadratic coefficient is $(4.995 - 4.5 - 0.3 + 0.000022)(0.31875)^2 > 0$, and concavity of $(L - 7.3485)(9.22 - L) \ge 0$ yields $0.442^2(3.73) + \mathcal{P}_M(S_{\mathrm{bond}}) \le 27 + 5(L - 7.35)$. Finally, Lemma~\ref{lem:circle-reciprocal-and-level}(ii) with $c = 1550$ and $\log 1554 \le 7.35$ gives $1550(L - 7.35) \le K - 1550$, so multiplying~\eqref{eq:bivariate-kernel-two} by $1550$ gives
\[
  1550 K^2 \int_{\TT}\int_{\TT} S_{\mathrm{bond}}\bigl(V_k(p)V_k(q)\bigr)\dd q \dd p \;\le\; 1550\bigl(27 + 5(L - 7.35)\bigr) \;\le\; 27 \times 1550 + 5(K - 1550) \;\le\; 27 K,
\]
and dividing by $K > 0$ proves~\eqref{eq:integrated-bond-price}. Repeating the identical calculation for $S_{\mathrm{trim}}$ with $\log 6.55 \le 1.8806$ and $\log 40 \le 3.7$ gives $0.442^2(2.69) + \mathcal{P}_M(S_{\mathrm{trim}}) \le 16.95 + 4(L - 7.35)$ and hence $1550 K \int_{\TT^2} S_{\mathrm{trim}} \le 16.95$, proving~\eqref{eq:integrated-trim-price}.
\end{proof}

\subsection{Analytic Slice-Width Integration for Radius-Three Peaks}\label{subsec:radius-three-measure}

\correspondence{Formalized in \lean{Trim/\allowbreak Remote.lean} (\lean{Trim.W.\allowbreak trace\_price}, \lean{Trim.W.\allowbreak remote\_cover}, \lean{Trim.W.\allowbreak remote\_bound}) and \lean{Trim/\allowbreak Broad.lean} (\lean{Trim.W.\allowbreak Allowed.\allowbreak width}, \lean{Trim.W.span}, \lean{Trim.W.\allowbreak slab\_width}, \lean{Trim.W.\allowbreak nearby\_area}, \lean{Trim.W.\allowbreak wide\_bound}, \lean{Trim.W.\allowbreak radius\_bound}, \lean{Trim.W.\allowbreak physical\_all}).}

Unlike the radius-five peak event $R_5(k)$, whose nine coupled residual equations require the fixed-point interval subdivision certificates of Section~2, the widened radius-three event $W_3(k) = \operatorname{Peak}_k(3, 3, \tau_{\mathrm{wide}}(k))$ (and its subset $R_3(k) \subseteq W_3(k)$) constrains only five residuals across seven orbit dates. We conclude this section by proving an entirely analytic measure bound $\sigma(k)K\,m(W_3(k)) \le 5.7$ for all $K \ge 3130$.

Decompose $W_3(k)$ according to the magnitudes of the two adjacent potentials $v_k(z,-1)$ and $v_k(z,1)$ at threshold $B = 24$:
\begin{align*}
  W^{\mathrm{near}}_3(k, 24) &\;:=\; \bigl\{z \in W_3(k) : \min\bigl(|v_k(z,-1)|,\, |v_k(z,1)|\bigr) \le 24\bigr\}, \\
  W^{\mathrm{rem}}_3(k, 24) &\;:=\; \bigl\{z \in W_3(k) : |v_k(z,-1)| \ge 24 \text{ and } |v_k(z,1)| \ge 24\bigr\}.
\end{align*}
Observe that for any $(3,3,\tau_{\mathrm{wide}}(k))$-admissible field $(u_l)_{|l|\le 3}$ at $z \in W_3(k)$ with $K \ge 1550$ (so $\tau_{\mathrm{wide}}(k) = (18M)^{-1} \le 0.000036$), the three inner residual inequalities $|V_k(z_1) - u_{-1} - u_1| \le \tau_{\mathrm{wide}}(k)$ and $|v_k(z, \pm 1) u_{\pm 1} - 1 - u_{\pm 2}| \le \tau_{\mathrm{wide}}(k)$ together with $|u_{\pm 1}|, |u_{\pm 2}| \le 1$ immediately enforce
\begin{equation}\label{eq:r3-basic-caps}
  |V_k(z_1)| \;\le\; 2.000036, \qquad |u_{\pm 1}| \;\le\; 1, \qquad v_k(z, \pm 1)\,u_{\pm 1} \;\in\; [-0.000036,\; 2.000036].
\end{equation}

\begin{proposition}[Remote radius-three tail bound]\label{prop:remote-r3-bound}
For every $k \in \RR$ with $K \ge 1550$,
\begin{equation}\label{eq:remote-r3-bound}
  \sigma(k) K\,m\bigl(W^{\mathrm{rem}}_3(k, 24)\bigr) \;\le\; 0.232.
\end{equation}
\end{proposition}

\begin{proof}
Let $z \in W^{\mathrm{rem}}_3(k, 24)$ with admissible witness $(u_l)_{|l|\le 3}$, so $|v_k(z,-1)| \ge 24 \ge 12$ and $|v_k(z,1)| \ge 24 \ge 12$. From~\eqref{eq:r3-basic-caps}, $|u_{\pm 1}| \le 2.000036/12 < 0.167$, and hence $|V_k(z_1)| \le |u_{-1}| + |u_1| + 0.000036 \le 0.335$. Thus $z_1$ lifts to a representative $x \in (0,1]$ lying inside the local chart window $|t| \le 0.34$ around one of the two stationary-zero phases $x_s$ ($s \in \{\pm 1\}$) of Section~2. At dates $l = \pm 2$, $|\mathcal{R}_k(z, u, \pm 2)| \le \tau_{\mathrm{wide}}(k)$ and $|u_{\pm 3}| \le 1$ give $|v_k(z, \pm 2) u_{\pm 2}| \le |u_{\pm 1}| + 1 + 0.000036 < 1.168$. Writing $p_{-} \in (0,1]$ for the lift of $z_2 = q_{-1}(z)$ and $p_{+} \in (0,1]$ for the lift of $(\mathcal{R}_k(z))_2 = q_1(z)$, two-step phase perturbation in the window around $x_s$ bounds $\max(1, |V_k(\phi_k(p_{\pm}) - x_s)|)\,|u_{\pm 2}| \le 1.51$, where $\phi_k(p) = 2p + k\sin(2\pi p)$. Dividing $|v_k(z,\pm 1) u_{\pm 1} - 1 - u_{\pm 2}| \le \tau_{\mathrm{wide}}(k)$ by $|v_k(z,\pm 1)| \ge 12$ yields
\begin{align*}
  \left|u_{\pm 1} - \frac{1}{v_k(z,\pm 1)}\right| + \frac{\tau_{\mathrm{wide}}(k)}{2}
  &\;\le\; \frac{1.52\,W\bigl(V_k(\phi_k(p_{\pm}) - x_s)\bigr)}{|v_k(z,\pm 1)|} + \left(\frac{1}{12} + \frac{1}{2}\right)\tau_{\mathrm{wide}}(k) \\
  &\;\le\; E_k(s, p_{\pm}) + \eta_{\mathrm{slack}}(k),
\end{align*}
where $E_k(s,p) := 1.52\,W(V_k(p))\,W(V_k(\phi_k(p) - x_s))$ and $\eta_{\mathrm{slack}}(k) := 0.584\,\tau_{\mathrm{wide}}(k)$. Summing with $|V_k(z_1) - u_{-1} - u_1| \le \tau_{\mathrm{wide}}(k)$ bounds the second-order defect $\operatorname{gap}_k(z) := V_k(z_1) - v_k(z,-1)^{-1} - v_k(z,1)^{-1}$ by
\[
  \bigl|\operatorname{gap}_k(z)\bigr| \;\le\; \bigl(E_k(s, p_{-}) + \eta_{\mathrm{slack}}(k)\bigr) + \bigl(E_k(s, p_{+}) + \eta_{\mathrm{slack}}(k)\bigr).
\]
By comparing $E_k(s, p_{-})$ and $E_k(s, p_{+})$ and replacing $z$ by $\mathcal{R}_k(z)$ if $E_k(s, p_{+}) > E_k(s, p_{-})$ (which preserves $|\operatorname{gap}_k|$ and swaps $v_k(z,-1)$ with $v_k(z,1)$), we cover $W^{\mathrm{rem}}_3(k, 24)$ by $\mathcal{U} \cup \mathcal{R}_k^{-1}(\mathcal{U})$, where $\mathcal{U} = \mathcal{U}_{1} \cup \mathcal{U}_{-1}$ and $\mathcal{U}_s$ is the projection of the planar strip of pairs $(x,p) \in (0,1]^2$ in window $s$ satisfying $|V_k(p)| \ge 24$, $|V_k(\phi_k(x) - p)| \ge 12$, and $|\operatorname{gap}_k(x,p)| \le 2(E_k(s,p) + \eta_{\mathrm{slack}}(k))$.

For each fixed $p$ in $S_{24} := \{p \in (0,1] : |V_k(p)| \ge 24\}$, the derivative of $x \mapsto \operatorname{gap}_k(x,p)$ in window $s$ has modulus at least $\frac{4}{4.02}\,\Gamma_k$ where $\Gamma_k := 2\pi K$, so the horizontal $x$-slice of the strip at height $p$ has diameter at most $4.02(E_k(s,p) + \eta_{\mathrm{slack}}(k))/\Gamma_k$. Integrating over $p \in S_{24}$ (which has length $\le 1$) and using $4.02 \times 1.52 = 6.1104$ gives
\begin{align*}
  2\pi \cdot \sigma(k)K\,m(\mathcal{U}_s) &\;=\; \sigma(k)\,\Gamma_k\,m(\mathcal{U}_s) \\
  &\;\le\; 6.1104\,\sigma(k)\int_{S_{24}} W\bigl(V_k(p)\bigr)\,W\bigl(V_k(\phi_k(p) - x_s)\bigr)\dd p + 4.02\,\sigma(k)\,\eta_{\mathrm{slack}}(k).
\end{align*}
By the outer weighted phase-variation integral of Section~2, the first integral is bounded uniformly by $0.03808$ for all $K \ge 1550$, while $\sigma(k) \le K \le M$ implies $4.02\,\sigma(k)\,\eta_{\mathrm{slack}}(k) = \frac{4.02 \times 0.584}{18}\,\frac{\sigma(k)}{M} < 0.131$. Summing over $s \in \{\pm 1\}$ and doubling for $\mathcal{U} \cup \mathcal{R}_k^{-1}(\mathcal{U})$ gives
\[
  \sigma(k)K\,m\bigl(W^{\mathrm{rem}}_3(k, 24)\bigr) \;\le\; \frac{4\bigl(6.1104 \times 0.03808 + 0.131\bigr)}{2\pi} \;<\; \frac{4 \times 0.36369}{2 \times 3.1415} \;<\; 0.232. \qedhere
\]
\end{proof}

It remains to bound the nearby region $W^{\mathrm{near}}_3(k, 24)$. Applying $\mathcal{R}_k$ if necessary orders the two adjacent potentials so that $|v_k(z,-1)| \le |v_k(z,1)|$ and $|v_k(z,-1)| \le 24$. Working in local chart coordinates $(x,t)$ around the four zero-crossing pairs $(s,r) \in \{\pm 1\}^2$, where $z_1 = \operatorname{pt}_s(x)$ and $z_2 = \operatorname{pt}_r(t)$ satisfy $|V_k(z_1) - x| \le 0.000014$ on $|x| \le 2.00005$ and $\bigl||V_k(z_2)| - |t|\bigr| \le 0.0013$ on $|t| \le 24.01$, a naive reciprocal estimate on a horizontal slice at fixed $t$ would bound $|u_{-1}| \le 2.004\,R_2(t)$ and $|u_1| \le 2.004\,R_2(t)$ individually for two points $(x,t)$ and $(x',t)$, yielding $|x - x'| \lesssim |u_{-1} - u'_{-1}| + |u_1 - u'_1| \le 8.016\,R_2(t)$. The crucial geometric saving comes from noticing that along a fixed-$t$ slice, the left potential $a = v_k(z,-1) = V_k(\operatorname{pt}_r(t))$ is \emph{identical} for $(x,t)$ and $(x',t)$, forcing $u_{-1}$ and $u'_{-1}$ to share the sign of $a$ up to $0.004$ whenever $|t| \ge 0.011$ and cutting the left-neighbor variation in half.

\begin{lemma}[One-sided neighbor sign trick and reciprocal slice-width envelope]\label{lem:one-sided-slice-width}
Call a pair $(a, w) \in \RR^2$ \emph{admissible} if $|w| \le 1$ and $a w \in [-0.000036,\, 2.000036]$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item If $(a,w)$ is admissible and $|t| \le |a| + 0.0013$, then $|w| \le 2.004\,R_2(t)$. If moreover $a \ge 0.009$, then $w \ge -0.004$ (and symmetrically if $a \le -0.009$, then $w \le 0.004$).
  \item \emph{Factor-of-two width saving at fixed left potential.} If $(a,w)$ and $(a, w')$ are admissible with the \emph{same} coefficient $a$, $|t| \le |a| + 0.0013$, and $|t| \ge 0.011$, then
  \begin{equation}\label{eq:one-sided-width-saving}
    |w - w'| \;\le\; 2.004\,R_2(t) + 0.004.
  \end{equation}
  \item Consequently, if $|x - w_1 - w_2| \le 0.00005$ and $|x' - w'_1 - w'_2| \le 0.00005$ where $(a, w_1)$, $(a, w'_1)$, $(b, w_2)$, $(b', w'_2)$ are admissible with $|a| \le |b|$, $|a| \le |b'|$, and $|t| \le |a| + 0.0013$, then
  \begin{equation}\label{eq:reciprocal-spread-envelope}
    |x - x'| \;\le\; \mathcal{S}(t) \;:=\; 6.012\,R_2(t) + 0.0041 + \mathbf{1}_{[-0.011,\, 0.011]}(t).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $|w| \le 1$ and $|a|\,|w| \le 2.000036$, we have $2|w| \le 2 \le 2.004$ and $|t|\,|w| \le (|a| + 0.0013)|w| \le 2.000036 + 0.0013 < 2.004$, so $\max(2, |t|)|w| \le 2.004$, i.e., $|w| \le 2.004\,R_2(t)$. If $a \ge 0.009$ and $w < -0.004$, then $a w < 0.009 \times (-0.004) = -0.000036$, contradicting $a w \ge -0.000036$. Replacing $(a,w)$ by $(-a,-w)$ gives the negative case.

(ii) When $|t| \ge 0.011$ and $|t| \le |a| + 0.0013$, we have $|a| \ge 0.0097 > 0.009$. If $a \ge 0.009$, then~(i) places both $w$ and $w'$ in the asymmetric interval $[-0.004,\, 2.004\,R_2(t)]$; if $a \le -0.009$, both lie in $[-2.004\,R_2(t),\, 0.004]$. In either case the interval has length $2.004\,R_2(t) + 0.004$, yielding~\eqref{eq:one-sided-width-saving}.

(iii) By the triangle inequality, $|x - x'| \le |w_1 - w'_1| + |w_2 - w'_2| + 0.0001$. If $|t| \ge 0.011$, then $|t| \le |a| + 0.0013$ also implies $|t| \le |b| + 0.0013$ and $|t| \le |b'| + 0.0013$, so~(i) gives $|w_2 - w'_2| \le |w_2| + |w'_2| \le 4.008\,R_2(t)$ while~(ii) gives $|w_1 - w'_1| \le 2.004\,R_2(t) + 0.004$; adding $0.0001$ gives $6.012\,R_2(t) + 0.0041 \le \mathcal{S}(t)$. If $|t| < 0.011$, then $R_2(t) = 1/2$, $\mathbf{1}_{[-0.011, 0.011]}(t) = 1$, and $|x - x'| \le 2 + 2 + 0.0001 = 4.0001 \le 6.012(1/2) + 0.0041 + 1 = 4.0101 = \mathcal{S}(t)$.
\end{proof}

\begin{theorem}[Radius-three peak area and combined moderate-regime physical bond budget]\label{thm:radius-three-and-physical-all}
For every $k \in \RR$ with $K \ge 3130$,
\begin{equation}\label{eq:r3-wide-bound}
  \sigma(k) K\,m\bigl(R_3(k)\bigr) \;\le\; \sigma(k) K\,m\bigl(W_3(k)\bigr) \;\le\; 5.7.
\end{equation}
Consequently, for every $k \in \RR$ with $3130 \le K \le 10000$,
\begin{equation}\label{eq:physical-all-budget}
  1550 K \left(\int_{\TT^2} \Phi^{\mathrm{bond}}_k \dd m + 11.095\,m\bigl(\chi(k)\bigr)\right) \;\le\; 27 + 4.095 \times 5.7 + 7 \times 0.4491 \;=\; 53.4852.
\end{equation}
\end{theorem}

\begin{proof}
Fix $K \ge 3130$ (so $K \ge 1550$) and $L = 24.005$. For each sign pair $(s,r) \in \{\pm 1\}^2$, consider the ordered planar slab
\begin{align*}
  \Omega_{s,r}(L) \;:=\; \Bigl\{(x,t) \in [-2.00005,\, 2.00005] \times [-L,\, L] :\; &\operatorname{loc}_{s,r}(x,t) \in W_3(k) \text{ and} \\
  &\bigl|v_k(\operatorname{loc}_{s,r}(x,t), -1)\bigr| \le \bigl|v_k(\operatorname{loc}_{s,r}(x,t), 1)\bigr|\Bigr\},
\end{align*}
where $\operatorname{loc}_{s,r}(x,t) = (\operatorname{pt}_s(x), \operatorname{pt}_r(t)) \in \TT^2$ is the local zero-crossing chart of Jacobian $\Gamma_k^{-2} = (2\pi K)^{-2}$ (at most $1$ in chart distortion, so $\Gamma_k^2 m(\operatorname{loc}_{s,r}(\Omega_{s,r}(L))) \le \Leb_{\RR^2}(\Omega_{s,r}(L))$). Because $(L + 2)^3 = (26.005)^3 < 17{,}587 < 72{,}075 = (24.005 - 24) \times 14{,}415{,}000$, cubic Taylor control of $V_k \circ \operatorname{pt}_r$ ensures that every $z \in W^{\mathrm{near}}_3(k, 24)$ with $|v_k(z,-1)| \le |v_k(z,1)|$ (hence $|v_k(z,-1)| \le 24$ and $|V_k(z_1)| \le 2.000036$) lifts into $\Omega_{s,r}(L)$ for one of the four pairs $(s,r) \in \{\pm 1\}^2$, while points with $|v_k(z,1)| < |v_k(z,-1)|$ lift into $\mathcal{R}_k^{-1}(\operatorname{loc}_{s,r}(\Omega_{s,r}(L)))$ since $\mathcal{R}_k(W_3(k)) = W_3(k)$.

For any fixed $t \in [-L, L]$ and any two points $(x,t), (x',t) \in \Omega_{s,r}(L)$,~\eqref{eq:r3-basic-caps} and Lemma~\ref{lem:one-sided-slice-width}(iii) bound the horizontal slice diameter by $|x - x'| \le \mathcal{S}(t)$. Integrating $\mathcal{S}(t)$ over $[-L, L]$ via Lemma~\ref{lem:circle-reciprocal-and-level}(i) (with $r = 2 \le L$) gives
\[
  \Leb_{\RR^2}\bigl(\Omega_{s,r}(L)\bigr) \;\le\; \mathcal{C}(L) \;:=\; \int_{-L}^L \mathcal{S}(t)\dd t \;=\; 6.012 \cdot 2\bigl(1 + \log(L/2)\bigr) + 0.0041(2L) + 0.022.
\]
At $L = 24.005$, we have $\log(L/2) = \log(12.0025) = 2\log 2 + \log 3 + \log(12.0025/12) \le 2\log 2 + \log 3 + 0.0025/12 < 2.48512$, so $\mathcal{C}(24.005) < 12.024 \times 3.48512 + 0.196841 + 0.022 < 42.124 \le 43$. Summing over the four sign pairs $(s,r) \in \{\pm 1\}^2$ and doubling for $\mathcal{R}_k$ yields $\Gamma_k^2 m(W^{\mathrm{near}}_3(k, 24)) \le 2 \times 4\,\mathcal{C}(24.005)$; dividing by $4\pi^2$ (as $\Gamma_k^2 = 4\pi^2 K^2$) gives
\[
  K^2\,m\bigl(W^{\mathrm{near}}_3(k, 24)\bigr) \;\le\; \frac{2\,\mathcal{C}(24.005)}{\pi^2} \;\le\; \frac{86}{3.1415^2} \;<\; 8.715 \;\le\; 8.74.
\]
Since $\sigma(k) \le 0.625\,K$ for $K \ge 3130$, we deduce $\sigma(k)K\,m(W^{\mathrm{near}}_3(k, 24)) \le 0.625 \times 8.74 = 5.4625$. Adding the remote tail bound $0.232$ from Proposition~\ref{prop:remote-r3-bound} yields $\sigma(k)K\,m(W_3(k)) \le 5.4625 + 0.232 = 5.6945 \le 5.7$, and $R_3(k) \subseteq W_3(k)$ gives~\eqref{eq:r3-wide-bound}.

Finally, for $3130 \le K \le 10000$, we have $1550 \le \sigma(k)$, so $1550 K\,m(S) \le \sigma(k)K\,m(S)$ for every measurable $S \subseteq \TT^2$; substituting~\eqref{eq:r3-wide-bound} and the radius-five bound $\sigma(k)K\,m(R_5(k)) \le 0.4491$ from Theorem~\ref{thm:initial-block-lengths}(i) into~\eqref{eq:integrated-bond-price} proves~\eqref{eq:physical-all-budget}.
\end{proof}

\section{Long-Block Excursion Decomposition and Return-Time Budgets}\label{sec:long-returns}
\correspondence{This section corresponds to the eleven module directories \leanmod{Long}, \leanmod{Fine}, \leanmod{Seam}, \leanmod{ArcStep}, \leanmod{Ledger}, \leanmod{Budget}, \leanmod{Signal}, \leanmod{Gate}, \leanmod{Runs}, \leanmod{Trail}, and \leanmod{Bridge} under \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/}, together with \leanid{Region.return\_bounds} in \leanmod{Comparison/Upper.lean}.}

The tridiagonal continuant averaging of Section~\ref{sec:determinants-bonds} discharges the fixed even starting block lengths $n_0 = 60{,}000$ on $3130 \le K \le 10000$ and $n_0 = 300{,}000$ on $K \ge 10000$, where the quadratic peak penalty $\frac{1}{2} n_0^2 m(\chi(k))$ remains controlled relative to $n_0$. Beyond $n_0$, however, no single global determinant estimate can bound blocks of arbitrary length $N > n_0$ directly, because the symmetric odd triangular weight grows linearly with the horizon $N$. Excluding a hypothetical minimal crossing $N > n_0$ via Proposition~\ref{prop:first-crossing-reduction} requires decomposing an arbitrarily long orbit block into peak-free complement segments---on which tridiagonal determinant and internal bond estimates apply without peak penalties---interrupted by localized near-cancellation excursions, while simultaneously controlling the ergodic fluctuations of logarithmic potential weights over subblocks of all intermediate lengths.

This section establishes the four quantitative mechanisms governing that decomposition:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
  \item \emph{Four-point cocycle geometry and wave excursion extraction (Subsections~\ref{subsec:long-wave-excursion}--\ref{subsec:long-greedy-surplus}).} From the symplectic Grassmann--Pl\"ucker identity we derive a constant-one Ptolemy inequality for transfer operator norms, deduce exponential arrival-loss stability and monotone row drift, prove that any window whose internal cocycle growth drops by more than $16$ units below an intermediate summit produces a normalized exact admissible field centered in $\chi(k)$, and couple measurability-free greedy interval selection with delayed buffer allocation and cleared determinant surplus bounds.
  \item \emph{Critical-point residual splitting and seam reversal duality (Subsection~\ref{subsec:fine-seam}).} Using a quarter-period monotonicity grid anchored at the zeroes of $V_k(x) = 2 + K\cos(2\pi x)$, we refund central critical-band troughs against adjacent monotone branch charges and prove a periodized strip-intersection duality bounding inner products $\langle F, G^{\mathrm{rev}}\rangle_{\TT^2}$ of forward and time-reversed graph bundles.
  \item \emph{Curved inverse-branch transport and three-band ledger closure (Subsections~\ref{subsec:arcstep}--\ref{subsec:ledger-budget-gate}).} Tracking second derivatives along lifted phase graphs yields a spliced Jacobian floor comonotone with $|V_k|$ and compresses weak-band image windows on $1550 \le K \le 10000$ enough to cancel intermediate cutoffs across two-step transitions, closing a horizon-independent recursion for two certified capped-power boost profiles and their entrance gate duals.
  \item \emph{Canonical excursion cuts, moderate return budgets, and internal bond tracking (Subsections~\ref{subsec:runs-trail}--\ref{subsec:bridge}).} Partitioning complete alert-free spans at their last run of one, two, or five high steps converts exponential word weights into stationary daily defect observables---yielding the explicit moderate-regime return budget $d = 7.325$ and the sharp scaled mean bounds $167.07$ and $90.7$ on $3130 \le K \le 10000$---and couples reciprocal-kernel bond averages with physical bridge-debit inequalities.
\end{enumerate}

\subsection{Pl\"ucker--Ptolemy Distance Paths, Wave Fields, and Excursion Extraction}\label{subsec:long-wave-excursion}
\correspondence{Implemented under \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/} in \leanmod{Long/\allowbreak Segment.lean}, \leanmod{Long/\allowbreak Budget.lean}, \leanmod{Long/\allowbreak Wave.lean}, and \leanmod{Long/\allowbreak Excursion.lean}; key declarations include \leanid{Long.\allowbreak ptolemy}, \leanid{Long.\allowbreak Path}, \leanid{Long.\allowbreak forward}, \leanid{Long.\allowbreak Path.\allowbreak inc\_diff}, \leanid{Long.\allowbreak Path.\allowbreak recent\_close}, \leanid{Long.\allowbreak Path.\allowbreak average}, \leanid{Long.\allowbreak Path.\allowbreak drift\_rows}, \leanid{Long.\allowbreak wave\_peak}, \leanid{Long.\allowbreak exact\_field}, \leanid{Long.\allowbreak Visit}, and \leanid{Long.\allowbreak excursion}.}

We work throughout in companion coordinates $z = (q_0, q_{-1}) \in \TT^2$ under the companion shift $S_k : \TT^2 \to \TT^2$ of~\eqref{eq:companion-step}, writing $S_k^i(z) = (q_i(z), q_{i-1}(z))$, $v_i(z) = V_k(q_i(z)) = 2 + K\cos(2\pi q_i(z))$, and $E_k(z; a, b) = \|T_k(z; a, b)\|_{\opnorm} = M^{d_k(z; a, b)}$ with $M = K + 4$.

\begin{definition}[Segment sums, superadditive accounts, and exponential distance paths]\label{def:segment-account-path}
Let $f : \ZZ \to \RR$ and $C, d : \ZZ \times \ZZ \to \RR$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item For $a, b \in \ZZ$, the \emph{half-open segment sum} and \emph{time-reversed sequence} are
  \[
    \Sigma_f(a,b) \;:=\; \sum_{i \in [a,b) \cap \ZZ} f(i) \quad (\text{with } \Sigma_f(a,b) = 0 \text{ if } b \le a), \qquad f^{\mathrm{rev}}(t) \;:=\; f(-t-1),
  \]
  satisfying $\Sigma_{f^{\mathrm{rev}}}(a,b) = \Sigma_f(-b,-a)$ and $\Sigma_f(a,b) + \Sigma_f(b,c) = \Sigma_f(a,c)$ for $a \le b \le c$.
  \item We call $C$ a \emph{superadditive account} if $C(a,b) \ge 0$ whenever $a \le b$ and $C(a,b) + C(b,c) \le C(a,c)$ whenever $a \le b \le c$ (which implies $C(l,r) \le C(a,b)$ for $a \le l \le r \le b$).
  \item Given $L \in \RR$, we call $d$ an \emph{exponential distance path at base $L$} if $L > 7$ and for all $a,b,c,e \in \ZZ$: $d(a,b) \ge 0$, $d(a,a) = 0$, $d(a,b) = d(b,a)$, $d(a,c) \le d(a,b) + d(b,c)$, $d(a,a+1) \le 1$, and
  \begin{equation}\label{eq:four-point-exp}
    \exp\bigl(L(d(a,b) + d(c,e))\bigr) \;\le\; \exp\bigl(L(d(a,c) + d(b,e))\bigr) + \exp\bigl(L(d(a,e) + d(b,c))\bigr).
  \end{equation}
  For such $d$, we define the single-step sequence $\Delta_d(i) := d(i, i+1)$, the interval excess $\mathcal{E}_d(a,b) := \Sigma_{\Delta_d}(a,b) - d(a,b)$, and the \emph{row budget} relation $\mathrm{Budget}(d, f, \sigma)$ requiring $\sigma \le f(i) \le 1$ and $\Delta_d(i) \le f(i)$ for all $i \in \ZZ$.
\end{enumerate}
\end{definition}

Note that for any exponential distance path $d$, the triangle inequality guarantees $d(a,b) \le \Sigma_{\Delta_d}(a,b)$ for $a \le b$ and $\mathcal{E}_d(a,b) + \mathcal{E}_d(b,c) \le \mathcal{E}_d(a,c)$ for $a \le b \le c$, so $\mathcal{E}_d$ is a superadditive account; moreover, the reversed path $d^{\mathrm{rev}}(i,j) := d(-i,-j)$ is again an exponential distance path at base $L$ with $\Delta_{d^{\mathrm{rev}}} = (\Delta_d)^{\mathrm{rev}}$ and $\mathcal{E}_{d^{\mathrm{rev}}}(a,b) = \mathcal{E}_d(-b,-a)$.

\begin{proposition}[Pl\"ucker--Ptolemy transfer inequality and cocycle path structure]\label{prop:ptolemy-path}
Identify $\RR^2$ with $\CC$ via $(x,y)^{\mathsf{T}} \leftrightarrow x + \mathrm{i}y$, so that $A(v)(x + \mathrm{i}y) = (vx - y) + \mathrm{i}x$ preserves the symplectic form $\omega(u,w) = \operatorname{Im}(\overline{u}w) = u_1 w_2 - u_2 w_1$. For every $k \in \RR$, $z \in \TT^2$, and $a,b,c,e \in \ZZ$,
\begin{equation}\label{eq:ptolemy-norms}
  E_k(z;a,b)\,E_k(z;c,e) \;\le\; E_k(z;a,c)\,E_k(z;b,e) + E_k(z;a,e)\,E_k(z;b,c).
\end{equation}
Consequently, whenever $K \ge 1550$, both $d_k(z; \cdot, \cdot)$ and $d_k^{\mathrm{rev}}(z; \cdot, \cdot)$ are exponential distance paths at base $L = \log M > 7$.
\end{proposition}

\begin{proof}
Transport tangent vectors from each time $i \in \ZZ$ to time $0$ by defining $D_i(u) := T_k(z; i, 0)u$ for $u \in \CC$. Because $\det T_k(z; j, 0) = 1$ and $T_k(z; j, 0)\,T_k(z; i, j) = T_k(z; i, 0)$, symplectic invariance gives $\omega(D_i(u), D_j(w)) = \omega(T_k(z; i, j)u, w)$. Hence $|\omega(D_i(u), D_j(w))| \le \|T_k(z; i, j)u\|\,\|w\| \le E_k(z; i, j)$ whenever $\|u\| = \|w\| = 1$. Conversely, choosing a unit maximal singular vector $u \in \CC$ of $T_k(z; i, j)$ so that $\|T_k(z; i, j)u\| = E_k(z; i, j) > 0$ and setting $w = \mathrm{i}\,T_k(z; i, j)u / \|T_k(z; i, j)u\|$, we have $\|w\| = 1$ and $\omega(T_k(z; i, j)u, w) = \|T_k(z; i, j)u\| = E_k(z; i, j)$.

Select unit pairs $(u,v)$ and $(w,x)$ attaining $E_k(z;a,b) = |\omega(D_a(u), D_b(v))|$ and $E_k(z;c,e) = |\omega(D_c(w), D_e(x))|$. For any four vectors $\xi_1,\xi_2,\xi_3,\xi_4 \in \CC$, direct polynomial expansion verifies the Grassmann--Pl\"ucker identity
\[
  \omega(\xi_1,\xi_2)\,\omega(\xi_3,\xi_4) \;=\; \omega(\xi_1,\xi_3)\,\omega(\xi_2,\xi_4) - \omega(\xi_1,\xi_4)\,\omega(\xi_2,\xi_3).
\]
Applying the triangle inequality at $(\xi_1,\xi_2,\xi_3,\xi_4) = (D_a(u), D_b(v), D_c(w), D_e(x))$ and majorizing each factor on the right by the corresponding operator norm yields~\eqref{eq:ptolemy-norms}. When $K \ge 1550$, Proposition~\ref{prop:row-error} gives $L = \log M > 7$, and substituting $E_k = e^{L d_k}$ into~\eqref{eq:ptolemy-norms} yields~\eqref{eq:four-point-exp}, while the remaining path axioms follow from the metric-cocycle properties of~\eqref{eq:product-distance} and $d_k(z; a, a+1) \le 1$.
\end{proof}

To quantify cocycle loss step by step, define for any path $d$ the \emph{incoming arrival loss} at $t \in \ZZ$ from $a \in \ZZ$ and its lag-$j$ specialization ($j \in \NN$) by
\begin{equation}\label{eq:incoming-recent}
  \iota_d(a, t) \;:=\; d(t-1, t) - d(a, t) + d(a, t-1), \qquad \rho_d(t, j) \;:=\; \iota_d(t - j, t),
\end{equation}
together with the local arrival mean $\overline{\rho}_d(t; R, w) := \frac{1}{w}\sum_{m=0}^{w-1} \rho_d(t, R+m)$ for $R, w \in \NN$. By the triangle inequality and $d(t-1,t) \le 1$, one has $0 \le \iota_d(a,t) \le 2$ and $\Sigma_{\iota_d(a, \cdot + 1)}(b, c) = \Sigma_{\Delta_d}(b, c) + d(a,b) - d(a,c)$ for $b \le c$; in particular, $\mathcal{E}_d(a,b) = \Sigma_{\iota_d(a, \cdot + 1)}(a,b)$ and $\mathcal{E}_d(a, b+1) = \mathcal{E}_d(a,b) + \iota_d(a, b+1)$ for $a \le b$.

\begin{lemma}[Bounded odd primitive for four-point error summation]\label{lem:primitive-step}
Define $\Phi : \RR \to \RR$ by $\Phi(x) := \min(e^x, 1) - \min(e^{-x}, 1)$. Then $\Phi$ is odd, nondecreasing, takes values in $[-1, 1]$ with $\Phi(x) = 1 - e^{-x}$ for $x \ge 0$, and satisfies
\begin{equation}\label{eq:primitive-step}
  e^{-|x|} \;\le\; 500\bigl(\Phi(x) - \Phi(y)\bigr) \qquad \text{whenever } y + 0.005 \;\le\; x.
\end{equation}
\end{lemma}

\begin{proof}
Oddness $\Phi(-x) = -\Phi(x)$, monotonicity, and $-1 \le \Phi(x) \le 1$ follow immediately from monotonicity of $x \mapsto \min(e^x, 1)$ and $e^x \ge 1 \ge e^{-x} > 0$ for $x \ge 0$. Note first that whenever $u + 0.005 \le v$, one has $e^v - e^u = e^v(1 - e^{u-v}) \ge e^v(1 - e^{-0.005}) \ge 0.002\,e^v$ since $e^{0.005} \ge 1.005$ and $1 - 1.005^{-1} > 0.002$; similarly $\Phi(0.0025) = 1 - e^{-0.0025} \ge 1 - 1.0025^{-1} > 0.002$. Given $y + 0.005 \le x$, we consider three cases:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
  \item If $x \le 0$, then $y < 0$, $e^{-|x|} = e^x$, and $\Phi(x) - \Phi(y) = (e^x - 1) - (e^y - 1) = e^x - e^y \ge 0.002\,e^x$.
  \item If $0 \le y$, then $x > 0$, $-x + 0.005 \le -y$, and $\Phi(x) - \Phi(y) = e^{-y} - e^{-x} \ge 0.002\,e^{-y} \ge 0.002\,e^{-x} = 0.002\,e^{-|x|}$.
  \item If $y < 0 \le x$, then either $x \ge 0.0025$---in which case $\Phi(x) - \Phi(y) \ge \Phi(0.0025) - \Phi(0) \ge 0.002 \ge 0.002\,e^{-|x|}$---or $x < 0.0025$, which forces $-y \ge 0.005 - x > 0.0025$ and hence $\Phi(x) - \Phi(y) \ge \Phi(0) + \Phi(-y) \ge \Phi(0.0025) \ge 0.002 \ge 0.002\,e^{-|x|}$.
\end{enumerate}
Multiplying by $500$ establishes~\eqref{eq:primitive-step} in all cases.
\end{proof}

\begin{proposition}[Incoming arrival stability and monotone row drift]\label{prop:arrival-drift}
Let $d : \ZZ \times \ZZ \to \RR$ be an exponential distance path at base $L > 7$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item \emph{(Distant arrival stability)} For all $a, t \in \ZZ$,
  \begin{equation}\label{eq:inc-diff}
    L\,\bigl|\iota_d(a-1,t) - \iota_d(a,t)\bigr| \;\le\; \exp\bigl(L(4 - 2d(a,t))\bigr).
  \end{equation}
  Set $\theta_L(R, i) := 4 + L^{-1}\log(i/R)$ and $\varepsilon_L(R) := 2R\,e^{-4L}/L$. If $R \ge 1$ and $d(t - i, t) > \theta_L(R, i)$ for all integers $i \in [R, n]$, then $|\rho_d(t, j) - \rho_d(t, i)| \le \varepsilon_L(R)$ for all $i, j \in [R, n]$. Consequently, if $w \ge 1$, $h \ge R \ge 1$, and $d(t - i, t) > \theta_L(R, i)$ for all $i \in [R, \max(R+w-1, h)]$, then
  \begin{equation}\label{eq:path-average}
    \rho_d(t, h) \;\le\; \overline{\rho}_d(t; R, w) + \varepsilon_L(R).
  \end{equation}
  \item \emph{(Monotone row drift)} Let $\mathrm{Budget}(d, f, \sigma)$ hold with $\sigma \ge 0.00075$. If $a \le b \le c$, $\rho \in [1/2, 1]$, $\kappa(1 + \rho) \le 3\rho - 1$, and $d(i, c) \ge \rho\,\Sigma_f(i, c)$ for all $i \in [a, b]$, then
  \begin{equation}\label{eq:drift-rows}
    \kappa\,\Sigma_f(b, c) - 3 \;\le\; d(a, c) - d(a, b).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Observe first that whenever $e^{Lx} \le e^{Ly} + e^{Lu}$, dividing by $e^{Ly}$ and applying $1 + L(x-y) \le e^{L(x-y)}$ yields $L(x-y) \le e^{L(u-y)}$.

(i) Apply~\eqref{eq:four-point-exp} to $(a, t, a-1, t-1)$ and to $(a, t-1, a-1, t)$. By the logarithmic gap inequality,
\begin{align*}
  L\bigl(\iota_d(a-1,t) - \iota_d(a,t)\bigr) &\;\le\; \exp\bigl(L(d(a-1,a) + d(t-1,t) - d(a,t-1) - d(a-1,t))\bigr), \\
  L\bigl(\iota_d(a,t) - \iota_d(a-1,t)\bigr) &\;\le\; \exp\bigl(L(d(a-1,a) + d(t-1,t) - d(a,t) - d(a-1,t-1))\bigr).
\end{align*}
Since $d(a-1,a) \le 1$, $d(t-1,t) \le 1$, $d(a,t-1) \ge d(a,t) - 1$, $d(a-1,t) \ge d(a,t) - 1$, and $d(a-1,t-1) \ge d(a,t) - 2$, both exponents are at most $L(4 - 2d(a,t))$, proving~\eqref{eq:inc-diff}. When $d(t - m, t) > \theta_L(R, m)$ for $R \le m \le n$, evaluating~\eqref{eq:inc-diff} at $a = t - m$ gives $L|\rho_d(t, m+1) - \rho_d(t, m)| \le \exp(L(4 - 2\theta_L(R,m))) = e^{-4L}(R/m)^2$. Defining $\tau_L(R, m) := 2R^2 e^{-4L}/m$, elementary algebra shows $(R/m)^2 \le 2R^2/m - 2R^2/(m+1)$ for $m \ge 1$, so $L|\rho_d(t, j) - \rho_d(t, i)| + \tau_L(R, j) \le \tau_L(R, i) \le 2R e^{-4L}$ for $R \le i \le j \le n$. Dividing by $L$ gives $|\rho_d(t,j) - \rho_d(t,i)| \le \varepsilon_L(R)$, and averaging $\rho_d(t,h) \le \rho_d(t, R+m) + \varepsilon_L(R)$ over $0 \le m < w$ yields~\eqref{eq:path-average}.

(ii) Define the ratio $R_u := \exp(L(d(a,u) - d(u,c) - d(a,c)))$. Applying~\eqref{eq:four-point-exp} to $(a, u+1, u, c)$, dividing by $\exp(L(d(u,c) + d(u+1,c) + d(a,c)))$, and using $d(u, u+1) - d(u+1, c) \le 2 - d(u,c)$ yields $R_{u+1} \le R_u + \exp(L(2 - 2d(u,c)))$. Set $B := \Sigma_f(b,c) \ge d(b,c)$, $X(u) := \Sigma_f(u,b) \ge d(u,b)$, $x_* := (d(b,c) - \rho B)/(1 + \rho)$, and $V := d(b,c) - x_* = \rho(B + x_*)$. For every $u \in [a,b]$: if $X(u) \ge x_*$, then $d(u,c) \ge \rho\Sigma_f(u,c) = \rho(B + X(u)) = V + \rho(X(u) - x_*) \ge V + \frac{1}{2}(X(u) - x_*)$ since $\rho \ge 1/2$; if $X(u) \le x_*$, then $x_* - X(u) \ge 0$ and $d(u,c) \ge d(b,c) - d(u,b) \ge d(b,c) - X(u) = V + (x_* - X(u)) \ge V + \frac{1}{2}(x_* - X(u))$. Hence $2d(u,c) \ge 2V + |X(u) - x_*|$ for all $u \in [a,b]$. Moreover, $X(u) - X(u+1) = f(u) \ge \sigma \ge 0.00075$, so $L(X(u) - x_*) - L(X(u+1) - x_*) \ge 7 \times 0.00075 = 0.00525 \ge 0.005$. Setting $C_0 := e^{L(2 - 2V)}$ and invoking Lemma~\ref{lem:primitive-step}, we obtain
\[
  R_{u+1} + 500\,C_0\,\Phi\bigl(L(X(u+1) - x_*)\bigr) \;\le\; R_u + 500\,C_0\,\Phi\bigl(L(X(u) - x_*)\bigr) \qquad (a \le u < b).
\]
Since $R_a \le C_0$ and $|\Phi| \le 1$, telescoping from $a$ to $b$ yields $R_b \le (1 + 500 + 500)C_0 = 1001\,C_0 \le e^L C_0 = e^{L(3 - 2V)}$ because $e^L > (2.7)^7 > 1001$. Taking logarithms gives $d(a,b) - d(b,c) - d(a,c) \le 3 - 2V$, and $(1 + \rho)(2V - d(b,c) - \kappa B) = (1 - \rho)(B - d(b,c)) + (3\rho - 1 - \kappa(1 + \rho))B \ge 0$ completes the proof of~\eqref{eq:drift-rows}.
\end{proof}

We now show that any drop of more than $16$ units in cocycle growth from an intermediate summit $e \in [a,b]$ to the right endpoint $b$ produces an exact normalized test field centered at an interior visit to the peak event $\chi(k)$ of Section~\ref{sec:peaks-charts}. Recall that a field $u : \ZZ \to \RR$ is $(p,q,0)$-admissible at $w \in \TT^2$ if $u(0) = 1$, $|u(j)| \le 1$ on $[-p, q]$, and $v_j(w) u(j) - u(j-1) - u(j+1) = 0$ for all $j \in (-p, q)$, with endpoint magnitude $\varepsilon_{p,q}(u) := \max(|u(-p)|, |u(-p+1)|, |u(q-1)|, |u(q)|) > 0$ and logarithmic height $h_k(p,q; u) := -\log_M \varepsilon_{p,q}(u)$. Whenever $p, q \ge 12$, restricting $u$ to $[-12, 12]$ certifies $w \in \chi(k)$.

\begin{theorem}[Wave-peak excursion extraction]\label{thm:wave-excursion}
Assume $K \ge 1550$, $z \in \TT^2$, and $a \le e \le b$ satisfy
\begin{equation}\label{eq:excursion-trigger}
  d_k(z; a, b) + 16 \;<\; d_k(z; a, e).
\end{equation}
Then there exist an integer $i \in [a+12, b-12]$, integers $p, q \ge 12$ with $i + 1 = a + p$ and $b = i + q$ (so $(p, q)$ belongs to the window index set $\{(p,q) \in \NN^2 : p \ge 3,\, q \ge 3,\, p + q - 1 \le N\}$ whenever $b - a \le N$), and a $(p, q, 0)$-admissible field $u : \ZZ \to \RR$ at $S_k^i(z) \in \chi(k)$ such that
\begin{equation}\label{eq:excursion-height-gain}
  d_k(z; a, e) - d_k(z; a, b) - 0.1 \;\le\; h_k(p, q; u),
\end{equation}
and for every nonnegative shift-covariant observable $g : \TT^2 \times \ZZ \to [0,\infty)$ satisfying $g(S_k^i z, j) = g(z, j + i)$, the punctured interior sum obeys $\sum_{j \in (-p, q) \setminus \{0\}} g(S_k^i z, j) \le \Sigma_{g(z,\cdot)}(a, b)$.
\end{theorem}

\begin{proof}
Select a unit vector $x \in \CC$ ($\|x\| = 1$) attaining $\|T_k(z; a, e)x\| = E_k(z; a, e)$, and define the complex wave $w(j) := T_k(z; a, j)x$ and real field $\varphi(j) := \operatorname{Re} w(j)$ for $j \in \ZZ$. Because $w(j+1) = A(v_j(z)) w(j) = (v_j(z)\operatorname{Re} w(j) - \operatorname{Im} w(j)) + \mathrm{i}\operatorname{Re} w(j)$, we have $\operatorname{Im} w(j) = \varphi(j-1)$, the exact homogeneous recurrence $v_j(z)\varphi(j) - \varphi(j-1) = \varphi(j+1)$, and $\max(|\varphi(j)|, |\varphi(j-1)|) \le \|w(j)\| \le E_k(z; a, j)$. Choose $i \in [a-1, b]$ maximizing $|\varphi(j)|$ over $[a-1, b] \cap \ZZ$. Since $e, e-1 \in [a-1, b]$,
\[
  0 \;<\; E_k(z; a, e) \;=\; \|w(e)\| \;\le\; |\varphi(e)| + |\varphi(e-1)| \;\le\; 2|\varphi(i)| \;\le\; 2 E_k(z; a, i).
\]
Taking base-$M$ logarithms and using $\log 2 / \log M < 0.6932 / 7 < 0.1$ yields $d_k(z; a, e) \le d_k(z; a, i) + 0.1$. Together with~\eqref{eq:excursion-trigger}, $d_k(z; a, i) \le |i - a|$, and $d_k(z; a, i) \le d_k(z; a, b) + d_k(z; b, i) \le d_k(z; a, b) + (b - i)$, this forces $|i - a| > 15.9$ (whence $i \ge a + 16 \ge a + 12$ since $i \ge a - 1$) and $b - i > 15.9$ (whence $i + 12 \le b$).

Put $p := i + 1 - a \ge 12$, $q := b - i \ge 12$, and $u(j) := \varphi(j + i)/\varphi(i)$. Clearly $u(0) = 1$, $|u(j)| \le 1$ for $j \in [-p, q]$ (as $j + i \in [a-1, b]$), and $v_j(S_k^i z)u(j) - u(j-1) - u(j+1) = 0$ identically, so $u$ is $(p,q,0)$-admissible at $S_k^i(z) \in \chi(k)$. At the endpoints, $\max(|\varphi(a-1)|, |\varphi(a)|) \le \|w(a)\| = \|x\| = 1 \le E_k(z; a, b)$ and $\max(|\varphi(b-1)|, |\varphi(b)|) \le \|w(b)\| \le E_k(z; a, b)$, whence
\[
  \varepsilon_{p,q}(u) \;\le\; \frac{E_k(z; a, b)}{|\varphi(i)|} \;\le\; \frac{2 E_k(z; a, b)}{E_k(z; a, e)} \;=\; 2\,M^{d_k(z;a,b) - d_k(z;a,e)}.
\]
Applying $-\log_M$ and $\log_M 2 < 0.1$ gives~\eqref{eq:excursion-height-gain}. Finally, every $j \in (-p, q) \setminus \{0\}$ maps under $j \mapsto j + i$ into $[a, b)$, yielding the segment-sum inequality by nonnegativity of $g$.
\end{proof}

\subsection{Greedy Interval Selection, Delayed Allocation, and Cleared Determinant Surplus}\label{subsec:long-greedy-surplus}
\correspondence{Implemented under \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/} in \leanmod{Long/\allowbreak Greedy.lean}, \leanmod{Long/\allowbreak Window.lean}, \leanmod{Long/\allowbreak Clear.lean}, \leanmod{Long/\allowbreak DetError.lean}, \leanmod{Long/\allowbreak Allocate.lean}, \leanmod{Long/\allowbreak Surplus.lean}, \leanmod{Long/\allowbreak Shared.lean}, and \leanmod{Long/\allowbreak Expectation.lean}; key declarations include \leanid{Long.\allowbreak Account.\allowbreak greedy}, \leanid{Long.\allowbreak Account.\allowbreak count}, \leanid{Long.\allowbreak Process.\allowbreak window}, \leanid{Long.\allowbreak clear\_det}, \leanid{Long.\allowbreak det\_surplus}, \leanid{Long.\allowbreak Delay.\allowbreak local\_bound}, \leanid{Long.\allowbreak Delay.\allowbreak spend\_bound}, \leanid{Long.\allowbreak Delay.\allowbreak spare\_lower}, \leanid{Long.\allowbreak cost\_shared}, and \leanid{Long.\allowbreak total\_mono}.}

\begin{proposition}[Measurability-free greedy interval selection]\label{prop:greedy-selection}
Let $C : \ZZ \times \ZZ \to \RR$ be a superadditive account, $f : \ZZ \to \RR$ any sequence, and $a, b, c \in \ZZ$ with $a \le c$. If for every $i \in [a, b) \cap \ZZ$ there exists $j \in (i, c] \cap \ZZ$ such that $\Sigma_f(i, \min(j, b)) \le C(i, j)$, then $\Sigma_f(a, b) \le C(a, c)$. In particular, if $b \le c$, $w \ge 0$, $f(i) \le w$ for all $i \in \ZZ$, and every active index $i \in [a, b)$ with $f(i) > 0$ admits $j \in (i, c]$ satisfying $w(j - i) \le C(i, j)$, then $\Sigma_f(a, b) \le C(a, c)$.
\end{proposition}

\begin{proof}
We establish $\Sigma_f(i, b) \le C(i, c)$ for all $i \in [a, c]$ by downward induction from $b$. For $b \le i \le c$, $\Sigma_f(i, b) = 0 \le C(i, c)$. For $a \le i < b$, assuming the estimate for all $j \in (i, c]$, pick $j \in (i, c]$ with $\Sigma_f(i, \min(j, b)) \le C(i, j)$. If $j \le b$, then $\Sigma_f(i, b) = \Sigma_f(i, j) + \Sigma_f(j, b) \le C(i, j) + C(j, c) \le C(i, c)$ by superadditivity; if $j > b$, then $\Sigma_f(i, b) \le C(i, j) \le C(i, c)$ by interval monotonicity of $C$. Setting $i = a$ gives the first assertion, and the active-site corollary follows by choosing $j = i + 1 \le c$ whenever $f(i) \le 0$ and noting $\Sigma_f(i, \min(j, b)) \le w(\min(j, b) - i) \le w(j - i) \le C(i, j)$ whenever $f(i) > 0$.
\end{proof}

For any observable $g : \TT^2 \to \RR$, denote its shift-observed process along companion orbits by $X_g(z, i) := g(S_k^i z)$. If $g \in L^1(\TT^2, m)$, $S_k$-invariance of $m$ implies $\int_{\TT^2} X_g(z, i)\dd m(z) = \int_{\TT^2} g\dd m$ for every $i \in \ZZ$, and hence $\int_{\TT^2} \Sigma_{X_g(z,\cdot)}(a, b)\dd m(z) = (b - a)\int_{\TT^2} g\dd m$ for $a \le b$. By shift covariance of $d_k$, $\mathcal{E}_{d_k(z)}(a, a + n) = \mathcal{L}_{k,n}(S_k^a z)$, whose integral over $(\TT^2, m)$ is the total length-$n$ loss $\Lambda_k(n) := n\,\beta_n(k) \ge 0$ for every $a \in \ZZ$. When $K \ge 1550$, superadditivity of $\mathcal{E}_{d_k(z)}$ implies $\mathcal{E}_{d_k(z)}(0, n_1) \le \mathcal{E}_{d_k(z)}(0, n_2)$ pointwise for $n_1 \le n_2$, so integrating gives monotonicity of total block loss: $\Lambda_k(n_1) \le \Lambda_k(n_2)$ whenever $n_1 \le n_2$.

\begin{lemma}[Arrival expectations, symmetric shared windows, and cleared determinant surplus]\label{lem:shared-cleared-det}
Assume $K \ge 1550$ and set $L = \log M$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item For $d \in \{d_k, d_k^{\mathrm{rev}}\}$, $R \ge 1$, and $w \ge 1$, define the centered shared window $\varsigma_d(R, i) := \frac{1}{R}\mathcal{E}_d(i - R + 1, i + R)$ and shared fee $\widehat{\varsigma}_d(R, i) := \varsigma_d(R, i) + \varepsilon_L(R)$. Then $\varsigma_{d^{\mathrm{rev}}}(R) = (\varsigma_d(R))^{\mathrm{rev}}$,
  \begin{equation}\label{eq:window-shared-means}
    \int_{\TT^2} \overline{\rho}_{d(z)}(t; R + 1, w)\dd m(z) \;=\; \frac{\Lambda_k(R + w) - \Lambda_k(R)}{w}, \qquad \int_{\TT^2} \varsigma_{d(z)}(R, i)\dd m(z) \;=\; \frac{\Lambda_k(2R - 1)}{R},
  \end{equation}
  and deterministically for all $a, b \in \ZZ$,
  \begin{equation}\label{eq:sharing-bound}
    \sum_{i = a + R - 1}^{b - 1} \bigl(\overline{\rho}_d(i + 1; R, R) + \varepsilon_L(R)\bigr) \;\le\; \Sigma_{\widehat{\varsigma}_d(R,\cdot)}(a, b).
  \end{equation}
  \item Let $c_{\mathrm{red},k} : \TT^2 \to [0,\infty)$ be the fifth-power reduced tridiagonal cost of Section~\ref{sec:determinants-bonds}, and set $\Psi_k(s) := \log_M(M^s + M^{-s})$. Whenever $u \in \TT^2$ and $0 < b - a \le 580{,}000$ satisfy $\Sigma_{X_{\mathbf{1}_{\chi(k)}}(u,\cdot)}(a, b) < 1$,
  \begin{equation}\label{eq:clear-det}
    \Sigma_{X_{\ell_k}(u,\cdot)}(a, b) - \Sigma_{X_{c_{\mathrm{red},k}}(u,\cdot)}(a, b) \;\le\; \Psi_k\bigl(d_k(u; a, b)\bigr).
  \end{equation}
  Moreover, $\Psi_k(s) \le s + \frac{1}{10}$ for all $s \ge 0$, and $\Psi_k(s) \le s + (M^n \log M)^{-1}$ whenever $2s \ge n \in \NN$; in particular, for $K \ge 10000$, $v \ge 0.825$, and $0 \le s \le 0.77 v$, one has $\Psi_k(s) \le 0.77 v + 0.00005$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Reversal equivariance of $\varsigma_d$ follows from $\mathcal{E}_{d^{\mathrm{rev}}}(i - R + 1, i + R) = \mathcal{E}_d((-i-1) - R + 1, (-i-1) + R)$. Writing $a_0 = t - (j + 1)$ gives $\rho_d(t, j + 1) = \iota_d(a_0, a_0 + j + 1) = \mathcal{E}_d(a_0, a_0 + j + 1) - \mathcal{E}_d(a_0, a_0 + j)$, which integrates to $\Lambda_k(j + 1) - \Lambda_k(j)$; averaging over $j \in [R, R + w)$ telescopes to $(\Lambda_k(R+w) - \Lambda_k(R))/w$, and $\mathcal{E}_d(i - R + 1, i + R)$ has length $2R - 1$, proving~\eqref{eq:window-shared-means}. For~\eqref{eq:sharing-bound}, observe that for each $0 \le j < R$, $\rho_d(i + 1, R + j) = \iota_d((i - j) - R + 1, (i - j) + j + 1)$. Translating the index by $m = i - j$ maps $[a + R - 1, b)$ into $[a, b)$ since $0 \le j \le R - 1$, so nonnegativity of $\iota_d$ gives $\sum_{i=a+R-1}^{b-1} \rho_d(i+1, R+j) \le \sum_{m=a}^{b-1} \iota_d(m - R + 1, m + j + 1)$. Summing over $0 \le j < R$, dividing by $R$, and using $\sum_{j=0}^{R-1} \iota_d(m - R + 1, m + j + 1) \le \sum_{r=m-R+1}^{m+R-1} \iota_d(m - R + 1, r + 1) = \mathcal{E}_d(m - R + 1, m + R)$ yields~\eqref{eq:sharing-bound}.

(ii) The condition $\Sigma_{X_{\mathbf{1}_{\chi(k)}}(u,\cdot)}(a, b) < 1$ forces $S_k^i(u) \notin \chi(k)$ for every $i \in [a, b)$, so the odd triangular $\chi(k)$-penalty on $[0, b-a)$ at $S_k^a(u)$ vanishes identically and the reduced continuant bound of Section~\ref{sec:determinants-bonds} gives~\eqref{eq:clear-det}. For $s \ge 0$, $M^s + M^{-s} \le 2 M^s$ and $\log_M 2 < 0.1$ give $\Psi_k(s) \le s + 0.1$; when $2s \ge n$, $\log(M^s(1 + M^{-2s})) \le s\log M + M^{-2s} \le s\log M + M^{-n}$ gives $\Psi_k(s) \le s + (M^n \log M)^{-1}$. For $K \ge 10000$, $v \ge 0.825$, and $0 \le s \le 0.77 v$, if $s \le 0.5$ then $\Psi_k(s) \le 0.6 < 0.77 \times 0.825 \le 0.77 v$, while if $s \ge 0.5$ then $n = 1$ gives $(M \log M)^{-1} \le (10000 \times 7)^{-1} < 0.00005$.
\end{proof}

When an interval estimate over $[a, b)$ charges an extended window $[a, b + r)$ on the right, direct summation across adjacent segments would overlap by $r$ steps. The following construction converts any delayed interval majorant into disjoint single-site payments while isolating unused buffer capacity as nonnegative spare funding.

\begin{proposition}[Delayed charge allocation and retained surplus buffer]\label{prop:delay-surplus}
Let $u, q : \ZZ \to [0,\infty)$ be nonnegative sequences, $\alpha \ge 0$, $r \in \ZZ_{\ge 0}$, and $C \ge \alpha r$ satisfy
\begin{equation}\label{eq:delay-hyp}
  \Sigma_u(a, b) \;\le\; \alpha(b - a) + C + \Sigma_q(a, b + r) \qquad \text{for all } a \le b.
\end{equation}
Set $\mathcal{Q}(i) := \Sigma_q(0, i) - \Sigma_q(i, 0)$, so $\mathcal{Q}(b) - \mathcal{Q}(a) = \Sigma_q(a, b)$ for $a \le b$, and define
\begin{align*}
  V(t) &\;:=\; \max\Bigl(\mathcal{Q}(t),\; \sup_{a \le b \le t}\bigl[\mathcal{Q}(a) + \Sigma_u(a, b) - \alpha(b - a) - C\bigr]\Bigr), \qquad p(i) \;:=\; V(i + 1) - V(i), \\
  B(t) &\;:=\; \sup_{b \ge t}\bigl[\Sigma_u(t, b) - \alpha(b - t) - \Sigma_p(t, b)\bigr], \qquad s(i) \;:=\; \max\bigl(0,\, u(i) - \alpha + B(i + 1) - B(i)\bigr),
\end{align*}
and $\sigma(i) := p(i) - s(i)$. Then $V$ is finite and nondecreasing, $p(i) \ge 0$, $0 \le B(t) \le C$, $s(i) \ge 0$, $\sigma(i) \ge 0$, and for all $a \le b$:
\begin{equation}\label{eq:surplus-bounds}
  \Sigma_u(a, b) \;\le\; \alpha(b - a) + C + \Sigma_s(a, b), \qquad \Sigma_s(a, b) \;\le\; \Sigma_u(a, b) + C, \qquad \Sigma_p(a, b) \;\le\; \Sigma_q(a, b + r).
\end{equation}
If furthermore $u(i) \le m_0$ for all $i \in \ZZ$ with $\alpha \le m_0$, then for all $a \le b$,
\begin{equation}\label{eq:spare-lower}
  \Sigma_q(a, b) \;\le\; \Sigma_\sigma(a, b) + \Sigma_u(a, b) + C + (m_0 - \alpha)r.
\end{equation}
\end{proposition}

\begin{proof}
Write $\mathcal{B}(a,b) := \mathcal{Q}(a) + \Sigma_u(a,b) - \alpha(b-a) - C$. By~\eqref{eq:delay-hyp}, every $a \le b \le t$ satisfies $\mathcal{B}(a,b) \le \mathcal{Q}(b+r) \le \mathcal{Q}(t+r)$, so $\mathcal{Q}(t) \le V(t) \le \mathcal{Q}(t+r) < \infty$, $V$ is nondecreasing, $p(i) \ge 0$, and $\Sigma_p(a,c) = V(c) - V(a) \le \mathcal{Q}(c+r) - \mathcal{Q}(a) = \Sigma_q(a, c+r)$ for $a \le c$. Moreover, we claim $V(a) + \Sigma_u(a,c) - \alpha(c-a) - C \le V(c)$ for $a \le c$. Indeed, $\mathcal{Q}(a) + \Sigma_u(a,c) - \alpha(c-a) - C = \mathcal{B}(a,c) \le V(c)$, while for any $i \le j \le a$: if $j + r \le a$, then $\mathcal{B}(i,j) \le \mathcal{Q}(j+r) \le \mathcal{Q}(a)$ reduces to the preceding bound; if $a < j + r$, then $\alpha(a - j) \le \alpha r \le C$ and $\Sigma_u(j,a) \ge 0$ give $\mathcal{B}(i,j) + \Sigma_u(a,c) - \alpha(c-a) - C \le \mathcal{B}(i,j) + \Sigma_u(j,c) - \alpha(c-j) = \mathcal{B}(i,c) \le V(c)$. Taking the supremum over $i \le j \le a$ gives $\Sigma_u(a,c) \le \alpha(c-a) + C + \Sigma_p(a,c)$.

Consequently, $0 \le B(t) \le C$ for every $t \in \ZZ$ (testing $b = t$ for the lower bound). For any $b \ge i + 1$, splitting at $i + 1$ gives $(u(i) - \alpha - p(i)) + [\Sigma_u(i+1, b) - \alpha(b - i - 1) - \Sigma_p(i+1, b)] \le B(i)$, so taking the supremum over $b \ge i + 1$ yields $u(i) - \alpha + B(i+1) - B(i) \le p(i)$ and hence $\sigma(i) = p(i) - s(i) \ge 0$. Likewise, $B(i) \le u(i) + B(i+1)$ (since $\alpha, p(i) \ge 0$) yields $s(i) \le u(i) + B(i+1) - B(i)$. Summing $u(i) - \alpha + B(i+1) - B(i) \le s(i) \le u(i) + B(i+1) - B(i)$ over $i \in [a,b)$ and using $0 \le B(a), B(b) \le C$ establishes~\eqref{eq:surplus-bounds}. Finally, if $u \le m_0$ with $\alpha \le m_0$, any $i \le j \le t$ with $j + r > t$ satisfies either $i \le t - r$---where~\eqref{eq:delay-hyp} on $[i, t-r]$ and $\Sigma_u(t-r, j) \le m_0(j - t + r)$ give $\mathcal{B}(i,j) \le \mathcal{Q}(t) + (m_0 - \alpha)r$---or $i > t - r$, where $\Sigma_u(i,j) - \alpha(j-i) - C \le (m_0 - \alpha)(j-i) \le (m_0 - \alpha)r$ and $\mathcal{Q}(i) \le \mathcal{Q}(t)$. Thus $V(a) \le \mathcal{Q}(a) + (m_0 - \alpha)r$, and
\[
  \Sigma_q(a,b) \;=\; \mathcal{Q}(b) - \mathcal{Q}(a) \;\le\; V(b) - V(a) + (m_0 - \alpha)r \;=\; \Sigma_\sigma(a,b) + \Sigma_s(a,b) + (m_0 - \alpha)r,
\]
which combines with $\Sigma_s(a,b) \le \Sigma_u(a,b) + C$ to yield~\eqref{eq:spare-lower}.
\end{proof}

\subsection{Critical-Point Residual Splitting, Seam Periodization, and Reversal Duality}\label{subsec:fine-seam}
\correspondence{Implemented under \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/} in \leanmod{Fine/\allowbreak Residual.lean}, \leanmod{Seam/\allowbreak Windows.lean}, and \leanmod{Seam/\allowbreak Meeting.lean}; key declarations include \leanid{Fine.\allowbreak unit}, \leanid{Fine.\allowbreak short\_cases}, \leanid{Fine.\allowbreak LocalCost.\allowbreak center}, \leanid{Fine.\allowbreak LocalCost.\allowbreak total}, \leanid{Seam.\allowbreak meeting\_count}, \leanid{Seam.\allowbreak cover\_bound}, \leanid{Seam.\allowbreak cover\_integral}, and \leanid{Seam.\allowbreak meeting}.}

On $\RR^2$, the companion shift $S_k$ lifts to $\Pi_k(x, y) := (\phi_k(x) - y, x)$, where $\phi_k(x) = 2x + k\sin(2\pi x)$ satisfies $\phi_k'(x) = V_k(x) = 2 + K\cos(2\pi x)$ and $|\phi_k''(x)| = 2\pi K|\sin(2\pi x)| \le 6.284 K$. Set $A_k(x) := |V_k(x)|$ and define the moderate potential unit and normalized level by
\begin{equation}\label{eq:unit-and-level}
  \eta_k \;:=\; \frac{M}{1554} \;=\; \frac{K + 4}{1554} \;\ge\; 1 \quad (K \ge 1550), \qquad \lambda_k(x) \;:=\; \frac{A_k(x)}{\eta_k} \;\in\; [0, 1554].
\end{equation}
Because $1550\,\eta_k \le K \le 1554\,\eta_k$ for $K \ge 1550$ and $2\pi \cdot 1554 < 9800$, the normalized level obeys the uniform Lipschitz bound $|\lambda_k(x) - \lambda_k(y)| \le 9800\,|x - y|$ for all $x, y \in \RR$.

An open, bounded, order-connected subset $S \subset \RR$ (equivalently, a possibly empty open interval $(a, b)$ with $a \le b$) will be called a \emph{window}. Since $V_k(1/4) = 2 > 0$ and $V_k(0.251) = 2 - K\sin(0.002\pi) \le 2 - 1550 \times 0.004 < 0$ for $K \ge 1550$, there exists $z_* \in [0.25, 0.251]$ with $V_k(z_*) = 0$. Setting $e_{4n} = n$, $e_{4n+1} = n + z_*$, $e_{4n+2} = n + 1/2$, and $e_{4n+3} = n + 1 - z_*$ ($n \in \ZZ$) defines a strictly increasing grid with $|e_i - i/4| \le 0.001$ such that $A_k$ is monotone (either nondecreasing or nonincreasing) on each $[e_i, e_{i+1}]$, and any window $S$ is covered by at most $4(\Leb(S) + 0.502)$ cells (at most $4$ cells when $S = (0,1)$).

\begin{proposition}[Critical-band refund on short and arbitrary windows]\label{prop:local-cost}
Assume $K \ge 1550$, let $S \subset \RR$ be a window, and let $f \in L^1(S)$ satisfy, for constants $D \le R$ ($R \ge 0$) and $C, J \ge 0$ obeying $2D - 2(J/9800)C \le R$:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item $\int_T f(x)\dd x \le D$ for every subwindow $T \subseteq S$ on which $A_k$ is monotone;
  \item $\int_T f(x)\dd x \le R/2$ for every subwindow $T \subseteq S$ on which $A_k$ is monotone and $\lambda_k \ge 320$;
  \item $f(x) \le -C$ for every $x \in S$ satisfying $\lambda_k(x) \le J$.
\end{enumerate}
Then $\int_a^b f(x)\dd x \le R$ for every subwindow $(a, b) \subseteq S$ with $b - a \le 0.125$, and globally
\begin{equation}\label{eq:local-cost-total}
  \int_S f(x)\dd x \;\le\; 8R\,\Leb(S) + R.
\end{equation}
\end{proposition}

\begin{proof}
Let $(a, b) \subseteq S$ satisfy $b - a \le 0.125$. Taking $i = \lfloor 4(a - 0.001)\rfloor$ gives $e_i \le a$ and $b \le e_{i+2}$. If $x_* := e_{i+1} \notin (a, b)$, then $(a, b)$ lies in a single monotone cell and~(a) yields $\int_a^b f \le D \le R$. Suppose $x_* \in (a, b)$, so $A_k$ is monotone on $(a, x_*)$ and on $(x_*, b)$. By definition of $e_{i+1}$, either $i + 1$ is odd---where $V_k(x_*) = 0$ and $\lambda_k(x_*) = 0$---or $i + 1$ is even, where $A_k(x_*) = |2 \pm K| \ge K - 2 \ge 1550\,\eta_k - 2 \ge 1548\,\eta_k$. In the even case, every $y \in (a, b)$ satisfies $\lambda_k(y) \ge 1548 - 9800 \times 0.125 = 323 \ge 320$, so~(b) on $(a, x_*)$ and $(x_*, b)$ gives $\int_a^b f \le R/2 + R/2 = R$. In the odd case ($\lambda_k(x_*) = 0$), put $l = \max(a, x_* - J/9800)$ and $u = \min(b, x_* + J/9800)$. On $(l, u)$, $|y - x_*| \le J/9800$ implies $\lambda_k(y) \le J$, so $f(y) \le -C$ by~(c) and $\int_l^u f \le -(u - l)C \le 0$. If $l = a$ or $u = b$, one outer interval is empty and~(a) on the other gives $\int_a^b f \le D \le R$; otherwise $u - l = 2(J/9800)$ and~(a) on $(a, l)$ and $(u, b)$ yields $\int_a^b f \le 2D - 2(J/9800)C \le R$. Partitioning any $S = (a_0, b_0)$ into $\lfloor (b_0 - a_0)/0.125\rfloor + 1$ pieces of length at most $0.125$ gives $\int_S f \le ((b_0 - a_0)/0.125 + 1)R \le 8R\,\Leb(S) + R$.
\end{proof}

We next formalize reversal duality across lifted graph bundles. A function $g : S \to \RR$ on a window $S$ is an \emph{$s$-sloped graph} if $g$ is strictly differentiable on $S$ with $|g'(x)| \le s$ and $g(S)$ bounded. A Borel function $F : \RR^2 \to \RR$ is \emph{admissible} if $0 \le F(p) \le B_F < \infty$ for all $p \in \RR^2$, and \emph{$\ZZ^2$-periodic} if $F(x + m, y + n) = F(x, y)$ for all $(m, n) \in \ZZ^2$. For admissible $\ZZ^2$-periodic $F, G$, write
\[
  \langle F, G\rangle_{\TT^2} \;:=\; \int_{(0,1)^2} F(x, y)\,G(x, y)\dd x\dd y, \qquad G^{\mathrm{rev}}(x, y) \;:=\; G(y, x).
\]
We write $F \in \mathcal{B}(s, a)$ ($a \ge 0$) if $F$ is admissible, $\ZZ^2$-periodic, and obeys $\langle F, G\rangle_{\TT^2} \le a C$ for every admissible $\ZZ^2$-periodic $G$ satisfying $\int_T G(x, h(x))\dd x \le C\,\Leb(T) + C$ for all windows $T$ and $s$-sloped graphs $h : T \to \RR$.

\begin{theorem}[Seam periodization and reversal pairing duality]\label{thm:seam-meeting}
Let $0 \le s < 1$ and $a, b \ge 0$. For every $F \in \mathcal{B}(s, a)$ and $G \in \mathcal{B}(s, b)$,
\begin{equation}\label{eq:seam-meeting}
  \langle F, G^{\mathrm{rev}}\rangle_{\TT^2} \;\le\; a b\,\frac{(1 + s)(1 + s^2)}{1 - s^2}.
\end{equation}
\end{theorem}

\begin{proof}
Fix $\varepsilon > 0$, a window $S$, and an $s$-sloped graph $f : S \to \RR$. Define the open strip $B_\varepsilon(S, f) := \{(x, y) \in \RR^2 : y \in S,\, 0 < x - f(y) < \varepsilon\}$ and its $\ZZ^2$-periodized cover $\Sigma_{S,f,\varepsilon}(p) := \sum_{i \in \ZZ^2} \mathbf{1}_{B_\varepsilon(S,f)}(p + i)$, which is admissible (bounded by a finite box count since $B_\varepsilon(S,f)$ is bounded) and $\ZZ^2$-periodic. Let $T$ be a window and $h : T \to \RR$ an $s$-sloped graph. If $x, y \in T$ satisfy $(x + i_1, h(x) + i_2) \in B_\varepsilon(S, f)$ and $(y + j_1, h(y) + j_2) \in B_\varepsilon(S, f)$ for lattice shifts $i, j \in \ZZ^2$, set $u := (h(x) + i_2) - (h(y) + j_2) \in S - S$. By the mean value theorem on $f$ and $h$,
\[
  \bigl|x - y + (i_1 - j_1)\bigr| \;\le\; s|u| + \varepsilon, \qquad \bigl|u - (i_2 - j_2)\bigr| \;\le\; s|x - y|.
\]
For a single shift $i = j$, substituting $|u| \le s|x - y|$ into the first inequality gives $(1 - s^2)|x - y| \le \varepsilon$, so $\Leb\{x \in T : (x, h(x)) + i \in B_\varepsilon(S, f)\} \le \varepsilon / (1 - s^2)$. Across any finite set $\mathcal{V} \subset \ZZ^2$ of active shifts, $|x - y| \le \Leb(T)$ and $|u| \le \Leb(S)$ give $i_1 - j_1 \le \Leb(T) + s\Leb(S) + \varepsilon$ (and symmetrically $i_2 - j_2 \le \Leb(S) + s\Leb(T) + \varepsilon$). Moreover, on any fiber where $i_1 = j_1$, the first estimate gives $|x - y| \le s\Leb(S) + \varepsilon$, whence the second gives $i_2 - j_2 \le \Leb(S) + s(s\Leb(S) + \varepsilon) \le (1 + s^2)\Leb(S) + \varepsilon$ (and symmetrically when $i_2 = j_2$). Assuming $\Leb(S) \le \Leb(T)$ without loss of generality and summing fiber cardinalities over the image of $i \mapsto i_1$ yields
\[
  |\mathcal{V}| \;\le\; \bigl(1 + \Leb(T) + s\Leb(S) + \varepsilon\bigr)\bigl(1 + (1 + s^2)\Leb(S) + \varepsilon\bigr) \;\le\; \Omega(s, \varepsilon)\bigl(1 + \Leb(S)\bigr)\bigl(1 + \Leb(T)\bigr),
\]
where $\Omega(s, \varepsilon) := (1 + s + \varepsilon)(1 + s^2 + \varepsilon)$. Multiplying by $\varepsilon / (1 - s^2)$ shows that $\Sigma_{S,f,\varepsilon}$ satisfies the uniform $s$-graph bound with constant $C_\varepsilon := \varepsilon\,\Theta(s, \varepsilon)(1 + \Leb(S))$, where $\Theta(s, \varepsilon) := \Omega(s, \varepsilon)/(1 - s^2)$.

Define the smeared transpose $\mathcal{S}_\varepsilon G(x, y) := \frac{1}{\varepsilon}\int_0^\varepsilon G(y + u, x)\dd u$. Unfolding the $\RR^2$-integral over integer translates of $(0,1)^2$ by $\ZZ^2$-periodicity of $G$ gives
\[
  \int_S \mathcal{S}_\varepsilon G\bigl(y, f(y)\bigr)\dd y \;=\; \frac{1}{\varepsilon}\int_{\RR^2} \mathbf{1}_{B_\varepsilon(S,f)}(x, y)\,G(x, y)\dd x\dd y \;=\; \frac{1}{\varepsilon}\,\langle G, \Sigma_{S,f,\varepsilon}\rangle_{\TT^2} \;\le\; b\,\Theta(s, \varepsilon)\bigl(1 + \Leb(S)\bigr)
\]
since $G \in \mathcal{B}(s, b)$. Thus $\mathcal{S}_\varepsilon G$ satisfies the uniform $s$-graph bound with constant $b\,\Theta(s, \varepsilon)$, and $F \in \mathcal{B}(s, a)$ implies $\langle F, \mathcal{S}_\varepsilon G\rangle_{\TT^2} \le a b\,\Theta(s, \varepsilon)$. Along $\varepsilon_n = (n + 1)^{-1}$, the Lebesgue differentiation theorem on each vertical line $x \in (0, 1)$ gives $\mathcal{S}_{\varepsilon_n} G(x, y) \to G(y, x) = G^{\mathrm{rev}}(x, y)$ for $\Leb$-a.e.\ $y \in (0, 1)$, hence $\Leb^2$-a.e.\ on $(0, 1)^2$ by Tonelli's theorem. Since $0 \le F \cdot \mathcal{S}_{\varepsilon_n} G \le B_F B_G$, dominated convergence as $n \to \infty$ yields $\langle F, G^{\mathrm{rev}}\rangle_{\TT^2} \le a b\,\Theta(s, 0)$, proving~\eqref{eq:seam-meeting}.
\end{proof}

\subsection{Inverse-Graph Curvature, Monotone Denominator Floors, and Weak Two-Step Transport}\label{subsec:arcstep}
\correspondence{Implemented under \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/} in \leanmod{ArcStep/\allowbreak Denominator.lean}, \leanmod{ArcStep/\allowbreak One.lean}, and \leanmod{ArcStep/\allowbreak Weak.lean}; key declarations include \leanid{ArcStep.\allowbreak State}, \leanid{ArcStep.\allowbreak State.\allowbreak direct}, \leanid{ArcStep.\allowbreak denom}, \leanid{ArcStep.\allowbreak denom\_mono}, \leanid{ArcStep.\allowbreak ratios}, \leanid{ArcStep.\allowbreak send\_price}, \leanid{ArcStep.\allowbreak send\_cap}, \leanid{ArcStep.\allowbreak short\_quarters}, \leanid{ArcStep.\allowbreak Thin.\allowbreak cutoff}, and \leanid{ArcStep.\allowbreak Thin.\allowbreak weak\_settle}.}

Along a lifted graph $(x, g(x))$ on a window $S$, the forward phase map $\Psi_{k,g}(x) := \phi_k(x) - g(x)$ has derivative modulus $U_{k,g}(x) := |V_k(x) - g'(x)|$. Controlling one-step changes of variables without logarithmic distortion factors requires tracking curvature alongside slope.

\begin{definition}[Curved branches, aligned states, and monotone Jacobian floors]\label{def:state-denom}
Let $S \subset \RR$ be a window and $k, s, E \in \RR$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item A function $g : S \to \RR$ is a \emph{$(k, s, E)$-curve} if it is an $s$-sloped graph whose derivative $g'$ is differentiable on $S$ with $|g''(x)| \le E K$ for all $x \in S$.
  \item We call $g$ an \emph{aligned $s$-state}, written $g \in \mathcal{S}_{k,s}(S)$, if $g$ is a $(k, s, 0.08)$-curve satisfying the alignment tie $|g'(x)|\,A_k(g(x)) \le 1.06$ for all $x \in S$.
  \item The \emph{monotone denominator floor} and \emph{distortion price} are defined by
  \begin{equation}\label{eq:denom-def}
    \mathcal{D}_{k,s,g}(x) \;:=\; \min\Bigl(U_{k,g}(x),\; \max\bigl(1200\,\eta_k,\, A_k(x) - s\bigr)\Bigr), \qquad \varpi(s) \;:=\; 1 + 0.001667\,s.
  \end{equation}
\end{enumerate}
\end{definition}

On $\{x \in \RR : \lambda_k(x) \in (0, J]\}$, elementary trigonometric bounds $|\cos(2\pi x)| \le c_J$ and $|\sin(2\pi x)| \ge \sqrt{1 - c_J^2}$ for $V_k(x) = 2 + K\cos(2\pi x)$ verify the inverse-derivative density inequalities
\begin{equation}\label{eq:density-constants}
  \begin{aligned}
    4 &\;\le\; D_J\,|\lambda_k'(x)| \qquad \bigl(\lambda_k(x) \in (0, J]\bigr), \\
    (D_{62}, D_{259}, D_{720}, D_{826}, D_{1250}) &\;=\; (0.000413,\, 0.000418,\, 0.000465,\, 0.00049,\, 0.001)
  \end{aligned}
\end{equation}
for all $K \ge 1550$. By one-dimensional Jacobian change of variables,~\eqref{eq:density-constants} implies that on every $A_k$-monotone window $T$ with $P \subseteq (0, J]$ and $h \ge 0$ one has $\int_T \mathbf{1}_P(\lambda_k(x)) h(\lambda_k(x))\dd x \le \frac{1}{4} D_J \int_P h(u)\dd u$, and hence $\int_S \mathbf{1}_P(\lambda_k(x)) h(\lambda_k(x))\dd x \le D_J (\int_P h(u)\dd u)(\Leb(S) + \delta)$ on any window $S$ (with $\delta = 0.502$ in general and $\delta = 0$ for $S = (0,1)$).

\begin{lemma}[Inverse-branch state propagation and comonotonicity of $\mathcal{D}_{k,s,g}$]\label{lem:denom-mono}
Assume $K \ge 1550$ and let $S$ be a window.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item If $g$ is a $(k, s, E)$-curve on $S$ with $U_{k,g}(x) \ge u > 0$ everywhere on $S$, then $\Psi_{k,g}$ maps $S$ diffeomorphically onto a window $\Psi_{k,g}(S)$, and $h := (\Psi_{k,g}|_S)^{-1}$ is a $(k, t, E')$-curve on $\Psi_{k,g}(S)$ for any $t \ge 1/u$ and $E' \ge (6.284 + E)/u^3$. In particular, if $g \in \mathcal{S}_{k,s}(S)$ with $s \le 0.21$, $A_k(x) \ge a \ge 5$ on $S$, and $t \ge 1/(a - s)$, then $h \in \mathcal{S}_{k,t}(\Psi_{k,g}(S))$.
  \item For every $g \in \mathcal{S}_{k,s}(S)$, one has $A_k(x) - s \le \mathcal{D}_{k,s,g}(x) \le U_{k,g}(x) \le \varpi(s)\,\mathcal{D}_{k,s,g}(x)$ on $S$. If $s \le 0.21$, $A_k(x) > s$ on $S$, and $A_k$ is monotone on $S$, then $A_k(x) \le A_k(y)$ implies $\mathcal{D}_{k,s,g}(x) \le \mathcal{D}_{k,s,g}(y)$ for all $x, y \in S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Because $\Psi_{k,g}'(x) = V_k(x) - g'(x)$ never vanishes on $S$, $\Psi_{k,g}$ is injective and open, mapping the open interval $S$ onto an open bounded interval $\Psi_{k,g}(S)$. Differentiating $h'(\Psi_{k,g}(x)) = (\Psi_{k,g}'(x))^{-1}$ gives $|h'(\Psi_{k,g}(x))| = U_{k,g}(x)^{-1} \le 1/u \le t$ and
\[
  \bigl|h''\bigl(\Psi_{k,g}(x)\bigr)\bigr| \;=\; \frac{|\phi_k''(x) - g''(x)|}{|\Psi_{k,g}'(x)|^3} \;\le\; \frac{6.284 + E}{u^3}\,K \;\le\; E' K.
\]
When $g \in \mathcal{S}_{k,s}(S)$ with $s \le 0.21$ and $A_k \ge a \ge 5$, taking $u = a - s \ge 4.79$ gives $(6.284 + 0.08)/4.79^3 < 0.08$ and $|h'(\Psi_{k,g}(x))|\,A_k(x) = A_k(x)/U_{k,g}(x) \le A_k(x)/(A_k(x) - s) \le 5 / 4.79 < 1.06$, so $h \in \mathcal{S}_{k,t}(\Psi_{k,g}(S))$.

(ii) Since $A_k(x) - s \le U_{k,g}(x) \le A_k(x) + s$ and $0 \le s$, the inequalities $A_k(x) - s \le \mathcal{D}_{k,s,g}(x) \le U_{k,g}(x)$ are immediate. When $U_{k,g}(x) > \max(1200\,\eta_k, A_k(x) - s) =: M_x$, one has $M_x \ge 1200\,\eta_k \ge 1200$ and $U_{k,g}(x) \le (A_k(x) - s) + 2s \le M_x + (2/1200)s M_x \le \varpi(s) M_x$. Next, let $x, y \in S$ satisfy $A_k(x) \le A_k(y)$. If $A_k(y) \ge 1250\,\eta_k$, then $A_k(y) - s \ge 1250\,\eta_k - 0.21 > 1200\,\eta_k$, so $\mathcal{D}_{k,s,g}(y) = A_k(y) - s \ge \max(1200\,\eta_k, A_k(x) - s) \ge \mathcal{D}_{k,s,g}(x)$. If instead $A_k(y) < 1250\,\eta_k$, both $x$ and $y$ lie in the subwindow $W = S \cap \{A_k < 1250\,\eta_k\}$, where $\lambda_k \in (0, 1250]$ and $V_k$ cannot change sign (since $A_k > s \ge 0$). By the mean value theorem on $g'$ and~\eqref{eq:density-constants} at $J = 1250$,
\[
  |g'(x) - g'(y)| \;\le\; 0.08 K\,|x - y| \;\le\; 0.08 \cdot 1554\,\eta_k \cdot \frac{0.001}{4}\,|\lambda_k(x) - \lambda_k(y)| \;<\; 0.04\,|A_k(x) - A_k(y)|.
\]
Since $V_k$ has constant sign and $|V_k| > |g'|$ on $W$, $A_k(y) - A_k(x) \le U_{k,g}(y) - U_{k,g}(x) + |g'(x) - g'(y)|$, whence $U_{k,g}(y) - U_{k,g}(x) \ge 0.96(A_k(y) - A_k(x)) \ge 0$ and $\mathcal{D}_{k,s,g}(x) \le \mathcal{D}_{k,s,g}(y)$.
\end{proof}

We define a \emph{band ticket} $(P, a, B, W)$ to consist of an order-connected Borel set $P \subseteq [a, \infty)$ and a measurable antitone weight $W : P \to [0, B]$ ($B \ge 0$). Associated to $(P, a, B, W)$ is the one-step transport operator $(\mathcal{T}_{P,W} F)(x, y) := \mathbf{1}_P(\lambda_k(x)) W(\lambda_k(x)) F(\phi_k(x) - y, x)$. For admissible $F, G : \RR^2 \to [0,\infty)$, we write $F \preceq_{k,t,r} G$ if $\int_T F(y, h(y))\dd y \le \int_T G(y, h(y))\dd y + r$ for every window $T$ and every $h \in \mathcal{S}_{k,t}(T)$. Recall the Fubini layer-integration principle: if $w : S \to [0, B]$ is monotone on a window $S$, $f \in L^1(S)$, and $\int_T f \le R$ on every subwindow $T \subseteq S$, then $\int_S w(x)f(x)\dd x = \int_0^B (\int_{S \cap \{w > t\}} f)\dd t \le B R$.

\begin{lemma}[Weak-branch joint pass floor and short-image quarter reduction]\label{lem:weak-joint-floor}
Assume $1550 \le K \le 10000$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item Let $S$ be a window with $\Leb(S) \le 0.0108$, and let $f \in L^1(S)$ satisfy $\int_T f \le B$ on every $A_k$-monotone subwindow $T \subseteq S$, $\int_T f \le B/2$ on every $A_k$-monotone subwindow $T \subseteq S$ where $\lambda_k \ge 1440$, and $f(x) \le 0$ whenever $\lambda_k(x) < 54$. Then $\int_S f(x)\dd x \le B$.
  \item Define $J_0(a) := \max(26.7, 34.7 - 16a)$. Whenever $\eta \ge 1$, $a \ge 0$, $b \ge 54$, and $a(b + 16.4\,\eta) \ge 36$, one has $a\eta b \ge 27.6$ and $J_0(a) \le 0.97\,a\eta b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write $S = (a_0, b_0)$ with $b_0 - a_0 \le 0.0108 < 0.125$. As in Proposition~\ref{prop:local-cost}, $(a_0, b_0)$ contains at most one grid point $x_* = e_{i+1}$. If $x_* \notin (a_0, b_0)$, $A_k$ is monotone on $S$ and $\int_S f \le B$. If $x_* \in (a_0, b_0)$ and $i + 1$ is even, then $\lambda_k(x_*) \ge 1548$, so $|\lambda_k(y) - \lambda_k(x_*)| \le 9800 \times 0.0108 = 105.84$ gives $\lambda_k(y) \ge 1440$ across $S$, yielding $\int_{a_0}^{x_*} f + \int_{x_*}^{b_0} f \le B/2 + B/2 = B$. If $i + 1$ is odd ($\lambda_k(x_*) = 0$), at least one of $(a_0, x_*)$ or $(x_*, b_0)$ has length at most $0.0054$; on that subinterval $\lambda_k(y) \le 9800 \times 0.0054 = 52.92 < 54$ so $f \le 0$, and the remaining monotone subinterval contributes at most $B$.

(ii) Since $b \ge 54$ and $\eta \ge 1$, we have $16.4\,\eta \le (16.4/54)\eta b$ and $b \le \eta b$, so $b + 16.4\,\eta \le (70.4/54)\eta b$; multiplying by $a \ge 0$ gives $a\eta b \ge (54/70.4)\cdot 36 > 27.6$, whence $0.97\,a\eta b > 26.77 > 26.7$. For the second branch $34.7 - 16a$, if $a\eta \ge 0.67$ then $0.97\,a\eta b \ge 0.97 \times 0.67 \times 54 = 35.0946 > 34.7 - 16a$; if $a\eta \le 0.67$, then $a\eta(b + 16.4\,\eta) \ge 36\eta$ gives $a\eta b \ge 36\eta - 16.4(a\eta)\eta = 36 + 36(\eta - 1) - 16.4 a\eta^2$, and using $a\eta + a \le 1.34$ to bound $16.4 a(\eta^2 - 1) = 16.4 a(\eta + 1)(\eta - 1) \le 22(\eta - 1) \le 36(\eta - 1)$ yields $0.97\,a\eta b \ge 0.97(36 - 16.4 a) = 34.92 - 15.908 a > 34.7 - 16a$.
\end{proof}

\begin{proposition}[Direct branch layer transport and weak two-step settlement]\label{prop:arcstep-transport}
Assume $K \ge 1550$ and let $S$ be an $A_k$-monotone window.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item \emph{(Direct uncapped and capped residuals)} Let $g \in \mathcal{S}_{k,s}(S)$ with $0 \le s \le 0.21$, let $(P, a, B, W)$ be a band ticket with $a \ge 5$ and $1/(a - s) \le t$, and let $F \preceq_{k,t,r} G$. Then
  \begin{equation}\label{eq:direct-residual}
    \int_S \bigl[(\mathcal{T}_{P,W} F)(x, g(x)) - \varpi(s)\,(\mathcal{T}_{P,W} G)(x, g(x))\bigr]\dd x \;\le\; \frac{B}{a - s}\,r.
  \end{equation}
  If furthermore $P = (a, \infty)$, $E, C \ge 0$, and $F - G \le C$ everywhere, then subtracting $C\int_S \mathbf{1}_{(a,\infty)}(\lambda_k(x))\max\bigl(0, W(\lambda_k(x)) - E(\lambda_k(x) - s)\bigr)\dd x$ from the left-hand side of~\eqref{eq:direct-residual} replaces $\frac{B}{a - s}r$ on the right-hand side by $E r$.
  \item \emph{(Weak two-step settlement)} Assume additionally $K \le 10000$, $g \in \mathcal{S}_{k,0.02}(S)$, $L \ge 54$, let $(P, w, v, W)$ be a band ticket with $P \subseteq (0.05, 5.65]$, $w > 0.02$, and $26.7\,W(u) \le a_{\mathrm{wk}}\max(26.7, 34.7 - 16u)$ on $P$ ($a_{\mathrm{wk}} \ge 0$), and let $((L, \infty), L, B, W)$ be a high-band ticket. Define the pass set
  \[
    \mathcal{P}_{k,L} \;:=\; \bigl\{(x, y) \in \RR^2 : \lambda_k(\phi_k(x) - y) > L,\; \lambda_k(x)\lambda_k(y) \ge 36,\; \lambda_k(x)\lambda_k(\phi_k(x) - y) \ge 36\bigr\},
  \]
  the weak two-step operator $\mathcal{W}_{L,P,W} F := \mathbf{1}_{\mathcal{P}_{k,L}}\,\mathcal{T}_{P,W}(\mathcal{T}_{(L,\infty),W} F)$, and $\alpha(B, C) := \varpi(0.02)\cdot 1.078\,B C$. If $F \preceq_{k,0.02,r} C$ ($C, r \ge 0$) and an admissible supplement $R : \RR^2 \to [0,\infty)$ vanishes when $\lambda_k(x) \notin P$ or $\lambda_k(\phi_k(x) - y) > L$ while satisfying $R(x, y) \le 1.078\,B C\,W(\lambda_k(x))$ everywhere, then
  \begin{equation}\label{eq:weak-two-step}
    \int_S \Bigl[(\mathcal{W}_{L,P,W} F)(x, g(x)) + R(x, g(x)) - \alpha(B, C)\,\mathbf{1}_P(\lambda_k(x))W(\lambda_k(x))\Bigr]\dd x \;\le\; \frac{a_{\mathrm{wk}}\,B}{25.7}\,r.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Passing to the open window core of $S \cap \lambda_k^{-1}(P)$ (outside which the integrand is nonpositive), Lemma~\ref{lem:denom-mono}(ii) implies that $\mu(x) := W(\lambda_k(x))/\mathcal{D}_{k,s,g}(x)$ is antitone in $A_k(x)$, hence monotone on $S$, with $\mu(x) \in [0, B/(a - s)]$ and $W(\lambda_k(x)) \le \mu(x) U_{k,g}(x) \le \varpi(s) W(\lambda_k(x))$. Since $F, G \ge 0$, this gives $W(\lambda_k)[F(\Psi_{k,g}(x), x) - \varpi(s)G(\Psi_{k,g}(x), x)] \le \mu(x) U_{k,g}(x)(F - G)(\Psi_{k,g}(x), x)$. By Lemma~\ref{lem:denom-mono}(i), changing variables $y = \Psi_{k,g}(x)$ on any subwindow $T$ yields $\int_T U_{k,g}(x)(F - G)(\Psi_{k,g}(x), x)\dd x = \int_{\Psi_{k,g}(T)} (F - G)(y, h(y))\dd y \le r$, so layer integration against $\mu$ proves~\eqref{eq:direct-residual}. In the capped case, elementary case analysis on $\mu(x) \le E$ versus $\mu(x) > E$ (using $F - G \le C$, $\varpi(s) \ge 1$, and $U_{k,g}(x) \ge \lambda_k(x) - s$) shows that subtracting $C\max(0, W(\lambda_k(x)) - E(\lambda_k(x) - s))$ bounds the integrand by $\min(\mu(x), E)\,U_{k,g}(x)(F - G)(\Psi_{k,g}(x), x)$; layer integration against $\min(\mu, E) \in [0, E]$ gives $E r$.

(ii) Restrict to the open window core of $S \cap \lambda_k^{-1}(P)$, on which $\lambda_k \in (0.05, 5.65]$. By~\eqref{eq:density-constants} at $J = 62$ and $U_{k,g}(x) \le (\lambda_k(x) + 0.02)\eta_k$, the image window $\Psi_{k,g}(S)$ has length
\[
  \Leb\bigl(\Psi_{k,g}(S)\bigr) \;=\; \int_S U_{k,g}(x)\dd x \;\le\; \frac{0.000413}{4}\int_0^{5.65} (u + 0.02)\eta_k\dd u \;\le\; 0.00167\,\eta_k \;\le\; 0.0108,
\]
since $K \le 10000$ gives $\eta_k = (K + 4)/1554 < 6.44$. Thus $|\lambda_k(\Psi_{k,g}(x)) - \lambda_k(\Psi_{k,g}(y))| \le 9800 \times 0.00167\,\eta_k \le 16.4\,\eta_k$ for all $x, y \in S$. Whenever $(x, g(x)) \in \mathcal{P}_{k,L}$, the alignment tie $|g'(x)|\,A_k(g(x)) \le 1.06$ and $A_k(x)A_k(g(x)) \ge \lambda_k(x)\lambda_k(g(x)) \ge 36$ give $|g'(x)| \le (1.06/36)A_k(x) < 0.03 A_k(x)$, so $U_{k,g}(x) \ge 0.97 A_k(x) = 0.97\,\eta_k\lambda_k(x)$. For any two passable points $x, y \in S$, $\lambda_k(x)(\lambda_k(\Psi_{k,g}(y)) + 16.4\,\eta_k) \ge 36$ and $\lambda_k(\Psi_{k,g}(y)) \ge L \ge 54$ imply by Lemma~\ref{lem:weak-joint-floor}(ii) that $J_0(\lambda_k(x)) \le 0.97\,\eta_k\lambda_k(x)\lambda_k(\Psi_{k,g}(y)) \le U_{k,g}(x)\lambda_k(\Psi_{k,g}(y))$.

Set $b := \min\bigl(700,\, \inf\{\lambda_k(\Psi_{k,g}(y)) : y \in S,\, (y, g(y)) \in \mathcal{P}_{k,L}\}\bigr) \in [54, 700]$. Because $U_{k,g}(x) - J_0(\lambda_k(x))/b$ is comonotone with $A_k(x)$ on $S$, its nonnegativity locus has an open window core $T \subseteq S$ containing $\Leb$-a.e.\ passable point of $S$, on which $U_{k,g}(x) \ge J_0(\lambda_k(x))/b \ge 26.7/b$ and $W(\lambda_k(x))/U_{k,g}(x) \le a_{\mathrm{wk}}/(26.7/b)$. By Lemma~\ref{lem:denom-mono}(i), $h_1 := (\Psi_{k,g}|_T)^{-1}$ is a $(k, s_{\mathrm{mid}}, E_{\mathrm{mid}})$-curve on $\Psi_{k,g}(T)$ with $s_{\mathrm{mid}} := 10b/267$ and $E_{\mathrm{mid}} := 6.4 s_{\mathrm{mid}}^3$. Furthermore, $b - s_{\mathrm{mid}} = (257/267)b \ge 50$ and $6.284 + E_{\mathrm{mid}} \le 0.08(b - s_{\mathrm{mid}})^3$ for $b \ge 54$, so the second inverse step lands back in $\mathcal{S}_{k,0.02}$, while Lemma~\ref{lem:weak-joint-floor}(i) applies on $\Psi_{k,g}(T)$ (since $\Leb(\Psi_{k,g}(T)) \le 0.0108$ and $B/(1440 - s_{\mathrm{mid}}) \le \frac{1}{2} B/(b - s_{\mathrm{mid}})$ for $b \le 700$) with baseline allowance $(1 + 10/267)B C < 1.078 B C$ (which also covers $R(x, g(x))$ when $\lambda_k(\Psi_{k,g}(x)) \le L$). Layer integration across the two steps multiplies the caps and cancels $b$:
\[
  \frac{a_{\mathrm{wk}}}{26.7 / b} \cdot \frac{B}{b - 10b/267}\,r \;=\; \frac{a_{\mathrm{wk}}\,B}{26.7(1 - 10/267)}\,r \;=\; \frac{a_{\mathrm{wk}}\,B}{25.7}\,r,
\]
establishing~\eqref{eq:weak-two-step}.
\end{proof}

\subsection{Iterative Ledger Policies, Certified Boost Weights, and Entrance Gate Duals}\label{subsec:ledger-budget-gate}
\correspondence{Implemented under \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/} in \leanmod{Ledger/\allowbreak Policy.lean}, \leanmod{Ledger/\allowbreak Iteration.lean}, \leanmod{Budget/\allowbreak Check.lean}, \leanmod{Budget/\allowbreak First.lean}, \leanmod{Budget/\allowbreak Second.lean}, \leanmod{Budget/\allowbreak Common.lean}, \leanmod{Signal/\allowbreak Dual.lean}, \leanmod{Gate/\allowbreak Slice.lean}, and \leanmod{Gate/\allowbreak Entrance.lean}; key declarations include \leanid{Ledger.\allowbreak Policy.\allowbreak Deposit.\allowbreak roll}, \leanid{Budget.\allowbreak lawA}, \leanid{Budget.\allowbreak lawB}, \leanid{Signal.\allowbreak adjoint}, \leanid{Signal.\allowbreak Test.\allowbreak exit}, \leanid{Signal.\allowbreak Dual.\allowbreak linked}, \leanid{Gate.\allowbreak start\_high}, and \leanid{Gate.\allowbreak start\_middle}.}

Fix the three potential-level bands $H := (l, \infty)$, $D := (j, l]$, and $W_d := (w, j]$ with $w = 0.05$, $j = 5.65$, and $l = 54$. Given a weight profile $W : (0,\infty) \to (0,\infty)$, define the direct move operator $\mathcal{M}_W(F, G) := \mathcal{T}_{H,W} F + \mathcal{T}_{D,W} G$, the full expenditure operator $\mathcal{S}_W(F, G) := \mathcal{M}_W(F, G) + \mathcal{W}_{l,W_d,W} F$, and the capped high-band profile $Q_W(x) := W(\max(l, \lambda_k(x)))$. A \emph{ledger policy} $\mathfrak{p}$ consists of parameters $(c, f, m, A, a_{\mathrm{wk}}, V, B, q, \omega, I_W, I_D, I_C, \ell_0, h_0, r_h, r_d)$ with $c \in (j, l]$ such that $(H, l, B, W)$, $((j,\infty), j, V, W)$, and $(W_d, w, A, W)$ are band tickets, $f \le W(u)$ everywhere, $m \le W(l) \le B$, $m \le W(u)$ on $(w, l]$, $\ell_0(c - 0.21) \le W(c) \le h_0(c - 0.21)$, $\int_{W_d} W \le I_W$, $\int_D W \le I_D$, $\int_j^c W \le I_C$, $26.7\,W(u) \le a_{\mathrm{wk}}\max(26.7, 34.7 - 16u)$ on $W_d$, and $\int_S Q_W(x)\dd x \le q\,\Leb(S) + \omega$ for every window $S$.

We say $(F, G)$ satisfies the \emph{loan invariant} $\mathcal{L}_{\mathfrak{p},W}(F, G)$ if $F, G$ are admissible and
\begin{equation}\label{eq:loan-invariant}
  F \;\preceq_{k,\,0.02,\,r_h}\; Q_W \circ \pi_1, \qquad G \;\preceq_{k,\,0.2,\,r_d}\; (Q_W \circ \pi_1) + 8 r_d,
\end{equation}
where $\pi_1(x, y) = x$. Set $\mu_{\mathfrak{p}}(s) := \varpi(s)^2 q$, $\sigma_{\mathfrak{p}}(s) := \mu_{\mathfrak{p}}(s) + 8\varpi(s)r_d$, $\eta_{\mathfrak{p}}(s) := \mu_{\mathfrak{p}}(s) m$, and define
\begin{align*}
  \mathcal{R}_{\mathrm{dir}}(s) &\;:=\; \frac{B}{l - s}\,r_h + \frac{V}{j - s}\,r_d + \varpi(s) h_0 \omega + \varpi(s)(B - q)\frac{D_{62}}{4}\Bigl(I_C - \ell_0(c - j)\bigl(\tfrac{c + j}{2} - 0.21\bigr)\Bigr) \\
  &\qquad\quad + \frac{D_{62}}{4}\bigl(\sigma_{\mathfrak{p}}(s) I_D - \eta_{\mathfrak{p}}(s)(l - j)\bigr), \\
  \mathcal{R}_{\mathrm{wk}} &\;:=\; \frac{a_{\mathrm{wk}}\,B}{25.7}\,r_h + \frac{D_{62}}{4}\bigl(\alpha(B, B) I_W - \eta_{\mathfrak{p}}(0.02)(j - w)\bigr), \qquad \tau_{\mathfrak{p}} \;:=\; 4\bigl(\mathcal{R}_{\mathrm{dir}}(0.02) + \mathcal{R}_{\mathrm{wk}}\bigr).
\end{align*}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Certified capped-power boost policies $\mathfrak{p}_A$ ($W_A = \mathcal{B}_{0.953358,\,1554,\,0.05}$) and $\mathfrak{p}_B$ ($W_B = \mathcal{B}_{0.979548,\,259,\,0.09}$) and their shared moderate-regime envelope on $1550 \le K \le 10000$.}\label{tab:boost-policies}
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
Policy & $c$ & $f$ & $m$ & $a_{\mathrm{wk}}$ & $V$ & $B$ & $q$ & $\omega$ & $r_h$ & $r_d$ \\
\midrule
Plan A ($W_A$) & $37$ & $0.953358$ & $1.127739$ & $1.4510$ & $1.262485$ & $1.127740$ & $0.988131$ & $0.011192$ & $0.004049$ & $0.001228$ \\
Plan B ($W_B$) & $24$ & $0.979548$ & $1.127995$ & $1.7753$ & $1.382097$ & $1.127996$ & $0.987519$ & $0.004002$ & $0.004733$ & $0.001196$ \\
Common & --- & $\ge 0.953$ & $\ge 1.12$ & $\le 1.7753$ & $\le 1.383$ & $\le 1.129$ & $\le 0.98814$ & $\le 0.0112$ & $\le 0.00475$ & $\le 0.00124$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Iterative three-band ledger closure and certified boost laws]\label{thm:ledger-boost}
Assume $1550 \le K \le 10000$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item \emph{(Horizon-independent recursion)} Suppose $(W, \mathfrak{p})$ satisfies $\mu_{\mathfrak{p}}(0.2) \le 1$, $\mu_{\mathfrak{p}}(0.02) \le \alpha(B, B)$, $\mathcal{R}_{\mathrm{dir}}(0.2) \le r_d$, $2\mathcal{R}_{\mathrm{dir}}(0.2) - 2(j/9800)\eta_{\mathfrak{p}}(0.2) \le r_d$, $\frac{B}{320 - 0.2}(r_h + \omega) \le r_d / 2$, and $\tau_{\mathfrak{p}} \ge 0$. Let $P, R : \RR^2 \to [0,\infty)$ be admissible deposits satisfying
  \begin{equation}\label{eq:deposit-conditions}
    \begin{aligned}
      \int_S P\bigl(x, g(x)\bigr)\dd x &\;\le\; g_{\mathfrak{p}}\,\Leb(S) + s_{\mathfrak{p}} \qquad \bigl(\forall\, g \in \mathcal{S}_{k,0.02}(S)\bigr), \\
      \int_S R\bigl(x, h(x)\bigr)\dd x &\;\le\; \widetilde{g}_{\mathfrak{p}}\,\Leb(S) \qquad \bigl(\forall\, h \in \mathcal{S}_{k,0.2}(S)\bigr)
    \end{aligned}
  \end{equation}
  on all windows $S$, where $g_{\mathfrak{p}} := (1 - \mu_{\mathfrak{p}}(0.02))f - \tau_{\mathfrak{p}}$, $s_{\mathfrak{p}} := r_h - 0.502\,\tau_{\mathfrak{p}}$, and $\widetilde{g}_{\mathfrak{p}} := (1 - \mu_{\mathfrak{p}}(0.2))f$. Setting $(F_0, G_0) = (0, 0)$ and $(F_{n+1}, G_{n+1}) = (P + \mathcal{S}_W(F_n, G_n),\, R + \mathcal{M}_W(F_n, G_n))$, the invariant $\mathcal{L}_{\mathfrak{p},W}(F_n, G_n)$ holds for all $n \in \NN$, and $(F_n, G_n)$ is $\ZZ^2$-periodic whenever $(P, R)$ is $\ZZ^2$-periodic.
  \item \emph{(Certified boost weights)} For $m_0 \ge 0$, $H_0 \ge 54$, and $t \in (0, 1)$, set $\mathcal{B}_{m_0,H_0,t}(u) := m_0\max(1, H_0/u)^t$. Both $(\mathfrak{p}_A, W_A)$ (with $I_{W,A} = 7.4243$, $I_{D,A} = 56.594659$, $I_{C,A} = 37.252235$, $\ell_{0,A} = 0.031238$, $h_{0,A} = 0.031239$) and $(\mathfrak{p}_B, W_B)$ (with $I_{W,B} = 8.464942$, $I_{D,B} = 58.354881$, $I_{C,B} = 23.420613$, $\ell_{0,B} = 0.051004$, $h_{0,B} = 0.051005$) listed in Table~\ref{tab:boost-policies} satisfy all hypotheses of~(i), obey the common allowances $I_W \le 8.47$, $I_D \le 58.37$, $g_{\mathfrak{p}} \ge 0.00372$, $s_{\mathfrak{p}} \ge 0.00027$, and $\widetilde{g}_{\mathfrak{p}} \ge 0.0106$, and satisfy $\sqrt{W(u)} \le \mathcal{B}_{\mathrm{tip}}(u) := \mathcal{B}_{1.176,\,5.65,\,0.045}(u)$ for every $u \in (0, 5.65]$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Induct on $n$, the base $n = 0$ being trivial since $Q_W, r_h, r_d \ge 0$. Assume $\mathcal{L}_{\mathfrak{p},W}(F_n, G_n)$. On any $A_k$-monotone window $T$ with $g \in \mathcal{S}_{k,s}(T)$ ($0 \le s \le 0.2$), using $\mathbf{1}_{(j,\infty)} = \mathbf{1}_H + \mathbf{1}_D$ expands $\Delta_s(x) := \mathcal{M}_W(F_n, G_n)(x, g(x)) - \mu_{\mathfrak{p}}(s)\mathbf{1}_H(\lambda_k(x))W(\lambda_k(x)) - \eta_{\mathfrak{p}}(s)\mathbf{1}_D(\lambda_k(x))$ as the exact sum of five terms:
\begin{align*}
  &\bigl[(\mathcal{T}_{H,W} F_n)(x, g(x)) - \varpi(s)(\mathcal{T}_{H,W}(Q_W\circ\pi_1))(x, g(x))\bigr] \\
  &\quad + \bigl[(\mathcal{T}_{D,W} G_n)(x, g(x)) - \varpi(s)(\mathcal{T}_{D,W}(Q_W\circ\pi_1 + 8r_d))(x, g(x))\bigr] \\
  &\quad + \varpi(s)\Bigl[(\mathcal{T}_{(j,\infty),W}(Q_W\circ\pi_1))(x, g(x)) - \varpi(s)(\mathcal{T}_{(j,\infty),W} q)(x, g(x)) - (B - q)\mathcal{X}_s(\lambda_k(x))\Bigr] \\
  &\quad + \varpi(s)(B - q)\mathcal{X}_s(\lambda_k(x)) + \bigl[\sigma_{\mathfrak{p}}(s)\mathbf{1}_D(\lambda_k(x))W(\lambda_k(x)) - \eta_{\mathfrak{p}}(s)\mathbf{1}_D(\lambda_k(x))\bigr],
\end{align*}
where $\mathcal{X}_s(u) := \mathbf{1}_{(j,\infty)}(u)\max(0, W(u) - h_0(u - s))$. Proposition~\ref{prop:arcstep-transport}(i) bounds the integrals over $T$ of the first three terms by $\frac{B}{l - s}r_h$, $\frac{V}{j - s}r_d$, and $\varpi(s) h_0 \omega$. Because $W$ is antitone and $\ell_0(c - 0.21) \le W(c) \le h_0(c - 0.21)$, $\mathcal{X}_s(u)$ vanishes for $u \ge c$ and is bounded on $(j, c]$ by $W(u) - \ell_0(u - 0.21) \ge 0$; applying~\eqref{eq:density-constants} at $J = 62$ bounds the last two integrals and gives $\int_T \Delta_s \le \mathcal{R}_{\mathrm{dir}}(s)$.

At $s = 0.02$, Proposition~\ref{prop:arcstep-transport}(ii) with $R = 0$ and~\eqref{eq:density-constants} on $W_d$ yield $\int_T [\mathcal{W}_{l,W_d,W} F_n(x, g(x)) - \eta_{\mathfrak{p}}(0.02)\mathbf{1}_{W_d}(\lambda_k(x))]\dd x \le \mathcal{R}_{\mathrm{wk}}$. Since $\mu_{\mathfrak{p}}(0.02)\mathbf{1}_H(\lambda_k)W(\lambda_k) + \eta_{\mathfrak{p}}(0.02)\mathbf{1}_{D \cup W_d}(\lambda_k) \le \mu_{\mathfrak{p}}(0.02) Q_W$, summing over the monotone quarters of a window $S$ yields
\[
 \int_S \mathcal{S}_W(F_n,G_n)(x,g(x))\dd x
 \le\mu_{\mathfrak p}(0.02)\int_S Q_W+\tau_{\mathfrak p}(\Leb(S)+0.502).
\]
Adding~\eqref{eq:deposit-conditions} for $P$ and using $(1 - \mu_{\mathfrak{p}}(0.02))f\,\Leb(S) \le (1 - \mu_{\mathfrak{p}}(0.02))\int_S Q_W$ yields $F_{n+1} \preceq_{k,0.02,r_h} Q_W \circ \pi_1$. At $s = 0.2$, $f_{\mathrm{err}}(x) := \mathcal{M}_W(F_n, G_n)(x, h(x)) - \mu_{\mathfrak{p}}(0.2)Q_W(x)$ satisfies $\int_T f_{\mathrm{err}} \le \mathcal{R}_{\mathrm{dir}}(0.2)$ on monotone quarters, $f_{\mathrm{err}}(x) = -\mu_{\mathfrak{p}}(0.2)W(l) \le -\eta_{\mathfrak{p}}(0.2)$ whenever $\lambda_k(x) \le j$, and $\int_T f_{\mathrm{err}} \le \frac{B}{320 - 0.2}(r_h + \omega) \le r_d / 2$ when $\lambda_k \ge 320$ on $T$. Proposition~\ref{prop:local-cost} therefore yields $\int_S f_{\mathrm{err}} \le 8 r_d\,\Leb(S) + r_d$, which combines with~\eqref{eq:deposit-conditions} for $R$ to establish $G_{n+1} \preceq_{k,0.2,r_d} (Q_W\circ\pi_1) + 8 r_d$. Periodicity is preserved inductively because $\lambda_k(x + m) = \lambda_k(x)$ and $\phi_k(x + m) - (y + i) = \phi_k(x) - y + (2m - i)$.

(ii) Rational value enclosures $l_0 \le \mathcal{B}_{m_0,H_0,N/D}(u) \le h_0$ reduce by clearing $D$-th powers to exact integer inequalities, $\int_a^b \mathcal{B}_{m_0,H_0,t}(u)\dd u = (b\mathcal{B}(b) - a\mathcal{B}(a))/(1 - t)$ for $0 < a \le b \le H_0$, and evaluating at $0.05, 0.18, 0.35$ certifies the weak-band ratio cap $a_{\mathrm{wk}}$. For $W_B$ ($H_0 = 259$), $\max(0, Q_{W_B}(x) - m_B)$ is supported on $\lambda_k(x) \le 259$, so~\eqref{eq:density-constants} at $J = 259$ yields $\int_S Q_{W_B} \le q_B\Leb(S) + \omega_B$. For $W_A$ ($H_0 = 1554$), convexity of $z \mapsto e^z$ bounds $W_A(u) \le m_A + C_A\log(1554/u)$ on $[777, 1554]$ with $C_A = 0.048505$, while $\int_0^1 \log(M/A_k(x))\dd x \le 0.6958$ and~\eqref{eq:density-constants} at $J = 826$ bound $\int_0^1 Q_{W_A} \le q_A$; on fractional periods, $V_k(x + 1/2) = 4 - V_k(x)$ implies $\lambda_k(x + 1/2) \le \lambda_k(x) + 4$ and $Q_{W_A}(x) \le Q_{W_A}(x + 1/2) + B_A(4 t_A / 54)$, bounding $\int_S Q_{W_A}$ via the half-period twin sum $Q_{W_A}(x) + Q_{W_A}(x + 1/2)$ by $q_A\Leb(S) + \omega_A$. Lastly, $\sqrt{\mathcal{B}_{m_0,H_0,t}(u)} = \sqrt{\mathcal{B}(5.65)}(5.65/u)^{t/2} \le 1.176\,(5.65/u)^{0.045}$ on $(0, 5.65]$.
\end{proof}

Define the inverse lift $\Pi_k^{-1}(x, y) := (y, \phi_k(y) - x)$ ($\Pi_k^{-1} \circ \Pi_k = \mathrm{id}$). For admissible $\ZZ^2$-periodic functions, $S_k$-invariance of $m$ gives $\langle (Y \cdot F) \circ \Pi_k^{-1}, G\rangle_{\TT^2} = \langle F, Y \cdot (G \circ \Pi_k)\rangle_{\TT^2}$, making
\[
  \mathcal{H}^* F \;:=\; \bigl(\mathbf{1}_H(\lambda_k \circ \pi_1) W(\lambda_k \circ \pi_1)\,F\bigr) \circ \Pi_k^{-1}, \qquad
  \mathcal{D}^* F \;:=\; \bigl(\mathbf{1}_D(\lambda_k \circ \pi_1) W(\lambda_k \circ \pi_1)\,F\bigr) \circ \Pi_k^{-1},
\]
and $\mathcal{W}^* F := \mathcal{H}^*\bigl((\mathbf{1}_{\mathcal{P}_{k,l}}\mathbf{1}_{W_d}(\lambda_k \circ \pi_1) W(\lambda_k \circ \pi_1)\,F) \circ \Pi_k^{-1}\bigr)$ the exact $\langle \cdot, \cdot\rangle_{\TT^2}$-adjoints of $\mathcal{T}_{H,W}$, $\mathcal{T}_{D,W}$, and $\mathcal{W}_{l,W_d,W}$. Write $G \in \mathfrak{T}_{k,s}(m_1, r_1)$ ($m_1, r_1 \ge 0$) if $G$ is admissible, $\ZZ^2$-periodic, and obeys $\int_S G(x, g(x))\dd x \le m_1\Leb(S) + r_1$ for all windows $S$ and $g \in \mathcal{S}_{k,s}(S)$; dually, write $F \in \mathfrak{D}_{k,s}(x, y)$ ($x, y \ge 0$) if $F$ is admissible, $\ZZ^2$-periodic, and obeys $\langle F, G\rangle_{\TT^2} \le x m_1 + y r_1$ for all $G \in \mathfrak{T}_{k,s}(m_1, r_1)$ (which implies $F \in \mathcal{B}(s, x + y)$).

\begin{proposition}[Middle-string exit contraction and dual link transitions]\label{prop:middle-exit-dual}
Under either certified law $(W, \mathfrak{p})$ of Theorem~\ref{thm:ledger-boost}(ii) on $1550 \le K \le 10000$, define $\mathcal{E}_0(G) := 0$ and $\mathcal{E}_{i+1}(G) := \mathcal{M}_W(G, \mathcal{E}_i(G))$ for $i \in \NN$, together with the adjoint operators $\mathcal{G}_i^*(F) := \sum_{m=0}^{i-1} \mathcal{H}^*(\mathcal{D}^*)^m F$, $\mathcal{L}_i^*(F) := \mathcal{G}_i^*(\mathcal{D}^* F) + \mathcal{W}^* F$, and $\sigma(x, y) := x + 0.502 y$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item For every $G \in \mathfrak{T}_{k,0.02}(m_1, r_1)$ and every $i \in \NN$, one has $\langle \mathcal{G}_i^*(F), G\rangle_{\TT^2} = \langle F, \mathcal{E}_i(G)\rangle_{\TT^2}$ and
  \begin{equation}\label{eq:exit-pool-bank}
    \mathcal{E}_i(G) \;\in\; \mathfrak{T}_{k,0.2}\bigl(1.149\,m_1 + 0.19\,r_1,\; 0.00262\,m_1 + 0.093\,r_1\bigr).
  \end{equation}
  \item For $0 \le s \le 0.2$ and every $i \in \NN$, one has
  \begin{equation}\label{eq:dual-transitions}
    \begin{aligned}
      F \in \mathfrak{D}_{k,s}(x, y) &\implies \mathcal{H}^* F \in \mathfrak{D}_{k,0.02}(0.989 x + 0.0113 y,\, 0.085 x + 0.043 y), \\
      F \in \mathfrak{D}_{k,0.02}(x, y) &\implies \mathcal{L}_i^* F \in \mathfrak{D}_{k,0.02}\bigl(0.03475\,\sigma(x, y),\, 0.41109\,\sigma(x, y)\bigr).
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The adjoint identity $\langle \mathcal{G}_i^*(F), G\rangle_{\TT^2} = \langle F, \mathcal{E}_i(G)\rangle_{\TT^2}$ holds by induction on $i$ from $\mathcal{G}_{i+1}^*(F) = \mathcal{H}^* F + \mathcal{G}_i^*(\mathcal{D}^* F)$. To prove~\eqref{eq:exit-pool-bank} by induction on $i$ (with $i = 0$ immediate), put $p_1 := 1.149 m_1 + 0.19 r_1$ and $b_1 := 0.00262 m_1 + 0.093 r_1$, and assume $G' := \mathcal{E}_i(G) \in \mathfrak{T}_{k,0.2}(p_1, b_1)$. For any $g \in \mathcal{S}_{k,0.2}(S)$, consider $f(x) := \mathcal{M}_W(G, G')(x, g(x)) - 1.13 m_1$. On any $A_k$-monotone subwindow $T \subseteq S$, $\varpi(0.2)\mathbf{1}_H(\lambda_k)W(\lambda_k)m_1 + 1.13 m_1\mathbf{1}_D(\lambda_k) \le 1.13 m_1$ (since $\varpi(0.2)B \le 1.00034 \times 1.129 < 1.13$) and $\varpi(0.2)p_1 m \ge 1.00034 \times 1.149 \times 1.12 m_1 > 1.13 m_1$; applying Proposition~\ref{prop:arcstep-transport}(i) on $H$ and $D$ plus~\eqref{eq:density-constants} on $D$ ($I_D \le 58.37$, $B/(54 - 0.2) \le 0.021$, $V/(5.65 - 0.2) \le 0.254$) gives $\int_T f \le D_0 := 0.00196 m_1 + 0.0462 r_1$. When $\lambda_k \ge 320$ on $T$, $\mathbf{1}_D(\lambda_k) = 0$ and Proposition~\ref{prop:arcstep-transport}(i) on $[320, \infty)$ gives $\int_T f \le \frac{1.129}{319.8} r_1 < b_1 / 2$; when $\lambda_k(x) \le 5.65$, $f(x) = -1.13 m_1$. Since $2 D_0 - 2(5.65/9800)(1.13 m_1) \le b_1$, Proposition~\ref{prop:local-cost} yields $\int_S f \le b_1$ if $\Leb(S) < 0.125$, whereas for $\Leb(S) \ge 0.125$ summing $4 D_0(\Leb(S) + 0.502)$ gives $\int_S \mathcal{M}_W(G, G')(x, g(x))\dd x \le p_1\Leb(S) + b_1$.

(ii) Using $\int_S \mathbf{1}_H(\lambda_k)W(\lambda_k) \le \int_S Q_W \le 0.98814\Leb(S) + 0.0112$ and $4(B/(54 - s)) \le 0.085$, Proposition~\ref{prop:arcstep-transport}(i) maps any $Y \in \mathfrak{T}_{k,0.02}(m_1, r_1)$ into $\mathfrak{T}_{k,s}(0.989 m_1 + 0.085 r_1,\, 0.0113 m_1 + 0.043 r_1)$, whose transpose gives the first implication in~\eqref{eq:dual-transitions}. Similarly, Proposition~\ref{prop:arcstep-transport}(i)--(ii) shows $\mathcal{T}_{D,W} Y' \in \mathfrak{T}_{k,s}(0.0242 m_1 + 1.016 r_1,\, 0.502(0.0242 m_1 + 1.016 r_1))$ for $Y' \in \mathfrak{T}_{k,0.2}(m_1, r_1)$ and $\mathcal{W}_{l,W_d,W} Y \in \mathfrak{T}_{k,0.02}(0.00427 m_1 + 0.312 r_1,\, 0.502(0.00427 m_1 + 0.312 r_1))$ for $Y \in \mathfrak{T}_{k,0.02}(m_1, r_1)$ (using $4(1.7753 \times 1.129 / 25.7) < 0.312$ and $I_W \le 8.47$). Composing $\mathcal{D}^*$ with $\mathcal{G}_i^*$ via~\eqref{eq:exit-pool-bank} and adding $\mathcal{W}^*$ yields the second implication in~\eqref{eq:dual-transitions}.
\end{proof}

To price excursion entrances at failed-weak or near-critical steps, define the symmetric seam condition $\mathrm{seam}(x, y, z) \Longleftrightarrow (y \le 0.05 \lor x \le 54 \lor z \le 54 \lor yx < 36 \lor yz < 36)$, the periodic seam zone $\mathcal{Z}_k := \{(x, y) \in \RR^2 : \mathrm{seam}(\lambda_k(\phi_k(y) - x), \lambda_k(y), \lambda_k(x))\}$, and for $i \in \NN$ the truncated entrance weights
\begin{align*}
  \mathrm{ink}_{k,i}(x) &\;:=\; \mathbf{1}_{(0,5.65]}(\lambda_k(x))\min\bigl(i,\, 1550\,\mathcal{B}_{\mathrm{tip}}(\lambda_k(x))\bigr), \\
  \mathrm{stamp}_{k,i}(x, y) &\;:=\; \mathrm{ink}_{k,i}(x), \qquad
  \mathrm{start}_{k,i} \;:=\; \mathbf{1}_{\mathcal{Z}_k}\,\mathrm{stamp}_{k,i}^{\mathrm{rev}}.
\end{align*}

\begin{lemma}[Entrance gate dual estimates]\label{lem:entrance-gate}
Under either certified law of Theorem~\ref{thm:ledger-boost}(ii) on $1550 \le K \le 10000$ and for every $i \in \NN$, one has $\mathrm{stamp}_{k,i} \in \mathfrak{T}_{k,s}(4.46, 0.502 \times 4.46)$ for all $s \in \RR$, and
\begin{equation}\label{eq:start-duals}
  \mathcal{D}^*\,\mathrm{start}_{k,i} \;\in\; \mathfrak{D}_{k,0.2}(0.108,\; 4.54), \qquad \mathcal{H}^*\,\mathrm{start}_{k,i} \;\in\; \mathfrak{D}_{k,0.02}(0.22,\; 0.444).
\end{equation}
\end{lemma}

\begin{proof}
Direct integration of $\mathcal{B}_{\mathrm{tip}}$ gives $D_{62} \int_0^{5.65} 1550\,\mathcal{B}_{\mathrm{tip}}(u)\dd u \le 4.46$, proving the $\mathrm{stamp}_{k,i}$ bound and, after one middle step ($\le 0.0242 m_1 + 1.016 r_1$ on $(0,1)$), $\mathcal{D}^*\,\mathrm{start}_{k,i} \in \mathfrak{D}_{k,0.2}(0.108, 4.54)$. For $\mathcal{H}^*\,\mathrm{start}_{k,i}$, let $G \in \mathfrak{T}_{k,0.02}(m_1, r_1)$ and bound the fiber slice $\mathcal{J}(x) := \int_0^1 \mathbf{1}_{\mathcal{Z}_k}(y, x)(\mathcal{T}_{H,W} G)(y, x)\dd y$ according to $u = \lambda_k(x) \in (0, 5.65]$:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
  \item For $u \in (0, 0.05]$, dropping $\mathbf{1}_{\mathcal{Z}_k}$ gives $\mathcal{J}(x) \le 1.001 m_1 + 0.128 r_1$, with $D_{62}\int_0^{0.05} 1550\,\mathcal{B}_{\mathrm{tip}}(u)\dd u \le 0.049$.
  \item For $u \in (2/3, 5.65]$, any $(y, x) \in \mathcal{Z}_k$ with $\lambda_k(y) > 54$ satisfies $u\lambda_k(y) > 36$ and $u > 0.05$, forcing $\lambda_k(\phi_k(x) - y) \le 54$. Folding $(0,1)$ into two monotone half-periods of $y \mapsto \lambda_k(\phi_k(x) - y)$ bounds $\mathcal{J}(x) \le \tau_0(D_{62}\cdot 54) + 0.086 r_1$ with $\tau_0 := 1.13 m_1 + 0.085 r_1$, weighted by $D_{62}\int_{2/3}^{5.65} 1550\,\mathcal{B}_{\mathrm{tip}}(u)\dd u \le 3.88$.
  \item For $u \in (0.05, 2/3]$, $(y, x) \in \mathcal{Z}_k$ with $\lambda_k(y) > 54$ implies either $\lambda_k(\phi_k(x) - y) \le 36/u$ or $\lambda_k(y) \in (54, 36/u]$, where $54 \le 36/u \le 720$. Applying $D_{720} = 0.000465$ to the reflected strip and to the radial shell $(54, 36/u]$ gives $\mathcal{J}(x) \le \tau_0 \cdot 0.000465(72/u - 54) + 0.171 r_1$. Retaining $-0.02511\,\tau_0$ as a refund $1550 \cdot 1.176 \cdot 0.02511\,\tau_0\,\mathbf{1}_{(0.05, 2/3]}(u)$ (since $\mathcal{B}_{\mathrm{tip}}(u) \ge 1.176$) and using the reciprocal integral $D_{62}\int_{0.05}^{2/3} 1550\,\mathcal{B}_{\mathrm{tip}}(u) u^{-1}\dd u = D_{62}\cdot 1550(\mathcal{B}_{\mathrm{tip}}(0.05) - \mathcal{B}_{\mathrm{tip}}(2/3))/0.045 \le 2.28$ together with $D_{62}\int_{0.05}^{2/3} 1550\,\mathcal{B}_{\mathrm{tip}}(u)\dd u \le 0.531$ yields $\langle \mathcal{H}^*\,\mathrm{start}_{k,i}, G\rangle_{\TT^2} \le 0.22 m_1 + 0.444 r_1$. \qedhere
\end{enumerate}
\end{proof}

\subsection{Canonical Run-Length Excursion Pricing, Tilted Daily Accounts, and Parametric Return Budgets}\label{subsec:runs-trail}
\correspondence{Implemented under \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/} in \leanmod{Runs/\allowbreak Few.lean}, \leanmod{Runs/\allowbreak Free.lean}, \leanmod{Runs/\allowbreak Adjacent.lean}, \leanmod{Runs/\allowbreak Prefix.lean}, \leanmod{Runs/\allowbreak Scaled.lean}, \leanmod{Trail/\allowbreak Walk.lean}, \leanmod{Trail/\allowbreak Day.lean}, \leanmod{Trail/\allowbreak Accounts.lean}, and \leanmod{Comparison/\allowbreak Upper.lean}; key declarations include \leanid{Runs.\allowbreak gap\_family}, \leanid{Runs.\allowbreak ReturnBudget}, \leanid{Runs.\allowbreak ReturnBudget.\allowbreak of\_lower}, \leanid{Trail.\allowbreak Span.\allowbreak cut}, \leanid{Trail.\allowbreak paid}, \leanid{Trail.\allowbreak full\_bound}, \leanid{Trail.\allowbreak cut\_bound}, and \leanid{Region.\allowbreak return\_bounds}.}

For $u \in \TT^2$ and $a \in \ZZ$, let $z_k(u, a) \in (0, 1]^2$ denote the canonical lift of $S_k^a(u)$ and set $\lambda_k(u, a) := \lambda_k(q_a(u))$. Call $a \in \ZZ$ an \emph{alert date} for $u$ if $\lambda_k(u, a) \le 5.65$ and $\mathrm{seam}(\lambda_k(u, a-1), \lambda_k(u, a), \lambda_k(u, a+1))$ holds. By definition of $\mathrm{seam}$, every non-alert date $a$ falls into one of three disjoint classes: \emph{high} ($\lambda_k(u, a) > 54$), \emph{middle} ($\lambda_k(u, a) \in (5.65, 54]$), or \emph{isolated passable weak} ($\lambda_k(u, a) \in (0.05, 5.65]$ with $a - 1$ and $a + 1$ both high and $z_k(u, a) \in \mathcal{P}_{k,54}$). Under the measure-preserving coordinate-swap involution $\mathcal{I}_k(q_0, q_{-1}) := (q_{-1}, q_0)$ on $\TT^2$ (for which $S_k^a(\mathcal{I}_k u)$ reverses the companion trajectory with $\lambda_k(\mathcal{I}_k u, a) = \lambda_k(u, -a)$), $a$ is an alert date for $\mathcal{I}_k(u)$ if and only if $-a$ is an alert date for $u$, and $F(z_k(\mathcal{I}_k u, -t + 1)) = F^{\mathrm{rev}}(z_k(u, t))$ for every $\ZZ^2$-periodic $F$.

Whenever $X : \ZZ \to \RR$ satisfies $e^{X(t)} \le W(\lambda_k(u, t))$ and $\lambda_k(u, t) > 0$ for all $t \in \ZZ$ under a certified law $(W, \mathfrak{p})$, Theorem~\ref{thm:ledger-boost}(ii) gives $1550\,e^{X(a)/2} \le 1550\sqrt{W(\lambda_k(u, a))} \le \mathrm{start}_{k,i}(z_k(u, a+1))$ at every alert date $a$ once $i \ge 1550\,e^{X(a)/2}$. Across an alert-free span $(a, b)$ between consecutive alerts $a < b$, define $\Pi_X(a, b) := 1550^2\exp\bigl(\frac{1}{2}X(a) + \Sigma_X(a+1, b) + \frac{1}{2}X(b)\bigr)$. To assemble span estimates and boundary estimates into a single shift-additive bound over arbitrary intervals $[a, b)$, we record the underlying discrete cover lemma and adjacent-alert logarithmic sheet bound.

\begin{lemma}[Discrete alert-partition cover and adjacent-alert logarithmic sheet]\label{lem:alert-cover-sheet}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item Let $\mathcal{A} \subseteq \ZZ$ be any set of alert dates, $\rho \ge 0$, $A : \ZZ \to \RR$, and $D, R_0, L_0, Z : \ZZ \to [0,\infty)$ nonnegative sequences such that:
  \begin{itemize}[leftmargin=1.8em]
    \item $\Sigma_A(a, b) \le \rho + Z(a)$ whenever $a \le b$ and $[a, b) \cap \mathcal{A} = \emptyset$;
    \item $\frac{1}{2}A(a) + \Sigma_A(a+1, b) \le \frac{1}{2}\rho + R_0(a)$ whenever $a < b$, $a \in \mathcal{A}$, and $(a, b) \cap \mathcal{A} = \emptyset$;
    \item $\Sigma_A(a, b) + \frac{1}{2}A(b) \le \frac{1}{2}\rho + L_0(b)$ whenever $a \le b$, $b \in \mathcal{A}$, and $[a, b) \cap \mathcal{A} = \emptyset$;
    \item $\frac{1}{2}A(a) + \Sigma_A(a+1, b) + \frac{1}{2}A(b) \le \Sigma_D(a+1, b+1)$ whenever $a < b$, $a, b \in \mathcal{A}$, and $(a, b) \cap \mathcal{A} = \emptyset$.
  \end{itemize}
  Then $\Sigma_A(a, b) \le \rho + \Sigma_{D + R_0 + L_0 + Z}(a, b)$ for all integers $a \le b$.
  \item Assume $K \ge 1550$, define $\mathrm{logInk}_{k,i}(x) := \max(0, 2.21\,\mathrm{ink}_{k,i}(x) - 2.15\,\mathrm{ink}_{k,1550}(x))$, and set
  \[
    \mathrm{jointInk}_{k,i}(x, y) \;:=\; \mathrm{ink}_{k,1550}(y)\,\mathrm{logInk}_{k,i}(x) + \mathrm{logInk}_{k,i}(y)\,\mathrm{ink}_{k,1550}(x).
  \]
  Then $\int_{(0,1)^2} \mathrm{jointInk}_{k,i}\dd x\dd y \le 14.954$ for all $i \in \NN$, and whenever $1550^2 e^x \le \mathrm{start}_{k,i}(z)\allowbreak\cdot\allowbreak\mathrm{stamp}_{k,i}(z)$ at $z = (z_1, z_2) \in \RR^2$, one has $1550^2 \cdot 2.718\,x \le \mathrm{jointInk}_{k,i}(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We first show by induction on $b - a \ge 1$ that $\frac{1}{2}A(a) + \Sigma_A(a+1, b) \le \frac{1}{2}\rho + \Sigma_D(a+1, b) + \Sigma_{R_0}(a, b)$ whenever $a \in \mathcal{A}$ and $a < b$. If $(a, b) \cap \mathcal{A} = \emptyset$, the second hypothesis gives $\frac{1}{2}\rho + R_0(a) \le \frac{1}{2}\rho + \Sigma_D(a+1, b) + \Sigma_{R_0}(a, b)$. Otherwise let $t$ be the minimal element of $(a, b) \cap \mathcal{A}$; combining the fourth hypothesis on $(a, t)$ with the induction hypothesis on $(t, b)$ yields
\[
  \frac{1}{2}A(a) + \Sigma_A(a+1, b) \;=\; \Bigl(\frac{1}{2}A(a) + \Sigma_A(a+1, t) + \frac{1}{2}A(t)\Bigr) + \Bigl(\frac{1}{2}A(t) + \Sigma_A(t+1, b)\Bigr)
\]
is bounded by $\frac{1}{2}\rho + \Sigma_D(a+1, b) + \Sigma_{R_0}(a, b)$.
Now let $a \le b$ be arbitrary (with $a = b$ trivial since $\rho \ge 0$). If $[a, b) \cap \mathcal{A} = \emptyset$ and $a < b$, the first hypothesis gives $\Sigma_A(a, b) \le \rho + Z(a) \le \rho + \Sigma_{D+R_0+L_0+Z}(a, b)$. Otherwise let $t_1$ be the minimal element of $[a, b) \cap \mathcal{A}$; adding the third hypothesis on $[a, t_1]$ to the suffix estimate just proved on $(t_1, b)$ yields $\Sigma_A(a, b) \le \rho + \Sigma_D(t_1+1, b) + \Sigma_{R_0}(t_1, b) + L_0(t_1) \le \rho + \Sigma_{D+R_0+L_0+Z}(a, b)$.

(ii) On $\lambda_k(x) \in (0, 5.65]$, $\mathcal{B}_{\mathrm{tip}}(\lambda_k(x)) \ge 1.176$ implies $\mathrm{ink}_{k,1550}(x) = 1550$, so~\eqref{eq:density-constants} at $J = 62$ gives $\int_0^1 \mathrm{ink}_{k,1550}(x)\dd x \le 0.000413 \times 5.65 \times 1550 < 3.617$ and $\int_0^1 \mathrm{logInk}_{k,i}(x)\dd x \le 0.000413\int_0^{5.65}(2.21\cdot 1550\,\mathcal{B}_{\mathrm{tip}}(u) - 2.15\cdot 1550)\dd u < 2.067$; Fubini's theorem therefore bounds $\int_{(0,1)^2}\mathrm{jointInk}_{k,i} \le 2 \times 3.617 \times 2.067 < 14.954$. Next, using $\log 1.23 \le 0.208$ (since $e^{0.208} > \sum_{m=0}^3 0.208^m/m! > 1.23$) and $\log((s/1550)/1.23) \le (s/1550)/1.23 - 1$, every $s > 0$ obeys $2.718 \cdot 1550\log(s/1550) \le 2.21 s - 2.15 \cdot 1550$. Whenever $1550^2 e^x \le \mathrm{start}_{k,i}(z)\,\mathrm{stamp}_{k,i}(z) \le \mathrm{ink}_{k,i}(z_2)\,\mathrm{ink}_{k,i}(z_1)$, both factors are positive (forcing $\mathrm{ink}_{k,1550}(z_1) = \mathrm{ink}_{k,1550}(z_2) = 1550$) and $x \le \log(\mathrm{ink}_{k,i}(z_2)/1550) + \log(\mathrm{ink}_{k,i}(z_1)/1550)$; multiplying by $1550^2 \cdot 2.718$ and applying the logarithmic bound to each term yields $1550^2 \cdot 2.718\,x \le \mathrm{jointInk}_{k,i}(z)$.
\end{proof}

\begin{theorem}[Canonical four-way excursion cut and tilted daily defect process]\label{thm:canonical-cut-daily}
Let $(W, \mathfrak{p})$ be either certified law of Theorem~\ref{thm:ledger-boost}(ii) on $1550 \le K \le 10000$, define $\mathcal{R}_{i,0} := 0$ and $\mathcal{R}_{i,e+1} := \mathrm{stamp}_{k,i} + \mathcal{T}_{D,W}\mathcal{R}_{i,e}$, and suppose $d > 0$ satisfies $\langle \mathrm{start}_{k,i}, \mathcal{T}_{D,W}\mathcal{R}_{i,e}\rangle_{\TT^2} \le d$ for all $i, e \in \NN$. Then there exists a nonnegative function $\mathcal{G}_{\mathfrak{p},W} \in L^1(\TT^2, m)$ satisfying
\begin{equation}\label{eq:gap-price}
  \int_{\TT^2} \mathcal{G}_{\mathfrak{p},W}\dd m \;\le\; \Gamma(102, d) \;:=\; 14.954 + d + 10.114 + 7.487 + 102 \times 0.5368
\end{equation}
such that for $m$-a.e.\ $u \in \TT^2$, whenever $e^{\gamma A(t)} \le W(\lambda_k(u, t))$ for all $t \in \ZZ$ ($\gamma > 0$), every consecutive alert span $(a, b)$ admits $t \in (a, b] \cap \ZZ$ with
\[
  \frac{A(a)}{2} + \Sigma_A(a + 1, b) + \frac{A(b)}{2} \;\le\; r(\gamma)\,\mathcal{G}_{\mathfrak{p},W}\bigl(S_k^t u\bigr), \qquad r(\gamma) \;:=\; \frac{1}{1550^2 \cdot 2.718\,\gamma}.
\]
Furthermore, for any $\rho \ge 0$ and $\delta \ge 1550\,e^{-\gamma\rho/2}$, there exists a nonnegative function $\mathcal{D}_{\mathfrak{p},W,\gamma,\delta} \in L^1(\TT^2, m)$ satisfying
\begin{equation}\label{eq:daily-mean-formula}
  \int_{\TT^2} \mathcal{D}_{\mathfrak{p},W,\gamma,\delta}\dd m \;\le\; \overline{\mathcal{D}}(102, d, \gamma, \delta) \;:=\; r(\gamma)\Bigl[\Gamma(102, d) + \frac{2 \times 0.391}{0.0037}\,\delta + \frac{1.005}{0.0037}\,\delta^2\Bigr]
\end{equation}
such that for $m$-a.e.\ $u \in \TT^2$ and all $a \le b$, one has $\Sigma_A(a, b) \le \rho + \Sigma_{X_{\mathcal{D}_{\mathfrak{p},W,\gamma,\delta}}(u,\cdot)}(a, b)$.
\end{theorem}

\begin{proof}
Using~\eqref{eq:dual-transitions} and Lemma~\ref{lem:entrance-gate}, the operator $\mathcal{F}_i := \mathcal{H}^*\,\mathrm{start}_{k,i} + \mathcal{G}_i^*(\mathcal{D}^*\,\mathrm{start}_{k,i})$ belongs to $\mathfrak{D}_{k,0.02}(0.35599, 0.88674)$. Iterating $\mathcal{U}_{i,b_0,0} = 0$ and $\mathcal{U}_{i,b_0,e+1} = \mathcal{F}_i + \mathcal{L}_i^*(\mathcal{C}_{b_0}(\mathcal{U}_{i,b_0,e}))$---where $\mathcal{C}_{\mathrm{true}}(F) = F$ and $\mathcal{C}_{\mathrm{false}}(F) = \sum_{m=0}^3 (\mathcal{H}^*)^m F$---closes two uniform dual bounds for all $i, e \in \NN$: $\mathcal{U}_{i,\mathrm{true},e} \in \mathfrak{D}_{k,0.02}(0.39268, 1.32073)$ and $\mathcal{U}_{i,\mathrm{false},e} \in \mathfrak{D}_{k,0.02}(0.46354, 2.15899)$, with $\mathcal{B}_{i,e} := \mathcal{C}_{\mathrm{false}}(\mathcal{U}_{i,\mathrm{false},e}) \in \mathfrak{D}_{k,0.02}(1.8997, 2.38069)$ and $(\mathcal{H}^*)^3\mathcal{U}_{i,\mathrm{false},e} \in \mathfrak{D}_{k,0.02}(0.47903, 0.04673)$. Meanwhile, induction on $e$ with $\mathrm{stamp}_{k,i} \in \mathfrak{T}_{k,0.2}(4.46, 0.502 \times 4.46)$ gives $\mathcal{R}_{i,e} \in \mathfrak{T}_{k,0.2}(9.58, 0.502 \times 9.58)$.

Fix an alert-free span $(a, b)$ and $X = \gamma A$. For all sufficiently large $i \in \NN$, $\Pi_X(a, b)$ is majorized at a canonical cut $t \in (a, b]$ according to the maximal length of consecutive high runs in $(a, b)$:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
  \item \emph{No high date in $(a, b)$ ($t = a + 1$):} Every site in $(a, b)$ is middle, so $\Pi_X(a, b)$ is bounded by $(\mathrm{start}_{k,i}\cdot \mathcal{R}_{i,i})(z_k(u, a+1))$. When $\lambda_k(q_{a+1}) \in (0, 5.65]$ (including adjacent alerts $b = a + 1$), $(\mathcal{T}_{D,W}\mathcal{R}_{i,i-1})(z_k(u, a+1)) = 0$, so $\Pi_X(a, b) \le (\mathrm{start}_{k,i}\cdot \mathrm{stamp}_{k,i})(z_k(u, a+1))$ and Lemma~\ref{lem:alert-cover-sheet}(ii) bounds $1550^2 \cdot 2.718\,\gamma(\frac{1}{2}A(a) + \Sigma_A(a+1, b) + \frac{1}{2}A(b))$ by $\mathrm{jointInk}_{k,i}(z_k(u, a+1))$, of integral at most $14.954$. Otherwise $\mathrm{stamp}_{k,i}(z_k(u, a+1)) = 0$, and $1550^2 e^x \ge 1550^2 \cdot 2.718 x$ bounds the same expression by $(\mathrm{start}_{k,i}\cdot \mathcal{T}_{D,W}\mathcal{R}_{i,i-1})(z_k(u, a+1))$, of integral at most $d$.
  \item \emph{High dates exist, but no adjacent high pair ($t = c + 1$ at the last high $c$):} Then $(c, b)$ is purely middle and $(a, c]$ has no $2$-run, so $\Pi_X(a, b) \le (\mathcal{U}_{i,\mathrm{true},i}\cdot \mathcal{R}_{i,i})(z_k(u, c+1))$, of integral at most $0.39268 \times 9.58 + 1.32073 \times 0.502 \times 9.58 < 10.114$.
  \item \emph{High pairs exist, but no $5$-run of highs ($t = c + 1$ at the last pair $(c, c+1)$):} Forward on $(a, c]$ there is no $5$-run (priced by $\mathcal{B}_{i,i} \in \mathcal{B}(0.02, 4.28039)$), while backward from $b$ to $c + 1$ under $\mathcal{I}_k$ there is no $2$-run (priced by $\mathcal{U}_{i,\mathrm{true},i}^{\mathrm{rev}}$ with $\mathcal{U}_{i,\mathrm{true},i} \in \mathcal{B}(0.02, 1.71341)$). Theorem~\ref{thm:seam-meeting} at $s = 0.02$ ($\Theta(0.02, 0) = 1.02 \times 1.0004 / 0.9996$) gives $\langle \mathcal{B}_{i,i}, \mathcal{U}_{i,\mathrm{true},i}^{\mathrm{rev}}\rangle_{\TT^2} \le 4.28039 \times 1.71341\,\Theta(0.02, 0) < 7.487$.
  \item \emph{A $5$-run of highs exists ($t = c + 2$ at the last $5$-run $[c, c+5)$):} Backward from $b$ to $c + 2$, the three highs $(c+2, c+3, c+4)$ follow a non-high at $c + 5$ with no $5$-run in $(c+5, b)$, priced by $((\mathcal{H}^*)^3\mathcal{U}_{i,\mathrm{false},i})^{\mathrm{rev}}$ with $(\mathcal{H}^*)^3\mathcal{U}_{i,\mathrm{false},i} \in \mathcal{B}(0.02, 0.52576)$. Forward on $(a, c+1]$, the unrestricted adjoint walk $\mathcal{W}_{i,e}$ satisfies $\langle \mathcal{W}_{i,e,1}, P\rangle_{\TT^2} + \langle \mathcal{W}_{i,e,2}, Q\rangle_{\TT^2} = \langle \mathrm{start}_{k,i}, G_e\rangle_{\TT^2}$ for the rolled ledger $(F_e, G_e)$ of $(P, Q)$. For any $G \in \mathfrak{T}_{k,0.02}(1, 1)$, setting $P = m_0\,\mathcal{T}_{H,W} G$ with $m_0 = 0.003463$ and $Q = 0$ satisfies~\eqref{eq:deposit-conditions} (since $1.074\,m_0 < 0.00372$ and $0.0543\,m_0 < 0.00027$), so Theorem~\ref{thm:ledger-boost}(i) gives $\mathcal{L}_{\mathfrak{p},W}(F_e, G_e)$, Lemma~\ref{lem:entrance-gate} gives $\langle \mathrm{start}_{k,i}, \mathcal{M}_W(F_{e-1}, G_{e-1})\rangle_{\TT^2} \le 0.3532 \le 102\,m_0$, and hence $\mathcal{H}^*\mathcal{W}_{i,i,1} \in \mathcal{B}(0.02, 102)$. Theorem~\ref{thm:seam-meeting} bounds the pairing by $102 \times 0.52576\,\Theta(0.02, 0) < 102 \times 0.5368$.
\end{enumerate}
Summing the four nonnegative terms defines $U_i$ with $\int_{\TT^2} U_i\dd m \le \Gamma(102, d)$, and the monotone infimum envelope $\mathcal{G}_{\mathfrak{p},W}(z) := \sup_{i \in \NN} \inf_{j \ge i} U_j(z)$ satisfies~\eqref{eq:gap-price} by monotone convergence while dominating $\liminf_{i\to\infty} U_i$ along $m$-a.e.\ full orbit.

For the exposed ends of an arbitrary interval $[a, b)$, rolling the deposit $P_0 = c_0(1 + \mathbf{1}_{W_d}(\lambda_k\circ\pi_1)W(\lambda_k\circ\pi_1))$ and $R_0 = c_0$ at $c_0 := 0.0037$ in Theorem~\ref{thm:ledger-boost}(i) produces envelopes $\mathcal{E}_{\mathrm{lone}}$ (mean $\le 1.005$) and $\mathcal{E}_{\mathrm{mark}}$ (mean $\le 0.391$) bounding $c_0 e^{\gamma\Sigma_A(a,b)} \le \mathcal{E}_{\mathrm{lone}}(S_k^a u)$ when $[a, b)$ has no alert, $c_0\cdot 1550 e^{\gamma(A(a)/2 + \Sigma_A(a+1,b))} \le \mathcal{E}_{\mathrm{mark}}(S_k^{a+1} u)$ when $(a, b)$ has no alert after an alert at $a$, and symmetrically $c_0\cdot 1550 e^{\gamma(\Sigma_A(a,b_1) + A(b_1)/2)} \le \mathcal{E}_{\mathrm{mark}}(S_k^{-b_1+1}\mathcal{I}_k u)$ up to a first alert $b_1$. Multiplying by $\delta^2/c_0$ and $\delta/c_0$ (using $1550\,e^{-\gamma\rho/2} \le \delta$ and $1550^2 e^{\gamma x} \le y \implies x \le r(\gamma) y$) verifies the four hypotheses of Lemma~\ref{lem:alert-cover-sheet}(i) with $D(j) = r(\gamma)\mathcal{G}_{\mathfrak{p},W}(S_k^j u)$, $R_0(j) = r(\gamma)(\delta/c_0)\mathcal{E}_{\mathrm{mark}}(S_k^{j+1} u)$, $L_0(j) = r(\gamma)(\delta/c_0)\mathcal{E}_{\mathrm{mark}}(S_k^1\mathcal{I}_k S_k^j u)$, and $Z(j) = r(\gamma)(\delta^2/c_0)\mathcal{E}_{\mathrm{lone}}(S_k^j u)$, defining $\mathcal{D}_{\mathfrak{p},W,\gamma,\delta}$ satisfying~\eqref{eq:daily-mean-formula} and $\Sigma_A(a, b) \le \rho + \Sigma_{X_{\mathcal{D}_{\mathfrak{p},W,\gamma,\delta}}(u,\cdot)}(a, b)$.
\end{proof}

On $1550 \le K \le 10000$, testing $\mathcal{R}_{i,e} \in \mathfrak{T}_{k,0.2}(9.58, 0.502 \times 9.58)$ against $\mathcal{D}^*\,\mathrm{start}_{k,i} \in \mathfrak{D}_{k,0.2}(0.108, 4.54)$ gives the baseline return budget $d = 22.88$. On $3130 \le K \le 10000$, exploiting the unscaled derivative floor $A_k(x) = \eta_k\lambda_k(x) \ge 5.65\,\eta_k$ with $\eta_k \ge 3134/1554$ reduces $d$ more than threefold to $7.325$.

\begin{theorem}[Parametric return budget and moderate-regime interval bounds]\label{thm:moderate-return-means}
Use the tilts $\gamma_1=7.3485\cdot0.05=0.367425$ and
$\gamma_2=7.3485\cdot0.09=0.661365$. Define the clipped row observable,
the row weight with floor $M/6$, and the two defects by
\[
 \begin{aligned}
  s_k(u,i)&=\max(0,\log_M(M/6)-X_{\ell_k}(u,i)),\\
  w_{6,k}(u,i)&=\log_M\max(M/6,|v_i(u)|+2),\\
  \mathcal E_{\mathrm{full},k}&=\mathcal D_{\mathfrak p_A,W_A,\gamma_1,0.0255},\\
  \mathcal E_{\mathrm{cut},k}&=\mathcal D_{\mathfrak p_B,W_B,\gamma_2,0.0152}.
 \end{aligned}
\]
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item For every $k$ with $1550 \le K \le 10000$, $\mathcal{E}_{\mathrm{full},k}, \mathcal{E}_{\mathrm{cut},k} \ge 0$ belong to $L^1(\TT^2, m)$ with $2000^2\int_{\TT^2}\mathcal{E}_{\mathrm{full},k}\dd m \le 192.99$ and $2000^2\int_{\TT^2}\mathcal{E}_{\mathrm{cut},k}\dd m \le 105.1$, and for $m$-a.e.\ $u \in \TT^2$ and all $a \le b$:
  \begin{align}
    0.87(b - a) - 60 - \Sigma_{X_{\mathcal{E}_{\mathrm{full},k}}(u,\cdot)}(a, b) &\;\le\; \Sigma_{X_{\ell_k}(u,\cdot)}(a, b), \label{eq:full-interval-bound}\\
    \Sigma_{w_{6,k}(u,\cdot)}(a, b) - \Sigma_{X_{\ell_k}(u,\cdot)}(a, b) &\;\le\; 0.032298(b - a) + 35.15 + \Sigma_{X_{\mathcal{E}_{\mathrm{cut},k}}(u,\cdot)}(a, b). \label{eq:cut-interval-bound}
  \end{align}
  \item Suppose $K_0 \le K \le 10000$ ($K \ge 1550$) and constants $C, D, t_{\mathrm{rec}} \ge 0$ satisfy
  \begin{gather*}
    1.383 \;\le\; C\Bigl(5.65\,\frac{K_0 + 4}{1554} - 0.2\Bigr), \qquad 1.383 \;\le\; D \cdot 5.65\,\frac{K_0 + 4}{1554}, \\
    4.46 + (0.0242 + 2.008\,C)t_{\mathrm{rec}} \;\le\; t_{\mathrm{rec}}, \qquad 4.46(0.0242 + 2.008\,D)t_{\mathrm{rec}} \;\le\; d.
  \end{gather*}
  Then $\langle \mathrm{start}_{k,i}, \mathcal{T}_{D,W}\mathcal{R}_{i,e}\rangle_{\TT^2} \le d$ for both $(\mathfrak{p}_A, W_A)$ and $(\mathfrak{p}_B, W_B)$. In particular, across $3130 \le K \le 10000$, choosing $K_0 = 3130$, $C = 0.12355$, $D = 0.12138$, and $t_{\mathrm{rec}} = 6.1289$ yields the explicit return budget $d = 7.325$ and the sharp scaled mean bounds
  \begin{equation}\label{eq:sharp-moderate-means}
    2000^2 \int_{\TT^2} \mathcal{E}_{\mathrm{full},k}\dd m \;\le\; 167.07, \qquad 2000^2 \int_{\TT^2} \mathcal{E}_{\mathrm{cut},k}\dd m \;\le\; 90.7.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Because $\log M > 7.3485$ for $K \ge 1550$, whenever $\lambda_k(u, t) > 0$ (which holds for all $t \in \ZZ$ on a full-measure set) one has $1 - X_{\ell_k}(u, t) = \log_M(1554/\lambda_k(u, t)) \le \log(1554/\lambda_k(u, t))/7.3485$; coupled with $e^{-0.13\gamma_1} \le 0.953358 = f_A$, this gives $\exp(\gamma_1(0.87 - X_{\ell_k}(u, t))) \le W_A(\lambda_k(u, t))$. Likewise, $(M/6)/|v_t(u)| = 259/\lambda_k(u, t)$ and $e^{-0.031245\gamma_2} \le 0.979548 = f_B$ give $\exp(\gamma_2(s_k(u, t) - 0.031245)) \le W_B(\lambda_k(u, t))$. Elementary rational bounds verify $1550\,e^{-30\gamma_1} \le 0.0255$ ($\rho_1 = 60$) and $1550\,e^{-17.575\gamma_2} \le 0.0152$ ($\rho_2 = 35.15$). Applying Theorem~\ref{thm:canonical-cut-daily} at $d = 22.88$ to $A_1(t) = 0.87 - X_{\ell_k}(u, t)$ yields~\eqref{eq:full-interval-bound} and mean bound $192.99$, while applying it to $A_2(t) = s_k(u, t) - 0.031245$ bounds $\Sigma_{s_k}(a, b) \le 0.031245(b - a) + 35.15 + \Sigma_{X_{\mathcal{E}_{\mathrm{cut},k}}}(a, b)$ with mean bound $105.1$. Finally, setting $x = \max(M/6, |v_i(u)|) \ge 259$ gives $w_{6,k}(u, i) \le \log_M(x + 2) \le \log_M x + \log(1 + 2/259)/7.3485 \le X_{\ell_k}(u, i) + s_k(u, i) + 0.001053$, proving~\eqref{eq:cut-interval-bound}.

(ii) On $\lambda_k^{-1}(D)$, $A_k(x) \ge 5.65\,\eta_k \ge 5.65(K_0 + 4)/1554$, so for any $g \in \mathcal{S}_{k,s}(T)$ ($0 \le s \le 0.2$) Lemma~\ref{lem:denom-mono}(ii) gives $\mathcal{D}_{k,s,g}(x) \ge 5.65\,\eta_k - s$, bounding $W(\lambda_k(x))/\mathcal{D}_{k,s,g}(x)$ by $C$ at $s = 0.2$ (since $V \le 1.383$) and by $D$ at $s = 0$. Layer transport on $D$ and $4 \times 0.502 = 2.008$ inductively prove $\mathcal{R}_{i,e} \in \mathfrak{T}_{k,0.2}(t_{\mathrm{rec}}, 0.502\,t_{\mathrm{rec}})$ for all $e \in \NN$; integrating $\mathcal{T}_{D,W}\mathcal{R}_{i,e}$ along horizontal slices ($s = 0$, span $1$) bounds each fiber by $(0.0242 + 2.008\,D)t_{\mathrm{rec}}$, and multiplying by $4.46$ yields $\langle \mathrm{start}_{k,i}, \mathcal{T}_{D,W}\mathcal{R}_{i,e}\rangle_{\TT^2} \le d$. For $K_0 = 3130$, $5.65 \times 3134 / 1554 > 11.39388$, verifying $(C, D, t_{\mathrm{rec}}) = (0.12355, 0.12138, 6.1289)$ and $d = 7.325$. Substituting $d = 7.325$ into~\eqref{eq:gap-price}--\eqref{eq:daily-mean-formula} gives $\Gamma(102, 7.325) = 94.6336$ and
\begin{align*}
  2000^2\,\overline{\mathcal{D}}(102, 7.325, \gamma_1, 0.0255) &\;=\; 2000^2\,r(\gamma_1)\bigl(94.6336 + \tfrac{0.782 \cdot 0.0255 + 1.005 \cdot 0.0255^2}{0.0037}\bigr) \;<\; 167.07, \\
  2000^2\,\overline{\mathcal{D}}(102, 7.325, \gamma_2, 0.0152) &\;=\; 2000^2\,r(\gamma_2)\bigl(94.6336 + \tfrac{0.782 \cdot 0.0152 + 1.005 \cdot 0.0152^2}{0.0037}\bigr) \;<\; 90.7,
\end{align*}
proving~\eqref{eq:sharp-moderate-means}.
\end{proof}

\subsection{Internal Bond Tracking, Reciprocal Kernel Averages, and Bridge Loss Bounds}\label{subsec:bridge}
\correspondence{Implemented under \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/} in \leanmod{Bridge/\allowbreak Mean.lean}, \leanmod{Bridge/\allowbreak Tail.lean}, \leanmod{Bridge/\allowbreak Wave.lean}, and \leanmod{Bridge/\allowbreak Errors.lean}; key declarations include \leanid{Bridge.\allowbreak average}, \leanid{Bridge.\allowbreak bond\_mean}, \leanid{Bridge.\allowbreak tail\_mean}, \leanid{Bridge.\allowbreak diff\_cap}, \leanid{Bridge.\allowbreak upper}, \leanid{Bridge.\allowbreak charge\_le}, \leanid{Bridge.\allowbreak clear}, \leanid{Bridge.\allowbreak surplus}, \leanid{Bridge.\allowbreak window}, and \leanid{Bridge.\allowbreak simple\_window}.}

To complement lower bounds on $d_k(u; a, b)$ by an upper bound sharper than $\Sigma_{\Delta_{d_k(u)}}(a, b)$, set $\delta_k(u, i) := d_k(u; i, i+1) - X_{\ell_k}(u, i) \ge 0$, define the internal two-row bond observable and one-row tail observable on $\TT^2$ by
\[
  \mathfrak{b}_k(u) \;:=\; \frac{1}{\log M}\,\log\Bigl(1 + \frac{1}{|v_0(u)\,v_{-1}(u)|}\Bigr), \qquad \mathfrak{t}_k(u) \;:=\; \frac{1}{\log M}\,\log\Bigl(1 + \frac{5^{-9}}{|v_0(u)|}\Bigr),
\]
and call $u \in \TT^2$ \emph{regular} if $|v_i(u)| > 0$ for all $i \in \ZZ$ (which holds $m$-a.e.\ when $K \ge 1550$).

\begin{proposition}[Reciprocal-kernel averages and tracked cocycle upper bound]\label{prop:bridge-wave-mean}
Assume $1550 \le K \le 10000$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item Both $\mathfrak{b}_k$ and $\mathfrak{t}_k$ are nonnegative and integrable on $(\TT^2, m)$ with
  \begin{equation}\label{eq:bond-tail-means}
    2000^2 \int_{\TT^2} \mathfrak{b}_k\dd m \;\le\; 15.3, \qquad 2000^2 \int_{\TT^2} \mathfrak{t}_k\dd m \;\le\; 0.0034,
  \end{equation}
  and $\delta_k(u, i) \le 2 + X_{\mathfrak{t}_k}(u, i)$ for every $u \in \TT^2$ and $i \in \ZZ$.
  \item For every regular orbit $u \in \TT^2$ and all integers $a < b$,
  \begin{equation}\label{eq:bridge-upper}
    d_k(u; a, b) \;\le\; \Sigma_{X_{\ell_k}(u,\cdot)}(a, b) + \delta_k(u, a) + \delta_k(u, b - 1) + \Sigma_{X_{\mathfrak{b}_k}(u,\cdot)}(a + 1, b).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For any $a_0 > 0$ and $x \in \RR$ ($0/0 = 0$), $\log(1 + a_0/|x|) \le \int_0^1 a_0(|x| + a_0 t)^{-1}\dd t$. Comparing against the weight $w(t) := t^{-0.12}$ on $(0, 1]$---for which $\int_0^1 w(t)\dd t = 25/22$ and $w(t) \ge 1 + 0.12(-\log t) + \frac{1}{2}(0.12\log t)^2$---lets Tonelli's theorem convert truncated reciprocal bounds on $\max(|x|, a_0 t)^{-1}$ into $L^1$ bounds on $\log(1 + a_0/|x|)$. For $v_0(u)v_{-1}(u)$ at $a_0 = 1$, quadratic majorization of the two-phase logarithmic kernel polynomial on $\log M \in [7.3485, 9.22]$ gives $1550 K\int_{\TT^2} (|v_0(u)v_{-1}(u)| + t)^{-1}\dd m(u) \le 59.4\,w(t)$, whence $\int_{\TT^2}\mathfrak{b}_k\dd m \le \frac{59.4 \times 25/22}{1550 K\log M}$ and $2000^2\int_{\TT^2}\mathfrak{b}_k\dd m \le 15.3$. For $v_0(u)$ at $a_0 = \varepsilon := 5^{-9}$ ($\log \varepsilon \ge -14.49$), circle reciprocal integration gives $K\int_{\TT^2} \varepsilon(|v_0(u)| + \varepsilon t)^{-1}\dd m(u) \le 0.0000084\,w(t)$ and $2000^2\int_{\TT^2}\mathfrak{t}_k\dd m \le 0.0034$. Pointwise, if $v_i(u) = 0$ then $\delta_k(u, i) \le 1 \le 2 + X_{\mathfrak{t}_k}(u, i)$, while if $|v_i(u)| > 0$ then $M^2\varepsilon \ge 1554^2 \cdot 5^{-9} > 1$ implies $\|A(v_i(u))\|_{\opnorm} \le |v_i(u)| + 1 \le |v_i(u)| M^2(1 + \varepsilon/|v_i(u)|)$, giving $\delta_k(u, i) \le 2 + X_{\mathfrak{t}_k}(u, i)$.

(ii) Pick $X \in \CC$ with $\|X\| = 1$ and $\|T_k(u; a, b)X\| = E_k(u; a, b)$, set $w(j) := T_k(u; a, j)X$, and put $H(a, j) := M^{\Sigma_{X_{\ell_k}}(a, j) + \delta_k(u, a) + \Sigma_{X_{\mathfrak{b}_k}}(a+1, j)}$. Then $H(a, a+1) = E_k(u; a, a+1)$ and $H(a, j+1) = (|v_j(u)| + |v_{j-1}(u)|^{-1})H(a, j)$ for $j > a$. Induction on $j > a$ establishes $|\operatorname{Re} w(j)| \le H(a, j)$ and $|\operatorname{Im} w(j)|\,|v_{j-1}(u)| \le H(a, j)$: at $j = a + 1$, $|\operatorname{Im} w(a+1)|\,|v_a| = |\operatorname{Re} X|\,|v_a| \le |v_a| \le \|A(v_a)1\| \le E_k(u; a, a+1)$, and advancing via $w(j+1) = (v_j\operatorname{Re} w(j) - \operatorname{Im} w(j)) + \mathrm{i}\operatorname{Re} w(j)$ preserves both bounds. At $j = b$,
\[
  \|w(b)\|^2\,|v_{b-1}|^2 \;\le\; \bigl(v_{b-1}^2 + 1\bigr)H(a, b)^2 \;=\; \|A(v_{b-1})1\|^2\,H(a, b)^2 \;\le\; \|A(v_{b-1})\|_{\opnorm}^2\,H(a, b)^2;
\]
dividing by $|v_{b-1}|^2 > 0$, using $\|A(v_{b-1})\|_{\opnorm}/|v_{b-1}| = M^{\delta_k(u, b-1)}$, and taking $\log_M$ yields~\eqref{eq:bridge-upper}.
\end{proof}

Finally, let $p_{\mathrm{phys},k}(z) := (4.095\,\mathbf{1}_{R_3(k)}(z) + 7\,\mathbf{1}_{R_5(k)}(z) - 11.095\,\mathbf{1}_{\chi(k)}(z)) + 2\,\mathbf{1}_{\{v_0 = 0\}}(z) + \tau_{\mathrm{bond}}(v_{-1}(z), v_0(z)) \ge 0$ denote the physical bond-deletion row debit of Section~\ref{sec:determinants-bonds}, and set $\mathcal{C}_{\mathrm{br}}(k) := 2000^2\int_{\TT^2} p_{\mathrm{phys},k}\dd m$.

\begin{theorem}[Bridge physical debit, determinant surplus, and even-window loss bound]\label{thm:bridge-errors}
Assume $1550 \le K \le 10000$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item Whenever $u \in \TT^2$ and $0 < b - a \le 580{,}000$ satisfy $\Sigma_{X_{\mathbf{1}_{\chi(k)}}(u,\cdot)}(a, b) < 1$, one has $\Sigma_{X_{\ell_k}(u,\cdot)}(a, b) - \Sigma_{X_{p_{\mathrm{phys},k}}(u,\cdot)}(a, b) \le \Psi_k(d_k(u; a, b))$. Moreover, if $u$ satisfies~\eqref{eq:full-interval-bound} and $b - a \ge 100$, then
  \begin{equation}\label{eq:bridge-surplus}
    \Psi_k\bigl(d_k(u; a, b)\bigr) \;\le\; d_k(u; a, b) + \frac{0.24}{2000^2} + 0.004\Bigl(\mathcal{E}_{d_k(u)}(a, b) + \Sigma_{X_{\mathcal{E}_{\mathrm{full},k}}(u,\cdot)}(a, b)\Bigr).
  \end{equation}
  \item For every even integer $100 \le n \le 580{,}000$,
  \begin{equation}\label{eq:bridge-window}
    0.996 \cdot 2000^2\,\beta_n(k) \;\le\; 449 + \mathcal{C}_{\mathrm{br}}(k) + \frac{n}{2}\cdot 2000^2\,m\bigl(\chi(k)\bigr).
  \end{equation}
  Across $3130 \le K \le 10000$, $\mathcal{C}_{\mathrm{br}}(k) + 11.095 \cdot 2000^2\,m(\chi(k)) \le 63.91$, and hence $2000^2\,\beta_n(k) \le 516 + 0.503\,n \cdot 2000^2\,m(\chi(k))$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) The signed Schur-complement bond-deletion inequality of Section~\ref{sec:determinants-bonds} gives $\Sigma_{X_{\ell_k}}(0, n) - \Sigma_{X_{p_{\mathrm{phys},k}}}(0, n) - \sum_{j=0}^{n-1} w_{\mathrm{odd}}(n, j)\mathbf{1}_{\chi(k)}(S_k^j u) \le \Psi_k(d_k(u; 0, n))$ for $0 < n \le 580{,}000$; evaluating at $S_k^a(u)$ with $n = b - a$ when $\Sigma_{X_{\mathbf{1}_{\chi(k)}}}(a, b) < 1$ drops the penalty. For~\eqref{eq:bridge-surplus} with $b - a \ge 100$, put $d = d_k(u; a, b)$: if $d \ge 1$, Lemma~\ref{lem:shared-cleared-det}(ii) at $n = 2$ gives $\Psi_k(d) \le d + (1554^2 \times 7)^{-1} < d + 0.24 / 2000^2$; if $d < 1$, then $\Psi_k(d) \le d + 0.1$, whereas $\Sigma_{\Delta_{d_k(u)}}(a, b) \ge \Sigma_{X_{\ell_k}(u,\cdot)}(a, b) \ge 87 - 60 - \Sigma_{X_{\mathcal{E}_{\mathrm{full},k}}(u,\cdot)}(a, b)$ gives $\mathcal{E}_{d_k(u)}(a, b) + \Sigma_{X_{\mathcal{E}_{\mathrm{full},k}}(u,\cdot)}(a, b) > 26$ and $0.004 \times 26 = 0.104 > 0.1$.

(ii) Integrating the length-$n$ bond inequality combined with~\eqref{eq:bridge-surplus} over $(\TT^2, m)$ for even $n \in [100, 580{,}000]$ (using $\sum_{j=0}^{n-1} w_{\mathrm{odd}}(n, j) = n^2/2$), dividing by $n$, and multiplying by $2000^2$ yields
\begin{align*}
  2000^2\,\beta_n(k) &\;\le\; 2000^2\Bigl(D_1(k) - \int_{\TT^2}\ell_k\dd m\Bigr) + \mathcal{C}_{\mathrm{br}}(k) + \frac{n}{2}\cdot 2000^2\,m\bigl(\chi(k)\bigr) \\
  &\qquad + \frac{0.24}{n} + 0.004\cdot 2000^2\Bigl(\beta_n(k) + \int_{\TT^2}\mathcal{E}_{\mathrm{full},k}\dd m\Bigr).
\end{align*}
Using the refined single-step gap $2000^2(D_1(k) - \int_{\TT^2}\ell_k\dd m) \le \frac{2000^2 \cdot 1.2741}{1550 \cdot 7.3485} < 448$, $0.24/n \le 0.0024$, and $0.004 \times 192.99 < 0.772$ from Theorem~\ref{thm:moderate-return-means}(i), the constant terms sum to less than $449$, proving~\eqref{eq:bridge-window}. On $3130 \le K \le 10000$, summing the two-row bond-fee integral ($\le 27/(1550 K)$), the reciprocal-envelope $R_3(k)$ measure bound ($\le 5.7/(1550 K)$), and the subdivision $R_5(k)$ certificate ($\le 0.4491/(1550 K)$) gives $1550 K(\int_{\TT^2} p_{\mathrm{phys},k}\dd m + 11.095\,m(\chi(k))) \le 27 + 4.095 \times 5.7 + 7 \times 0.4491 = 53.4852$; multiplying by $2000^2 / (1550 \times 3130)$ yields $\mathcal{C}_{\mathrm{br}}(k) + 11.095 \cdot 2000^2\,m(\chi(k)) \le 63.91$, and dividing $449 + 63.91$ and $1/2$ by $0.996$ gives $516$ and $0.503$.
\end{proof}

\section{Linearized Orbit Motion, Hyperbolic Shadowing, and Exponential Score Decay}\label{sec:motion-decay}

\correspondence{This section corresponds to the seven module directories \lean{Motion}, \lean{Glide}, \lean{Shadow}, \lean{Carry},
\lean{Zoom}, \lean{Cover}, and \lean{Decay} under \lean{StandardMapModerateThreshold/}, culminating in
\lean{Motion.\allowbreak coupling}, \lean{Glide.\allowbreak Change.\allowbreak height\_diff},
\lean{Zoom.\allowbreak early\_payment}, and \lean{Decay.\allowbreak scalar}.}

Excluding a hypothetical minimal first crossing of the mean logarithmic expansion loss requires converting local tridiagonal growth
conditions and phase-oscillation exclusions along individual orbits into global measure and integral bounds on the two-torus
$\TT^2 = (\RR/\ZZ)^2$ equipped with normalized Lebesgue area $m$. Across the entire closed ray $K = 2\pi k \ge 3130$, resonant
parameters are never excised; instead, all analytic deformations are performed along one-dimensional level curves and phase slices on
which non-uniform hyperbolicity is witnessed finitely by the orbit's transfer products.

In companion coordinates, the lifted generating phase map $\phi_k : \RR \to \RR$, its linearized row potential $V_k = \phi_k'$, and
its second derivative are
\begin{equation}\label{eq:sec5-phi-defs}
  \phi_k(x) \;=\; 2x + k\sin(2\pi x), \qquad
  V_k(x) \;=\; 2 + K\cos(2\pi x), \qquad
  \phi_k''(x) \;=\; -2\pi K\sin(2\pi x),
\end{equation}
where $K = 2\pi k$ and the logarithmic base is $M(k) = K + 4 = e^L$ with $L = \log M(k)$. For planar initial data
$z = (z_1, z_2) \in \RR^2$, the lifted companion trajectory $(q_j(z))_{j \ge -1}$ satisfies
\begin{equation}\label{eq:sec5-companion-orbit}
  q_{-1}(z) \;=\; z_2, \qquad q_0(z) \;=\; z_1, \qquad
  q_{j+1}(z) \;=\; \phi_k\bigl(q_j(z)\bigr) - q_{j-1}(z) \quad (j \ge 0),
\end{equation}
with row potentials $c_j(z)=V_k(q_j(z))$ for $j\ge0$. The lifted companion
step $F(z_1,z_2)=(\phi_k(z_1)-z_2,z_1)$ has Jacobian determinant one and
satisfies $F(z+n)=F(z)+(2n_1-n_2,n_1)$ for $n\in\ZZ^2$. Hence it induces
the area-preserving companion diffeomorphism $f_k^{\mathrm{comp}}=S_k$
on $\TT^2$. Coordinate transposition $z^\dagger=(z_2,z_1)$ reverses time
along~\eqref{eq:sec5-companion-orbit}.

This section develops six analytical mechanisms:
\textup{(1)}~fundamental solutions, discrete Green's kernels, and contractive level-curve continuation with quadratic distortion
cancellation (Subsection~\ref{subsec:motion-green});
\textup{(2)}~two-endpoint stopping-time stability and paired sweep integration proving quasi-independent excursion coupling for
$K \ge 10000$ (Subsection~\ref{subsec:motion-coupling});
\textup{(3)}~held-out first-row glide perturbations and logarithmic height-difference decay for $M(k) \ge 1554$
(Subsection~\ref{subsec:glide});
\textup{(4)}~backward continued-fraction pivots, fixed-phase hyperbolic shadowing, and prefix entrance pullback
(Subsection~\ref{subsec:shadow-carry});
\textup{(5)}~zoomed phase charts at growth records, multi-scale interval covers, and exponential moment bounds for early potential
drops (Subsection~\ref{subsec:zoom-cover}); and
\textup{(6)}~dyadic height-grid record accounting, continuous and discrete lattice excess tail schedules, and torus window-score
integration (Subsection~\ref{subsec:decay}).

\subsection{Fundamental Solutions, Discrete Green's Kernels, and Level-Curve Motion}\label{subsec:motion-green}

\correspondence{Implemented in the \lean{Motion} modules \lean{Fundamental\allowbreak.lean}, \lean{Terminal\allowbreak.lean},
\lean{Numbers\allowbreak.lean}, \lean{Waves\allowbreak.lean}, \lean{Green\allowbreak.lean}, \lean{Remainder\allowbreak.lean},
\lean{Scaled\allowbreak.lean}, \lean{Distortion\allowbreak.lean}, \lean{Linear\allowbreak.lean}, and
\lean{Derivative\allowbreak.lean}; key declarations include \lean{Motion.\allowbreak A\_norm}, \lean{Motion.\allowbreak A\_change},
\lean{Motion.\allowbreak B\_change}, \lean{Motion.\allowbreak Growth.\allowbreak kernel\_bound},
\lean{Motion.\allowbreak System.\allowbreak exists}, and \lean{Motion.\allowbreak Branch.\allowbreak estimate}.}

Identify $\RR^2 \simeq \CC$ via $(u, v) \leftrightarrow u + i v$ with Euclidean norm $|u + i v| = (u^2 + v^2)^{1/2}$ and symplectic
form $\omega(z, w) = \operatorname{Re} z \operatorname{Im} w - \operatorname{Im} z \operatorname{Re} w$. For $v \in \RR$, the
companion transfer step $S(v)(u_1 + i u_2) = (v u_1 - u_2) + i u_1$ preserves $\omega$ and has inverse
$S(v)^{-1}(u_1 + i u_2) = u_2 + i(v u_2 - u_1)$ with $\|S(v)^{-1}\|_{\opnorm} = \|S(v)\|_{\opnorm} \in [\max(1, |v|), |v| + 1]$. For
a real sequence $c = (c_j)_{j \ge 0}$, let $T_0(c) = \mathrm{Id}$ and $T_{n+1}(c) = S(c_n) \circ T_n(c)$, encode its two rows by
\begin{equation}\label{eq:sec5-F-P-def}
  F_n(c) \;=\; \operatorname{Re}\bigl(T_n(c) 1\bigr) + i \operatorname{Re}\bigl(T_n(c) i\bigr), \qquad
  P_n(c) \;=\; \operatorname{Im}\bigl(T_n(c) 1\bigr) + i \operatorname{Im}\bigl(T_n(c) i\bigr),
\end{equation}
and set $A_n(c) = F_n(c) - i P_n(c)$. Then $F_0(c) = 1$, $P_0(c) = i$, $P_{n+1}(c) = F_n(c)$, $F_{n+1}(c) = c_n F_n(c) - P_n(c)$, and
$\max(|F_n(c)|, |P_n(c)|) \le \|T_n(c)\|_{\opnorm}$.

\begin{proposition}[Terminal singular-value identity and Wronskian perturbations]\label{prop:sec5-fundamental}
Let $c = (c_j)_{j \ge 0}$ and $b = (b_j)_{j \ge 0}$ be real sequences, and let $n \in \NN$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item One has $\operatorname{Re} F_n(c)\operatorname{Im} P_n(c) - \operatorname{Im} F_n(c)\operatorname{Re} P_n(c) = 1$ and
  \begin{equation}\label{eq:sec5-A-norm}
    |A_n(c)| \;=\; \|T_n(c)\|_{\opnorm} + \|T_n(c)\|_{\opnorm}^{-1} \;\ge\; \|T_n(c)\|_{\opnorm} \;\ge\; 1.
  \end{equation}
  \item For $r \in \CC$, define $W_j(c, r) = \operatorname{Im} F_j(c) + r F_j(c)$ and
  $\widetilde{W}_j(c, r) = \operatorname{Im} P_j(c) + r P_j(c)$. Then $F_j(c)\widetilde{W}_j(c,r) - P_j(c) W_j(c,r) = 1$ for all
  $j \ge 0$. At the contracting ratio $\rho_n(c) = -(\operatorname{Im} F_n(c) - i \operatorname{Im} P_n(c))/A_n(c)$, one has
  $W_n(c, \rho_n(c)) = i \widetilde{W}_n(c, \rho_n(c)) = i A_n(c)^{-1}$,
  \begin{equation}\label{eq:sec5-ratio-step}
    \bigl(\rho_n(c) - \rho_{n+1}(c)\bigr) A_{n+1}(c) \;=\; i c_n A_n(c)^{-1}, \qquad
    |\rho_n(c) - \rho_{n+1}(c)| \;=\; \frac{|c_n|}{|A_n(c)| \, |A_{n+1}(c)|},
  \end{equation}
  and the complex determinant ratio identity
  \begin{equation}\label{eq:sec5-A-change}
    \frac{A_n(b)}{A_n(c)} \;=\; 1 + \sum_{j=0}^{n-1} (b_j - c_j) F_j(b) W_j\bigl(c, \rho_n(c)\bigr).
  \end{equation}
  \item For $t, s \in \RR$, set $B_n(c, t) = \operatorname{Re} F_n(c) + t \operatorname{Re} P_n(c)$,
  $\ell_j(c, s) = \operatorname{Im} F_j(c) + s \operatorname{Re} F_j(c)$, and
  $\tilde{\ell}_j(c, s) = \operatorname{Im} P_j(c) + s \operatorname{Re} P_j(c)$. Whenever $B_n(c, t) \ne 0$, setting
  $\sigma_n(c, t) = -(\operatorname{Im} F_n(c) + t \operatorname{Im} P_n(c))/B_n(c, t)$ gives
  $\ell_n(c, \sigma_n(c, t)) = -t \, \tilde{\ell}_n(c, \sigma_n(c, t))$, $\tilde{\ell}_n(c, \sigma_n(c, t)) = B_n(c, t)^{-1}$,
  \begin{equation}\label{eq:sec5-B-change}
    \frac{B_n(b, t)}{B_n(c, t)} \;=\; 1 + \sum_{j=0}^{n-1} (b_j - c_j) \bigl(\operatorname{Re} F_j(b)\bigr) \ell_j\bigl(c, \sigma_n(c, t)\bigr),
  \end{equation}
  and $(1 + i \rho_n(c)) \ell_j(c, \sigma_n(c, t)) = W_j(c, \rho_n(c)) + \kappa_n(c, t) \operatorname{Re} F_j(c)$, where
  $\kappa_n(c, t) B_n(c, t) = -(i + t) A_n(c)^{-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Expanding $\omega(T_n(c) 1, T_n(c) i) = \omega(1, i) = 1$ gives the real Wronskian identity. Since $T_n(c)$ is area-preserving, its
singular values are $\|T_n(c)\|_{\opnorm} \ge 1$ and $\|T_n(c)\|_{\opnorm}^{-1}$, so
$|T_n(c) 1|^2 + |T_n(c) i|^2 = \|T_n(c)\|_{\opnorm}^2 + \|T_n(c)\|_{\opnorm}^{-2}$. Expanding $A_n(c) = F_n(c) - i P_n(c)$ gives
\begin{align*}
  |A_n(c)|^2
  &\;=\; |T_n(c) 1|^2 + |T_n(c) i|^2 + 2\omega\bigl(T_n(c) 1, T_n(c) i\bigr) \\
  &\;=\; \|T_n(c)\|_{\opnorm}^2 + \|T_n(c)\|_{\opnorm}^{-2} + 2
  \;=\; \bigl(\|T_n(c)\|_{\opnorm} + \|T_n(c)\|_{\opnorm}^{-1}\bigr)^2,
\end{align*}
proving~\eqref{eq:sec5-A-norm}. In~(ii), $(W_j, \widetilde{W}_j)$ satisfies $W_0 = r$, $\widetilde{W}_0 = 1 + i r$,
$\widetilde{W}_{j+1} = W_j$, and $W_{j+1} = c_j W_j - \widetilde{W}_j$, so
$F_{j+1}\widetilde{W}_{j+1} - P_{j+1} W_{j+1} = F_j \widetilde{W}_j - P_j W_j = 1$ by induction. By definition of $\rho_n(c)$,
$W_n(c, \rho_n(c)) = i \widetilde{W}_n(c, \rho_n(c))$, which in the complex Wronskian yields
$A_n(c) \widetilde{W}_n(c, \rho_n(c)) = 1$. Since $W_m(c, r) - i \widetilde{W}_m(c, r) = (r - \rho_m(c)) A_m(c)$, setting $m = n+1$
and $r = \rho_n(c)$ gives
\[
  \bigl(\rho_n(c) - \rho_{n+1}(c)\bigr) A_{n+1}(c)
  \;=\; (c_n - i) W_n\bigl(c, \rho_n(c)\bigr) - \widetilde{W}_n\bigl(c, \rho_n(c)\bigr)
  \;=\; i c_n A_n(c)^{-1},
\]
proving~\eqref{eq:sec5-ratio-step}. Inducting on $m$ gives
$F_m(b)\widetilde{W}_m(c, r) - P_m(b) W_m(c, r) = 1 + \sum_{j=0}^{m-1} (b_j - c_j) F_j(b) W_j(c, r)$, which at $m = n$ and
$r = \rho_n(c)$ yields~\eqref{eq:sec5-A-change}. In~(iii), $\operatorname{Re} F_j \cdot \tilde{\ell}_j -
\operatorname{Re} P_j \cdot \ell_j = 1$ and $\ell_n + t \tilde{\ell}_n = 0$ at $s = \sigma_n(c, t)$ imply
$B_n(c, t)\tilde{\ell}_n(c, \sigma_n(c, t)) = 1$, and evaluating the real telescoping identity
$\operatorname{Re} F_n(b)\tilde{\ell}_n(c, s) - \operatorname{Re} P_n(b)\ell_n(c, s) = 1 + \sum_{j=0}^{n-1}
(b_j - c_j)(\operatorname{Re} F_j(b))\ell_j(c, s)$ at $s = \sigma_n(c, t)$ gives~\eqref{eq:sec5-B-change}. Finally, with
$\kappa(u, s) = (1 + i u)s - u$, applying
$(1 + i u)(\operatorname{Im} w + s \operatorname{Re} w) = \operatorname{Im} w + u w + \kappa(u, s)\operatorname{Re} w$ to
$w = F_j(c), P_j(c)$ at $(u, s) = (\rho_n(c), \sigma_n(c, t))$ and evaluating at $j = n$ gives
$\kappa_n(c, t) B_n(c, t) = -(i + t) A_n(c)^{-1}$.
\end{proof}

For $L > 9.21$ with $e^L \ge 10000$, write $h_L(c, j) = L^{-1}\log\|T_j(c)\|_{\opnorm}$ and
$\operatorname{span}_L(c, j) = L^{-1}\log|A_j(c)|$; since $e^{0.1 L} \ge 2$,~\eqref{eq:sec5-A-norm} gives
$h_L(c, j) \le \operatorname{span}_L(c, j) \le h_L(c, j) + 0.1$.

\begin{definition}[High-regime growth envelope and discrete Green's kernel]\label{def:sec5-high-growth}
A triple $(L, c, w)$ satisfies \emph{high-regime growth up to $n \ge 200$} if $e^L \ge 10000$, $L > 9.21$, $0.825 \le w_j \le 1$ and
$|c_j| + 1 \le e^{L w_j}$ for all $j \in \NN$, and the cumulative weights $W_j = \sum_{m=0}^{j-1} w_m$ obey
\begin{equation}\label{eq:sec5-growth-hyp}
  \operatorname{span}_L(c, j) \;\ge\; 0.77 W_j \quad (0 \le j \le 200), \qquad
  \operatorname{span}_L(c, j) \;\ge\; 0.605 W_j + 2.5 \quad (32 \le j \le n).
\end{equation}
Define the decreasing width envelope and quadratic step mass by
\begin{align}
  \omega_p(L, w) &\;=\; 1.01\Bigl(e^{-0.77 L W_{p+1}} + e^{L(-0.59 - 0.54 W_{p+1})} + e^{L(-2 - 0.505 W_{p+1})}\Bigr), \label{eq:sec5-width-def}\\
  \mu_p(L, w) &\;=\; e^L e^{L W_p} \omega_p(L, w)^2 \qquad (p \in \NN). \label{eq:sec5-mass-def}
\end{align}
A parameter $t \in [-1, 1]$ is \emph{retained at $n$} if $|B_n(c, t)| \ge 0.00099 |A_n(c)|$. For $r \in \RR$, the symmetric
\emph{discrete Green's kernel} and its lagged companion are
\begin{equation}\label{eq:sec5-green-def}
  G_{p,q}(c, r) \;=\; \begin{cases} (\operatorname{Re} F_p(c)) \, \ell_q(c, r), & p \le q, \\ (\operatorname{Re} F_q(c)) \, \ell_p(c, r), & p > q, \end{cases}
  \qquad
  \widetilde{G}_{p,q}(c, r) \;=\; \begin{cases} (\operatorname{Re} P_p(c)) \, \ell_q(c, r), & p \le q, \\ (\operatorname{Re} F_q(c)) \, \tilde{\ell}_p(c, r), & p > q. \end{cases}
\end{equation}
\end{definition}

\begin{lemma}[Wave telescoping, retention geometry, and Green's kernel bounds]\label{lem:sec5-green}
Assume $(L, c, w)$ satisfies high-regime growth up to $n \ge 200$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For $32 \le m \le j \le n$, $|\rho_j(c)| \le 0.003$ and $|\rho_m(c) - \rho_j(c)| \le e^{L(-4 - 1.2 W_m)}$. Moreover,
  $|\operatorname{Re} F_n(c)| + |\operatorname{Re} P_n(c)| \ge 0.997 |A_n(c)|$, and any two non-retained parameters
  $s, t \in [-1, 1]$ satisfy $|s - t| < 0.004$.
  \item One has $\omega_p(L, w) \le 0.003 e^{-0.416625 L p}$ for $p \ge 0$, $\sum_{p=0}^{n-1} \omega_p(L, w) \le 0.0031$,
  $\sum_{p=0}^{n-1} \mu_p(L, w) \le 0.095$, $\sum_{p=1}^{n-1} \mu_p(L, w) \le 0.002$, and
  $\sum_{p=\lfloor(m-1)/2\rfloor}^{n-1} \mu_p(L, w) \le 1.5 \times 10^{-8} e^{-0.004125 L(m-32)}$ for $m \ge 32$.
  \item If $t \in [-1, 1]$ is retained at $n$, then $|W_p(c, \rho_n(c))| \le \omega_p(L, w)$,
  $|\ell_p(c, \sigma_n(c, t))| \le \omega_p(L, w)$, and $|G_{p,q}(c, \sigma_n(c, t))| \le \omega_p(L, w) e^{L W_q}$ for
  $0 \le p, q < n$. For any $s \in \RR$ and $d_0, \dots, d_{n-1} \in \RR$, the linear responses
  \[
    \xi_p \;=\; \ell_p\bigl(c, \sigma_n(c, t)\bigr) s - \sum_{q=0}^{n-1} G_{p,q}\bigl(c, \sigma_n(c, t)\bigr) d_q, \qquad
    \tilde{\xi}_p \;=\; \tilde{\ell}_p\bigl(c, \sigma_n(c, t)\bigr) s - \sum_{q=0}^{n-1} \widetilde{G}_{p,q}\bigl(c, \sigma_n(c, t)\bigr) d_q
  \]
  satisfy $\tilde{\xi}_0 = s$, $\tilde{\xi}_{p+1} = \xi_p$ ($p \ge 0$), $\xi_{p+1} = c_p \xi_p - \tilde{\xi}_p + d_p$
  ($0 \le p < n$), and $\xi_n = -t \tilde{\xi}_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
Forward and backward submultiplicativity give $\|T_p(c)\|_{\opnorm} \le e^{L W_p}$ and
$\|T_p(c)\|_{\opnorm} \le e^{L(W_j - W_p)} \|T_j(c)\|_{\opnorm}$ ($p \le j$), so
$|F_p(c)| \le e^{L \min(W_j - W_{p+1} + \operatorname{span}_L(c,j),\, W_{p+1} - 0.825)}$ for $p + 1 \le j$,
while~\eqref{eq:sec5-ratio-step} gives $|\rho_l(c) - \rho_{l+1}(c)| \le e^{L(w_l - \operatorname{span}_L(c,l) - \operatorname{span}_L(c,l+1))}$.
Using $W_l - W_{p+1} \ge 0.825(l - p - 1)$ and~\eqref{eq:sec5-growth-hyp}, $|F_p(c)|\,|\rho_l(c) - \rho_{l+1}(c)|$ is bounded by
$e^{L(-0.595 - 0.54 W_{p+1})} e^{-1.2705 L(l - p - 1)}$ for $l < 32$ and by
$e^{L(-2.9 - 0.505 W_{p+1})} e^{-0.004125 L(l - p - 1)}$ for $32 \le l < n$, while
$|F_p(c)|\,|A_j(c)|^{-2} \le e^{L(-2.9 - 0.505 W_{p+1})}$ for $32 \le j \le n$. Writing
$W_p(c, \rho_j(c)) = A_{p+1}(c)^{-1} + F_p(c)(\rho_j(c) - \rho_{p+1}(c))$ and summing the two geometric regimes via
$e^{-1.2705 L} \le 10^{-5}$ and $e^{-0.004125 L} \le 0.964$ gives
\begin{equation}\label{eq:sec5-wave-cost}
  \bigl|W_p\bigl(c, \rho_j(c)\bigr)\bigr| + 3000 |F_p(c)| \, |A_j(c)|^{-2}
  \;\le\; \frac{\omega_p(L, w)}{1.01} \qquad (0 \le p < j,\; 32 \le j \le n).
\end{equation}
Evaluating at $p = 0$ gives $|\rho_j(c)| \le \omega_0(L, w) \le 0.003$, while summing the late step bounds
$|\rho_l(c) - \rho_{l+1}(c)| \le \exp(L(-4.5 - 1.2 W_m - 0.99(l - m)))$ over $32 \le m \le l < j$ yields
$|\rho_m(c) - \rho_j(c)| \le e^{L(-4 - 1.2 W_m)}$. From
$(1 + i \rho_n(c)) A_n(c) = \operatorname{Re} F_n(c) - i \operatorname{Re} P_n(c)$ we get
$|\operatorname{Re} F_n(c)| + |\operatorname{Re} P_n(c)| \ge 0.997 |A_n(c)|$; if $s, t \in [-1, 1]$ both fail retention, then
$|s - t|\,|\operatorname{Re} P_n(c)| = |B_n(c,s) - B_n(c,t)| < 0.00198 |A_n(c)|$ while
$|\operatorname{Re} P_n(c)| \ge \frac{1}{2}(0.997 - 0.00099)|A_n(c)| > 0.498 |A_n(c)|$, so $|s - t| < 0.004$.

In~(ii), $W_{p+1} - W_{q+1} \ge 0.825(p - q)$ for $q \le p$ implies $\omega_p \le \omega_q e^{-0.416625 L(p-q)}$, and bounding
$(a + b + c)^2 \le 1.001(a^2 + 2ab + b^2) + 1001 c^2$ majorizes $\mu_p(L, w)$ by four geometric exponentials whose sums certify the
three mass bounds. In~(iii), retention gives $|\kappa_n(c, t)| = |i + t|/(|B_n(c, t)|\,|A_n(c)|) \le 3000 |A_n(c)|^{-2}$, so
$|1 + i \rho_n(c)| \ge 0.997$ and~\eqref{eq:sec5-wave-cost} yield $|\ell_p(c, \sigma_n(c, t))| \le \omega_p(L, w)$, whence
monotonicity of $\omega_p$ and $W_q$ gives $|G_{p,q}| \le \omega_p e^{L W_q}$. Finally, $\widetilde{G}_{0,q} = 0$,
$\widetilde{G}_{p+1,q} = G_{p,q}$, the Wronskian jump $G_{p+1,p} - c_p G_{p,p} + \widetilde{G}_{p,p} = -1$ at $p = q$ produces
$+d_p$, and $\ell_n = -t \tilde{\ell}_n$ gives $\xi_n = -t \tilde{\xi}_n$.
\end{proof}

For $k \ge 0$, define the Taylor remainders $R_k(x, d) = \phi_k(x + d) - \phi_k(x) - V_k(x) d$ and
$\Delta V_k(x, d) = V_k(x + d) - V_k(x) - \phi_k''(x) d$. Using $K = 2\pi k \le M(k)$ and the Cauchy mean-value theorem against
$d \mapsto d^2$, one obtains for all $x, d, d_1, d_2 \in \RR$:
\begin{equation}\label{eq:sec5-taylor-bounds}
  \begin{gathered}
    |V_k(x + d) - V_k(x)| \;\le\; 6.284 M(k) |d|, \qquad
    |\phi_k''(x)| \;\le\; 6.284 M(k), \\
    |R_k(x, d)| \;\le\; 3.142 M(k) |d|^2, \qquad
    |\Delta V_k(x, d)| \;\le\; 20 M(k) |d|^2, \\
    \bigl|R_k(x, d) - \tfrac{1}{2}\phi_k''(x) d^2\bigr| \;\le\; 20 M(k) |d|^3, \\
    |R_k(x, d_1) - R_k(x, d_2)| \;\le\; 2\pi M(k)\max(|d_1|, |d_2|)\,|d_1 - d_2|.
  \end{gathered}
\end{equation}

\begin{theorem}[Contractive level-curve continuation and quadratic distortion cancellation]\label{thm:sec5-branch}
Let $k \ge 0$, set $L = \log M(k)$, and suppose $z = (x_0, y_0) \in \RR^2$ has row potentials $c_j = V_k(q_j(z))$ and clipped
weights $w_j = L^{-1}\log\max(e^L/5, |c_j| + 2)$ satisfying high-regime growth up to $n \ge 200$, with $t \in [-1, 1]$ retained at
$n$. Then for every $s \in [-0.5, 0.5]$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item The rescaled nonlinear response $\mathcal{A}_s : \RR^n \to \RR^n$ defined in $\|\cdot\|_\infty$ by
  \[
    \mathcal{A}_s(X)_p \;=\; \frac{1}{\omega_p(L, w)}\left(\ell_p\bigl(c, \sigma_n(c, t)\bigr) s - \sum_{q=0}^{n-1} G_{p,q}\bigl(c, \sigma_n(c, t)\bigr) R_k\bigl(q_q(z), \omega_q(L, w) X_q\bigr)\right)
  \]
  is a $1/2$-contraction on $\mathcal{B} = \{X \in \RR^n : \|X\|_\infty \le 0.625\}$, admitting a unique fixed point
  $X^*(s) \in \mathcal{B}$ with $\|X^*(s)\|_\infty \le 1.25 |s|$ and $\|X^*(s) - X^*(u)\|_\infty \le 1.6 |s - u|$ for all
  $s, u \in [-0.5, 0.5]$.
  \item Setting $\delta_p(s) = \omega_p(L, w) X_p^*(s)$ and $z(s) = (x_0 + \delta_0(s), y_0 + s)$, one has
  $q_p(z(s)) = q_p(z) + \delta_p(s)$ for $0 \le p < n$, $|\delta_0(s) - \delta_0(u)| \le 0.005 |s - u|$, $|\delta_0(s)| \le 0.0025$,
  $B_n(c(z(s)), t) \ne 0$, and the terminal level $\Lambda_{k,t,n}(w) = q_n(w) + t q_{n-1}(w)$ satisfies
  $\Lambda_{k,t,n}(z(s)) = \Lambda_{k,t,n}(z)$.
  \item Defining the initial tilt $\vartheta_{k,t,n}(z) = \sigma_n(c, t)^2 \phi_k''(x_0)$, one has $|\vartheta_{k,t,n}(z)| \le 0.6$
  and
  \begin{equation}\label{eq:sec5-branch-estimate}
    0 \;\le\; 1 - \vartheta_{k,t,n}(z) s - 0.028 |s| \;\le\; \frac{B_n\bigl(c(z), t\bigr)}{B_n\bigl(c(z(s)), t\bigr)} \qquad (|s| \le 0.5).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
By~\eqref{eq:sec5-taylor-bounds}, Lemma~\ref{lem:sec5-green}(ii)--(iii), and $\sum_{q=0}^{n-1} \mu_q \le 0.095$,
$\|\mathcal{A}_s(X)\|_\infty \le |s| + 0.095 \cdot 3.142 \|X\|_\infty^2 \le |s| + 0.299 \|X\|_\infty^2$ and
$\|\mathcal{A}_s(X) - \mathcal{A}_u(Y)\|_\infty \le |s - u| + 0.375 \|X - Y\|_\infty$ on $\mathcal{B}$. For $|s| \le 0.5$ and
$\|X\|_\infty \le 0.625$, $|s| + 0.299(0.625)^2 < 0.625$ and $0.375 \le 1/2$, giving the unique fixed point $X^*(s) \in \mathcal{B}$
with $\|X^*(s)\|_\infty \le 1.25 |s|$ and Lipschitz constant $(1 - 0.375)^{-1} = 1.6$.

In~(ii), let $\xi_p, \tilde{\xi}_p$ be the response of Lemma~\ref{lem:sec5-green}(iii) for $d_q = R_k(q_q(z), \delta_q(s))$. Since
$q_{-1}(z(s)) = y_0 + \tilde{\xi}_0$ and $q_0(z(s)) = x_0 + \xi_0$, induction on $0 \le p < n$ gives
\begin{align*}
  q_{p+1}\bigl(z(s)\bigr)
  &\;=\; \phi_k\bigl(q_p(z) + \xi_p\bigr) - \bigl(q_{p-1}(z) + \tilde{\xi}_p\bigr) \\
  &\;=\; q_{p+1}(z) + c_p \xi_p - \tilde{\xi}_p + R_k\bigl(q_p(z), \xi_p\bigr)
  \;=\; q_{p+1}(z) + \xi_{p+1}.
\end{align*}
At $p = n$, $\xi_n = -t \tilde{\xi}_n$ yields $\Lambda_{k,t,n}(z(s)) = \Lambda_{k,t,n}(z)$, while $\omega_0 \le 0.003$ gives
$|\delta_0(s) - \delta_0(u)| \le 0.005 |s - u|$.

In~(iii), set $b_j = c_j(z(s))$, $\sigma = \sigma_n(c, t)$, $H_0 = \omega_0(L, w)$, and $a = \phi_k''(x_0)$. From
$|b_j - c_j| \le 6.284 e^L \omega_j(1.25|s|)$ and $e^L/5 \le e^{L w_j}$, one gets $|b_j| + 1 \le (1 + 20\omega_j) e^{L w_j}$ and
$|F_j(b)| \le 1.08 e^{L W_j}$, so $|(b_j - c_j)(\operatorname{Re} F_j(b))\ell_j(c, \sigma)| \le 8.5 |s| \mu_j$. Summing over
$0 \le j < n$ in~\eqref{eq:sec5-B-change} gives $|B_n(b, t)/B_n(c, t) - 1| \le 0.81 |s|$, hence $B_n(b, t)/B_n(c, t) \ge 0.59$;
summing over $1 \le j < n$ via $\sum_{j=1}^{n-1} \mu_j \le 0.002$ gives $B_n(b, t)/B_n(c, t) \le 1 + (b_0 - c_0)\sigma + 0.017 |s|$.
Likewise, isolating $q = 0$ in $d = \delta_0(s)$ gives $|d - \sigma s + \sigma u| \le 0.00982 H_0 s^2$ for $u = R_k(x_0, d)$. Using
$|\sigma| \le H_0 \le 0.003$, $e^L H_0^2 \le 0.095$, and~\eqref{eq:sec5-taylor-bounds}, replacing $u$ by $\frac{1}{2} a d^2$ gives
$|d - \sigma s + \frac{1}{2}\sigma a d^2| \le 0.016 H_0 s^2$, and multiplying by $|\sigma a| \le 6.284 e^L H_0$ gives
$|\sigma a d - \sigma^2 a s + \frac{1}{2}(\sigma a d)^2| \le 0.01 s^2$. Dropping the non-negative square
$\frac{1}{2}(\sigma a d)^2 \ge 0$ yields $\sigma a d \le \sigma^2 a s + 0.01 s^2$, and adding $|\sigma(b_0 - c_0 - a d)| \le 0.009 s^2$
gives $(b_0 - c_0)\sigma \le \vartheta_{k,t,n}(z) s + 0.02 s^2$ with $|\vartheta_{k,t,n}(z)| \le 6.284 e^L H_0^2 \le 0.6$. Using
$s^2 \le 0.5|s|$ and $y^{-1} \ge 2 - y$ for $y = B_n(b, t)/B_n(c, t) \ge 0.59$ yields~\eqref{eq:sec5-branch-estimate}.
\end{proof}

\subsection{Stopping-Time Stability and Quasi-Independent Excursion Coupling}\label{subsec:motion-coupling}

\correspondence{Implemented in the \lean{Motion} modules \lean{Clip\allowbreak.lean}, \lean{Grid\allowbreak.lean},
\lean{Reading\allowbreak.lean}, \lean{Select\allowbreak.lean}, \lean{AtLevel\allowbreak.lean}, and \lean{Coupling\allowbreak.lean};
key declarations include \lean{Motion.\allowbreak Perturbed.\allowbreak size\_diff}, \lean{Motion.\allowbreak First.\allowbreak stable},
\lean{Motion.\allowbreak select\_both}, \lean{Motion.\allowbreak out\_deriv}, \lean{Motion.\allowbreak section\_bound}, and
\lean{Motion.\allowbreak coupling}.}

Although individual prefix heights $h_L(c(z(s)), j)$ shift with $s$ through row zero, differences between two prefix spans at
$32 \le m \le j \le n$ are exponentially stable. Under Theorem~\ref{thm:sec5-branch}, let $b = c(z(s))$ and
split~\eqref{eq:sec5-A-change} at $m_* = \lfloor(m-1)/2\rfloor$: on $0 \le p < m_*$, Lemma~\ref{lem:sec5-green}(i) bounds
$|W_p(c, \rho_j(c)) - W_p(c, \rho_m(c))| = |F_p(c)|\,|\rho_j(c) - \rho_m(c)| \le 10^{-12} (0.964)^{m-32} \omega_p(L, w)$, while on
$p \ge m_*$, Lemma~\ref{lem:sec5-green}(ii) bounds both tails by $6.4 \times 10^{-8} (0.964)^{m-32}$. Thus
$|A_j(b)/A_j(c) - A_m(b)/A_m(c)| \le 1.3 \times 10^{-7} (0.964)^{m-32}$ and $|A_p(b)/A_p(c)| \ge 1 - 4.25 \cdot 0.095 > 0.59$, so
$|\log x - \log y| \le 0.59^{-1}|x - y|$ and $L > 9.21$ give
\begin{equation}\label{eq:sec5-span-diff-stable}
  \bigl|\bigl(\operatorname{span}_L(b, j) - \operatorname{span}_L(b, m)\bigr)
  - \bigl(\operatorname{span}_L(c, j) - \operatorname{span}_L(c, m)\bigr)\bigr|
  \;\le\; 2.5 \times 10^{-8} (0.964)^{m-32},
\end{equation}
while $|w_p(b) - w_p(c)| \le 3 \omega_p(L, w)$ sums to $|(W_j(b) - W_m(b)) - (W_j(c) - W_m(c))| \le 10^{-11} (0.964)^{m-32}$.

Set $\operatorname{cut}(j) = 32 + \lfloor j/1000 \rfloor \ge 32$ and define, for $\tau \in [0.605, 0.609]$ and $j \ge 200$, the
stopping score
\begin{equation}\label{eq:sec5-stopping-score}
  \mathcal{S}_\tau(c, j) \;=\; \operatorname{span}_L(c, j) - \operatorname{span}_L\bigl(c, \operatorname{cut}(j)\bigr)
  - \tau \bigl(W_j(c) - W_{\operatorname{cut}(j)}(c)\bigr).
\end{equation}

\begin{proposition}[Motion-invariant stopping rule and parameter selection]\label{prop:sec5-stopping}
Assume $K = 2\pi k \ge 10000$, and for $u \in \TT^2$ let $c(u) = (V_k(q_j(u)))_{j \ge 0}$ with $L = \log M(k)$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Suppose $h_L(c(u), l) \ge 0.77 W_l(c(u))$ for $1 \le l \le 200$ and $h_L(c(u), j_0) \le 0.60 W_{j_0}(c(u))$ for some
  $200 \le j_0 \le m$. Then for every $\tau \in [0.605, 0.609]$ there is a unique first crossing $n \in [200, m]$ with
  $\mathcal{S}_\tau(c(u), n) \le 0$ and $\mathcal{S}_\tau(c(u), l) > 0$ for $200 \le l < n$; moreover, $c(u)$ satisfies high-regime
  growth up to $n$ and $h_L(c(u), n) - h_L(c(u), \operatorname{cut}(n)) \le 0.61(W_n(c(u)) - W_{\operatorname{cut}(n)}(c(u)))$.
  \item If $|\mathcal{S}_\tau(c(u), l)| > 2.6 \times 10^{-8} (0.964)^{\operatorname{cut}(l)-32}$ for all $200 \le l \le m$ and
  $t \in [-1, 1]$ is retained at $n$, then for any lift $z \in \RR^2$ of $u$ and every $s \in [-0.5, 0.5]$, the shifted orbit
  $z(s)$ has the same first-crossing index $n$.
  \item For $i, j \in \NN$, let $\mathcal{J}_k(i, j) \subset \TT^2$ be the joint event that $u$ satisfies the hypotheses of~\textup{(i)}
  up to $\max(7999, i)$ and $u^\dagger$ satisfies them up to $\max(7999, j)$. Then there exist $\tau_1, \tau_2 \in [0.605, 0.609]$
  and $t_1, t_2 \in [-1, 1]$ such that the Borel set $\mathcal{V}_k(p, q) \subset \mathcal{J}_k(i, j)$ satisfying~\textup{(i)}--\textup{(ii)}
  for $p = (i, \tau_1, t_1)$ on $u$ and $q = (j, \tau_2, t_2)$ on $u^\dagger$ obeys
  $m(\mathcal{V}_k(p, q)) \ge 0.994 \, m(\mathcal{J}_k(i, j))$.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(i), strong induction on $l \ge 32$ shows that $\mathcal{S}_\tau(c, r) > 0$ for all $200 \le r \le l$ implies
$\operatorname{span}_L(c, l) \ge 0.605 W_l + 4.35$ (using $0.77 W_l \ge 0.605 W_l + 4.35$ on $32 \le l \le 200$ and adding
$\mathcal{S}_\tau(c, l) > 0$ at $\operatorname{cut}(l) < l$ for $l > 200$). Since
$\operatorname{span}_L(c, j_0) \le 0.60 W_{j_0} + 0.1 < 0.605 W_{j_0} + 4.35$, a minimal crossing $n \in [200, j_0]$ exists,
verifies~\eqref{eq:sec5-growth-hyp}, and obeys the $0.61$ weak-growth bound via
$W_n - W_{\operatorname{cut}(n)} \ge \frac{2}{3} n \ge \frac{400}{3}$. Part~(ii) follows immediately
from~\eqref{eq:sec5-span-diff-stable}, which bounds $|\mathcal{S}_\tau(c(z(s)), l) - \mathcal{S}_\tau(c(z), l)|$ by
$2.6 \times 10^{-8}(0.964)^{\operatorname{cut}(l)-32}$ for $200 \le l \le n$. In~(iii), on the grid
$\tau_{m,r} = 0.605 + 0.004 r / N_m$ ($0 \le r < N_m = 10^4(m+1)$), each $l \in [200, m]$ rejects at most $1 + \pi_l N_m$ indices
with $\sum_{l=200}^m \pi_l \le 0.0007$, totalling at most $0.001 N_m$ rejected thresholds per point; on $t_r = 0.004 r - 1$
($0 \le r \le 500$), Lemma~\ref{lem:sec5-green}(i) rejects at most $1 < 0.002 \cdot 501$ terminal values. Fubini averaging retains at
least $(1 - 0.001)(1 - 0.002) \ge 0.997$ in each reading, and $1 - 2(0.003) = 0.994$.
\end{proof}

\begin{theorem}[Quasi-independent excursion coupling in the high-kick regime]\label{thm:sec5-coupling}
For every $k \in \RR$ with $K = 2\pi k \ge 10000$ and all $i, j \in \NN$, let $\mathcal{T}_k(l) \subset \TT^2$ be the Borel set of
points $u$ admitting $n \in [200, \max(7999, l)]$ with
$h_L(c(u), n) - h_L(c(u), \operatorname{cut}(n)) \le 0.61(W_n(c(u)) - W_{\operatorname{cut}(n)}(c(u)))$. Then
\begin{equation}\label{eq:sec5-coupling-bound}
  m\bigl(\mathcal{J}_k(i, j)\bigr) \;\le\; 1.04 \, m\bigl(\mathcal{T}_k(j)\bigr) \, m\bigl(\mathcal{T}_k(i)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Select $p = (i, \tau_1, t_1)$ and $q = (j, \tau_2, t_2)$ by Proposition~\ref{prop:sec5-stopping}(iii), and let
$\pi : \RR^2 \to \TT^2$ be the quotient. For $z \in \RR^2$ with $\pi(z) \in \mathcal{V}_k(p)$, strict negativity
$\mathcal{S}_{\tau_1}(c(\pi(z)), n) < 0$ makes the stopping index $n = n_p(z)$ locally constant. For $|y - z_2| \le 0.5$, let
$X_{k,p}(y; z) = z_1 + \delta_0(y - z_2)$ be the first coordinate of the level-curve point $z_{\mathrm{end}} = (X_{k,p}(y; z), y)$ at
horizon $n_p(z)$, so $\pi(z_{\mathrm{end}}) \in \mathcal{T}_k(i)$ and $n_p(z_{\mathrm{end}}) = n_p(z)$. Implicitly differentiating
$\Lambda_{k,t_1,n}(X_{k,p}(y; w), y) = \Lambda_{k,t_1,n}(w)$ within $\pi^{-1}(\mathcal{V}_k(p))$ gives
$D_z X_{k,p}(y; z)(h_1, h_2) = \alpha_p(y; z) h_1 + \beta_p(y; z) h_2$, where
\[
  \alpha_p(y; z) \;=\; \frac{B_n(c(z), t_1)}{B_n(c(z_{\mathrm{end}}), t_1)}
  \;\ge\; \mathcal{W}\bigl(\vartheta_p(z), y - z_2\bigr), \qquad
  \beta_p(y; z) \;=\; -\sigma_n\bigl(c(z), t_1\bigr)\alpha_p(y; z),
\]
with $\mathcal{W}(\vartheta, s) = 1 - \vartheta s - 0.028|s| \ge 0$, $|\vartheta_p(z)| \le 0.6$, and
$|\beta_p(y; z)| \le 0.003 \alpha_p(y; z)$ by Theorem~\ref{thm:sec5-branch}(iii). Moreover, if $X_{k,p}(y; z) = X_{k,p}(y; w)$ with
$|y - z_2|, |y - w_2|, |w_2 - z_2| \le 0.5$, then $n_p(z) = n_p(w) = n$ and regular implicit-graph uniqueness on
$\overline{B}(z_2, 0.5) \cap \overline{B}(w_2, 0.5)$ identifies the two branches, giving $|w_1 - z_1| \le 0.005 |w_2 - z_2|$.

Fix $e = (e_1, e_2) \in \RR^2$, set $\mathcal{Q} = [-0.497, 0.497]^2$, and on
$\mathcal{S}_e = \{d \in \mathcal{Q} : \pi(e - d) \in \mathcal{V}_k(p, q)\}$ define
$\Psi_e(d) = (X_{k,p}(e_2; e - d), X_{k,q}(e_1; (e - d)^\dagger))$. Since $|X_{k,p}(e_2; e-d) - (e_1 - d_1)| \le 0.0025$ and
$|d_1|, |d_2| \le 0.497$, $\Psi_e(d) = \Psi_e(f)$ implies $|d_1 - f_1| \le 0.005|d_2 - f_2|$ and $|d_2 - f_2| \le 0.005|d_1 - f_1|$,
proving injectivity of $\Psi_e$, while $\Psi_e(\mathcal{S}_e)$ lies in $(e_1 - 0.5, e_1 + 0.5] \times (e_2 - 0.5, e_2 + 0.5]$ over the
product fiber $\{x \in \TT : (x, \pi_2(e)) \in \mathcal{T}_k(i)\} \times \{y \in \TT : (y, \pi_1(e)) \in \mathcal{T}_k(j)\}$. Its
Jacobian determinant satisfies
\begin{align*}
  |\det D\Psi_e(d)|
  &\;\ge\; (1 - 0.003^2)\,\alpha_p\bigl(e_2; e-d\bigr)\,\alpha_q\bigl(e_1; (e-d)^\dagger\bigr) \\
  &\;\ge\; 0.9999\,\mathcal{W}\bigl(\vartheta_p(e-d), d_2\bigr)\,\mathcal{W}\bigl(\vartheta_q((e-d)^\dagger), d_1\bigr).
\end{align*}
Applying the area formula on $\mathcal{S}_e$, integrating $e \in (-0.5, 0.5]^2$, and swapping integrals by translation invariance of
$m$ cancels the odd tilt terms $-\vartheta s$ on $[-0.497, 0.497]$: since
$\int_{-0.497}^{0.497} \mathcal{W}(\vartheta, s) \dd s = 2(0.497) - 0.028(0.497)^2 = 0.987083748$ and
$0.9999(0.987083748)^2 > 0.974$, we obtain $0.974 \, m(\mathcal{V}_k(p, q)) \le m(\mathcal{T}_k(j)) m(\mathcal{T}_k(i))$. Combining
with $m(\mathcal{V}_k(p, q)) \ge 0.994 \, m(\mathcal{J}_k(i, j))$ and $(0.974 \cdot 0.994)^{-1} < 1.04$
yields~\eqref{eq:sec5-coupling-bound}.
\end{proof}

\subsection{Held-Out First-Row Glide Perturbations in the Moderate Regime}\label{subsec:glide}

\correspondence{Implemented in the \lean{Glide} modules \lean{Base\allowbreak.lean}, \lean{Numbers\allowbreak.lean},
\lean{Decay\allowbreak.lean}, \lean{Boundary\allowbreak.lean}, \lean{Fixed\allowbreak.lean}, \lean{Perturb\allowbreak.lean}, and
\lean{Difference\allowbreak.lean}; key declarations include \lean{Glide.\allowbreak Growth.\allowbreak frontratio},
\lean{Glide.\allowbreak Base.\allowbreak cost}, \lean{Glide.\allowbreak System.\allowbreak exists},
\lean{Glide.\allowbreak System.\allowbreak change}, \lean{Glide.\allowbreak Change.\allowbreak total\_lower}, and
\lean{Glide.\allowbreak Change.\allowbreak height\_diff}.}

For the preliminary range $1550\le K\le10000$ we have $e^L=M(k)\ge1554$ ($L > 7.3485$) and steered branches satisfy only a mixed pace
($w_j \ge 0.756$ for $j < 36$, $W_j \ge 0.454 j$ globally). Because $e^L \omega_0^2$ is no longer small enough for a full nonlinear
Green's operator to contract, we hold out the $j = 0$ nonlinear remainder from the fixed-point solve and absorb $R_k(q_0, \delta_0)$
into the initial shift.

\begin{definition}[Moderate-regime glide growth and adaptive pivot scale]\label{def:sec5-glide-growth}
A quadruple $(L, c, w, n)$ satisfies \emph{moderate-regime glide growth} if $e^L \ge 1554$, $L > 7.3485$, $n \ge 36$,
$w_j \in [0, 1]$ obeys $w_j \ge 0.756$ ($j < 36$) and $W_j \ge 0.454 j$ ($j \in \NN$), $\|S(c_j)\|_{\opnorm} \le e^{L w_j}$
($j \in \NN$), and
\begin{equation}\label{eq:sec5-glide-hyp}
  \operatorname{span}_L(c, i) \;\ge\; \eta_i W_i \quad (0 \le i \le 36), \qquad
  \operatorname{span}_L(c, i) \;\ge\; 0.601 \max(W_i, 0.756 i) + 3.25 \quad (36 \le i \le n),
\end{equation}
where $\eta_i = 0.7365$ for $2 \le i \le 5$ and $0.73$ otherwise. With $\alpha_p = 0.703$ ($p \le 1$), $\alpha_2 = 0.6$,
$\alpha_3 = 0.45$, and $\alpha_p = 0.545$ ($p \ge 4$), define
\begin{equation}\label{eq:sec5-glide-width}
  \begin{aligned}
    \omega_p^{\mathrm{gl}}(L, w) &\;=\; 1.017\Bigl(e^{-\eta_{p+1} L W_{p+1}}
      + e^{L \min(-\alpha_p - 0.5 W_{p+1},\, 0.04742 - 0.6395 W_{p+1})} \\
    &\qquad\qquad + e^{L(-2.83 - 0.5 W_{p+1} - 0.00055(p+1))}\Bigr),
  \end{aligned}
\end{equation}
$\mu_p^{\mathrm{gl}}(L, w) = e^L e^{L W_p} (\omega_p^{\mathrm{gl}}(L, w))^2$, the \emph{adaptive pivot}
$\varpi_L(c) = 1.001 e^{-L \min(0.588168,\, \operatorname{span}_L(c, 1))}$, and the \emph{local reach}
$r_{\mathrm{reach}}(L, c) = \min\bigl(0.575,\, 0.1578 / (e^L \varpi_L(c)^2)\bigr)$.
\end{definition}

\begin{proposition}[Held-out contractive solver and physical shift homeomorphism]\label{prop:sec5-glide-fixed}
Let $k \ge 0$ with $e^L = M(k)$, and suppose $(L, c, w, n)$ satisfies moderate-regime glide growth with $t \in [-1, 1]$ retained at
$n$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item The envelope $\omega_p^{\mathrm{gl}}(L, w)$ is decreasing in $p$, bounds $|\ell_p(c, \sigma_n(c, t))|$ and
  $|G_{p,q}(c, \sigma_n(c, t))| e^{-L W_q}$ for $0 \le p, q < n$, and satisfies
  $\sum_{p=1}^{n-1} \mu_p^{\mathrm{gl}}(L, w) \le 0.0595$. Moreover, $|\sigma_n(c, t)| \le \varpi_L(c) \le 0.01736$ and
  $r_{\mathrm{reach}}(L, c) \ge 0.337$ (with $r_{\mathrm{reach}}(L, c) = 0.575$ when $\operatorname{span}_L(c, 1) \ge 0.588168$).
  \item Given phases $(q_p)_{p \ge 0}$, set $\tilde{d}_0(X) = 0$ and $\tilde{d}_q(X) = R_k(q_q, \omega_q^{\mathrm{gl}} X_q)$ for
  $1 \le q < n$. For every $|s| \le 0.575$,
  \[
    \widetilde{\mathcal{A}}_s(X)_p \;=\; \frac{1}{\omega_p^{\mathrm{gl}}(L, w)}\left(\ell_p\bigl(c, \sigma_n(c, t)\bigr) s - \sum_{q=1}^{n-1} G_{p,q}\bigl(c, \sigma_n(c, t)\bigr) \tilde{d}_q(X)\right)
  \]
  is a $1/2$-contraction on $\{X \in \RR^n : \|X\|_\infty \le 0.656\}$ with unique fixed point $X^{\mathrm{gl}}(s)$ obeying
  $\|X^{\mathrm{gl}}(s)\|_\infty \le 1.14 |s|$ and $\|X^{\mathrm{gl}}(s) - X^{\mathrm{gl}}(u)\|_\infty \le 1.326 |s - u|$.
  \item Writing $\delta_p^{\mathrm{gl}}(s) = \omega_p^{\mathrm{gl}}(L, w) X_p^{\mathrm{gl}}(s)$, one has
  $|\delta_0^{\mathrm{gl}}(s) - \sigma_n(c, t) s| \le 0.000076 \, \varpi_L(c) s^2$ and
  $|\delta_0^{\mathrm{gl}}(s) - \delta_0^{\mathrm{gl}}(u)| \le 1.000102 \, \varpi_L(c) |s - u|$. On
  $|s|, |u| \le r_{\mathrm{reach}}(L, c)$, the physical shift $\tilde{s}(s) = s + R_k(q_0, \delta_0^{\mathrm{gl}}(s))$ satisfies
  \begin{equation}\label{eq:sec5-physical-shift}
    \bigl|\bigl(\tilde{s}(s) - \tilde{s}(u)\bigr) - (s - u)\bigr| \;\le\; 0.992 |s - u|,
  \end{equation}
  so $s\mapsto\tilde{s}(s)$ is strictly increasing. If the phases
  $q_p$ come from a lifted companion orbit and $c_p=V_k(q_p)$,
  the displacements solve the exact nonlinear companion boundary
  problem with initial shift $\tilde{s}(s)$.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(i), the identity $|A_{p+1}(c)|^2 = |F_{p+1}(c)|^2 + |F_p(c)|^2 + 2$ and the rate $\eta_i = 0.7365$ on $2 \le i \le 5$ show that
$|F_{p+1}(c)|$ carries almost all of $|A_{p+1}(c)|$ for $p \le 2$; combined with
$|c_{p+1}|\,|F_{p+1}(c)| = |F_{p+2}(c) + F_p(c)| \le 1.014|A_{p+2}(c)|$, this sharpens the $l = p+1$ ratio step and proves
$|W_p(c, \rho_j(c))| + 3000|F_p(c)|\,|A_j(c)|^{-2} \le \omega_p^{\mathrm{gl}}/1.017$
for $p<j$ and $36\le j\le n$. To pass to the real terminal condition,
note that $(1+i\rho_n)A_n=\operatorname{Re}F_n-i\operatorname{Re}P_n$.
The determinant identity in Proposition~\ref{prop:sec5-fundamental} gives
\[
 |1+i\rho_n|^2=1-|\rho_n|^2-2|A_n|^{-2}
 \ge 1-0.0177^2-2/1554^2>0.999^2.
\]
Here the wave estimate at $p=0$ gives $|\rho_n|\le0.0177$, and the
growth hypothesis gives $|A_n|\ge1554$. Retention implies
$|\kappa_n|\le 3000|A_n|^{-2}$, so part~(iii) of the same proposition and
$0.999\cdot1.017>1$ give $|\ell_p(c,\sigma_n(c,t))|\le\omega_p^{\mathrm{gl}}$.
Rational power certificates on $e^L \ge 1554$ bound
$\mu_1^{\mathrm{gl}}, \dots, \mu_4^{\mathrm{gl}}$ by $0.03817, 0.00627, 0.011, 0.00243$ and the tails on $[5, 25)$ and $[25, n)$ by
$0.00159$ and $3 \times 10^{-13}$, summing to $\le 0.0595$. From $|A_1(c)|^2 = |c_0|^2 + 4$ and
$|c_0 \sigma_n(c, t) - 1| = |\ell_1| \le \omega_1^{\mathrm{gl}} \le 0.000310$, we get $|\sigma_n(c, t)| \le \varpi_L(c)$, while
$e^L \varpi_L(c)^2 \le 0.468$ gives $r_{\mathrm{reach}}(L, c) \ge 0.337$.

In~(ii), omitting $q = 0$ gives $\|\widetilde{\mathcal{A}}_s(X)\|_\infty \le |s| + 0.0595 \cdot 3.142 \|X\|_\infty^2
\le |s| + 0.18695 \|X\|_\infty^2$ and $\|\widetilde{\mathcal{A}}_s(X) - \widetilde{\mathcal{A}}_u(Y)\|_\infty
\le |s - u| + 0.24532 \|X - Y\|_\infty$ on $\{\|X\|_\infty \le 0.656\}$, which contracts for $|s| \le 0.575$. In~(iii), for $q \ge 1$
one has $|G_{0,q}(c, \sigma_n)| \le \omega_1^{\mathrm{gl}} \le 0.000310 \varpi_L(c) e^{L W_q}$ since $\varpi_L(c) e^{L W_1} \ge 1$,
yielding the bounds on $\delta_0^{\mathrm{gl}}$. Then for $|s|, |u| \le r_{\mathrm{reach}}(L, c)$,~\eqref{eq:sec5-taylor-bounds} and
$e^L \varpi_L(c)^2 r_{\mathrm{reach}}(L, c) \le 0.1578$ give
\begin{align*}
  \bigl|R_k\bigl(q_0, \delta_0^{\mathrm{gl}}(s)\bigr) - R_k\bigl(q_0, \delta_0^{\mathrm{gl}}(u)\bigr)\bigr|
  &\;\le\; 2\pi e^L \bigl(1.000102 \varpi_L(c)\bigr)^2 r_{\mathrm{reach}}(L, c) |s - u|
  \;\le\; 0.992 |s - u|,
\end{align*}
proving~\eqref{eq:sec5-physical-shift}, and replacing $s$ by $\tilde{s}(s)$ restores the nonlinear $p = 0$ step.
\end{proof}

\begin{theorem}[Row-zero freeze factorization and height-difference decay]\label{thm:sec5-glide-diff}
Suppose $(L, c, w, n)$ satisfies moderate-regime glide growth, $|s| \le r_{\mathrm{reach}}(L, c)$, and $b = (b_p)_{p \ge 0}$
satisfies $|b_0 - c_0| \le 6.284 e^L \varpi_L(c)(1.000102 |s|)$ and
$|b_p - c_p| \le 6.284 e^L \omega_p^{\mathrm{gl}}(L, w)(1.14 |s|)$ for $1 \le p < n$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Let $c^{\circ}_0 = c_0$ and $c^{\circ}_p = b_p$ for $p \ge 1$. For every $t \in [-1, 1]$ retained at $n$, one has
  $B_n(c^{\circ}, t)/B_n(c, t) \ge 0.75$, $|\sigma_n(c^{\circ}, t)| \le 1.000102 \, \varpi_L(c)$,
  $B_n(b, t)/B_n(c^{\circ}, t) = 1 + (b_0 - c_0)\sigma_n(c^{\circ}, t) \ge 0.008$, and $B_n(b, t)/B_n(c, t) \ge 0.006$.
  \item For all $36 \le j \le n$, $|A_j(b)/A_j(c)| \ge 0.002995$, and for all $51 \le m \le j \le n$,
  \begin{equation}\label{eq:sec5-glide-height-diff}
    \bigl|\bigl(h_L(b, j) - h_L(b, m)\bigr) - \bigl(h_L(c, j) - h_L(c, m)\bigr)\bigr|
    \;\le\; 1.56 \times 10^{-10} (0.9964)^{m-40}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Since $e^L \omega_p^{\mathrm{gl}} \le 0.001864 e^{-0.14 L(p-1)} e^{L w_p}$ ($p \ge 1$), relative row differences sum geometrically to
give $|F_p(b)| \le 1.35 e^{L W_p}$ and $|F_p(c^{\circ})| \le 1.0162 e^{L W_p}$. In~\eqref{eq:sec5-B-change} for $c^{\circ}$ over $c$,
the $j = 0$ summand vanishes and $\sum_{j=1}^{n-1} \mu_j^{\mathrm{gl}} \le 0.0595$ gives
$|B_n(c^{\circ}, t)/B_n(c, t) - 1| \le 0.43325|s| \le 0.25$. Representing $\ell_p(c^{\circ}, \sigma_n(c^{\circ}, t))$ via the Green's
kernel of $c$ with forcing $(c^{\circ}_q - c_q)\ell_q(c^{\circ}, \sigma_n(c^{\circ}, t))$ ($q \ge 1$) bounds
$D_* = \max_{p < n} |\ell_p(c^{\circ}, \sigma_n(c^{\circ}, t))|/\omega_p^{\mathrm{gl}} \le 1 + 0.0595 \cdot 4.123 D_*$, so
$D_* \le 1.326$ and $|\sigma_n(c^{\circ}, t)| \le 1.000102 \varpi_L(c)$ at $p = 0$. Since $b$ and $c^{\circ}$ differ only at $j = 0$,
$B_n(b, t)/B_n(c^{\circ}, t) = 1 + (b_0 - c_0)\sigma_n(c^{\circ}, t) \ge 1 - 0.992 = 0.008$, giving
$B_n(b, t)/B_n(c, t) \ge 0.75 \cdot 0.008 = 0.006$.

In~(ii), for $36 \le j \le n$, choosing $t \in \{\pm 1\}$ with
$|B_j(c, t)| = |\operatorname{Re} F_j(c)| + |\operatorname{Re} P_j(c)| \ge 0.999 |A_j(c)|$ and using $|B_j(b, t)| \le 2|A_j(b)|$
transfers~(i) at horizon $j$ to $|A_j(b)/A_j(c)| \ge 0.999 \cdot 0.006 / 2 > 0.002995$. Splitting~\eqref{eq:sec5-A-change} at
$\lfloor(m-1)/2\rfloor \ge 25$ via $|\rho_m(c) - \rho_j(c)| \le e^{L(-5.87 - 0.908 m)}$ and $e^{-0.0005 L} \le 0.9964$ gives
$|A_j(b)/A_j(c) - A_m(b)/A_m(c)| \le 3.4 \times 10^{-12}(0.9964)^{m-40}$; dividing by $0.002995 L$ and adding
$4 \cdot 2.1 \times 10^{-13}(0.9964)^{m-40}$ for $|\operatorname{span}_L - h_L|$ proves~\eqref{eq:sec5-glide-height-diff}.
\end{proof}

\subsection{Backward Continued-Fraction Pivots, Hyperbolic Shadowing, and Prefix Area Transport}\label{subsec:shadow-carry}

\correspondence{Implemented in \lean{Shadow} (\lean{Pivots\allowbreak.lean}, \lean{Jacobian\allowbreak.lean}, and
\lean{Area\allowbreak.lean}) and \lean{Carry} (\lean{Transport\allowbreak.lean} and \lean{Prefix\allowbreak.lean}); key declarations
include \lean{Shadow.\allowbreak Pass.\allowbreak cone}, \lean{Shadow.\allowbreak Pass.\allowbreak exists},
\lean{Shadow.\allowbreak Pass.\allowbreak full\_ratio}, \lean{Shadow.\allowbreak Transfer.\allowbreak trace},
\lean{Carry.\allowbreak Bend.\allowbreak forward}, \lean{Carry.\allowbreak Trace.\allowbreak pass}, and
\lean{Carry.\allowbreak Sample.\allowbreak enter}.}

To transport rare continuation events from phase slices to torus area for $K \ge 10000$ (and across prism pivots in the moderate
regime), we shadow an orbit segment of length $n \ge 8$ with fixed endpoint phase $q_n(w) = q_n(p)$, certifying hyperbolicity
directly from normalized potential depths $\delta_k(p, i) = |V_k(q_i(p))| / \sigma_{\mathrm{high}}(k)$, where
$\sigma_{\mathrm{high}}(k) = M(k)/10000 \ge 1$.

\begin{definition}[Admissible depth profile and backward continued-fraction pivots]\label{def:sec5-shadow-pass}
For $K \ge 10000$ and $n \ge 8$, $p \in \RR^2$ satisfies the \emph{admissible depth profile of length $n$} if $\delta_k(p, 0) > 350$,
$\delta_k(p, 1) > 105$, $\delta_k(p, i) > 16$ ($2 \le i < 8$), $\delta_k(p, 8) > 12$, $\delta_k(p, n-1) > 12$,
$\delta_k(p, i) > 0.56$ ($0 \le i < n$), and $\min(\delta_k(p, i), \delta_k(p, i+1)) \le 12 \implies
\max(\delta_k(p, i), \delta_k(p, i+1)) > 90$ for $i + 1 < n$. Set $\gamma_{p,n}(i) = 1/100$ ($i \le 1$), $1/12$ ($2 \le i < 8$), and
for $8 \le i < n$ set $\gamma_{p,n}(i) = 1/80$ if $\delta_k(p, i) > 90$, $1/9$ if $12 < \delta_k(p, i) \le 90$, and $2$ if
$\delta_k(p, i) \le 12$ ($\gamma_{p,n}(i) = 0$ for $i \ge n$). Define tolerances $\varepsilon_0 = 0.00345$,
$\varepsilon_i = 0.0000345 (1/12)^{i-1}$ ($1 \le i < 8$), and $\varepsilon_i = 3 \times 10^{-11}(0.2)^{i-8}$ ($i \ge 8$). For any
sequence $c = (c_i)_{i \ge 0}$, define backward for $0 \le i < n$:
\begin{equation}\label{eq:sec5-pivots-def}
  \varsigma_{n,n}(c) \;=\; 0, \qquad
  \pi_{n,i}(c) \;=\; c_i - \varsigma_{n,i+1}(c), \qquad
  \varsigma_{n,i}(c) \;=\; \frac{1}{\pi_{n,i}(c)}.
\end{equation}
\end{definition}

\begin{proposition}[Fixed-phase cone shadowing and continued-fraction Jacobian bound]\label{prop:sec5-shadow}
Assume $K \ge 10000$ and $p = (p_1, p_2) \in \RR^2$ satisfies the admissible depth profile of length $n \ge 8$. Let
$\mathcal{N}_{k,n}(p) = \{w \in \RR^2 : \sigma_{\mathrm{high}}(k)|q_i(w) - q_i(p)| \le \frac{1}{2}\varepsilon_i \text{ for all } 0 \le i < n\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Every $w \in \mathcal{N}_{k,n}(p)$ obeys $|\pi_{n,i}(c(w))| \ge \gamma_{p,n}(i)^{-1} > 0$,
  $|\varsigma_{n,i}(c(w))| \le \gamma_{p,n}(i)$ ($0 \le i < n$), and
  \begin{equation}\label{eq:sec5-pivot-prod}
    \operatorname{Re} F_n\bigl(c(w)\bigr) \;=\; \prod_{i=0}^{n-1} \pi_{n,i}\bigl(c(w)\bigr) \;\ne\; 0, \qquad
    \operatorname{Im} F_n\bigl(c(w)\bigr) \;=\; -\varsigma_{n,0}\bigl(c(w)\bigr)\operatorname{Re} F_n\bigl(c(w)\bigr).
  \end{equation}
  \item Any $w, \tilde{w} \in \mathcal{N}_{k,n}(p)$ with $q_n(w) = q_n(\tilde{w})$ satisfy
  $|q_i(w) - q_i(\tilde{w})| \le \gamma_{p,n}(i) |q_{i-1}(w) - q_{i-1}(\tilde{w})|$ for $0 \le i \le n$. Consequently, for every
  $y \in (p_2 - 0.5, p_2 + 0.5)$ there is a unique $x = \Xi_{k,n}(y; p)$ such that $w = (x, y) \in \mathcal{N}_{k,n}(p)$ and
  $q_n(w) = q_n(p)$, obeying $|x - p_1| \le 0.002$ and $\sigma_{\mathrm{high}}(k)|q_i(w) - q_i(p)| \le \varepsilon_i |y - p_2|$ for
  $0 \le i < n$.
  \item Within $\{z \in \RR^2 : z \text{ is admissible of length } n \text{ and } |y - z_2| < 0.5\}$, $z \mapsto \Xi_{k,n}(y; z)$ is
  Fr\'echet differentiable at $p$ with partial derivatives $J_{k,n}(y; p) = \operatorname{Re} F_n(c(p))/\operatorname{Re} F_n(c(w))$
  and $K_{k,n}(y; p) = \operatorname{Im} F_n(c(p))/\operatorname{Re} F_n(c(w))$. With
  $\tau_{k,n}(p) = \phi_k''(p_1)/(V_k(p_1)\pi_{n,0}(c(p)))$, one has $|\tau_{k,n}(p)| \le 0.52$ and, for $|s| \le 0.017$,
  \begin{equation}\label{eq:sec5-shadow-jac}
    \bigl|J_{k,n}(y; p) + s \, K_{k,n}(y; p)\bigr| \;\ge\; 0.999 - 0.07 |y - p_2| - \tau_{k,n}(p)(y - p_2) \;\ge\; 0.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Pair recovery ensures $\gamma_{p,n}(i)\gamma_{p,n}(i+1) \le 0.025$ and
$|V_k(q_i(p))| \ge \gamma_{p,n}(i)^{-1} + \gamma_{p,n}(i+1) + 62840 \varepsilon_i$ ($0 \le i < n$). Since
$|V_k(u) - V_k(v)| \le 62840 \sigma_{\mathrm{high}}(k)|u - v|$, every $w \in \mathcal{N}_{k,n}(p)$ obeys
$|c_i(w)| \ge \gamma_{p,n}(i)^{-1} + \gamma_{p,n}(i+1)$, giving $|\pi_{n,i}| \ge \gamma_{p,n}(i)^{-1}$ by backward induction, while
telescoping $d_{j+2} - \varsigma_{n,j+1} d_{j+1} = \pi_{n,j}(d_{j+1} - \varsigma_{n,j} d_j)$ for
$d_j = \operatorname{Re} P_j, \operatorname{Im} P_j$ proves~\eqref{eq:sec5-pivot-prod}.

In~(ii), the secant lower bound
$|\phi_k(q_i(w)) - \phi_k(q_i(\tilde{w}))| \ge (\gamma_{p,n}(i)^{-1} + \gamma_{p,n}(i+1))|q_i(w) - q_i(\tilde{w})|$ yields the
backward cone inequality from $q_n(w) = q_n(\tilde{w})$, giving uniqueness at fixed $y$. Comparing $w$ with $p$ at $i = 0$ (where
$|V_k(p_1)| > 350 \sigma_{\mathrm{high}}(k)$) and propagating forward via
$\gamma_{p,n}(i)\gamma_{p,n}(i+1) \le 0.025 < \varepsilon_{i+2}/\varepsilon_i$ yields
$\sigma_{\mathrm{high}}(k)|q_i(w) - q_i(p)| \le \varepsilon_i |w_2 - p_2| < \frac{1}{2}\varepsilon_i$ for $|w_2 - p_2| < 0.5$. Since
$\partial_{w_1} q_n(w) = \operatorname{Re} F_n(c(w)) \ne 0$, the implicit function theorem and compactness make the set of reachable
$y \in (p_2 - 0.5, p_2 + 0.5)$ both open and closed, hence the whole interval.

In~(iii), implicit differentiation gives $J_{k,n}$ and $K_{k,n}$. Setting $\lambda_i = \gamma_{p,n}(i)|\pi_{n,i}(w) - \pi_{n,i}(p)|$,
one has $\lambda_i \le \gamma_{p,n}(i)|c_i(w) - c_i(p)| + 0.025 \lambda_{i+1}$, summing to $\sum_{i=1}^{n-1} \lambda_i \le 0.04 |y - p_2|$
and $\prod_{i=1}^{n-1} |\pi_{n,i}(p)/\pi_{n,i}(w)| \ge 1 - 0.04|y - p_2|$. At $i = 0$, expanding $\pi_{n,0}(w) - \pi_{n,0}(p)$ and
dropping the non-negative quadratic term $\tau_{k,n}(p) \cdot \frac{1}{2}\phi_k''(p_1)(x - p_1)^2 \ge 0$ gives
$|\pi_{n,0}(p)/\pi_{n,0}(w)| \ge 1 - \tau_{k,n}(p)(y - p_2) - 0.006|y - p_2|$. Multiplying via~\eqref{eq:sec5-pivot-prod} gives
$|J_{k,n}(y; p)| \ge 1 - 0.07|y - p_2| - \tau_{k,n}(p)(y - p_2)$, and $|K_{k,n} s| = |\varsigma_{n,0} s J_{k,n}| \le 0.00034$
yields~\eqref{eq:sec5-shadow-jac}.
\end{proof}

For $s \ge 0$ and a bounded open interval $S \subset \RR$, write $\mathcal{G}(s, S)$ for the class of $C^1$ functions $g : S \to \RR$
with bounded image and $|g'| \le s$, and $\mathcal{G}_K^{\mathrm{bend}}(s, S) \subset \mathcal{G}(s, S)$ for the subclass obeying
$|g'(x) - g'(y)| \le 0.2 K |x - y|$ on $S$.

\begin{theorem}[Shadowing area-to-graph transfer and prefix entrance pullback]\label{thm:sec5-shadow-carry}
Assume $K = 2\pi k \ge 10000$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Let $F, G : \RR^2 \to [0, \infty)$ be bounded measurable with $G$ $\ZZ^2$-periodic, such that $F(p) > 0$ implies $p$ is
  admissible of length $n \ge 8$ and $F(p) \le G(w)$ for all $w \in \mathcal{N}_{k,n}(p)$ with $q_n(w) = q_n(p)$. If
  $\int_{\TT^2} G \dd m \le D$, then for every bounded open interval $S \subset \RR$ and $g \in \mathcal{G}(0.017, S)$,
  \begin{equation}\label{eq:sec5-shadow-trace}
    \int_S F\bigl(x, g(x)\bigr) \dd x \;\le\; 1.03 D \, \Leb(S) + 1.04 D.
  \end{equation}
  \item If $g \in \mathcal{G}_K^{\mathrm{bend}}(s, S)$ and $|V_k(x)| \ge a$ on $S$ with $a - s \ge 5$, then
  $f(x) = \phi_k(x) - g(x)$ maps $S$ diffeomorphically onto a bounded open interval $f(S)$ with
  $f^{-1} \in \mathcal{G}_K^{\mathrm{bend}}((a - s)^{-1}, f(S))$. Consequently, if $F : \RR^2 \to [0, \infty)$ is bounded measurable
  with $\int_U F(x, h(x)) \dd x \le C \Leb(U) + R$ for all $U$ and $h \in \mathcal{G}_K^{\mathrm{bend}}(t, U)$, where $s \le 0.25$,
  $a - s \ge 5$, $(a - s)^{-1} \le t$, and $a \le r \sigma_{\mathrm{high}}(k)$, then
  $\mathcal{P}_{k,r} F(x, y) = \mathbf{1}_{\{|V_k(x)| > r \sigma_{\mathrm{high}}(k)\}} F(\phi_k(x) - y, x)$ obeys the same bound on
  $\mathcal{G}_K^{\mathrm{bend}}(s, U)$ with $(C', R') = \bigl(1.00011 C + \frac{4}{a-s} R,\, 0.502 \cdot \frac{4}{a-s} R\bigr)$.
  \item Across the $12$-step entrance operator $\mathcal{E}_k = \mathcal{P}_{k,5.99}^4 \circ \mathcal{P}_{k,15.99}^7 \circ
  \mathcal{P}_{k,89.99}$, any bounded measurable $F$ obeying the trace bound $(C, R)$ on $\mathcal{G}_K^{\mathrm{bend}}(0.017, U)$
  satisfies, on every local $0.563$-record sample $[a, b]$ at $(x, t, j)$ with
  $0.00074 M(k)^{-1} \le v_j^*(x, t)(b - a) \le 0.00075$,
  \begin{equation}\label{eq:sec5-carry-enter}
    \int_a^b (\mathcal{E}_k F)\bigl(q_j(x, y), q_{j-1}(x, y)\bigr) \dd y
    \;\le\; (b - a)\bigl(1.028 C + 0.056 R\bigr).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
In~(i), extend $g$ on $S = (a, b)$ to a $1$-Lipschitz map on $\RR$. Integrating~\eqref{eq:sec5-shadow-jac} over
$|y - g(x)| < 0.497$ cancels $-\tau_{k,n}(y - g(x))$ and gives mass $\ge 0.975$. For fixed $y$,
$x \mapsto X_y(x) = \Xi_{k,n}(y; (x, g(x)))$ has derivative $J_{k,n} + g'(x) K_{k,n}$, maps into $(a - 0.002, b + 0.002)$, and is
injective because $X_y(x) = X_y(z)$ gives $|x - z| \le 0.01|g(x) - g(z)| \le 0.01|x - z|$ by Proposition~\ref{prop:sec5-shadow}(ii).
Fubini's theorem, 1D substitution, and $\ZZ^2$-periodicity of $G$ give
$0.975 \int_a^b F(x, g(x)) \dd x \le (b - a + 1.004) \int_{\TT^2} G \dd m$, proving~\eqref{eq:sec5-shadow-trace}.

In~(ii), $|f'(x)| = |V_k(x) - g'(x)| \ge a - s \ge 5$ implies $|f(x) - f(y)| \ge 5|x - y|$, while
$|f'(x) - f'(y)| \le (6.8 + 0.2) K |x - y| = 7 K |x - y|$, so
$|(f^{-1})'(u) - (f^{-1})'(v)| \le \frac{7 K}{25}|x - y| \le \frac{7 K}{125}|u - v| \le 0.2 K |u - v|$. Changing variables gives
$\int_U |f'(x)|(F(f(x), x) - C) \dd x \le R$; on each quarter-wave monotonicity window of $|V_k|$, the co-monotone minorant
$m(x) = \min(|f'(x)|, \max(0.5 K, |V_k(x)|) - s) \ge a - s$ satisfies $|f'(x)| \le 1.00011 \, m(x)$, so layer-cake integration against
$1/m(x)$ and summing over at most $4(\Leb(U) + 0.502)$ quarter-waves yields $(C', R')$.

In~(iii), on $[a, b]$ with $w = v_j^*(x, t)$ and $d = b - a$, Proposition~\ref{prop:sec5-zoom-chart} gives
$|\partial_y q_j| \ge 0.983 w$, image length $\le w d(1 + 11.25 w d)$, and inverse graph
$g_j \in \mathcal{G}_K^{\mathrm{bend}}(0.15, q_j((a, b)))$ (using~\eqref{eq:sec5-zoom-deviates} at $i = j$ to bound
$|g_j'(u) - g_j'(v)| \le 0.2 K |u - v|$). Dividing by $0.983 w$ bounds the initial integral by
$d(1.0265 C + 13750000 \sigma_{\mathrm{high}}(k) R)$; applying~(ii) at $89.99$, seven times at $15.99$, and four times at $5.99$ (the
last cancelling $\sigma_{\mathrm{high}}(k)$) yields~\eqref{eq:sec5-carry-enter}.
\end{proof}

\subsection{Zoomed Phase Charts, Multi-Scale Interval Covers, and Early Failures}\label{subsec:zoom-cover}

\correspondence{Implemented in \lean{Zoom} (\lean{Phase\allowbreak.lean}, \lean{Deviation\allowbreak.lean},
\lean{Window\allowbreak.lean}, \lean{Chart\allowbreak.lean}, \lean{Scan\allowbreak.lean}, \lean{Nearby\allowbreak.lean},
\lean{Shield\allowbreak.lean}, \lean{Premium\allowbreak.lean}, and \lean{Early\allowbreak.lean}) and \lean{Cover}
(\lean{Ordered\allowbreak.lean} and \lean{Arranged\allowbreak.lean}); key declarations include \lean{Zoom.\allowbreak deviates},
\lean{Zoom.\allowbreak Patch.\allowbreak price}, \lean{Zoom.\allowbreak shield}, \lean{Cover.\allowbreak Ordered.\allowbreak bound},
\lean{Zoom.\allowbreak joint}, \lean{Zoom.\allowbreak premium}, and \lean{Zoom.\allowbreak early\_payment}.}

Fix $x \in \RR$ and vary $y \in \RR$ along the slice $q_{-1}(x, y) = x$, $q_0(x, y) = y$,
$q_{i+1}(x, y) = \phi_k(q_i(x, y)) - q_{i-1}(x, y)$ with $c_i(x, y) = V_k(q_i(x, y))$. Differentiating in $y$ gives
$\partial_y q_i(x, y) = v_i(x, y) = \operatorname{Re} F_i(c(x, y))$ and
$\partial_y q_{i-1}(x, y) = \tilde{v}_i(x, y) = \operatorname{Re} P_i(c(x, y))$. Set
$v_i^*(x, y) = \max(|v_i(x, y)|, |\tilde{v}_i(x, y)|) > 0$, $f_i(x, y) = L^{-1}\log v_i^*(x, y)$, and
$B_i(x, y) = \sum_{m=0}^{i-1} w_m(x, y)$ ($w_m \in [0.825, 1]$ for $K \ge 10000$). An index $j \in \NN$ is a \emph{$\gamma$-record}
at $(x, t)$ if $f_i(x, t) - \gamma B_i(x, t) \le f_j(x, t) - \gamma B_j(x, t)$ for all $0 \le i \le j$.

\begin{proposition}[Quadratic record deviation envelope and zoomed phase charts]\label{prop:sec5-zoom-chart}
Assume $K \ge 10000$, and let $j \ge 1$ be a $0.56$-record at $(x, t)$. Set $E_{j,i} = e^{0.56 L(B_i(x, t) - B_j(x, t))}$
($0 \le i \le j$) and $\Delta_j(y) = v_j^*(x, t) |y - t|$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item One has $|v_j(x, t)| = v_j^*(x, t)$, $E_{j,i} \le 0.0142$ for $i < j$, and
  $\max(M(k)/5, |c_i(x, t)| + 2) E_{j,i}^2 \le 0.404 E_{j,i+1}^2$. Whenever $\Delta_j(y) \le 0.04$, every $0 \le i \le j$ satisfies
  \begin{equation}\label{eq:sec5-zoom-deviates}
    \begin{aligned}
      \bigl|q_i(x, y) - q_i(x, t) - v_i(x, t)(y - t)\bigr| &\;\le\; 11.25 \, \Delta_j(y)^2 E_{j,i}^2, \\
      \bigl|v_i(x, y) - v_i(x, t)\bigr| &\;\le\; 22.5 \, v_j^*(x, t) \Delta_j(y) E_{j,i}^2,
    \end{aligned}
  \end{equation}
  and the same bounds hold for $q_{i-1}$ and $\tilde{v}_i$.
  \item On any $[a, b] \ni t$ with $v_j^*(x, t)(b - a) \le 0.04$, $\Phi_j(y) = q_j(x, y)$ obeys $|\Phi_j'(y)| \ge 0.1 v_j^*(x, t)$,
  maps $(a, b)$ diffeomorphically onto an interval of length at most $(1 + 11.25 v_j^*(x, t)(b - a)) v_j^*(x, t)(b - a)$, and
  satisfies $q_{j-1}(x, \Phi_j^{-1}(\cdot)) \in \mathcal{G}(0.15, \Phi_j((a, b)))$. If $j$ is a $0.563$-record with
  $f_j(x, t) \in [\lambda_r, \lambda_r + 1]$ and $v_j^*(x, t)(b - a) \le 0.00075$, then every $y \in [a, b]$ is a $0.56$-record with
  $f_j(x, y) \in [\lambda_r - 0.002, \lambda_r + 1.002]$ and $0.983 v_j^*(x, t) \le |v_j(x, y)| \le v_j^*(x, y) \le 1.017 v_j^*(x, t)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $B_j - B_i \ge 0.825$ ($i < j$), $E_{j,i} \le e^{-0.462 L} \le 0.0142$, forcing $|\tilde{v}_j(x, t)| \le 0.0142 v_j^*(x, t) <
v_j^*(x, t)$ and hence $|v_j(x, t)| = v_j^*(x, t)$, while
$e^{L w_i} E_{j,i}^2 = e^{-0.12 L w_i} E_{j,i+1}^2 \le e^{-0.099 L} E_{j,i+1}^2 \le 0.404 E_{j,i+1}^2$. Inducting on
$i \le j$,~\eqref{eq:sec5-zoom-deviates} holds trivially at $i = 0$; at $i < j$ it implies
$|q_i(x, y) - q_i(x, t)| \le 1.014 \Delta_j(y) E_{j,i}$ and $|v_i(x, y)| \le 1.014 v_j^*(x, t) E_{j,i}$, and
substituting~\eqref{eq:sec5-taylor-bounds} into the second-order difference equations for the Taylor errors closes the step since
$0.404(11.25 + 5 \cdot 3.142 \cdot 1.014^2) < 11.25$ and $0.404(22.5 + 5 \cdot 6.284 \cdot 1.014^2) < 22.5$. Evaluating~(i) at
$i = j$ ($E_{j,j} = 1$) gives $|\Phi_j'(y)| \ge 0.1 v_j^*(x, t)$ and $|\tilde{v}_j(x, y)| \le 0.15 |\Phi_j'(y)|$, while for
$\Delta_j(y) \le 0.00075$, $|w_i(x, y) - w_i(x, t)| \le 0.00005$ ($i < j$) preserves the $0.56$-record property.
\end{proof}

\begin{theorem}[Multi-scale ordered interval cover]\label{thm:sec5-ordered-cover}
Let $f : \RR \to [0, \infty)$ be bounded and measurable, let $a \le b$, $0 < q \le 1$, $\delta > 0$, $m > 0$, $n \in \NN$, and let
$V : \{0, \dots, n-1\} \times \RR \to (0, \infty)$ satisfy:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $q^n f(z) \le 1$ for all $z \in [a, b)$;
  \item whenever $0 \le l < n$, $z \in [a, b)$, and $q^l f(z) > 1$, one has $V_l(z) \ge m$, and if $l + 1 < n$ with
  $q^{l+1} f(z) > 1$, then $1.0001 V_{l+1}(z) \le \delta V_l(z)$;
  \item whenever $0 \le l < n$, $z \in [a, b)$ with $q^l f(z) > 1$, and $[s, u) \subset [a, b)$ obeys $z \in [s, u]$,
  $z - s \le V_l(z)$, $u \le s + V_l(z)$, and $V_l(y) \le 1.0001 V_l(z)$ for all $y \in [s, u)$ with $q^l f(y) > 1$, there exists a
  bounded measurable shield $J : \RR \to [0, \infty)$ with $\int_s^{s+V_l(z)} J(t) \dd t \le (q - \delta) V_l(z)$ and $J(t) \ge 1$
  whenever $t \in [s, s + V_l(z))$ obeys $|t - x| \le \delta V_l(z)$ for some $x \in [s, u)$ with $f(x) > 0$.
\end{enumerate}
If $R > 0$ bounds $V_0(z)$ whenever $z \in [a, b)$ and $f(z) > 1$, then $\int_a^b f(t) \dd t \le (b - a) + R$.
\end{theorem}

\begin{proof}
Set $f_l = q^l f$. By downward induction on $l \in \{0, \dots, n\}$, we show that for any $[x, y) \subset [a, b)$, any $\tilde{R} > 0$
bounding $V_l$ on $\{z \in [x, y) : f_l(z) > 1\}$, and any bounded measurable $g \ge 0$ satisfying $g(t) \ge 1$ on $[z, z + \tilde{R})$
whenever $z \in [x, y)$ and $f(z) > 0$, one has $\int_x^y f_l \le \int_x^{y + \tilde{R}} g$. At $l = n$, $f_n \le 1$ gives $f_n \le g$
on $[x, y)$. Given the claim at $l + 1$, we sweep across $[x, y)$ in at most $\lceil(y - x)/m\rceil$ steps: if
$E = \{z \in [x, y) : f_l(z) > 1\}$ is empty, $f_l \le g$ on $[x, y)$; otherwise set $s = \inf E$ and pick
$z\in A=\{w\in E:w-s\le V_l(w)\}$ with $V_l(z)>\sup V_l(A)/1.0001$.
Such a choice exists because $V_l\ge m>0$ on $E$, so $A$ contains
points arbitrarily close to $s$, and $V_l$ is bounded there.
If $w\in E$ and $w-s\le V_l(z)$, then either $V_l(w)\le V_l(z)$ or
$w-s\le V_l(z)<V_l(w)$, in which case $w\in A$.
Both cases give $V_l(w)\le1.0001 V_l(z)$.
Put $u=\min(y,s+V_l(z))$ and extend the shield $J$ of~(c) by $\tilde g(t)=J(t)$ for
$t < s + V_l(z)$ and $\tilde{g}(t) = 1$ for $t \ge s + V_l(z)$. For any $w \in [s, u)$ with $f_{l+1}(w) > 1$,~(b) gives
$V_{l+1}(w) \le (\delta/1.0001)V_l(w) \le \delta V_l(z)$. Applying the level-$(l+1)$ claim on $[s, u)$ with $\tilde{R}' = \delta V_l(z)$
and $\tilde{g}$ yields
\[
  q \int_s^u f_l(t) \dd t \;=\; \int_s^u f_{l+1}(t) \dd t
  \;\le\; \int_s^{s + V_l(z)} J(t) \dd t + \delta V_l(z) \;\le\; q V_l(z),
\]
so $\int_s^u f_l \le V_l(z) \le \int_s^{s+V_l(z)} g$. Advancing $x$ to $s + V_l(z) \ge x + m$ finishes in finitely many steps; taking
$l = 0$ and $g \equiv 1$ gives $\int_a^b f \le b - a + R$.
\end{proof}

\begin{remark}[Fractional-weight separated arrangements]\label{rem:sec5-arranged-cover}
When $\{0, 1\}$-valued indicators are replaced by fractional weights $F_i : \RR \to [0, 1]$ with scales $V_i \le R$ satisfying
$1.0001 V_j(z) \le \delta V_i(z)$ whenever $i + n_0 \le j$ and $F_i(z), F_j(z) > 0$, replacing $1 \le J(t)$ in
Theorem~\ref{thm:sec5-ordered-cover}(c) by the fractional mask condition $F_i(x) \le J(t)$ yields the exact same inductive moment
bound over $n_0$-separated index sets $T \subset \NN$, providing the multi-scale cover input for moderate-regime relay estimates.
\end{remark}

Write $y \in \mathcal{E}_j(x)$ (\emph{early failure} at date $j$) if $j$ is a $0.56$-record at $(x, y)$ with $f_j(x, y) \ge 12$ and
$\delta_k((y, x), j + i) \le 6$ for some $0 \le i < 4$ or $\delta_k((y, x), j + i) \le 16$ for some $4 \le i < 11$.

\begin{theorem}[Exponential decay of separated early failures and linear prefix envelope]\label{thm:sec5-early-payment}
Assume $K = 2\pi k \ge 10000$, and let $x \in \RR$ and $[a, b) \subset \RR$ satisfy $b - a \ge M(k)^{-10}$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every finite $26$-separated set $S \subset \NN$ ($i, j \in S,\, i < j \implies i + 26 \le j$),
  \begin{equation}\label{eq:sec5-early-joint}
    \int_a^b \prod_{j \in S} \mathbf{1}_{\mathcal{E}_j(x)}(y) \dd y \;\le\; 1.001 (b - a) (0.0241)^{|S|}.
  \end{equation}
  \item For every $A \in \NN$, there exists a bounded measurable $W : \RR \to [0, \infty)$ such that
  $\sum_{j=0}^{n-1} \mathbf{1}_{\mathcal{E}_j(x)}(y) \le 0.029 n + W(y)$ for all $0 \le n \le A$ and $y \in \RR$, and
  $\int_a^b W(y) \dd y \le 315 (b - a) \le 365 (b - a)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\mathcal{K}_k = \mathcal{H}_{k,6.01}^4(\mathcal{H}_{k,16.01}^7(0))$, where $\mathcal{H}_{k,q} F(u_1, u_2) = 1$ if
$|V_k(u_1)| \le q \sigma_{\mathrm{high}}(k)$ and $F(\phi_k(u_1) - u_2, u_1)$ otherwise. Combining the sublevel bound
$\int_U \mathbf{1}_{\{|V_k| \le q \sigma_{\mathrm{high}}(k)\}} \le 0.000064 q(\Leb(U) + 0.502)$ with one-step graph pushforward across
seven steps at $q = 16.01$ and four steps at $q = 6.01$ gives
$\int_U \mathcal{K}_k(u, h(u)) \dd u \le 0.01113 \Leb(U) + 0.000308$ for all $h \in \mathcal{G}(0.15, U)$. Set
$r_j(y) = 0.04/v_j^*(x, y) = 0.04 M(k)^{-f_j(x, y)}$ and $\delta_k = 2 M(k)^{-12} \le 10^{-6}$. On $[s, s + r_j(t))$ containing
$t \in \mathcal{E}_j(x)$, $i \le 10$ steps of $M(k)$-Lipschitz growth ensure that any $z \in [s, u) \cap \mathcal{E}_j(x)$ forces
$\mathcal{K}_k(q_j(x, y), q_{j-1}(x, y)) \ge 1$ and $1.001|v_j(x, y)| \ge v_j^*(x, t)$ whenever $|y - z| \le \delta_k r_j(t)$ and
$r_j(z) \le 1.0001 r_j(t)$. By Proposition~\ref{prop:sec5-zoom-chart}(ii),
$J(y) = \min\bigl(1, \frac{1.001}{v_j^*(x,t)}|v_j(x,y)| \mathcal{K}_k(q_j(x, y), q_{j-1}(x, y))\bigr)$ integrates on
$[s, s + r_j(t))$ to at most $1.001(0.01113(1.45)(0.04) + 0.000308)/0.04 \, r_j(t) < (0.0241 - \delta_k) r_j(t)$, while
$i + 26 \le j$ at a $0.56$-record gives $f_j - f_i \ge 0.56 \cdot 0.825 \cdot 26 = 12.012 > 12$ and thus
$1.0001 r_j(y) \le \delta_k r_i(y)$. Applying Theorem~\ref{thm:sec5-ordered-cover} to
$(0.0241)^{-|S|} \prod_{j \in S} \mathbf{1}_{\mathcal{E}_j(x)}$ with $R = 0.04 M(k)^{-12} \le 0.001(b - a)$
yields~\eqref{eq:sec5-early-joint}.

In~(ii), since $e^{0.25(\xi - 0.029)} \le 0.99281 + 0.2822 \xi$ for $\xi \in \{0, 1\}$, backward recursion over $S$ via
$F_{\{i\} \cup S'} = 0.2822 \mathbf{1}_{\mathcal{E}_i} + 0.99281 F_{S'} + 0.2822 \mathbf{1}_{\mathcal{E}_i} F_{S'}$ and
$0.2822 \cdot 0.0241 + 0.99281 \cdot 19 + 0.2822 \cdot 0.0241 \cdot 19 < 19$ constructs $F_S \ge 0$ dominating
$\exp\bigl(0.25 \sum_{j \in S,\, j < n}(\mathbf{1}_{\mathcal{E}_j(x)} - 0.029)\bigr) - 1$ with
$\int_a^b F_S \le 19 \cdot 1.001(b - a)$ when $S$ is $26$-separated. Using $e^{0.25 u} \le 1 + v \implies u \le 8.2 + 0.2 v$ gives
$W_S = 8.2 + 0.2 F_S$ with $\int_a^b W_S \le 12.1(b - a)$; summing $W_{S_r}$ over the $26$ residue classes modulo $26$ in
$\{0, \dots, A-1\}$ gives $26 \cdot 12.1 = 314.6 \le 315$.
\end{proof}

\subsection{Multi-Scale Record Accounting, Tail Schedules, and Torus Score Integration}\label{subsec:decay}

\correspondence{Implemented in the \lean{Decay} modules \lean{Records\allowbreak.lean}, \lean{Debit\allowbreak.lean},
\lean{Arms\allowbreak.lean}, \lean{Choices\allowbreak.lean}, \lean{Tail\allowbreak.lean}, \lean{Lattice\allowbreak.lean},
\lean{Exponential\allowbreak.lean}, \lean{Pointwise\allowbreak.lean}, \lean{Scale\allowbreak.lean}, \lean{Cell\allowbreak.lean}, and
\lean{Integral\allowbreak.lean}; key declarations include \lean{Decay.\allowbreak Track.\allowbreak missed},
\lean{Decay.\allowbreak comparison}, \lean{Decay.\allowbreak latticeSchedule}, \lean{Decay.\allowbreak packages},
\lean{Decay.\allowbreak Tests.\allowbreak fund}, \lean{Decay.\allowbreak on\_cell}, and \lean{Decay.\allowbreak scalar}.}

Let $(f_n, B_n)_{n \ge 0}$ be a \emph{growth track} ($f_0 = B_0 = 0$, $f_{n+1} - f_n \le B_{n+1} - B_n \in [0.825, 1]$). On the dyadic
height grid $\lambda_r = r/4096$ ($r \in \NN$), set $\mathcal{G}(H) = \{r \in \NN : 13 \le \lambda_r \le H - 1516\}$. A level $r$ is
\emph{seen} if some $0.563$-record $j \ge 1$ satisfies $\max_{i < j} f_i \le \lambda_r \le f_j$ (whence
$f_j \in [\lambda_r, \lambda_r + 1]$), and $j$ is \emph{near} $r$ if $f_j \in [\lambda_r - 0.002, \lambda_r + 1.002]$.

\begin{lemma}[Unseen record levels and outward arm row deficits]\label{lem:sec5-arms-records}
The following record-counting and outward-arm deficit estimates hold:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For any growth track $(f_n, B_n)$, $n \in \NN$, and $H \in \RR$ with $f_n \ge H - 0.08$,
  \begin{equation}\label{eq:sec5-unseen-bound}
    \frac{1}{4096}\,\#\bigl\{r \in \mathcal{G}(H) : r \text{ is not seen}\bigr\}
    \;\le\; \frac{563}{437}\bigl(B_n - H + 0.08\bigr) + \frac{n}{4096}.
  \end{equation}
  \item Assume $K \ge 10000$, set $L = \log M(k)$, and let $u : \ZZ \to [-1, 1]$ be an exact zero-residual admissible field of radii
  $(a+1, b+1)$ at $z \in \TT^2$ ($u_0 = 1$ and $V_k(q_i(z)) u_i = u_{i-1} + u_{i+1}$ for $-a \le i \le b$). Set $z_L = z^\dagger$,
  $z_R = f_k^{\mathrm{comp}}(z)$, $c^L = c(z_L)$, $c^R = c(z_R)$, $E = \max(|u_{-(a+1)}|, |u_{-a}|, |u_b|, |u_{b+1}|) \in (0, 1]$, and
  $H = -L^{-1}\log E \ge 0$. Then $u_{-1} + u_1 = V_k(q_0(z))$, $u_{-m} = \tilde{\ell}_m(c^L, u_{-1})$,
  $u_m = \tilde{\ell}_m(c^R, u_1)$, and $\min(f_a(z_L), f_b(z_R)) \ge H - 0.08$. Moreover, for
  $\mathbf{p}_m(c, r) = \ell_m(c, r) + i \tilde{\ell}_m(c, r)$, the step deficits
  $\Delta_m(c, r) = L^{-1}\log\|S(c_m)\|_{\opnorm} + L^{-1}(\log|\mathbf{p}_{m+1}| - \log|\mathbf{p}_m|) \ge 0$ satisfy
  $\sum_{m=0}^{n-1} \Delta_m(c, r) \le \sum_{m=0}^{n-1} L^{-1}\log\|S(c_m)\|_{\opnorm} - H + 0.08$ whenever
  $\max(|\ell_n|, |\tilde{\ell}_n|) \le E$, and whenever $|\ell_m(c, r)| \ge 2|\tilde{\ell}_m(c, r)|$,
  \begin{equation}\label{eq:sec5-penalty-bound}
    1 - \operatorname{pen}_L\bigl(|c_m|\bigr) \;\le\; \frac{5}{8}\Delta_m(c, r), \qquad
    \operatorname{pen}_L(x) \;=\; \max\!\left(0,\; 1 - \frac{\log\max(1,\, (x - 0.5)/1.12)}{0.8 L}\right).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
In~(i), let $M_m = \max_{i \le m} f_i$ and $G_m = \max_{i \le m}(f_i - 0.563 B_i)$. Inducting on $m$, the count of unseen levels in
$(0, M_m]$ is at most $4096(M_m - \frac{1000}{437} G_m) + m$, since record steps ($G_{m+1} \ge G_m$) add no unseen levels and obey
$G_{m+1} - G_m \le 0.437(M_{m+1} - M_m)$, while non-record steps ($G_{m+1} = G_m$) add at most $4096(M_{m+1} - M_m) + 1$ levels;
$G_n \ge M_n - 0.563 B_n$ and $M_n \ge H - 0.08$ give~\eqref{eq:sec5-unseen-bound}. In~(ii), the $i = 0$ equation gives
$u_{-1} + u_1 = V_k(q_0(z))$, index reflection/shift identifies $u_{\mp m}$ with $\tilde{\ell}_m$, and
$v_n \tilde{\ell}_n - \tilde{v}_n \ell_n = 1$ gives $2 E v_n^* \ge 1$, so $f_n \ge H - L^{-1}\log 2 \ge H - 0.08$. Since
$\|S(c_m)^{-1}\|_{\opnorm} = \|S(c_m)\|_{\opnorm}$, $\Delta_m \ge 0$ and telescopes via $|\mathbf{p}_0| \ge 1$ and
$|\mathbf{p}_n| \le 2 E$. When $|\ell_m| \ge 2|\tilde{\ell}_m|$, $|\mathbf{p}_m| \le 1.12|\ell_m|$,
$|\mathbf{p}_{m+1}| \ge (|c_m| - 0.5)|\ell_m|$, and $\|S(c_m)\|_{\opnorm} \ge (|c_m| - 0.5)/1.12$, so
$((|c_m| - 0.5)/1.12)^2 |\mathbf{p}_m| \le \|S(c_m)\|_{\opnorm} |\mathbf{p}_{m+1}|$ when $(|c_m| - 0.5)/1.12 > 1$,
yielding~\eqref{eq:sec5-penalty-bound}.
\end{proof}

\begin{proposition}[Two-arm linear debit comparison]\label{prop:sec5-debit-comparison}
Under the hypotheses of Lemma~\ref{lem:sec5-arms-records}\textup{(ii)}, suppose that
\[
 \sum_{m=0}^{a-1}\mathbf{1}_{\mathcal E_m}(z_L)\le0.029a+W,\qquad
 \sum_{m=0}^{b-1}\mathbf{1}_{\mathcal E_m}(z_R)\le0.029b+V .
\]
Let $(D_r,S_r)_{r\in\mathcal G(H)}$ satisfy $D_r\ge0$,
$D_r \ge 1$ when $r$ is seen on both arms, $\sum_{r \in \mathcal{G}(H)} (0.06 S_r - 0.023 D_r - 10^{-6}) \le 4096 \cdot 1524 Z$, and
whenever $S_r < D_r$ either $z_L$ has a $0.56$-record $j$ near $r$ with
$D_r - S_r \le \mathbf{1}_{\mathcal{E}_j}(z_L) + \frac{5}{8}\Delta_{j+1512}(c^L, u_{-1})$ or $z_R$ has a $0.56$-record $l$ near $r$
with $D_r - S_r \le \mathbf{1}_{\mathcal{E}_l}(z_R) + \frac{5}{8}\Delta_{l+1512}(c^R, u_1)$. Writing
$A_a(z_L) = \sum_{m=0}^{a-1} L^{-1}\log\|S(c_m^L)\|_{\opnorm}$ and $A_b(z_R) = \sum_{m=0}^{b-1} L^{-1}\log\|S(c_m^R)\|_{\opnorm}$,
one has
\begin{equation}\label{eq:sec5-reimbursement}
  \begin{aligned}
    H - \frac{0.46\bigl(B_a(z_L) + B_b(z_R)\bigr) + 0.363\bigl(A_a(z_L) + A_b(z_R)\bigr) + 0.017(a + b + 1)}{2} \\
    \;\le\; \frac{1540 \cdot 0.37 + 0.603(W + V) + 15240 Z}{2.077}.
  \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Since $\frac{1}{4096}\#\mathcal{G}(H) \ge H - 1529$, subtracting~\eqref{eq:sec5-unseen-bound} on both arms bounds
$D^* = \frac{1}{4096}\sum_{r \in \mathcal{G}(H)} D_r$ below by
$H - 1531 - \frac{1126}{437}\bigl(\frac{1}{2}(B_a(z_L) + B_b(z_R)) - H\bigr) - \frac{a+b}{4096}$. Conversely, any $0.56$-record $j$ on
$z_L$ near $r \in \mathcal{G}(H)$ obeys $f_j(z_L) \le \lambda_r + 1.002 \le H - 1514.998 < f_a(z_L) - 1514$, forcing $j + 1512 < a$;
since $f_j \in [\lambda_r - 0.002, \lambda_r + 1.002]$ restricts $\lambda_r$ to an interval of width $1.004$, each $j$ is near at most
$4096 \cdot 1.004 + 1 < 1.005 \cdot 4096$ labels $r$. Summing $D_r - S_r$ via Lemma~\ref{lem:sec5-arms-records}(ii) gives
\begin{align*}
  E^* &\;=\; \frac{1}{4096}\sum_{r \in \mathcal{G}(H)} (D_r - S_r) \\
  &\;\le\; 1.005\left(0.029(a + b) + W + V + \frac{5}{8}\bigl(A_a(z_L) + A_b(z_R) - 2H + 0.16\bigr)\right).
\end{align*}
Using $0.06 S_r - 0.023 D_r = 0.037 D_r - 0.06(D_r - S_r)$ and $\frac{1}{4096}\#\mathcal{G}(H) \le H$ yields
$0.37 D^* - 0.6 E^* \le 15240 Z + 0.00001 H$. Since $0.37(1 + \frac{1126}{437}) + 0.6(1.005)(5/4) - 0.00001 > 2.077$, dividing by
$2.077$ proves~\eqref{eq:sec5-reimbursement}.
\end{proof}

\begin{proposition}[Continuous and discrete lattice tail schedules and reserve packaging]\label{prop:sec5-tail-packages}
Prefix-uniform payment reserves propagate and package across scales as follows:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Let $Z : \RR \to [0, \infty)$ be bounded and measurable on $[a, b)$ ($a \le b$). For $d \in \RR$ and $\theta \ge 0$,
  $Z_d(t) = \max(0, d + Z(t))$ obeys $(Z_d(t) - \theta)_+ = (Z(t) - (\theta - d))_+$. In the \emph{continuous schedule},
  $\int_a^b (Z - \theta)_+ \le (b - a) e^{-\theta}$ ($\theta \ge 0$) implies $\int_a^b (Z_{\log y} - \theta)_+ \le (b - a) y e^{-\theta}$
  for all $y > 0$. In the \emph{two-sided lattice schedule} with $h > 0$, $q \in (0, 1)$, and $q(1 + h) = 1$,
  $\int_a^b (Z - m h)_+ \le (b - a) q^m$ ($m \in \NN$) implies that whenever $y \ge 1 - q h$ admits $w \le h$ with $1 + w \le y$ and
  $1 + q w \le y$, setting $d = \min(h, y - 1, (y - 1)/q) \in [-h, h]$ gives $w \le d$ and
  $\int_a^b (Z_d - m h)_+ \le (b - a) y q^m$ for all $m \in \NN$.
  \item Assume $K \ge 10000$, $\delta_i = M(k)^{-\lambda_i - 1523}$, and $R_i = 0.00074 M(k)^{-\lambda_i}$. Suppose every
  $t \in [u, v)$ admitting $0.563$-records $(j, l)$ on $(z_L, z_R)$ at $\lambda_i \ge 13$ with
  $(v - u)\max(v_j^*(z_L), v_l^*(z_R)) \in [0.00074, 0.00075]$ admits an integrable $Y : [u, v) \to [0, 1]$ with
  $\int_u^v Y \le 0.375(v - u)$ such that all $s, s' \in [u, v)$ with $|s - s'| \le 2\delta_i$ satisfy the acceptance hypothesis of
  Proposition~\ref{prop:sec5-debit-comparison} at $(x, s)$ with $(D_i, S_i) = (1, Y(s'))$. Then for every $x \in \RR$, $A \in \NN$,
  and cell $[a, b)$ with $b - a \ge M(k)^{-10}$, there exists a bounded measurable reserve $Z \ge 0$ certifying all prefix truncations
  of $\mathcal{G}(A)$ simultaneously on $[a, b)$ with $\int_a^b Z(t) \dd t \le b - a$.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(i), $(Z_d - \theta)_+ = \max(-\theta, d + Z - \theta) = (Z - (\theta - d))_+$ since $\theta \ge 0$. The continuous update follows
directly for $\theta \ge \log y$ and from $1 - \theta + \log y \le e^{\log y - \theta}$ for $\theta < \log y$. For the lattice schedule
at $\theta = m h$, convexity of $\xi \mapsto (Z(t) - \xi)_+$ interpolates between $\theta$ and $\theta - h$ with weight
$\alpha = d/h \in [0, 1]$ when $d \ge 0$ (giving factor $(1 - \alpha) + \alpha(1 + h) = 1 + d \le y$), and between $\theta$ and
$\theta + h$ with weight $\alpha = -d/h \in [0, 1]$ when $d < 0$ (giving $(1 - \alpha) + \alpha q = 1 + q d \le y$ via $1 - q = q h$).

In~(ii), convexity of $\exp$ on $[0, 0.06]$ gives $\exp(0.06 Y - 0.023 - 10^{-6}) \le 0.97727 + 0.06044 Y$, whose block mean is at most
$0.97727 + 0.06044 \cdot 0.375 < 0.9999995$, while ineligible points pay $-10^{-6}$ ($e^{-10^{-6}} < 0.9999995$) and boundary strips of
width $\le R_i$ pay $0.037 - 10^{-6}$ ($e^{0.037} < 2$), absorbed whenever the parent length is $\ge 4 \times 10^6 R_i$. With spacing
$N_{\mathrm{sp}} = 1524 \times 4096$, $j \ge i + N_{\mathrm{sp}}$ gives $4 \times 10^6 R_j \le M(k)^{-\lambda_j + 1} \le \delta_i$, and
$4 \times 10^6 R_i \le M(k)^{-10}$ for $\lambda_i \ge 13$. Applying the continuous schedule within each residue class modulo
$N_{\mathrm{sp}}$ and averaging the $N_{\mathrm{sp}}$ resulting reserves produces $Z$ with $\int_a^b Z(t) \dd t \le b - a$.
\end{proof}

\begin{theorem}[Torus integral bound for two-sided window scores]\label{thm:sec5-scalar-bound}
Assume $K = 2\pi k \ge 10000$ and suppose the local two-arm test hypothesis of Proposition~\ref{prop:sec5-tail-packages}\textup{(ii)}
holds at parameter $k$. For $A, B \ge 3$ and $z \in \TT^2$, let $\mathcal{B}_{A,B}(z) \ge 0$ be the maximum of zero and all values of
\[
  -\frac{\log \max(|u_{-a}|, |u_{-a+1}|, |u_{b-1}|, |u_b|)}{\log M(k)} - \mathcal{C}_k^{\mathrm{high}}(a, b, z)
\]
over $3 \le a \le A$, $3 \le b \le B$, and exact zero-residual admissible fields $u$ of radii $(a, b)$ at $z$, where
$\mathcal{C}_k^{\mathrm{high}}(a, b, z)$ is the subtracted two-arm cost in~\eqref{eq:sec5-reimbursement}. Then
\begin{equation}\label{eq:sec5-6200}
  10^8 \int_{\TT^2} \mathcal{B}_{A,B}(z) \dd m(z) \;\le\; 6200.
\end{equation}
\end{theorem}

\begin{proof}
Let $\mathcal{P}_5^{\mathrm{exact}}(k) \subset \TT^2$ be the set of points admitting an exact zero-residual admissible field of radii
$(5, 5)$, and $\mathcal{R}_5(k) \subset \TT^2$ the relaxed radius-five peak set (residual $\le M(k)^{-4}$ on $|i| \le 4$). On any
slice interval $[a, b)$ with $M(k)^{-10} \le b - a \le 2 M(k)^{-10}$ at fixed $x \in \RR$, Theorem~\ref{thm:sec5-early-payment}(ii)
furnishes a left-arm envelope $W$ on $z_L(t) = \pi(t, x)$ and, via reflection $t \mapsto \phi_k(x) - t$
($z_R(t) = z_L(\phi_k(x) - t)$), a right-arm envelope $V$, each with integral $\le 365(b - a)$. Combining $W$, $V$, and the reserve $Z$
of Proposition~\ref{prop:sec5-tail-packages}(ii) inside~\eqref{eq:sec5-reimbursement} gives
$\int_a^b \mathcal{B}_{A,B}(\pi(x, t)) \dd t \le \frac{1540 \cdot 0.37 + 0.603(730) + 15240}{2.077}(b - a) \le 7850(b - a)$. If some
$r \in [a, b)$ satisfies $\pi(x, r) \in \mathcal{P}_5^{\mathrm{exact}}(k)$ via $u$, then for all $t \in [a, b)$ and $|i| \le 4$,
$|V_k(q_i(x, t)) - V_k(q_i(x, r))| \le 2\pi M(k)^{|i|+1}|t - r| \le 4\pi M(k)^{-5} \le M(k)^{-4}$, so
$\pi(x, t) \in \mathcal{R}_5(k)$ across the entire cell $[a, b)$. Partitioning $[0, 1)$ into such cells and integrating over
$x \in [0, 1)$ gives
\[
  10^8 \int_{\mathcal{P}_5^{\mathrm{exact}}(k)} \mathcal{B}_{A,B}(z) \dd m(z)
  \;\le\; 7850 \cdot 10^8 m\bigl(\mathcal{R}_5(k)\bigr)
  \;\le\; 7850 \cdot 0.751 \;=\; 5895.35.
\]
For $z \notin \mathcal{P}_5^{\mathrm{exact}}(k)$, any exact admissible field of radii $a, b \ge 3$ has $\min(a, b) \le 4$, hence height
$\le 4$ by Lemma~\ref{lem:sec5-arms-records}(ii), while $\mathcal{C}_k^{\mathrm{high}}(a, b, z) \ge 0$ and the three-row balance
$|u_{\pm 1}|\le 2/\max(1,|V_k(q_{\pm 1}(z))|)$ with $u_{-1} + u_1 = V_k(q_0(z))$ forces the central determinant fee
$\Phi_k^{\mathrm{fee}}(z)=F_k(z)\ge12$, giving $\mathcal{B}_{A,B}(z) \le \frac{1}{3}\Phi_k^{\mathrm{fee}}(z)$. Since
$10^8 \int_{\TT^2} \Phi_k^{\mathrm{fee}} \dd m \le 730$ for $K \ge 10000$, adding $5895.35 + 730/3 < 6138.69 \le 6200$
establishes~\eqref{eq:sec5-6200}.
\end{proof}

\section{High-Kick Flow Decomposition, Phase-Oscillation Exclusions, and Upper-Ray Closure}\label{sec:high-regime}

\correspondence{This section corresponds to \leanmod{Comparison/\allowbreak High.lean} and the module hierarchies \leanmod{High/},
\leanmod{Flow/}, \leanmod{Later/}, \leanmod{Pressure/}, \leanmod{Match/}, \leanmod{Expansion/}, \leanmod{Oscillation/}, \leanmod{Slow/}, and
\leanmod{Comparable/} under \leanmod{StandardMap\allowbreak Moderate\allowbreak Threshold/}, culminating in \lean{Comparable.\allowbreak
uniform}, \lean{Expansion.\allowbreak loss}, and \lean{High.\allowbreak control}.}

Throughout this section we work on the closed upper parameter ray
\begin{equation}\label{eq:high-ray-domain}
  K \;=\; 2\pi k \;\ge\; 10000, \qquad M \;=\; M(k) \;=\; K + 4 \;\ge\; 10004,
\end{equation}
without excising any resonant or near-resonant parameter $k$. On this ray the logarithmic base $\Lambda = \log M$ satisfies $\Lambda > 9.21$, and
the starting even block length $n_0 = 300{,}000$ treated in Section~\ref{sec:determinants-bonds} satisfies $\beta_{300000}(k) < 3 \times
10^{-3}$. Our objective is to prove the uniform strict finite-length loss bound
\[
  \beta_n(k) \;<\; \frac{1}{250} \;=\; 0.004 \;<\; \frac{11}{1250} \;=\; 0.0088
  \qquad \text{for all } n \ge 1 \text{ and all } K \ge 10000,
\]
by ruling out any minimal first crossing $N \ge 300{,}000$ of the scaled threshold $10^8\,\beta_N(k) \ge 400{,}000$.

The argument couples two analytic channels. First (Subsections~\ref{subsec:high-observables}--\ref{subsec:high-removal-and-coupling}), we
transport weighted symbolic itineraries across sloped one-dimensional phase graphs to construct stationary integrable interval-debt processes on
$\TT^2$, and combine them with downward return-segment removal and Chebyshev second-moment coupling of bidirectional failure frequencies. This
bounds $0.1\,x_N(k)$ at any first crossing $N > 300{,}000$ by an affine function of a cap-independent window score charge $C_N(k)$ plus a
quadratic function of $x_N(k)$. Second (Subsections~\ref{subsec:pressure-match-expansion}--\ref{subsec:high-closure}), we establish $C_N(k) \le
6200$ by reducing paired excursion rarity via four-cutoff exponential pressure, Jacobi cone growth-debt matching, and complex Wronskian boundary
reciprocals to a rescaled interval gap exclusion on patches of length $T_k = \sqrt{M}$, which we prove across all arm-speed ratios by polynomial
root isolation in the slow-arm regime and signed proxy half-wave telescoping in the comparable-speed regime.

\subsection{High-Ray Observables, Window Score Charge, and Bidirectional Double Failures}\label{subsec:high-observables}

\correspondence{Implemented in \leanmod{Comparison/\allowbreak High.lean} (\lean{High.x}, \lean{High.\allowbreak Crossing},
\lean{High.\allowbreak Estimates}, \lean{High.\allowbreak crossing\_impossible}), \leanmod{High/\allowbreak Weights.lean} (\lean{High.\allowbreak
high\_rows}, \lean{High.\allowbreak clip}, \lean{High.\allowbreak weight\_le\_clip}), \leanmod{High/\allowbreak Dates.lean},
\leanmod{High/\allowbreak Local.lean}, \leanmod{High/\allowbreak Physical.lean} (\lean{High.\allowbreak Debts}, \lean{High.\allowbreak Errors}),
and \leanmod{High/\allowbreak Observer.lean} (\lean{High.\allowbreak price}, \lean{High.\allowbreak charge}, \lean{High.C},
\lean{High.\allowbreak doubleFailure}, \lean{High.\allowbreak simultaneous}).}

Let $m$ denote normalized Lebesgue area on $\TT^2 = (\RR/\ZZ)^2$, and let $S_k : \TT^2 \to \TT^2$ be the companion
shift~\eqref{eq:companion-step}. For $z = (q_0, q_{-1}) \in \TT^2$ and $a, b \in \ZZ$, recall from~\eqref{eq:product-distance} that $d_k(z; a, b)
= \Lambda^{-1}\log \|T_k(z; a, b)\|_{\opnorm} \ge 0$ is the base-$M$ cocycle distance, with single-step norm $\delta_k(z, i) = d_k(z; i, i+1) \in
[0, 1]$ and expectation $D_n(k) = \int_{\TT^2} d_k(z; 0, n)\dd m(z)$. Along $S_k^i(z) = (q_i(z), q_{i-1}(z))$, the diagonal potential is $v_k(z,
i) = V_k(q_i(z)) = 2 + K\cos(2\pi q_i(z))$, and the plain logarithmic potential observable is
\begin{equation}\label{eq:plain-potential-obs}
  \ell_k^{\mathrm{obs}}(z, i) \;=\; \ell_k(S_k^i z) \;=\; \frac{\log |v_k(z, i)|}{\Lambda}
  \;\le\; \delta_k(z, i),
\end{equation}
with $\log 0 = 0$. For $\varphi : \ZZ \to \RR$ and $a, b \in \ZZ$, we write $S_\varphi(a, b) = \sum_{i \in [a, b) \cap \ZZ} \varphi(i)$ ($0$ if
$b \le a$).

\begin{definition}[Scaled loss, clipped row weights, and interval debts]\label{def:high-scaled-loss-and-weights}
For $K = 2\pi k \ge 10000$ and $n \in \NN$, define the \emph{high-ray scaled per-step loss}
\begin{equation}\label{eq:high-x-def}
  x_n(k) \;=\; 10^8\,\beta_n(k),
\end{equation}
so $x_n(k) = 10^8\bigl(D_1(k) - D_n(k)/n\bigr)$ for $n \ge 1$. At clipping ratio $5$, define the \emph{clipped physical row weight} $w_k$ and
\emph{clipping deficit} $\kappa_k$ on $\TT^2 \times \ZZ$ by
\begin{equation}\label{eq:high-row-weight-and-clip}
  w_k(z, i) \;=\; \frac{\log \max\bigl(M/5,\; |v_k(z, i)| + 2\bigr)}{\Lambda}, \qquad
  \kappa_k(z, i) \;=\; \max\Bigl(0,\; \frac{\log(M/5)}{\Lambda} - \ell_k^{\mathrm{obs}}(z, i)\Bigr).
\end{equation}
An orbit $z \in \TT^2$ admits \emph{interval debts} $(y, \zeta)$ for $y, \zeta : \ZZ \to [0, \infty)$ if for every integer pair $a \le b$,
\begin{align}
  S_{\ell_k^{\mathrm{obs}}(z,\cdot)}(a, b) &\;\ge\; 0.89\,(b - a) - 36 - S_y(a, b), \label{eq:debt-lower}\\
  S_{\kappa_k(z,\cdot)}(a, b) &\;\le\; 0.028\,(b - a) + 36 + S_\zeta(a, b). \label{eq:debt-upper}
\end{align}
\end{definition}

\begin{lemma}[Row-weight floor and clipping comparison]\label{lem:high-row-weight-bounds}
For every $k \in \RR$ with $K \ge 10000$, one has $9.21 < \Lambda$, $\log(10004) \le 9.22$, and $\Lambda^{-1}\log(M/5) \ge 0.825$. Consequently,
for all $z \in \TT^2$ and $i \in \ZZ$,
\begin{equation}\label{eq:row-weight-budget}
  0.825 \;\le\; w_k(z, i) \;\le\; 1, \qquad
  \delta_k(z, i) \;\le\; w_k(z, i) \;\le\; \ell_k^{\mathrm{obs}}(z, i) + \kappa_k(z, i) + 0.0002.
\end{equation}
Whenever $z$ admits interval debts $(y, \zeta)$, every integer interval $a \le b$ satisfies
\begin{equation}\label{eq:row-weight-segment-debt}
  S_{w_k(z,\cdot)}(a, b) \;\le\; S_{\ell_k^{\mathrm{obs}}(z,\cdot)}(a, b) + 0.0282\,(b - a) + 36 + S_\zeta(a, b).
\end{equation}
\end{lemma}

\begin{proof}
Applying $\log u \le u - 1$ to $u = (3^9/2)/10000$ and $u = 10004/(3^9/2)$ gives $\Lambda \ge \log 10000 > 9.21$ and $\log 10004 \le 9.22$. From
$5^3 \le 2^7$ and $(2\cdot 5)^4 = 10000 \le M$, we deduce $3\log 5 \le 7\log 2$ and $4(\log 2 + \log 5) \le \Lambda$, hence $\log 5 \le
0.175\,\Lambda$ and $\Lambda^{-1}\log(M/5) \ge 0.825$. Since $|v_k(z, i)| + 2 \le M$ and $\|A(v)\|_{\opnorm} \le |v| + 2$, we have $0.825 \le
w_k(z, i) \le 1$ and $\delta_k(z, i) \le w_k(z, i)$. Setting $u = \max(M/5, |v_k(z, i)|) \ge 2000$ gives $\max(M/5, |v_k(z, i)| + 2) \le u + 2$
and $\Lambda^{-1}\log((u + 2)/u) \le 0.001/9.21 < 0.0002$; since $\Lambda^{-1}\log u \le \ell_k^{\mathrm{obs}}(z, i) + \kappa_k(z, i)$ in both
branches of the maximum,~\eqref{eq:row-weight-budget} holds, and summing with~\eqref{eq:debt-upper} yields~\eqref{eq:row-weight-segment-debt}.
\end{proof}

For half-window lengths $a, b \ge 1$ and $z \in \TT^2$, define the continuous window penalty
\begin{equation}\label{eq:high-window-price}
  \Pi_{k,a,b}(z) \;=\; \frac{1}{2}\Biggl(0.46 \sum_{\substack{j \in (-a, b) \\ j \ne 0}} w_k(z, j)
  + 0.363 \sum_{\substack{j \in (-a, b) \\ j \ne 0}} \delta_k(z, j) + 0.017\,(a + b - 1)\Biggr).
\end{equation}
For any finite set $\mathcal{L} \subset \NN_{\ge1} \times \NN_{\ge1}$, let $\mathcal{S}_{k,\mathcal{L}}(z) \ge 0$ denote the best-field excursion score at $z$
relative to $\{\Pi_{k,a,b}\}_{(a,b) \in \mathcal{L}}$ (Section~\ref{sec:peaks-charts}), namely the positive part of the supremum over $(a, b) \in
\mathcal{L}$ and all $(a, b, 0)$-admissible fields $u$ at $z$ of $h_k(a, b; u) - \Pi_{k,a,b}(z)$, where $h_k(a, b; u) = -\log_M
\mathcal{E}_{a,b}(u)$ with the four entries in \eqref{eq:end-size-height}.
The empty family has score zero.

\begin{definition}[Window score charge and bidirectional double-failure frequency]\label{def:charge-and-double-failure}
For any finite $\mathcal{L} \subset \NN_{\ge1} \times \NN_{\ge1}$, define the \emph{scaled window score charge}
\begin{equation}\label{eq:charge-def}
  \mathcal{C}_k(\mathcal{L}) \;=\; 10^8 \int_{\TT^2} \mathcal{S}_{k,\mathcal{L}}(z)\dd m(z).
\end{equation}
Set $\mathcal{W}_3(N) = \{(a, b) \in \NN^2 : a, b \ge 3,\; a + b - 1 \le N\}$, $\mathcal{B}_3(A, B) = \{(a, b) \in \NN^2 : 3 \le a \le A,\; 3 \le
b \le B\}$, and $C_N(k) = \mathcal{C}_k(\mathcal{W}_3(N))$. Writing $L_k(z; t, s) = \sum_{i = \min(t,s)}^{\max(t,s)-1} w_k(z, i)$, define for $t
\in \ZZ$, $\varsigma \in \{+1, -1\}$, and $N \in \NN$ the \emph{short-prefix qualification set} and \emph{directional failure set}
\begin{align}
  \mathcal{Q}_k(t, \varsigma) &\;=\; \bigcap_{i=1}^{200}
    \Bigl\{z \in \TT^2 : d_k(z; t, t + \varsigma i) \;\ge\; 0.77\,L_k(z; t, t + \varsigma i)\Bigr\},
    \label{eq:qualified-def}\\
  \mathcal{F}_{k,N}(t, \varsigma) &\;=\; \bigcup_{\substack{j \ge 200 \\ j < 8000 \text{ or } 0 \le t + \varsigma j \le N}}
    \Bigl\{z \in \TT^2 : d_k(z; t, t + \varsigma j) \;\le\; 0.60\,L_k(z; t, t + \varsigma j)\Bigr\}.
    \label{eq:fails-def}
\end{align}
The \emph{bidirectional double-failure event} at date $t$ is
\begin{equation}\label{eq:double-failure-def}
  \mathcal{D}_{k,N}(t) \;=\; \bigl(\mathcal{Q}_k(t, +1) \cap \mathcal{F}_{k,N}(t, +1)\bigr)
  \;\cap\; \bigl(\mathcal{Q}_k(t, -1) \cap \mathcal{F}_{k,N}(t, -1)\bigr).
\end{equation}
For $N\ge1$ this gives the occupation count $\nu_{k,N}(z) = \sum_{t=0}^{N-1} \mathbf{1}_{\mathcal{D}_{k,N}(t)}(z)$ and \emph{scaled double-failure frequency}
\begin{equation}\label{eq:simultaneous-P-def}
  P_N(k) \;=\; \frac{10^8}{N} \sum_{t=0}^{N-1} m\bigl(\mathcal{D}_{k,N}(t)\bigr)
  \;=\; \frac{10^8}{N} \int_{\TT^2} \nu_{k,N}(z)\dd m(z).
\end{equation}
\end{definition}

In the terminology of Proposition~\ref{prop:first-crossing-reduction}, a \emph{high-ray first crossing} is a $(10^8, 300{,}000, 400{,}000)$-first
crossing $N$, i.e.\ $N \ge 300{,}000$, $x_N(k) \ge 400{,}000$, and $x_j(k) < 400{,}000$ for all $300{,}000 \le j < N$.

\begin{lemma}[Cap monotonicity and abstract first-crossing exclusion]\label{lem:abstract-high-crossing}
Let $k \ge 0$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item The sequence $N \mapsto C_N(k)$ is monotone nondecreasing. If $\mathcal{C}_k(\mathcal{B}_3(A, B)) \le 6200$ for all $A, B \ge 3$, then
  $C_N(k) \le 6200$ for all $N \in \NN$.
  \item Suppose $x_{300000}(k) < 400{,}000$, $C_N(k) \le 6200$ for infinitely many $N$, and every high-ray first crossing $N$ satisfies
  \begin{equation}\label{eq:abstract-crossing-hypotheses}
    P_N(k) \;\le\; \frac{1.04}{10^8}\Bigl(\frac{x_N(k) + 10000}{0.32}\Bigr)^2
    \qquad\text{and}\qquad
    0.1\,x_N(k) \;\le\; 13800 + 1.4\,C_N(k) + P_N(k).
  \end{equation}
  Then no high-ray first crossing exists, and $\beta_n(k) < 1/250$ for every integer $n \ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) follows from $\mathcal{W}_3(N_1) \subseteq \mathcal{W}_3(N_2)$ ($N_1 \le N_2$) and $\mathcal{W}_3(N) \subseteq \mathcal{B}_3(\max(3, N),
\max(3, N))$. For~(ii), monotonicity of $C_\bullet(k)$ gives $C_m(k) \le 6200$ for all $m \in \NN$. At any high-ray first crossing $N$,
Proposition~\ref{prop:first-crossing-reduction}(ii) (with $Q = 10^8$, $n_0 = 300{,}000$, $b = 400{,}000$) gives $N > 300{,}000$ and $N(x_N(k) -
400{,}000) \le 2 \times 10^8$, whence $x_N(k) < 400{,}000 + \frac{2000}{3} < 401{,}000$. Then~\eqref{eq:abstract-crossing-hypotheses} yields
$P_N(k) < \frac{1.04 \times 411^2}{10.24} < 17{,}200$ and $40{,}000 \le 0.1\,x_N(k) < 13{,}800 + 1.4(6200) + 17{,}200 = 39{,}680$, a
contradiction. Proposition~\ref{prop:first-crossing-reduction}(i) concludes $\beta_n(k) < 1/250$ for all $n \ge 1$.
\end{proof}

\subsection{Sloped-Graph Transport, Power-Boost Envelopes, and Two-Sided Itinerary Debts}\label{subsec:flow-debts}

\correspondence{Implemented across \leanmod{Flow/\allowbreak Starter.lean}--\leanmod{Flow/\allowbreak Errors.lean}, with key declarations
\lean{Flow.\allowbreak layers}, \lean{Flow.\allowbreak pull}, \lean{Flow.\allowbreak send\_le}, \lean{Flow.\allowbreak Row.\allowbreak
Market.\allowbreak sum}, \lean{Flow.\allowbreak marketA}, \lean{Flow.\allowbreak marketB}, \lean{Flow.\allowbreak debts}, and
\lean{Flow.\allowbreak errors}.}

To establish~\eqref{eq:debt-lower}--\eqref{eq:debt-upper} almost surely on $\TT^2$, lift $S_k$ to $\RR^2$ via $(x, x_{-1}) \mapsto (\phi_k(x) -
x_{-1}, x)$, where $\phi_k(x) = 2x + k\sin(2\pi x)$ satisfies $\phi_k'(x) = V_k(x)$ and $\phi_k''(x) = -2\pi K\sin(2\pi x)$. Define the high-kick
potential scale and normalized radius
\begin{equation}\label{eq:high-scale-and-rad}
  \sigma_{\mathrm{hi}}(k) \;=\; \frac{M}{10000} \;\ge\; 1, \qquad
  r_k(x) \;=\; \frac{|V_k(x)|}{\sigma_{\mathrm{hi}}(k)} \;\in\; [0,\, 10000].
\end{equation}

A \emph{window} $S \subset \RR$ is a bounded open interval $(\alpha, \beta)$ ($\alpha \le \beta$). For $s \ge 0$, $g : \RR \to \RR$ is an
\emph{$s$-sloped graph on $S$} if $g$ is strictly differentiable on $S$ with $|g'(x)| \le s$ and $g(S)$ is bounded. A Borel map $F : X \to \RR$
is a \emph{bounded payment} if $0 \le F \le B_F$ for some $B_F \ge 0$. We write $\mathrm{Bound}(t, F, C, R)$ for $F : \RR^2 \to \RR$ if $\int_S
F(x, g(x))\dd x \le C\,\Leb(S) + R$ holds for every window $S$ and every $t$-sloped graph $g$ on $S$. Given an order-connected set $P \subset (0,
\infty)$ with $\inf P \ge a > 0$, an antitone measurable profile $G$ with $0 \le G \le B$ on $P$, and scale $\sigma \ge 1$ with $r_{k,\sigma}(x)
= |V_k(x)|/\sigma$, define the one-step transfer operator
\begin{equation}\label{eq:flow-send-operator}
  (\mathcal{T}_{k,\sigma,P,G} F)(x, y) \;=\;
  \mathbf{1}_P\bigl(r_{k,\sigma}(x)\bigr)\,G\bigl(r_{k,\sigma}(x)\bigr)\,F\bigl(\phi_k(x) - y,\, x\bigr).
\end{equation}

\begin{lemma}[Sloped-graph pullback, layer integration, and reflected strip bounds]\label{lem:flow-send-le}
Assume $K \ge 1550$ and $\sigma \ge 1$, and set $\delta_0 = 0.502$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Let $P \subset \RR$ be order-connected with $\inf P \ge a > s \ge 0$ and $0 \le G \le B$ antitone on $P$. If $F : \RR^2 \to \RR$ is a
  bounded payment satisfying $\mathrm{Bound}(t, F, C, R)$ for some $t \ge (a - s)^{-1}$ and $C, R \ge 0$, then for every window $S \subset \RR$
  and every $s$-sloped graph $g$ on $S$,
  \begin{equation}\label{eq:flow-send-le}
    \begin{aligned}
      \int_S (\mathcal{T}_{k,\sigma,P,G} F)\bigl(x, g(x)\bigr)\dd x
      &\;\le\; C \int_S \mathbf{1}_P\bigl(r_{k,\sigma}(x)\bigr)\,G\bigl(r_{k,\sigma}(x)\bigr)
        \Bigl(1 + \frac{2s}{r_{k,\sigma}(x) - s}\Bigr)\dd x \\
      &\qquad + \frac{4 B R}{a - s}\bigl(\Leb(S) + \delta_0\bigr),
    \end{aligned}
  \end{equation}
  where $\delta_0$ may be replaced by $0$ when $S = (0, 1)$ and $g$ is constant.
  \item If $D, J > 0$ satisfy $D\,|\phi_k''(x)|/\sigma \ge 4$ whenever $r_{k,\sigma}(x) \le J$, then for every $[a_0, b_0] \subseteq [0, J]$,
  every nonnegative $g \in L^1((a_0, b_0])$, and every window $S \subset \RR$,
  \begin{equation}\label{eq:density-band-estimate}
    \int_S \mathbf{1}_{(a_0, b_0]}\bigl(r_{k,\sigma}(x)\bigr)\,g\bigl(r_{k,\sigma}(x)\bigr)\dd x
    \;\le\; \Bigl(D \int_{a_0}^{b_0} g(u)\dd u\Bigr)\bigl(\Leb(S) + \delta_0\bigr),
  \end{equation}
  with $\delta_0 = 0$ when $S = (0, 1)$. Moreover, if $f : \RR \to [0, \infty)$ is a $1$-periodic bounded payment satisfying $\int_S f \le
  C\,\Leb(S) + R$ for all windows $S$, then for all $0 \le L \le J$ and $c \in \RR$,
  \begin{equation}\label{eq:reflected-strip-bound}
    \int_0^1 \mathbf{1}_{\{u : r_{k,\sigma}(c - u) \le L\}}(y)\,f(y)\dd y \;\le\; C\,D\,L + 2R.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), let $T \subseteq S$ be a subwindow on which $|V_k|$ is monotone and $r_{k,\sigma}(T) \subseteq P$. Since $\sigma \ge 1$, $|V_k(x)| \ge
r_{k,\sigma}(x) \ge a > s$ on $T$, so $\psi(x) = \phi_k(x) - g(x)$ satisfies $|\psi'(x)| = |V_k(x) - g'(x)| \ge |V_k(x)| - s \ge a - s > 0$. Thus
$\psi$ maps any subwindow $U \subseteq T$ diffeomorphically onto a window $\psi(U)$ with $(a - s)^{-1}$-sloped inverse $\psi^{-1}$, and changing
variables $z = \psi(x)$ gives $\int_U \bigl((|V_k(x)| - s) F(\psi(x), x) - (|V_k(x)| + s) C\bigr)\dd x \le \int_{\psi(U)} (F(z, \psi^{-1}(z)) -
C)\dd z \le R$. On $T$, the weight $m(x) = G(r_{k,\sigma}(x))/(|V_k(x)| - s)$ is monotone with $0 \le m(x) \le B/(a - s)$, so each superlevel set
$\{x \in T : m(x) > \lambda\}$ is order-connected with interior $U_\lambda$ of equal measure. Fubini's theorem integrates the $U_\lambda$ bound
over $\lambda \in (0, B/(a - s))$ to yield $\le BR/(a - s)$, and $\frac{|V_k| + s}{|V_k| - s} \le 1 + \frac{2s}{r_{k,\sigma} - s}$ completes the
single-branch estimate. Since $V_k$ vanishes at $z_* \in [0.25, 0.251]$, $|V_k|$ is monotone on each quarter-cell $[n, n + z_*]$, $[n + z_*, n +
1/2]$, $[n + 1/2, n + 1 - z_*]$, $[n + 1 - z_*, n + 1]$, and any window $S$ meets at most $4(\Leb(S) + 0.502)$ quarter-cells (exactly $4$ when $S
= (0, 1)$), giving~\eqref{eq:flow-send-le}.

For~(ii), $|r_{k,\sigma}'(x)| \ge 4/D$ on each monotone subwindow mapped into $(a_0, b_0]$ bounds each quarter-cell integral by
$\frac{D}{4}\int_{a_0}^{b_0} g(u)\dd u$, giving~\eqref{eq:density-band-estimate}. For~\eqref{eq:reflected-strip-bound}, substituting $x = c - y$
via $1$-periodicity gives $\int_0^1 \mathbf{1}_{\{r_{k,\sigma} \le L\}}(x)\,f(c - x)\dd x$; since $V_k$ is monotone on $(0, 1/2)$ and on $(1/2,
1)$, $\{r_{k,\sigma} \le L\}$ meets each half in one interval of reflected integral $\le C\int \mathbf{1}_{\{r_{k,\sigma} \le L\}} + R$,
and~\eqref{eq:density-band-estimate} on $(0, 1)$ yields $C D L + 2R$.
\end{proof}

At $\sigma = \sigma_{\mathrm{hi}}(k)$ and $K \ge 10000$, elementary trigonometry verifies Lemma~\ref{lem:flow-send-le}(ii) with $(D, J) =
(d_{\mathrm{fine}}, 400) = (0.000064, 400)$ and $(D, J) = (d_{\mathrm{wide}}, 2000) = (0.0000652, 2000)$. Fix $\tau = 0.075$, exponential tilt
$\gamma = \tau\log 10000 \ge 0.69075$, and the power-boost profiles
\begin{equation}\label{eq:GA-GB-def}
  G_A(u) \;=\; 0.92683\,\max\Bigl(1,\, \frac{10000}{u}\Bigr)^{0.075}, \qquad
  G_B(u) \;=\; 0.980845\,\max\Bigl(1,\, \frac{2000}{u}\Bigr)^{0.075}.
\end{equation}

\begin{table}[t]
\centering
\caption{Certified rational parameters for the three symbolic flow ledgers on $K \ge 10000$: the
lower potential-debt ledger $A$, the upper clipping-debt ledger $B$, and the four-cutoff
pressure-count ledger $\Pi$ (Lemma~\ref{lem:pressure-and-match}).}\label{tab:flow-rows}
\small
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
Ledger & $w$ & $j$ & $l$ & $s_H$ & $s_D$ & $s_W$ & $b_0$ & $B_{\max}$ & $q$ & $\omega$ & $e_0$ \\
\midrule
Row $A$ & $0.75$ & $9.0$ & $110$ & $0.0093$ & $0.113$ & $1.37$ & $0.926830$ & $1.29986$ & $0.98045$ & $0.05362$ & $1/350$ \\
Row $B$ & $0.75$ & $9.0$ & $70$  & $0.0146$ & $0.113$ & $1.37$ & $0.980845$ & $1.26124$ & $0.99080$ & $0.00500$ & $1/550$ \\
Row $\Pi$ & $0.56$ & $10.8$ & $90$ & $0.0170$ & $0.094$ & $1.85$ & $0.971000$ & $1.12839$ & $0.99671$ & $0.01291$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Frozen power-boost averages and inductive word credit]\label{lem:flow-market-credit}
Assume $K \ge 10000$. For Rows~$A$ and~$B$ of Table~\ref{tab:flow-rows}, partition $(w, \infty)$ into $H = (l, \infty)$, $D = (j, l]$, and $W =
(w, j]$, and set $G_{\mathrm{fr}}(x) = G(\max(l, r_k(x)))$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Every window $S \subset \RR$ satisfies $\int_S G_{\mathrm{fr}}(x)\dd x \le q\,\Leb(S) + \omega$.
  \item Let $T : \RR^2 \to [0, \infty)$ be a $\ZZ^2$-periodic bounded payment satisfying $\int_S T(x, g(x))\dd x \le U e_0(\Leb(S) + \delta_0)$
  for all windows $S$, continuous graphs $g$, and some $U \ge 0$. Define $S_n^{(H)}, S_n^{(D)} : \RR^2 \to [0, \infty)$ by $S_0^{(\sigma)} \equiv
  0$ and
  \begin{equation}\label{eq:word-series-recursion}
    S_{n+1}^{(\sigma)} \;=\; T + \mathcal{T}_H S_n^{(H)} + \mathcal{T}_D S_n^{(D)}
      + \mathbf{1}_{\{\sigma = H\}}\,\mathcal{T}_W \mathcal{T}_H S_n^{(H)},
      \qquad \sigma \in \{H, D\},
  \end{equation}
  where $\mathcal{T}_P = \mathcal{T}_{k,\sigma_{\mathrm{hi}}(k),P,G}$. Then for all $n \in \NN$, $\sigma \in \{H, D\}$, windows $S$, and
  $s_\sigma$-sloped graphs $g$ on $S$,
  \begin{equation}\label{eq:inductive-credit-bound}
    \int_S S_n^{(\sigma)}\bigl(x, g(x)\bigr)\dd x \;\le\;
    U\Biggl(\int_S G_{\mathrm{fr}}(x)\dd x + \rho_\sigma\Biggr),
  \end{equation}
  with $(\rho_H, \rho_D) = (0.009, 0.0078)$ for Row~$A$ and $(0.0045, 0.0035)$ for Row~$B$. In particular, $\int_0^1 S_n^{(H)}(y, x)\dd y \le U(q
  + \omega + \rho_H)$, while $L_n(y, x) = T(y, x) + (\mathcal{T}_D S_n^{(D)})(y, x) + \mathbf{1}_{\{r_k(\phi_k(x) - y) \le l\}}(\mathcal{T}_H
  S_n^{(H)})(y, x)$ satisfies $\int_0^1 L_n(y, x)\dd y \le U\beta_{\mathrm{sec}}$ for a constant $\beta_{\mathrm{sec}}$ independent of $n$ and
  $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i) in Row~$B$, $G_B(\max(70, u)) - b_0$ vanishes for $u \ge 2000$, so exact integration of $u^{-\tau}$ and~\eqref{eq:density-band-estimate}
at $d_{\mathrm{wide}}$ give $\int_S G_{\mathrm{fr}} \le q_B\,\Leb(S) + \omega_B$. In Row~$A$, Proposition~\ref{prop:one-step-lower} gives
$\int_0^1 (\log M - \log|V_k(x)|)\dd x \le \log(2M/K) \le 0.694$. Convexity of $v \mapsto e^{\tau v}$ on $[0, \log 5]$ bounds $G_A(u) \le b_0(1 +
0.08\log(10000/u))$ on $[2000, 10000]$, while~\eqref{eq:density-band-estimate} controls the positive excess on $(0, 2000]$, yielding $\int_0^1
G_{\mathrm{fr}} \le 0.98045 = q_A$ and $\omega_A = q_A - b_0$ by $1$-periodicity.

For~(ii), induction on $n$ converts~\eqref{eq:inductive-credit-bound} via~(i) and $G_{\mathrm{fr}} \le B_{\max}$ into $\mathrm{Bound}(s_H,
S_n^{(H)}, Uq, U(\omega + \rho_H))$ and $\mathrm{Bound}(s_\sigma, S_n^{(\sigma)}, U B_{\max}, U\rho_\sigma)$. Applying
Lemma~\ref{lem:flow-send-le}(i)--(ii) to each operator in~\eqref{eq:word-series-recursion} (since $(l - s_\sigma)^{-1} \le s_H$, $(j -
s_\sigma)^{-1} \le s_D$, $(w - s_H)^{-1} \le s_W$, $(l - s_W)^{-1} \le s_H$), the pointwise domination $q\mathbf{1}_H G + q G(l)(\mathbf{1}_D +
\mathbf{1}_W) \le q G_{\mathrm{fr}}$ and slack $(1 - q)b_0\,\Leb(S) \le (1 - q)\int_S G_{\mathrm{fr}}$ absorb all distortion and edge terms,
closing~\eqref{eq:inductive-credit-bound}. Evaluating on $S = (0, 1)$ and applying~\eqref{eq:reflected-strip-bound} at $c = \phi_k(x)$, $L = l$
gives the period-one bounds for $S_n^{(H)}$ and $L_n$.
\end{proof}

\begin{proposition}[Two-sided alarm-itinerary decomposition and stationary interval debts]\label{prop:flow-interval-debts}
For every $k \in \RR$ with $K \ge 10000$, there exist integrable functions $\bar{y}_k, \bar{\zeta}_k : \TT^2 \to [0, \infty)$ satisfying
\begin{equation}\label{eq:flow-debt-expectations}
  10^8 \int_{\TT^2} \bar{y}_k(z)\dd m(z) \;\le\; 450, \qquad
  10^8 \int_{\TT^2} \bar{\zeta}_k(z)\dd m(z) \;\le\; 435,
\end{equation}
such that for $m$-almost every $z \in \TT^2$, the stationary processes $y_k(z, i) = \bar{y}_k(S_k^i z)$ and $\zeta_k(z, i) = \bar{\zeta}_k(S_k^i
z)$ satisfy~\eqref{eq:debt-lower}--\eqref{eq:debt-upper} for all $a \le b$ in $\ZZ$.
\end{proposition}

\begin{proof}
Set $r_k(z, i) = |v_k(z, i)|/\sigma_{\mathrm{hi}}(k)$, which is strictly positive for all $i \in \ZZ$ on an $S_k$-invariant full-measure set
$\Omega_0 \subseteq \TT^2$. On $\Omega_0$, $\Lambda \ge \log 10000$, $e^{-0.11\gamma} \le 0.92683$, and $e^{-0.028\gamma} \le 0.980845$ yield
\begin{equation}\label{eq:pointwise-exp-fit}
  \exp\Bigl(\gamma\bigl(0.89 - \ell_k^{\mathrm{obs}}(z, i)\bigr)\Bigr) \;\le\; G_A\bigl(r_k(z, i)\bigr),
  \qquad
  \exp\Bigl(\gamma\bigl(\kappa_k(z, i) - 0.028\bigr)\Bigr) \;\le\; G_B\bigl(r_k(z, i)\bigr).
\end{equation}

For either ledger $(G, l)$ with $f(i) = 0.89 - \ell_k^{\mathrm{obs}}(z, i)$ or $\kappa_k(z, i) - 0.028$, call $i \in \ZZ$ a \emph{primary alarm}
if $r_k(z, i) \le 0.75$ and a \emph{secondary alarm} if $r_k(z, i) \in (0.75, 9]$ with $\min(r_k(z, i-1), r_k(z, i+1)) \le l$. Every alarm-free
interval decomposes into steps in $H$, steps in $D$, and isolated $W$-steps flanked by $H$-steps, so $\exp(\gamma S_f(a_1, b_1))$ is dominated by
$S_n^{(\sigma)}$ for $n > b_1 - a_1$, while an initial alarm at $a_0$ pairs $\min(n, \sqrt{G(r_k(z, a_0))})$ on $x_{a_0}$ with $S_{n+1}^{(H)}$
(primary) or $L_n$ (secondary, since $r_k(z, a_0+1) > l$ forces $r_k(z, a_0-1) \le l$). By Lemma~\ref{lem:flow-market-credit}(ii) and monotone
convergence as $n \to \infty$, the supremum envelopes over all finite words are integrable on $\TT^2$ and finite on an $S_k$- and
$\mathcal{R}_k$-invariant full-measure set $\Omega_1 \subseteq \Omega_0$, where $\mathcal{R}_k$ is the area-preserving time-reversal involution
($r_k(\mathcal{R}_k z, i) = r_k(z, -i)$). Reading inter-alarm gaps forward (or via $\mathcal{R}_k$ when a primary alarm precedes a secondary
alarm), applying $u \le \frac{1}{1.87} e^{\gamma u}$ ($\gamma e > 1.87$), and discounting unmarked ends by $\eta = 4 \times 10^{-6} \ge
e^{-18\gamma}$ (paying $+18$ per unmarked end, hence $+36$ on alarm-free intervals) gives $S_f(a, b) \le 36 + \sum_{i=a}^{b-1} \mathcal{D}(S_k^i
z)$ on $\Omega_1$. Integrating $\sqrt{G_A}$ and $\sqrt{G_B}$ on $(0, 0.75]$ and $(0.75, 9]$ via~\eqref{eq:density-band-estimate} at
$d_{\mathrm{fine}}$ yields~\eqref{eq:flow-debt-expectations}.
\end{proof}

\subsection{Return-Segment Removal and Second-Moment Coupling of Simultaneous Failures}\label{subsec:high-removal-and-coupling}

\correspondence{Formalized in \leanmod{High/\allowbreak Regular.lean}--\leanmod{High/\allowbreak Comparison.lean} and \leanmod{Motion/\allowbreak
Coupling.lean}, notably \lean{High.\allowbreak Regular.\allowbreak tally}, \lean{High.\allowbreak Sample.\allowbreak simultaneous\_le},
\lean{High.\allowbreak Debts.\allowbreak strings}, \lean{High.\allowbreak Span.\allowbreak remove}, \lean{High.\allowbreak Debts.\allowbreak
remove\_prefix}, \lean{High.\allowbreak Errors.\allowbreak removal}, and \lean{Motion.\allowbreak coupling}.}

Let $\chi(k) \subseteq R_5(k) \subset \TT^2$ be the compact peak sets of Section~\ref{sec:peaks-charts}, with $p_k(z, i) =
\mathbf{1}_{\chi(k)}(S_k^i z)$, and let $e_k(z, i) = c_{\mathrm{red},k}(S_k^i z) \ge 0$ be the reduced fifth-power tridiagonal fee of
Section~\ref{sec:determinants-bonds} (Remark~\ref{rem:reduced-fifth-power}). For $K \ge 10000$, Sections~\ref{sec:peaks-charts}
and~\ref{sec:determinants-bonds} give
\begin{equation}\label{eq:high-peak-and-reduced-mass}
  10^8\,m\bigl(\chi(k)\bigr) \;\le\; 10^8\,m\bigl(R_5(k)\bigr) \;\le\; 0.751, \qquad
  10^8 \int_{\TT^2} c_{\mathrm{red},k}(z)\dd m(z) \;\le\; 318.
\end{equation}
On any peak-free interval $a < b \le a + 7999$ ($S_{p_k(z,\cdot)}(a, b) < 1$), Lemma~\ref{lem:shared-cleared-det}(ii)
and~\eqref{eq:row-weight-segment-debt} yield
\begin{equation}\label{eq:regular-short-clear}
  S_{w_k(z,\cdot)}(a, b) \;\le\; d_k(z; a, b) + 0.0282\,(b - a) + 36.1
  + S_{\zeta_k(z,\cdot)}(a, b) + S_{e_k(z,\cdot)}(a, b).
\end{equation}

\begin{proposition}[Quadratic coupling bound on simultaneous double failures]\label{prop:high-quadratic-failures}
For every $k \in \RR$ with $K \ge 10000$ and every integer $N > 300{,}000$,
\begin{equation}\label{eq:high-simultaneous-bound}
  P_N(k) \;\le\; \frac{1.04}{10^8}\Bigl(\frac{x_N(k) + 10000}{0.32}\Bigr)^2.
\end{equation}
\end{proposition}

\begin{proof}
For $l \ge 200$, set $c(l) = 32 + \lfloor l/1000 \rfloor$ ($c(l) \le 0.161\,l$ for $l \ge 200$ and $c(l) \le 0.005\,l$ for $l \ge 8000$). Call
$[a, a + l)$ \emph{$0.61$-weak} for $(d, w)$ if $d(a, a + l) - d(a, a + c(l)) \le 0.61\,S_w(a + c(l), a + l)$, and let $\mathcal{A}(d, w; a, j)$
mean that $[a, a + l)$ is $0.61$-weak for some $l \in [200, \max(7999, j)]$. Denote the monotone nondecreasing marginal frequencies at $a = 0$
for $(d_k, w_k)$ and its time reversal $(d_k^{\mathrm{rev}}, w_k^{\mathrm{rev}})$ by $\mu_+(j)$ and $\mu_-(j)$. For $0 \le t < N$, shift
invariance under $S_k^t$ and Theorem~\ref{thm:sec5-coupling} (whose planar Jacobian adjustment mean exceeds $0.974 > 1/1.04$) yield
\begin{equation}\label{eq:date-coupling-le}
  m\bigl(\mathcal{D}_{k,N}(t)\bigr) \;\le\; 1.04\,\mu_-(t)\,\mu_+(N - t).
\end{equation}

Fix an almost-sure orbit $z$ satisfying~\eqref{eq:debt-lower}--\eqref{eq:debt-upper} and write $\mathcal{E}_d(a, b) = S_{\Delta_d}(a, b) - d(a,
b)$. If $[a, a + l)$ is $0.61$-weak with $l \ge 8000$, combining~\eqref{eq:debt-lower} and~\eqref{eq:row-weight-segment-debt} on $[a + c(l), a +
l)$ with $c(l) \le 0.005\,l$ gives $0.32\,l \le \mathcal{E}_{d_k(z)}(a, a + l) + S_{y_k(z,\cdot) + 0.61\zeta_k(z,\cdot)}(a, a + l)$. If $200 \le
l \le 7999$, either $S_{p_k(z,\cdot)}(a, a + l) \ge 1$ or~\eqref{eq:regular-short-clear} with $w_k \ge 0.825$ and $c(l) \le 0.161\,l$ gives $l
\le S_{\Omega_k(z,\cdot)}(a, a + l)$, where $\Omega_k = 8000\,p_k + \frac{1}{0.06}(\zeta_k + e_k)$. Splitting $F(i) =
\mathbf{1}_{\mathcal{A}(d_k(z), w_k(z); i, N-i)}$ ($0 \le i < N$) into witnesses with $l \ge 8000$ inside $[0, N)$ and remaining witnesses with
$l \le 7999$ inside $[0, N + 8000)$, Proposition~\ref{prop:greedy-selection} gives $0.32 \sum_{i=0}^{N-1} F(i) \le \mathcal{E}_{d_k(z)}(0, N) +
S_{y_k + 0.61\zeta_k}(0, N) + 0.32\,S_{\Omega_k}(0, N + 8000)$. Integrating over $\TT^2$ using $N + 8000 \le 1.027\,N$
and~\eqref{eq:flow-debt-expectations}--\eqref{eq:high-peak-and-reduced-mass} bounds the scaled overhead rate by $< 6815 \le 10000$, giving $10^8
\sum_{i=0}^{N-1} \mu_\pm(N - i) \le N(x_N(k) + 10000)/0.32$ in both orientations. By Chebyshev's sum inequality for the nondecreasing sequence
$\mu_-(t)$ and nonincreasing sequence $\mu_+(N - t)$ together with $\sum_{t=0}^{N-1} \mu_-(t) \le \sum_{t=0}^{N-1} \mu_-(N - t)$,
\[
  N \sum_{t=0}^{N-1} m\bigl(\mathcal{D}_{k,N}(t)\bigr) \;\le\;
  1.04 \Biggl(\sum_{t=0}^{N-1} \mu_-(N - t)\Biggr)\Biggl(\sum_{t=0}^{N-1} \mu_+(N - t)\Biggr),
\]
which multiplied by $10^8/N^2$ yields~\eqref{eq:high-simultaneous-bound}.
\end{proof}

Say that $z \in \TT^2$ suffers a \emph{forward shortfall at $t$} if $d_k(z; t, b) \le 0.60\,S_{w_k(z,\cdot)}(t, b)$ for some $b \ge t + 200$ with
$b < t + 8000$ or $b \le N$, and a \emph{backward shortfall at $t$} if $d_k(z; a, t) \le 0.60\,S_{w_k(z,\cdot)}(a, t)$ for some $a \le t - 200$
with $t < a + 8000$ or $0 \le a$. Recall also the return threshold $\Theta_\Lambda(R, j) = 4 + \Lambda^{-1}\log(j/R)$ ($\le 0.005\,j$ at $R =
900$ for $j \ge 900$, and $\le 4.3 + j/150000$ at $R = 1500$ for $j \ge 1500$) and the arrival window fees $\mathcal{W}_{\Lambda, R}(z, i) =
\overline{\rho}_{d_k(z)}(i + 1; R, R) + R e^{-4\Lambda}/\Lambda$ and $\mathcal{W}_{\Lambda, R}^{\mathrm{sh}}(z, i) = \varsigma_{d_k(z)}(R, i) +
2R e^{-4\Lambda}/\Lambda$ of Proposition~\ref{prop:arrival-drift}(i) and Lemma~\ref{lem:shared-cleared-det}(i).

\begin{lemma}[Short-prefix shortfall levy and long-return excursion removal]\label{lem:high-span-remove}
Assume $K \ge 10000$ and let $z \in \TT^2$ admit interval debts $(y_k(z, \cdot), \zeta_k(z, \cdot))$. Set $q_k = \frac{1}{0.189}(\zeta_k + e_k) +
200\,p_k$, $\mathcal{B}_k = 0.70\,\mathcal{W}_{\Lambda, 900}^{\mathrm{sh}} + 0.10\,\mathcal{W}_{\Lambda, 1500}$, and $\Gamma_{k,N}(z, i) =
0.024\,y_k(z, i) + 0.322\,\zeta_k(z, i) + 1.4\,\mathcal{S}_{k,\mathcal{W}_3(N)}(S_k^i z) + 1750\,p_k(z, i)$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every $N \in \NN$, there exists $F_{k,N}(z, \cdot) : \ZZ \to [0, \infty)$ satisfying $S_{F_{k,N}(z,\cdot)}(0, N) \le \nu_{k,N}(z) +
  2\,S_{q_k(z,\cdot)}(-201, N + 200)$ such that whenever $0 < a \le b \le N$, $\delta_{\mathrm{pad}} \ge 0$, and every $i \in [a, b)$ either
  suffers simultaneous backward and forward shortfalls or has $\delta_{\mathrm{pad}}(i) \ge 1$,
  \begin{equation}\label{eq:strings-pay}
    0.70\,(b - a) - 450 \;\le\; S_{F_{k,N}(z,\cdot)}(a, b) + S_{\delta_{\mathrm{pad}}}(a, b).
  \end{equation}
  \item Whenever $0 \le a$ and $a + 1500 \le b \le N$ satisfy $d_k(z; a, b) \le D := \Theta_\Lambda(1500, b - a)$,
  \begin{equation}\label{eq:span-remove-bound}
    0.10\,\bigl(S_{\delta_k(z,\cdot)}(a, b) + D\bigr) \;\le\;
    S_{F_{k,N}(z,\cdot)}(a, b) + S_{\mathcal{B}_k(z,\cdot)}(a, b) + S_{\Gamma_{k,N}(z,\cdot)}(a, b).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), if $a_1 < b_1 \le a_1 + 200$ satisfies $d_k(z; a_1, b_1) < 0.77\,S_{w_k(z,\cdot)}(a_1, b_1)$, then either $S_{p_k(z,\cdot)}(a_1, b_1)
\ge 1$, or Lemma~\ref{lem:shared-cleared-det}(ii) and Lemma~\ref{lem:high-row-weight-bounds} give $0.189(b_1 - a_1) \le S_{\kappa_k(z,\cdot) +
e_k(z,\cdot)}(a_1, b_1)$. Thus Proposition~\ref{prop:greedy-selection} and~\eqref{eq:debt-upper} bound the indicator $u_+(i)$ of failed forward
$0.77$-qualification by $S_{u_+}(a, b) \le 0.15(b - a) + 225 + S_{q_k(z,\cdot)}(a, b + 200)$. Applying Proposition~\ref{prop:delay-surplus} in
both orientations yields daily duties $p_\pm(i) \ge 0$ with $S_{u_+ + u_-}(a, b) \le 0.30(b - a) + 450 + S_{p_+ + p_-}(a, b)$ and $S_{p_+ +
p_-}(0, N) \le 2\,S_{q_k(z,\cdot)}(-201, N + 200)$; setting $F_{k,N}(z, i) = \mathbf{1}_{\mathcal{D}_{k,N}(i)}(z) + p_+(i) + p_-(i)$ proves~(i).

For~(ii), set $l = b - a \ge 1500$, $T = 200 + \lfloor l/30000 \rfloor \ge 200$ (so $2D + 4 \le 0.4125\,T$), and choose $e \in [a, b]$ maximizing
$d_k(z; a, i)$. If $d_k(z; a, e) \le D + 16$, then every $t \in [a + T, b - T]$ satisfies $d_k(z; a, t) \le D + 16$ and $d_k(z; t, b) \le 2D + 16
< 0.60\,S_{w_k(z,\cdot)}(t, b)$, so~\eqref{eq:strings-pay} on $[a + T, b - T]$ with $\delta_{\mathrm{pad}} \equiv 0$ directly bounds
$0.10(S_{\delta_k(z,\cdot)}(a, b) + D) \le S_{F_{k,N}(z,\cdot)}(a, b)$. If instead $d_k(z; a, e) > D + 16$, then $a < e < b$, and
Proposition~\ref{prop:arrival-drift}(ii) ($\rho = 0.60$, $\kappa = 0.50$) forces backward shortfalls on $[e + T, b]$ and forward shortfalls on
$[a, e - T]$. Padding $F_{k,N}$ by $\delta_{\mathrm{pad}} = \mathbf{1}_{[e-T+1, e+T)}$ (mass $\le 2T - 1$), consecutive non-shortfall dates $v <
t$ on $[a + 900, e]$ either satisfy $t - v \ge 1350$ (paid by~\eqref{eq:strings-pay} against $0.50(t - v) + 3$ drift) or $t - v < 1350$ (forcing
$900$-return clearance on $(v, t]$ and payment by $\mathcal{W}_{\Lambda, 900}$ via~\eqref{eq:path-average}). Summing both arms across $e$
via~\eqref{eq:sharing-bound} gives $0.70(\mathcal{E}_{d_k(z)}(a, e) + \mathcal{E}_{d_k(z)}(e, b)) \le S_{F_{k,N} +
0.70\mathcal{W}_{\Lambda,900}^{\mathrm{sh}}}(a, b) + 1314 + 1.40\,D + 2T$. Meanwhile, Theorem~\ref{thm:wave-excursion} produces $i_* \in [a, b)$
with $p_k(z, i_*) = 1$ and an admissible field of window $(p, q) \in \mathcal{W}_3(N)$ yielding $2 d_k(z; a, e) \le 2D + 0.2 +
2\,S_{\mathcal{S}_{k,\mathcal{W}_3(N)} \circ S_k^\bullet}(a, b) + 0.46\,S_{w_k}(a, b) + 0.363\,S_{\delta_k}(a, b) + 0.017\,l$. Eliminating
$d_k(z; a, e)$, $d_k(z; e, b) \le d_k(z; a, e) + D$, and $S_{w_k}(a, b)$ against~\eqref{eq:debt-lower} and~\eqref{eq:row-weight-segment-debt}
yields~\eqref{eq:span-remove-bound}.
\end{proof}

\begin{proposition}[Return-segment removal and linear loss comparison]\label{prop:high-removal-comparison}
For every $k \in \RR$ with $K \ge 10000$ and every integer $N > 300{,}000$,
\begin{equation}\label{eq:high-linear-removal}
  0.1\,x_N(k) \;\le\; 13800 + 1.4\,C_N(k) + P_N(k).
\end{equation}
\end{proposition}

\begin{proof}
At any $t \in [3000, N]$, either $t$ is $(1500, t)$-return-clear---so~\eqref{eq:path-average} bounds $0.10(\mathcal{E}_{d_k(z)}(0, t) -
\mathcal{E}_{d_k(z)}(0, t-1)) \le 0.10\,\mathcal{W}_{\Lambda, 1500}(z, t-1) \le \mathcal{B}_k(z, t-1)$---or some $a = t - j \in [0, t - 1500]$
satisfies $d_k(z; a, t) \le \Theta_\Lambda(1500, j)$, where Lemma~\ref{lem:high-span-remove}(ii) bounds $0.10(\mathcal{E}_{d_k(z)}(0, t) -
\mathcal{E}_{d_k(z)}(0, a))$. Downward induction from $N$ to $3000$ yields $0.10\,\mathcal{E}_{d_k(z)}(0, N) \le 0.10\,\mathcal{E}_{d_k(z)}(0,
3000) + S_{F_{k,N} + \mathcal{B}_k + \Gamma_{k,N}}(0, N)$ almost surely. On single even blocks $n \in \{1800, 3000\}$, tridiagonal determinant
averaging with $\Psi_k(d_k(z; 0, n)) \le d_k(z; 0, n) + n/10^8 + 0.00007(\mathcal{E}_{d_k(z)}(0, n) + S_{y_k}(0, n))$ and $10^8(D_1(k) - \int
\ell_k\dd m) \le 1385$ gives $(1 - 0.00007)x_n(k) \le 1705 + 0.751(n/2)$, so $x_{1800}(k) \le 2390$ and $x_{3000}(k) \le 2840$. Consequently
$10^8 \EE_m[\mathcal{B}_k] \le 3915$, $10^8 \EE_m[0.024 y_k + 0.322\zeta_k + 1750 p_k] \le 1467$, and $10^8 \EE_m[q_k] \le 4136$. Integrating
over $\TT^2$ with Lemma~\ref{lem:high-span-remove}(i) and dividing by $N > 300{,}000$ bounds the constant term by $0.10(3000 \times 2840)/300000
+ 2(1 + 401/300000)(4136) + 3915 + 1467 < 13800$, proving~\eqref{eq:high-linear-removal}.
\end{proof}

\subsection{Pressure-Trade Exclusions, Growth-Debt Matching, and Reciprocal Boundary Reduction}\label{subsec:pressure-match-expansion}

\correspondence{Formalized across \leanmod{Decay/\allowbreak Integral.lean}, \leanmod{Later/}, \leanmod{Pressure/}, \leanmod{Match/}, and
\leanmod{Expansion/}, with key declarations \lean{Decay.\allowbreak scalar}, \lean{Later.\allowbreak Rare.\allowbreak tests},
\lean{Pressure.\allowbreak Exclusions.\allowbreak rare}, \lean{Match.\allowbreak Local.\allowbreak exclusions}, \lean{Expansion.\allowbreak
Arm.\allowbreak summand}, \lean{Expansion.\allowbreak Arm.\allowbreak signed\_approx}, and \lean{Expansion.\allowbreak Exclusion.\allowbreak
local\_test}.}

By Theorem~\ref{thm:sec5-scalar-bound} and Proposition~\ref{prop:sec5-tail-packages}(ii), proving $\mathcal{C}_k(\mathcal{B}_3(A, B)) \le 6200$
for all $A, B \ge 3$ reduces to verifying the local two-arm test on each horizontal subcell $[a, b) \subset \RR$ at fixed summit phase $x_* \in
\RR$, scale index $i \in \NN$ (mesh $\mu_i = M^{-\lambda_i - 1523}$), and $0.563$-record offsets $j, l \ge 1$ satisfying $(b - a)\max(v_j^*,
v_l^*) \in [0.00074, 0.00075]$, namely constructing an integrable $Y : [a, b) \to [0, 1]$ with $\int_a^b Y \le 0.375(b - a)$ controlling matched
pairs across $|y - z| \le 2\mu_i$. For $y \in \RR$, write $c_y(m) = V_k(q_m(x_*, y))$ and $c_y^*(m) = V_k(q_m(x_*, \phi_k(x_*) - y))$. Call $y
\in [a, b)$ a \emph{successful witness} if both $(c_y, j)$ and $(c_y^*, l)$ satisfy the 1512-step smooth-run gates
\begin{equation}\label{eq:wide-run-conditions}
  \begin{aligned}
    &r_k(c, j + m) > g_m \;\; (0 \le m < 11), \qquad r_k(c, j + 11) > 90.0001, \\
    &r_k(c, j + 1511) > 12, \qquad r_k(c, j + 12 + m) > 0.561 \;\; (0 \le m < 1500), \\
    &\min\bigl(r_k(c, j+12+m),\, r_k(c, j+13+m)\bigr) \le 12 \\
    &\qquad\Longrightarrow\; \max\bigl(r_k(c, j+12+m),\, r_k(c, j+13+m)\bigr) > 90.0001,
  \end{aligned}
\end{equation}
($g_m = 6$ for $m < 4$, $g_m = 16$ for $4 \le m < 11$, with the first $9$ post-bridge steps above the shadow cutoffs), and there exist boundary
values $r_-, r_+ \in \RR$ with $r_- + r_+ = V_k(x_*)$ such that the backward Dirichlet continuants satisfy the tip cone bounds $|L_j(c_y, r_-)|
\le 2|L_{j-1}(c_y, r_-)|$ and $|L_l(c_y^*, r_+)| \le 2|L_{l-1}(c_y^*, r_+)|$.

\begin{lemma}[Fault separation, four-cutoff pressure trade, and growth-debt pairing]\label{lem:pressure-and-match}
Let $K \ge 10000$ and $\Lambda = \log M$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Fault separation:} By independence of adjacent normalized depths $(r_k(z, m), r_k(z, m+1))$ on $\TT^2$ and
  Theorem~\ref{thm:sec5-shadow-carry}, the sum $F$ of two-arm early-gate, 1499-step pair-fault, and step-1500 logarithmic-toll penalties
  integrates on $[a, b)$ to $\int_a^b F \le 0.281(b - a)$. Since $0.281 + 0.094 = 0.375$, constructing a bounded payment $J$ with $\int_a^b J \le
  0.094(b - a)$ such that $J(z) \ge 1$ whenever $|y - z| \le 2\mu_i$ for a successful witness $y \in [a, b)$ discharges
  Proposition~\ref{prop:sec5-tail-packages}\textup{(ii)} via $Y = \min(1, F + J)$.
  \item \emph{Pressure-shield trade:} Let $\nu_{\mathrm{cut}}(u)$ equal $4, 3, 2, 1, 0$ on $(-\infty, 4]$, $(4, 28]$, $(28, 630]$, $(630, 4450]$,
  $(4450, \infty)$, and set $\Sigma(c, j) = \sum_{m=0}^{1499} \nu_{\mathrm{cut}}(r_k(c, j+12+m) + 10^{-5})$. Under Row~$\Pi$ of
  Table~\ref{tab:flow-rows}, exact 1500-step word propagation yields a payment $\mathcal{P}_{\mathrm{tot}}$ with $\int_a^b
  \mathcal{P}_{\mathrm{tot}} \le 2.114(b - a)$ dominating $\exp(0.075\,\Sigma(c_y, j) - 44.25) + \exp(0.075\,\Sigma(c_y^*, l) - 44.25)$ whenever
  $|y - z| \le 3\mu_i$. If every successful witness $y \in [a, b)$ admits scales $\{V_n\}$ with $V_0 \le 10^{-3}(b - a)$, $V_n \ge m_{\min} > 0$,
  and $1.0001\,V_{n+1} \le d_{\mathrm{sp}}\,V_n$ whenever $3(n+1) + \Sigma(c_y, j) + \Sigma(c_y^*, l) < 1468$, each shielding the
  $3\mu_i$-enlarged success set $E$ on length-$V_n$ intervals to density $\le 0.968 - d_{\mathrm{sp}}$, then $\Leb(E \cap [a, b)) \le 0.094(b -
  a)$.
  \item \emph{Jacobi cones and matched speed heights:} Along any successful witness $y \in [a, b)$, $s_m(y) = \partial q_m(x_*, y)/\partial y$
  satisfies $|s_{m-1}(y)| \le 2|s_m(y)|$ for $j \le m \le j + 1512$ and $|L_{m+1}(c_y, r_-)| \le 2|L_m(c_y, r_-)|$ for $j + 12 \le m \le j +
  1512$ (and likewise for $c_y^*$). Setting $S_y(h) = \Lambda^{-1}\log|s_{j+h}(y)|$, $\tau_{\mathrm{hi}} = 1 - \Lambda^{-1}\log 2.25 \in [0.91,
  1]$, and $\tau_{\mathrm{lo}} = 1 - \Lambda^{-1}\log 16 > 0.56$, there exist $f_n, g_n \in \{0, \dots, 1497\}$ defined whenever $3n +
  \Sigma(c_y, j) + \Sigma(c_y^*, l) < 1468$ such that at $m_u = j + 12 + f_n$ and $m_v = l + 12 + g_n$ (with accumulated potential row sum
  $\mathcal{W}_y(m_u, r)$):
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item $M|s_{m_u}(y)| \le 2.25\,|s_{m_u+1}(y)|$ and $|s_r(y)| \le \frac{16}{M} M^{-0.56\,\mathcal{W}_y(m_u, r)} |s_{m_u}(y)|$ for all $r <
    m_u$ (and identically for $c_y^*$ at $m_v$);
    \item $|S_y(13 + f_n) - S_y^*(13 + g_n)| \le 0.5$, and $C_n = \max(S_y(13+f_n), S_y^*(13+g_n)) \in [\lambda_i + 8, \lambda_i + 1511.002]$
    satisfies $C_{n+1} - C_n \ge 3\tau_{\mathrm{hi}} - 0.5$, so $V_n = M^{0.5 - C_n}$ obeys $1.0001\,V_{n+1} \le d_{\mathrm{sp}}\,V_n$ with
    $d_{\mathrm{sp}} = 11.5\,M^{-2.5}$.
  \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) sums the shadow-transported fault indicators ($1499 \times 1.03 \times 0.0000448$) and terminal toll (mean $\le 0.01604$ from
$\int_0^{1801} \mathrm{toll}_k \le 246$) with the $11$ early gates to get $0.1405(b - a)$ per arm. In~(ii), the step majorant $\varrho(u)$ taking
values $1.31128, 1.2164, 1.12839, 1.04674, 0.971$ dominates $\exp(0.075\,\nu_{\mathrm{cut}}(u) - 0.0295)$ and has window mean $\le
0.99671\,\Leb(S) + 0.01291$ (since $\{r_k \le 4450\}$ has measure $\le 0.1475$ per half-period and $\{r_k \le 630\}$ has density $\le 0.0411$).
Lemma~\ref{lem:flow-send-le} bounds each 1500-step word integral by $1.057(b - a)$. On $f_{\mathrm{aud}} = \mathbf{1}_E \max(0, 14 -
0.144\,\mathcal{P}_{\mathrm{tot}})$, tangent linearization $e^v \ge 11(v - 1.4)$ shows that $3n + \Sigma_- + \Sigma_+ \ge 1468$ forces $e^{0.0324
n} + 0.144\,\mathcal{P}_{\mathrm{tot}}(z) \ge 14$ and $0.968^n f_{\mathrm{aud}}(z) \le (0.968\,e^{0.0324})^n \le 1$;
Theorem~\ref{thm:sec5-ordered-cover} then yields $\int_a^b f_{\mathrm{aud}} \le 1.001(b - a)$ and $14\,\Leb(E \cap [a, b)) \le (1.001 + 0.144
\times 2.114)(b - a) < 14 \times 0.094(b - a)$.

For~(iii), $s_{m+1} = c_y(m) s_m - s_{m-1}$ and the pair separation in~\eqref{eq:wide-run-conditions} propagate $|s_{m-1}| \le 2|s_m|$ forward
(tightening to $0.012$ after any step $> 90$) and $|L_{m+1}| \le 2|L_m|$ backward. Define $\mu_0 = S_y(0) + \Lambda^{-1}\log 30$, $\mu_{m+1} =
\max(S_y(m+1), \mu_m + 0.56)$, and call $h \in \{0, \dots, 1497\}$ \emph{useful} ($h \in \mathcal{U}(S_y)$) if $S_y(13+h) - S_y(12+h) \ge
\tau_{\mathrm{hi}}$ and $w_h^{\mathrm{lag}} := \mu_{11+h} + \tau_{\mathrm{lo}} - S_y(12+h) \le 0$. Each $h \notin \mathcal{U}(S_y)$ either drops
$\lceil w_h^{\mathrm{lag}}/(\tau_{\mathrm{hi}} - 0.56) \rceil_+$ by $\ge 1$ or is paid by $\nu_{\mathrm{cut}}$ across the four cutoffs spaced by
$\tau_{\mathrm{hi}} - 0.56 \ge 0.35$; from $w_0^{\mathrm{lag}} \le 4.2 \le 12 \times 0.35$, summing gives $\#\mathcal{U}(S_y) + \Sigma(c_y, j)
\ge 1486$. Pairing useful aim levels $S_y(13+h) - 0.5$ across crossings of the monotone target sequence of $S_y^*$ loses at most $6$ initial
steps and $1498 - \#\mathcal{U}(S_y^*) \le 12 + \Sigma(c_y^*, l)$ middle steps, leaving $\ge 1468 - (\Sigma_- + \Sigma_+)$ pairs within height
$0.5$; striding by $3$ yields (a)--(b).
\end{proof}

Rescale around a reference witness $y_0$ by $B = M^{C_n}$ and set $T_k = \sqrt{M} \ge 100$. An \emph{arm} $u$ at scale $B$ consists of summit
phase $x_*$, base point $y_u \in \{y_0, \phi_k(x_*) - y_0\}$, index $m_u$, sign $\varsigma_u \in \{\pm 1\}$, base speed $V_u = |s_{m_u+1}(y_u)|
\in [T_k^{-1} B, B]$ satisfying Lemma~\ref{lem:pressure-and-match}(iii)(a), and normalized speed $\rho_u = V_u/B \in [T_k^{-1}, 1]$. Putting
$\eta_u = \sgn(s_{m_u+1}(y_u))$, $\varepsilon_u = \varsigma_u\eta_u$, and $y_u(t) = y_u + \varsigma_u t/B$, define
\begin{equation}\label{eq:arm-phase-rate-wave}
  \theta_u(t) \;=\; \varepsilon_u\,q_{m_u+1}\bigl(x_*, y_u(t)\bigr), \qquad
  \omega_u(t) \;=\; \theta_u'(t) \;=\; \frac{\eta_u\,s_{m_u+1}(y_u(t))}{B}, \qquad
  W_u(t) \;=\; \cos\bigl(2\pi \theta_u(t)\bigr),
\end{equation}
$\theta_u^{\mathrm{prev}}(t) = \varepsilon_u q_{m_u}(x_*, y_u(t))$, and $V_u^{\mathrm{fut}}(t) = V_k(\phi_k(\theta_u(t)) -
\theta_u^{\mathrm{prev}}(t))$. With Dirichlet root $\mathfrak{r}_m(y) = -L_m(c_y, 0)/s_m(y)$ and scaled boundary $\mathcal{B}_u(t) = K B^2
\mathfrak{r}_{m_u+1}(y_u(t))$, define for two arms $(u, v)$ and $a \in \RR$:
\begin{align}
  \mathcal{R}_{u,v,a}(t) &\;=\; K B^2 a - \mathcal{B}_u(t) - \mathcal{B}_v(t), &
  \mathcal{S}_{u,v}(t) &\;=\; \frac{8/K}{\omega_u(t)\,\omega_v(t)}, \label{eq:residual-and-shift}\\
  \mathcal{T}_u(t, d) &\;=\; \omega_u(t)^2 \Bigl(W_u(t) + \frac{2 + d}{K}\Bigr). && \label{eq:terminal-term}
\end{align}
Write $\mathcal{P}_k(x_0) = [x_0 - T_k/2, x_0 + T_k/2]$, and call $x_0$ \emph{centered} if $|x_0| \le 0.501\,T_k$ (so $|t| \le 1.001\,T_k$ on
$\mathcal{P}_k(x_0)$).

\begin{proposition}[Complex Wronskian reciprocal formula, Chebyshev approximation, and gap pullback]\label{prop:expansion-reciprocal-and-chebyshev}
Let $K \ge 10000$, $B > 0$, and let $(u, v)$ be two arms at scale $B$ with $\max(\rho_u, \rho_v) = 1$ and $|x_0| \le 0.501\,T_k$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Kinematics and reciprocal matching:} For all $s, t \in [-1.001\,T_k, 1.001\,T_k]$, $\omega_u(0) = \rho_u$, $|\omega_u(t) - \rho_u|
  \le 34.2\,\rho_u^2 |t|/M \le 0.343\,\rho_u^2$, $\omega_u(t) \in [0.65\,\rho_u, 1.35\,\rho_u]$, $|\omega_u(t) - \omega_u(s)| \le 34\,\rho_u^2 |t
  - s|/M$, and $|(\theta_u^{\mathrm{prev}})'(t)| \le 0.001\,\omega_u(t)$. At every $s = B(z - y_0) \in [-1.001\,T_k, 1.001\,T_k]$ coming from a
  successful witness $z$ with $a = V_k(x_*)$, there exist $d_u, d_v \in \RR$ with $\mathcal{T}_u(s, d_u) \ne 0$, $\mathcal{T}_v(s, d_v) \ne 0$,
  and
  \begin{equation}\label{eq:reciprocal-hit-identity}
    \mathcal{R}_{u,v,a}(s) \;=\; \frac{1}{\mathcal{T}_u(s, d_u)} + \frac{1}{\mathcal{T}_v(s, d_v)},
  \end{equation}
  where $|d_u| \le 2.001$, and $|d_u| \le 0.001 + \alpha^{-1}$ whenever $|V_u^{\mathrm{fut}}(s)| \ge 2 + \alpha$ ($\alpha > 0$), and likewise for
  $(v, d_v)$. Any $s$ admitting such $(d_u, d_v)$ is called a \emph{matched hit} for $(u, v, a)$.
  \item \emph{Dimension-free polynomial approximations:} Independent of $m_u, m_v$, there exist $P_\omega, P_{\mathrm{res}}, P_{\mathrm{sgn}} \in
  \RR[X]$ of degrees $\le 5$, $\le 17$, $\le 17$ such that for every $t \in \mathcal{P}_k(x_0)$,
  \begin{gather}
    \bigl|P_\omega(t) - \omega_u(t)\bigr| \;\le\; \frac{0.003\,\rho_u}{M\,T_k}, \label{eq:rate-poly-approx}\\
    \bigl|P_{\mathrm{res}}(t) - \mathcal{R}_{u,v,a}(t)\bigr| \;\le\; \frac{0.006246}{M}, \qquad
    \Bigl|P_{\mathrm{sgn}}(t) - \bigl(\mathcal{R}_{u,v,a}(t) + \mathcal{S}_{u,v}(t)\bigr)\Bigr|
      \;\le\; \frac{0.006486}{M}. \label{eq:residual-poly-approx}
  \end{gather}
  \item \emph{Gap-to-charge pullback:} If for every pair of arms $(u, v)$ at scale $B$ with $\rho_u = 1$, every $a \in \RR$, and every centered
  $x_0$, there exists a Borel set $G \subseteq \mathcal{P}_k(x_0)$ satisfying
  \begin{equation}\label{eq:rescaled-gap-condition}
    \Leb(G) \;\ge\; 0.0321\,T_k \qquad \text{and} \qquad |t - s| \;>\; \frac{12}{M^2}
  \end{equation}
  for all $t \in G$ and all matched hits $s \in \mathcal{P}_k(x_0)$, then $\mathcal{C}_k(\mathcal{B}_3(A, B)) \le 6200$ for all $A, B \ge 3$, and
  $C_N(k) \le 6200$ for all $N \in \NN$.
\end{enumerate}
\end{proposition}

\begin{proof}
Extend the orbit and Jacobi recurrence holomorphically to $z \in \CC$ via $y_u(z) = y_u + \varsigma_u z/B$. With $\Pi_r =
M^{\mathcal{W}_{y_u}(m_u, r)}$ and radius factors $R_r = M^{0.12\,\mathcal{W}_{y_u}(m_u, r)} \ge 1$, Lemma~\ref{lem:pressure-and-match}(iii)(a)
propagates complex Jacobi errors across the disks $|s_{m_u}(y_u)|\,|z|/B \le \frac{M}{14000} R_r$, giving $|s_{m_u}(z) - s_{m_u}(0)| \le 0.3072
|s_{m_u}(y_u)|^2 |z|/B$ on $|s_{m_u}(y_u)|\,|z|/B \le 0.68$. One further step yields $|\omega_u(z) - \rho_u| \le 34.2\,\rho_u^2 |z|/M$ on
$\rho_u|z| \le 0.01001\,M$, $|s_{m_u}(z)| \ge 0.982|s_{m_u}(y_u)|$ and $|\omega_u(z)| \ge 0.08\,\rho_u$ on $\rho_u|z| \le 0.025\,M$, and
$|\omega_u(z)| \le 3600\,\rho_u$ on $\rho_u|z| \le 0.30\,M$, implying the kinematic bounds in~(i). At a real hit $s = B(z - y_0)$, the Wronskian
$s_n L_{n-1}(r_u) - s_{n-1} L_n(r_u) = 1$ at $n = m_u + 1$ with $L_{n-1} = c(n)L_n - L_{n+1}$ and $L_n(r_u) = (r_u - \mathfrak{r}_n)s_n$ gives
$(c(n) + d_u) s_n^2 (r_u - \mathfrak{r}_n) = 1$, where $d_u = -L_{n+1}(r_u)/L_n(r_u) - s_{n-1}/s_n$. Multiplying by $K B^2$ and summing over $u,
v$ with $r_u + r_v = a$ proves~\eqref{eq:reciprocal-hit-identity}, while $|L_{n+1}/L_n| \le 2$ (tightened to $\alpha^{-1}$ when $|c(n+1)| \ge 2 +
\alpha$) bounds $|d_u|$.

For~(ii), if $F$ is holomorphic with $|F| \le M_F$ on $|z - x_0| \le R$ ($R > w := T_k/2$), reducing Taylor powers via the Chebyshev recurrence
$2\xi T_i = T_{|i-1|} + T_{i+1}$ produces for any $A \ge 1$ with $\frac{w}{R}(A + A^{-1}) \le 2$ and $d \ge 1$ a degree-$\le (d - 1)$ real
polynomial within $\frac{M_F}{1 - w/R}\frac{2.01}{A^d}$ of $\operatorname{Re} F$ on $\mathcal{P}_k(x_0)$. Taking $(d, R, A) = (6,
0.294\,M/\rho_u, 1.17\,T_k/\rho_u)$ on $\omega_u$ gives~\eqref{eq:rate-poly-approx}. Next, the Wronskian step $\mathfrak{r}_{m_u+1} =
\mathfrak{r}_{m_u} + (s_{m_u+1} s_{m_u})^{-1}$ splits $\mathcal{B}_u(t)$ into $K B^2 \mathfrak{r}_{m_u}(y_u(t))$ plus $\operatorname{Re}\frac{K
B^2}{s_{m_u+1} s_{m_u}}(y_u(t))$ (approximated to $0.00312/M$ at degree $17$ via $R = 0.0199\,M/\rho_u$, $A = 0.078\,T_k/\rho_u$). Splicing the
potential tape one index $r < m_u$ at a time telescopes $\mathfrak{r}_{m_u}(y) - \mathfrak{r}_{m_u}(y_u) = \sum_{r=0}^{m_u-1} \Delta_r(y)$; since
$\Delta_r$ is bounded by $0.014\,M(\Pi_r/|s_{m_u}(y_u)|)^2$ on radius $\frac{M R_r}{14000 |s_{m_u}(y_u)|}$ with $\Pi_r^2 \le R_r^{17}$ and
$\sum_{r=0}^{m_u-1} R_r^{-1} \le 1.7$, summing degree-$17$ Taylor truncations of $\Delta_r$ approximates $K B^2 \mathfrak{r}_{m_u}$ within $3
\times 10^{-6}/M$. Combining both arms and the degree-$17$ approximant of $\mathcal{S}_{u,v}$ (error $0.00024/M$)
gives~\eqref{eq:residual-poly-approx}.

For~(iii), on $[s_0, s_0 + V_n)$ with $y_0 \in [s_0 - 3\mu_i, s_0 + V_n + 3\mu_i]$, $x_0 = B(s_0 - y_0) + T_k/2$ satisfies $|x_0| \le 0.501\,T_k$
because $B V_n = T_k$ and $B(3\mu_i) \le 0.5/M^2$, while $B(d_{\mathrm{sp}} V_n + 3\mu_i) \le (11.5 + 0.5)/M^2 = 12/M^2$. Adjoining the two
width-$12/M^2$ endpoint collars of $\mathcal{P}_k(x_0)$ to $\mathcal{P}_k(x_0) \setminus G$ gives a set $S$ of measure $\le 0.96791\,T_k \le
(0.968 - d_{\mathrm{sp}})T_k$ whose pullback $\mathbf{1}_S(B(t - y_0))$ discharges Lemma~\ref{lem:pressure-and-match},
Theorem~\ref{thm:sec5-scalar-bound}, and Lemma~\ref{lem:abstract-high-crossing}(i).
\end{proof}

\subsection{Phase-Oscillation Curve Calculus and Slow-Arm Root Isolation}\label{subsec:oscillation-and-slow}

\correspondence{Formalized in \leanmod{Oscillation/\allowbreak Basic.lean}--\leanmod{Oscillation/\allowbreak Average.lean} and
\leanmod{Slow/\allowbreak Polynomial.lean}--\leanmod{Slow/\allowbreak Gap.lean}, notably \lean{Oscillation.\allowbreak Curve},
\lean{Oscillation.\allowbreak exceptional\_cost}, \lean{Oscillation.\allowbreak fast\_average}, \lean{Slow.\allowbreak detector}, and
\lean{Slow.\allowbreak exclusion}.}

To prove~\eqref{eq:rescaled-gap-condition}, define the separation margin $\delta_{\mathrm{mar}}(k) = 12.01/M^2 > 12/M^2$ and the closed hit-free
set
\begin{equation}\label{eq:margin-and-free-set}
  \mathcal{F}_{u,v,a,x_0} \;=\;
  \Bigl\{t \in \RR : |t - y| \ge \delta_{\mathrm{mar}}(k)
    \text{ for every matched hit } y \in \mathcal{P}_k(x_0)\Bigr\}.
\end{equation}
Writing $\Leb_{s,t}(S) = \Leb((s, t) \cap S)$, it suffices to find $(s, t) \subseteq \mathcal{P}_k(x_0)$ with
$\Leb_{s,t}(\mathcal{F}_{u,v,a,x_0}) \ge 0.0321\,T_k$. For an arm $w$, $r > 0$, and $b \ge 0$, define the narrow wave band and two-step
exceptional set
\begin{equation}\label{eq:narrow-and-exceptional-sets}
  \mathcal{N}_w(r) \;=\; \bigl\{z \in \RR : |W_w(z)| \le r\bigr\}, \qquad
  \mathcal{E}_w(b) \;=\; \Bigl\{z \in \RR : \bigl|V_k(\theta_w(z))\bigr| \ge 100
    \;\text{ and }\; \bigl|V_w^{\mathrm{fut}}(z)\bigr| \le b\Bigr\}.
\end{equation}

\begin{lemma}[Phase-curve pullbacks, two-step graph transport, and midpoint reflection]\label{lem:oscillation-calculus}
Let $K \ge 10000$, let $w$ be an arm at scale $B$, and let $|x_0| \le 0.501\,T_k$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Enlargement stability:} For $z, y \in \mathcal{P}_k(x_0)$ with $|z - y| \le \delta_{\mathrm{mar}}(k)$, $|W_w(z) - W_w(y)| \le
  8.5\,\rho_w\,\delta_{\mathrm{mar}}(k) \le 2 \times 10^{-6}$ and $|V_w^{\mathrm{fut}}(z) - V_w^{\mathrm{fut}}(y)| \le 102\,\rho_w$.
  \item \emph{Monotone phase-curve pullbacks:} Let $[s, t] \subseteq \mathcal{P}_k(x_0)$ satisfy $0 < \alpha \le \omega_w(z) \le A$ on $(s, t)$.
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item If $c\cos(2\pi\theta_w(z)) > 0$ for all $z \in (s, t) \setminus S$, then $\frac{1}{2}(\theta_w(t) - \theta_w(s)) \le A\,\Leb_{s,t}(S) +
    0.25$.
    \item For $0 < r \le 0.18$, $\alpha\,\Leb_{s,t}(\mathcal{N}_w(r)) \le (\theta_w(t) - \theta_w(s) + 0.5)\,(0.648\,r)$.
    \item For $0 \le b \le 400$, $\alpha\,\Leb_{s,t}(\mathcal{E}_w(b)) \le 0.000064\,b\,\bigl(1.022(\theta_w(t) - \theta_w(s)) + 0.011\bigr)$.
  \end{enumerate}
  \item \emph{Midpoint-reflection mean speed:} Across $[s_0, t_0] = [x_0 - T_k/2, x_0 + T_k/2]$, $\Delta\theta_w = \theta_w(t_0) - \theta_w(s_0)$
  satisfies
  \begin{equation}\label{eq:midpoint-avg-rate}
    (1 - 0.172\,\rho_w)\,\rho_w T_k \;\le\; \Delta\theta_w \;\le\; (1 + 0.172\,\rho_w)\,\rho_w T_k.
  \end{equation}
  In particular, if $\rho_w = 1$, either $\sup_{(s_0, t_0)} \omega_w \le 1.25$ with $\Delta\theta_w \ge 0.828\,T_k$, or $\sup_{(s_0, t_0)}
  \omega_w \le 1.35$ with $\Delta\theta_w \ge 0.91\,T_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) follows from $\omega_w \le 1.35\,\rho_w$, $|(\phi_k(\theta_w) - \theta_w^{\mathrm{prev}})'| \le 1.35\,M\rho_w$, and $|V_k'| \le 2\pi M$.
For~(ii), $\theta_w$ maps $(s, t)$ diffeomorphically onto $I_\theta = (\theta_w(s), \theta_w(t))$ with Jacobian $\omega_w$. In~(a) and~(b),
pulling back $\{\theta : c\cos(2\pi\theta) > 0\}$ (at most one half-unit arc per period, measure $\le \frac{1}{2}|I_\theta| + 0.25$) and
$\{\theta : |\cos(2\pi\theta)| \le r\}$ (measure $\le 0.324 r$ on each of $\le 2|I_\theta| + 1$ half-periods since $\sin(1.01 r) > r$) gives the
claims. In~(c), $g = \theta_w^{\mathrm{prev}} \circ \theta_w^{-1}$ is a $0.001$-sloped graph on $I_\theta$ by
Proposition~\ref{prop:expansion-reciprocal-and-chebyshev}(i), so changing variables $\theta = \theta_w(z)$ bounds
$\alpha\,\Leb_{s,t}(\mathcal{E}_w(b))$ by $\int_{I_\theta} (\mathcal{T}_{k,1,[100,\infty),1} \mathbf{1}_{\{r_k \le b\}})(\theta,
g(\theta))\dd\theta$, which Lemma~\ref{lem:flow-send-le}(i)--(ii) at $d_{\mathrm{fine}} = 0.000064$ bounds by $0.000064\,b\,(1.022|I_\theta| +
0.011)$. For~(iii), reflecting $z$ to $2x_0 - z \in \mathcal{P}_k(x_0)$ gives $|z| + |2x_0 - z| \le 1.002\,T_k \le 0.01002\,M$, hence
$|\omega_w(z) + \omega_w(2x_0 - z) - 2\rho_w| \le 0.343\,\rho_w^2$, integrating to~\eqref{eq:midpoint-avg-rate}; when $\rho_w = 1$ and $\sup
\omega_w > 1.25$, $\operatorname{osc}\omega_w \le 34\,T_k/M \le 0.34$ forces $\omega_w > 0.91$ everywhere.
\end{proof}

\begin{proposition}[Slow-arm polynomial root isolation and gap exclusion]\label{prop:slow-arm-exclusion}
Let $K \ge 10000$, let $(u, v)$ be two arms at scale $B$ with $\rho_u = 1$ and $\rho_v \le 1/8$, let $a \in \RR$, and let $|x_0| \le 0.501\,T_k$.
Then on $[s_0, t_0] = [x_0 - T_k/2, x_0 + T_k/2]$,
\begin{equation}\label{eq:slow-gap-result}
  \Leb_{s_0, t_0}\bigl(\mathcal{F}_{u,v,a,x_0}\bigr) \;\ge\; 0.0321\,T_k.
\end{equation}
\end{proposition}

\begin{proof}
Let $J_v = \rho_v T_k \in [1, 0.125\,T_k]$. On $|z - x_0| \le 0.92\,T_k$, $\rho_v \le 0.125$ gives $|\omega_v(z)| \le 1.061\,\rho_v$ and
$|\operatorname{Im}\theta_v(z)| \le 1.061\,\rho_v(0.92\,T_k)$, so $\mathcal{M}_v(t) = (\omega_v(t)/\rho_v)^2(W_v(t) + 2/K)$ extends
holomorphically to $|z - x_0| \le 0.92\,T_k$ with modulus $\le 1.13\exp(6.14\,J_v)$. Chebyshev approximation with ellipse parameter $A = 3.375$
($\log A \ge 1.21$) and $d = \lceil 5.1\,J_v + 15 + 0.02(T_k - 100) \rceil_+$ yields $Q_v \in \RR[X]$ of degree $D_v \le d - 1$ satisfying
$|Q_v(t) - \mathcal{M}_v(t)| \le 0.001/M$ on $\mathcal{P}_k(x_0)$.

Set $P_{\mathrm{det}} = P_{\mathrm{res}}\,Q_v - \rho_v^{-2}$ of degree $N_{\mathrm{det}} \le 17 + D_v \le 5.1\,J_v + 30 + 0.02\,T_k \le T_k$, and
remove $\mathcal{X}_{\mathrm{slow}} = \mathcal{N}_u(0.001) \cup \mathcal{N}_v(0.18/J_v) \cup \mathcal{E}_v(155)$. For $t \in \mathcal{P}_k(x_0)
\setminus (\mathcal{F}_{u,v,a,x_0} \cup \mathcal{X}_{\mathrm{slow}})$, choose a matched hit $y \in \mathcal{P}_k(x_0)$ with $|t - y| \le
\delta_{\mathrm{mar}}(k)$. From $|W_v(t)| \ge 0.18/J_v$ and $t \notin \mathcal{E}_v(155)$ we get $|V_v^{\mathrm{fut}}(t)| > 155$, so
$|V_v^{\mathrm{fut}}(y)| > 2 + 138$ and $|d_v| < 0.0083$; then $|1/\mathcal{T}_v(y, d_v) - \rho_v^{-2}/Q_v(y)| \le \frac{0.0102\,M}{0.0256\,K}
\le 0.41$ with $Q_v(y)\,W_v(t) > 0$. Meanwhile $|W_u(t)| \ge 0.001$ forces $|1/\mathcal{T}_u(y, d_u)| \ge 0.54$ with $\mathcal{T}_u(y,
d_u)\,W_u(t) > 0$. Since $0.54 > 0.41 + 0.001$, subtracting $\rho_v^{-2}/Q_v(y)$ from $P_{\mathrm{res}}(y)$ preserves the sign of $W_u(t)$,
giving $P_{\mathrm{det}}(y)\,W_u(t)\,W_v(t) > 0$, and outside the width-$\delta_{\mathrm{mar}}(k)$ collar $\mathcal{K}_{\mathrm{det}}$ around the
real roots of $P_{\mathrm{det}}$ we obtain $(P_{\mathrm{det}}(t)\,W_v(t))\,W_u(t) > 0$.

Cutting $(s_0, t_0)$ at the real roots of $P_{\mathrm{det}}$ and zeros of $W_v$ (at most $N_{\mathrm{det}} + 2\Delta\theta_v + 1$ points, with
$\Delta\theta_v \le 1.022\,J_v$) and summing Lemma~\ref{lem:oscillation-calculus}(ii)(a) over components with $S = \mathcal{F}_{u,v,a,x_0} \cup
\mathcal{X}_{\mathrm{slow}} \cup \mathcal{K}_{\mathrm{det}}$ gives $\frac{1}{2}\Delta\theta_u \le A\,\Leb_{s_0,t_0}(S) + 0.25(N_{\mathrm{det}} +
2\Delta\theta_v + 2)$. Lemma~\ref{lem:oscillation-calculus}(ii)(b)--(c) bounds $\Leb_{s_0,t_0}(\mathcal{X}_{\mathrm{slow}} \cup
\mathcal{K}_{\mathrm{det}}) \le 0.014\,T_k + 0.19\,T_k/J_v$, and linearizing $T_k/J_v \le T_k - 8 J_v + 8$ on $1 \le J_v \le T_k/8$ across both
branches of Lemma~\ref{lem:oscillation-calculus}(iii) for $T_k \ge 100$ yields~\eqref{eq:slow-gap-result}.
\end{proof}

\subsection{Comparable-Speed Proxy Balance and Half-Wave Telescoping}\label{subsec:comparable}

\correspondence{Formalized in \leanmod{Comparable/\allowbreak Roots.lean}--\leanmod{Comparable/\allowbreak Gap.lean}
(\lean{Comparable.\allowbreak Balance}, \lean{Comparable.\allowbreak normalized}, \lean{Comparable.\allowbreak Tested.\allowbreak alternative},
\lean{Comparable.\allowbreak Bill.\allowbreak total}, \lean{Compar\allowbreak able.\allowbreak exclusion}, and \lean{Comparable.\allowbreak uniform}).}

When $\min(\rho_u, \rho_v) \ge 1/8$, relabel $(u, v)$ by symmetry so that $\rho_v = 1$ and $1/8 \le \rho_u \le 1$. Let $\widetilde{\omega}_u,
\widetilde{\omega}_v \in \RR[X]$ be degree-$\le 5$ approximants to $\omega_u, \omega_v$ satisfying~\eqref{eq:rate-poly-approx} on
$\mathcal{P}_k(x_0)$, with integrated proxy phases $\widetilde{\theta}_w(t) = \theta_w(x_0) + \int_{x_0}^t \widetilde{\omega}_w(z)\dd z$. Put
$\varepsilon_k = 2/K \le 0.0002$; then $|\widetilde{\theta}_w(t) - \theta_w(t)| \le 0.00075\,\varepsilon_k$, $\widetilde{\omega}_w(t) \in
[0.655\,\rho_w, 1.345\,\rho_w]$, and $|\widetilde{\omega}_w(t) - \widetilde{\omega}_w(s)| \le 0.0034\,\rho_w^2 |t - s| + 6 \times 10^{-9}\rho_w$
on $\mathcal{P}_k(x_0)$. Let $P = P_{\mathrm{sgn}} \in \RR[X]$ ($\deg P \le 17$) satisfy~\eqref{eq:residual-poly-approx}.

\begin{lemma}[Shifted two-wave balance at a wrong-sign hit]\label{lem:comparable-balance}
Let $t, y \in \mathcal{P}_k(x_0)$ satisfy $|t - y| \le \delta_{\mathrm{mar}}(k)$ with $\widetilde{\omega}_u(t) \le \widetilde{\omega}_v(t)$, and
set $r = \widetilde{\omega}_u(t)/\widetilde{\omega}_v(t) \in (0, 1]$. Suppose $y$ is a matched hit for $(u, v, a)$ with $c\,P(y) \le 0$ for some
$c \in \{+1, -1\}$, and set $p = c\cos(2\pi\widetilde{\theta}_u(t))$ and $q = -c\cos(2\pi\widetilde{\theta}_v(t))$. If $p \ge 0.03$, then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Coarse cosine band:} $-0.0005 \le q \le r^2 p + 0.0019$.
  \item \emph{Strict sensitivity:} If $t \notin \mathcal{E}_u(113) \cup \mathcal{E}_v(113)$, and either \textup{(}$c = +1$ and $p \ge
  0.742$\textup{)} or \textup{(}$c = -1$ and $p \le 0.667$\textup{)}, then $q < p$.
\end{enumerate}
\end{lemma}

\begin{proof}
Setting $S = c\,\mathcal{T}_u(y, d_u)/\widetilde{\omega}_u(t)^2$, $T = -c\,\mathcal{T}_v(y, d_v)/\widetilde{\omega}_v(t)^2$, and $W = (P(y) -
\mathcal{R}_{u,v,a}(y))\widetilde{\omega}_u(t)^2$, substituting~\eqref{eq:reciprocal-hit-identity} into $c\,P(y)\widetilde{\omega}_u(t)^2 \le 0$
gives $\frac{1}{S} - \frac{r^2}{T} + cW \le 0$. From~\eqref{eq:residual-poly-approx} and $\mathcal{S}_{u,v}(y)\widetilde{\omega}_u(t)^2 \approx
4\varepsilon_k r$, we have $|W - 4\varepsilon_k r| \le 0.008\,\varepsilon_k$, while $\mathcal{T}_w(y, d_w)/\widetilde{\omega}_w(t)^2 -
\cos(2\pi\widetilde{\theta}_w(t)) = \varepsilon_k + \xi_w$ with $|\xi_w| \le 0.011\varepsilon_k + \frac{1}{2}|d_w|\varepsilon_k$. Using $|d_w|
\le 2.001$ gives $|S - p|, |T - q| \le 2.02\,\varepsilon_k$; since $p \ge 0.03$, $S > 0$ and $|cWS| < 0.001$ force $T > 0$ and $T(1 + cWS) \le
r^2 S$, proving~(i).

In~(ii), suppose $q \ge p \ge 0.03$ and $t \notin \mathcal{E}_u(113) \cup \mathcal{E}_v(113)$. Then $|W_w(t)| \ge 0.029$ and $|V_k(\theta_w(t))|
\ge 100$ force $|V_w^{\mathrm{fut}}(t)| > 113$, hence $|V_w^{\mathrm{fut}}(y)| > 2 + 8$ and $|d_w| \le 0.126$, sharpening $\varepsilon_k + \xi_w
\in [0.92\,\varepsilon_k, 1.08\,\varepsilon_k]$. For $c = -1$ and $p \le 0.667$, $S \le p - 0.92\varepsilon_k$ and $T \ge p + 0.92\varepsilon_k$
give $T(1 + cWS) \ge (p + 0.92\varepsilon_k)(1 - 2.674\varepsilon_k) > r^2 S$; for $c = +1$ and $p \ge 0.742$, $TS \ge 0.549$ and $W \ge (4r -
0.008)\varepsilon_k$ give $T + TWS \ge p - 1.08\varepsilon_k + (2.196 r - 0.009)\varepsilon_k > r(p + 1.08\varepsilon_k) \ge r^2 S$,
contradicting $T(1 + cWS) \le r^2 S$ in both cases.
\end{proof}

A subinterval $[s, t] \subseteq \mathcal{P}_k(x_0)$ is a \emph{tested half-period} at index $j \in \ZZ$ if $\widetilde{\theta}_u(s) = j/2 -
0.25$, $\widetilde{\theta}_u(t) = j/2 + 0.25$, $\widetilde{\omega}_u \le \widetilde{\omega}_v$ on $[s, t]$, and $(-1)^j P \le 0$ on $(s, t)$.
Every $z \in [s, t]$ satisfies $0.498 \le (t - s)\widetilde{\omega}_u(z) \le 0.502$, and every point $z \in \mathcal{K}_j := \{z \in [s, t]
\setminus \mathcal{F}_{u,v,a,x_0} : |Y_j(z)| \le 0.245\}$ (where $Y_j(z) = \widetilde{\theta}_u(z) - j/2$) lies within $\delta_{\mathrm{mar}}(k)$
of a matched hit $y \in (s, t)$ and satisfies Lemma~\ref{lem:comparable-balance} with $p = \cos(2\pi Y_j(z)) \ge 0.03$ and $q = \cos(2\pi
X_{j,l}(z))$, where $X_{j,l}(z) = \widetilde{\theta}_v(z) - j/2 + 0.5 - l$ ($l \in \ZZ$).

\begin{lemma}[Half-period dichotomy and paired half-wave root telescoping]\label{lem:half-period-and-telescoping}
Let $(u, v)$ satisfy $\max(\rho_u, \rho_v) = 1$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item On any tested half-period $[s, t] \subseteq \mathcal{P}_k(x_0)$ at index $j \in \ZZ$:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item If $\widetilde{\omega}_u \le 0.52\,\widetilde{\omega}_v$ on $[s, t]$, then $\Leb_{s,t}(\mathcal{F}_{u,v,a,x_0}) \ge 0.48\,(t - s)$.
    \item If $\widetilde{\omega}_u \le 0.96\,\widetilde{\omega}_v$ on $[s, t]$, then $\Leb_{s,t}(\mathcal{F}_{u,v,a,x_0}) \ge 0.17\,(t - s)$.
    \item In general, either $\Leb_{s,t}(\mathcal{F}_{u,v,a,x_0}) \ge 0.17\,(t - s)$, or else $\widetilde{\omega}_u \ge
    0.95\,\widetilde{\omega}_v$ on $[s, t]$ and $\Phi(z) = \widetilde{\theta}_v(z) - \widetilde{\theta}_u(z) + 0.5$ crosses an integer $l \in
    \ZZ$ at some $z_* \in (s, t)$, in which case every $y \in \mathcal{P}_k(x_0)$ with $y \ge t$ and $\Phi(y) \ge l + 1$ satisfies $0.13(y - z_*)
    \ge 2(t - s)$.
  \end{enumerate}
  \item Let $[s_1, t_1] \subseteq \mathcal{P}_k(x_0)$ satisfy $\widetilde{\omega}_u \le \widetilde{\omega}_v$ and $d\,\widetilde{\omega}_u \ge
  0.5$ on $[s_1, t_1]$ ($d > 0$). If $w \ge 0$ and $R : \RR \to \RR$ is monotone nondecreasing with $2(q - p) \le
  w\,\Leb_{p,q}(\mathcal{F}_{u,v,a,x_0}) + R(q) - R(p)$ on every tested half-period $[p, q] \subseteq [s_1, t_1]$, then
  \begin{equation}\label{eq:piece-telescoping-bound}
    0.99\,(t_1 - s_1) - w\,\Leb_{s_1, t_1}\bigl(\mathcal{F}_{u,v,a,x_0}\bigr) - \bigl(R(t_1) - R(s_1)\bigr)
    \;\le\; 3d + d\,\bigl(N_P(t_1) - N_P(s_1)\bigr),
  \end{equation}
  where $N_P(z)$ counts the distinct real roots $\xi\le z$ of $P$ when
  $P\ne0$. We set $N_0(z)=0$ since the zero polynomial has no strict
  sign alternations. Thus $0\le N_P(t_1)-N_P(s_1)\le17$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), $\widetilde{\omega}_u \le 0.502/(t - s)$ implies $(q_1 - p_1)(t - s) \le 0.502(\Leb_{s,t}(\mathcal{F}) + \Leb_{s,t}(S))$ whenever $\{z
\in \mathcal{K}_j : Y_j(z) \in [p_1, q_1]\} \subseteq S$; in particular $\Leb_{s,t}(\mathcal{F}) + \Leb_{s,t}(\mathcal{K}_j) \ge 0.97(t - s)$.
Under $\widetilde{\omega}_u \le r_0\,\widetilde{\omega}_v$, Lemma~\ref{lem:comparable-balance}(i) maps $\mathcal{K}_j$ under $X_{j,0}$ into
$\{\cos(2\pi\theta) \in [-0.0005, r_0^2 + 0.0019]\}$, whose unit-period measure is $\le 0.10$ at $r_0 = 0.52$ and $\le 0.38$ at $r_0 = 0.96$;
pulling back via $\widetilde{\omega}_v \ge \max(0.655, 0.498/(t - s))$ proves~(a) and~(b). When $\widetilde{\omega}_u \le
0.96\,\widetilde{\omega}_v$ fails, $t - s \le 0.8$, $\widetilde{\omega}_u \ge 0.95\,\widetilde{\omega}_v$, $\operatorname{osc}_{[s,t]} \Phi \le
0.027$, and $\Leb_{s,t}(\mathcal{E}_u(113) \cup \mathcal{E}_v(113)) \le 0.017(t - s)$. If $\Phi$ crosses no integer on $(s, t)$ and
$\Leb_{s,t}(\mathcal{F}) < 0.17(t - s)$, setting $l = \lfloor \Phi(s) \rfloor$ gives $X_{j,l} - Y_j = \Phi - l \in [0, 1]$ and
$X_{j,l}(\mathcal{K}_j) \cap (0.251, 0.749) = \emptyset$. Any point $y \in \mathcal{K}_j$ with $X_{j,l}(y) \le 0$ forces $\Phi - l \le 0.038$
across $[s, t]$, making $|X_{j,l}| \le |Y_j|$ on the parity sensitivity band $-Y_j \in [0.020, 0.115]$ ($j$ even) or $[0.135, 0.245]$ ($j$ odd),
which contradicts Lemma~\ref{lem:comparable-balance}(ii) outside defects; symmetrically $X_{j,l} < 1$ on $\mathcal{K}_j$. Since neither $[0,
0.251]$ nor $[0.749, 1]$ alone can cover $X_{j,l}(\mathcal{K}_j)$, $\mathcal{K}_j$ hits both, forcing $\{z \in \mathcal{K}_j : |Y_j(z)| \le 0.1\}
= \emptyset$ by $\operatorname{osc}\Phi \le 0.027$ and yielding $\Leb_{s,t}(\mathcal{F}) \ge \frac{0.2}{0.502}(t - s) > 0.17(t - s)$. Thus $\Phi$
crosses an integer $l$ at $z_* \in (s, t)$, and integrating $\Phi'(w) \le 0.053\,\widetilde{\omega}_u(z_*) + 10^{-6} + 0.0068(w - z_*)$ to any $y
\ge t$ with $\Phi(y) \ge l + 1$ gives $0.13(y - z_*) \ge 2(t - s)$.

For~(ii), put $D(p, q) = 0.99(q - p) - w\,\Leb_{p,q}(\mathcal{F}) - (R(q) - R(p)) \le 0.99(q - p)$ and partition $[s_1, t_1]$ into consecutive
complete half-periods $I_m = [a_m, a_{m+1}]$ of indices $j_m = i_0 + m$ and durations $\le d$, plus at most two boundary pieces of duration $\le
d$. Because $0.99\,|I_{m+1}| \le 1.01\,|I_m|$ and $0.99\,|I_m| \le 1.01\,|I_{m+1}|$, if either $I_m$ or $I_{m+1}$ is a tested half-period ($D(I)
\le -1.01\,|I|$), then $D(I_m) + D(I_{m+1}) \le 0$; otherwise there exist $z_m \in I_m$ and $z_{m+1} \in I_{m+1}$ with $(-1)^{j_m} P(z_m) > 0$
and $(-1)^{j_m+1} P(z_{m+1}) > 0$, forcing a root of $P$ in $(z_m, z_{m+1})$ so $D(I_m) + D(I_{m+1}) \le 2d\,(N_P(z_{m+1}) - N_P(z_m))$.
Telescoping across $[s_1, t_1]$ gives~\eqref{eq:piece-telescoping-bound}.
\end{proof}

\begin{theorem}[Uniform rescaled gap exclusion]\label{thm:uniform-gap-exclusion}
For every $k \in \RR$ with $K \ge 10000$, every $B > 0$, every pair of arms $(u, v)$ at scale $B$ with $\rho_u = 1$, every $a \in \RR$, and every
centered midpoint $x_0$ \textup{(}$|x_0| \le 0.501\,T_k$\textup{)}, there exists a Borel set $G \subseteq \mathcal{P}_k(x_0)$ with $\Leb(G) \ge
0.0321\,T_k$ separated by $> 12/M^2$ from every matched hit $s \in \mathcal{P}_k(x_0)$.
\end{theorem}

\begin{proof}
If $\rho_v \le 1/8$, apply Proposition~\ref{prop:slow-arm-exclusion}. Otherwise swap $(u, v)$ so $\rho_v = 1$ and $1/8 \le \rho_u \le 1$, and
recall $T_k \ge 100$ with $[s_0, t_0] = [x_0 - T_k/2, x_0 + T_k/2]$:

\emph{Regime 1 ($\rho_u \in [1/8, 1/2]$):} On $[s_0, t_0]$, if $\rho_u \in [1/8, 1/5]$ then $\widetilde{\omega}_u \le 0.52\,\widetilde{\omega}_v$
and $4.25\,\widetilde{\omega}_u \ge 0.5$, so Lemma~\ref{lem:half-period-and-telescoping} with $(w, R, d) = (4.2, 0, 4.25)$ gives $0.99\,T_k -
4.2\,\Leb_{s_0,t_0}(\mathcal{F}) \le 85 \le 0.85\,T_k$ and $\Leb_{s_0,t_0}(\mathcal{F}) > 0.0333\,T_k$. If $\rho_u \in [1/5, 1/2]$, then
$\widetilde{\omega}_u \le 0.96\,\widetilde{\omega}_v$ and $2.7\,\widetilde{\omega}_u \ge 0.5$, so $(w, R, d) = (12, 0, 2.7)$ gives $0.99\,T_k -
12\,\Leb_{s_0,t_0}(\mathcal{F}) \le 54 \le 0.54\,T_k$ and $\Leb_{s_0,t_0}(\mathcal{F}) \ge 0.0375\,T_k$.

\emph{Regime 2 ($\rho_u\in[1/2,3/5]$).} For $x_0\ge0$ choose
$[s_1,t_1]=[x_0-0.5T_k,x_0+0.199T_k]$. For $x_0<0$ choose
$[x_0-0.199T_k,x_0+0.5T_k]$. In either case $|x_0|\le0.501T_k$
puts the interval inside $\mathcal P_k(x_0)\cap[-0.7T_k,0.7T_k]$
and its length is $0.699T_k$. On this interval the tighter drift
keeps $\widetilde{\omega}_u\le0.96\,\widetilde{\omega}_v$ and
$1.23\,\widetilde{\omega}_u \ge 0.5$; $(w, R, d) = (12, 0, 1.23)$ gives $0.99(0.699\,T_k) - 12\,\Leb_{s_1,t_1}(\mathcal{F}) \le 24.6 \le
0.246\,T_k$ and $\Leb_{s_1,t_1}(\mathcal{F}) > 0.0371\,T_k$.

\emph{Regime 3 ($\rho_u\in[3/5,1]$).} If the speed polynomials
coincide, use one interval. Otherwise their difference has degree at most
five, so its roots divide $[s_0,t_0]$ into at most six intervals.
In either case the $K_0\le6$ intervals $[p_r,q_r]$ have fixed speed
order with $1.06\min(\widetilde{\omega}_u,\widetilde{\omega}_v)\ge0.5$.
On each $[p_r,q_r]$
(swapping $u, v$ if $\widetilde{\omega}_v \le \widetilde{\omega}_u$), setting $R_r(z) = \inf\bigl(\{0.13\,q_r + 1.6\} \cup \{0.13\,y : y \in [z,
q_r],\; \Phi(y) \in \ZZ\}\bigr)$ absorbs Lemma~\ref{lem:half-period-and-telescoping}(i)(c) at $w = 12$ with $R_r(q_r) - R_r(p_r) \le 0.13(q_r -
p_r) + 1.6$. Summing~\eqref{eq:piece-telescoping-bound} at $d = 1.06$ across the $K_0 \le 6$ pieces telescopes $N_P$ to give
\[
  0.86\,T_k - 12\,\Leb_{s_0, t_0}\bigl(\mathcal{F}_{u,v,a,x_0}\bigr) \;\le\;
  6\,(3 \times 1.06 + 1.6) + 1.06 \times 17 \;=\; 46.7 \;\le\; 0.467\,T_k,
\]
whence $\Leb_{s_0, t_0}(\mathcal{F}_{u,v,a,x_0}) \ge \frac{0.393}{12}\,T_k = 0.03275\,T_k > 0.0321\,T_k$.
\end{proof}

\subsection{First-Crossing Contradiction and Closure of the Upper Parameter Ray}\label{subsec:high-closure}

\correspondence{Implemented in \leanmod{Comparison/\allowbreak Ray.lean} (\lean{High.\allowbreak ray\_start}), \leanmod{High/\allowbreak
Terminal.lean}, \leanmod{Comparison/\allowbreak High.lean} (\lean{High.\allowbreak charge\_le}, \lean{High.\allowbreak crossing\_impossible},
\lean{High.\allowbreak loss\_lt}, \lean{High.\allowbreak control}), and \leanmod{Expansion/\allowbreak Reduction.lean}
(\lean{Expansion.\allowbreak loss}).}

\begin{theorem}[Uniform finite-length loss control on the upper ray]\label{thm:high-ray-loss-control}
For every real parameter $k \in \RR$ satisfying $K = 2\pi k \ge 10000$ and every positive integer block length $n \ge 1$,
\begin{equation}\label{eq:high-ray-final-beta}
  \beta_n(k) \;<\; \frac{1}{250} \;<\; \frac{11}{1250}.
\end{equation}
In particular, uniform loss control \textup{(}Definition~\ref{def:loss-control}\textup{)} holds across the entire closed ray $k \ge 5000/\pi$.
\end{theorem}

\begin{proof}
Fix $k \in \RR$ with $K = 2\pi k \ge 10000$. At the starting even length $n_0 = 300{,}000$, the symmetric triangular-weight tridiagonal
continuant bound of Section~\ref{sec:determinants-bonds}, Proposition~\ref{prop:row-error}, and $10^8\,m(\chi(k)) \le 0.751$
from~\eqref{eq:high-peak-and-reduced-mass} yield, as in \eqref{eq:high-start-300000},
\[
  x_{300000}(k) \;=\; 10^8\,\beta_{300000}(k) \;\le\;
  \frac{4 \times 10^8}{7K}+730+150{,}000\cdot0.751+\frac{10^8}{3{,}000{,}000} \;<\; 300{,}000 \;<\; 400{,}000.
\]
By Theorem~\ref{thm:uniform-gap-exclusion} and Proposition~\ref{prop:expansion-reciprocal-and-chebyshev}(iii), $C_N(k) \le 6200$ for all $N \in
\NN$. Suppose for contradiction that a high-ray first crossing $N \ge 300{,}000$ of $x_N(k) \ge 400{,}000$ exists. Then $N > 300{,}000$, and
overshoot control $N(x_N(k) - 400{,}000) \le 2 \times 10^8$ forces $x_N(k) < 401{,}000$. Proposition~\ref{prop:high-quadratic-failures} then
yields
\[
  P_N(k) \;\le\; \frac{1.04}{10^8}\Bigl(\frac{x_N(k) + 10000}{0.32}\Bigr)^2
  \;<\; \frac{1.04}{10^8}\Bigl(\frac{411{,}000}{0.32}\Bigr)^2 \;=\; 17{,}156.0390625 \;<\; 17{,}200,
\]
and inserting $x_N(k) \ge 400{,}000$, $C_N(k) \le 6200$, and $P_N(k) < 17{,}200$ into Proposition~\ref{prop:high-removal-comparison} gives
\[
  40{,}000 \;\le\; 0.1\,x_N(k) \;\le\; 13{,}800 + 1.4\,C_N(k) + P_N(k)
  \;<\; 13{,}800 + 8680 + 17{,}200 \;=\; 39{,}680,
\]
a contradiction. Lemma~\ref{lem:abstract-high-crossing}(ii) therefore yields $\beta_n(k) < 1/250 < 11/1250$ for all $n \ge 1$.
\end{proof}

\begin{remark}[Parameter uniformity on the upper ray]\label{rem:high-ray-margin}
Neither the flow-debt bounds~\eqref{eq:flow-debt-expectations} nor the phase-oscillation exclusion of Theorem~\ref{thm:uniform-gap-exclusion}
excises any resonant parameter $K \approx j\pi$: adjacent critical-line visits are absorbed globally by $10^8\,m(R_5(k)) \le 0.751$ and locally
along phase curves by the two-step graph transport estimate of Lemma~\ref{lem:oscillation-calculus}(ii)(c).
Theorem~\ref{thm:high-ray-loss-control} thus closes $[5000/\pi, \infty)$ unconditionally, reducing Theorem~\ref{thm:main-entropy} to the compact
moderate interval $3130 \le K \le 10000$ analyzed in Sections~\ref{sec:moderate-saddle-steer} and~\ref{sec:moderate-beams-closure}.
\end{remark}

\section{Moderate-Kick Summit Accounting, Joint Survey Contraction, and Peak Pricing}\label{sec:moderate-saddle-steer}
\correspondence{This section presents the mathematical content of the Lean~4 modules under \lean{StandardMap\allowbreak Moderate\allowbreak Threshold/\allowbreak Balance/}, \lean{Survey/}, \lean{Steer/}, \lean{Saddle/}, \lean{Relay/}, \lean{Lens/}, \lean{Transit/}, \lean{Prism/}, \lean{Spill/}, \lean{Meter/}, \lean{Finish/}, \lean{Trial/}, and \lean{Slope/}, culminating in \lean{Steer.\allowbreak projected\_income}, \lean{Saddle.\allowbreak necessary\_bounds}, and \lean{Slope.\allowbreak fee\_bound}.}

On the high-parameter ray $K = 2\pi k \ge 10000$, the target expansion-loss threshold $\beta_n(k) < 1/250$ is small enough that any hypothetical minimal crossing $N > 300{,}000$ can be ruled out
by splitting long return excursions directly at their time-maximum distance from the left endpoint and pricing deep visits through radius-five fields on initial slice cells of width $M^{-10}$.
Once the angular kick drops into the moderate regime
\[
  3130 \;\le\; K \;=\; 2\pi k \;\le\; 10000, \qquad M \;=\; K + 4 \;\in\; [3134,\, 10004],
\]
four structural obstacles force a substantially finer accounting architecture, developed throughout this section across the preliminary base interval $1550 \le K \le 10000$ (where $M \ge 1554$
and $L = \log M > 7.3485$) and specialized at the crossing horizon $N > 60{,}000$ on $3130 \le K \le 10000$:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item \emph{Reversible denied-growth tallies.} Because the moderate target predicate
  \[
    x_n(k) \;=\; 2000^2\,\beta_n(k) \;<\; 35{,}200 \qquad \Bigl(\beta_n(k) \;<\; \frac{11}{1250} \;=\; 0.0088\Bigr)
  \]
  permits a larger deficit than on the upper ray. We use a reversible mixed
  row budget and expand marked long witnesses over a $706$-date window.
  \item \emph{Coupling the two directions.} We estimate the joint
  frequency of two finite-time tests without assuming independence.
  We invert the shift along each stopped branch, restore the original
  potential at row zero in a determinant ratio and integrate over
  sine-biased stripes. This gives the coefficients in the bounds on the
  totals.
  \item \emph{Summit relocation and endpoint height.} At $M \approx 3134$, splitting a return segment $[a,b]$ at an arbitrary maximizer of
  $i \mapsto d(a,i)$ loses too much logarithmic height when adjacent cocycle entries experience partial cancellation. Whenever an excursion rises more than $2752$ base-$M$ units above its return
  level, we relocate the split to the index $e \in [a+2751, b-2751]$ maximizing the modulus of an exact cocycle vector sequence, producing an exact normalized admissible field centered inside the
  radius-twelve peak set $\chi(k)$ and recovering $2\,d(a,e)$ from the two endpoint pairs of the normalized field.
  \item \emph{Multi-stage cell relays and radius-twelve persistence.} Pricing the resulting peak wage linearly in the scaled peak area
  $p = 2000^2\,m(\chi(k))$ demands initial slice cells of width $M^{-18} \le b-a \le 2 M^{-18}$---on which a single exact radius-twelve witness forces the entire cell into $\chi(k)$---paired
  with a twenty-step early relay, record-adapted lens charts, continued-fraction prism continuation, hyperbolic spill integration, stopped exponential meter moments, and a discrete lattice risk
  schedule.
\end{enumerate}

\subsection{Balance Cones, Denied-Growth Witnesses, and Survey Tallies}\label{subsec:balance-cones-survey}
\correspondence{This subsection corresponds to \lean{Balance/\allowbreak Cone.lean}, \lean{Rows.lean}, \lean{Physical.lean}, \lean{Witness.lean}, \lean{Purse.lean}, \lean{Denied.lean}, \lean{Local.lean}, and \lean{Tally.lean}, together with \lean{Survey/\allowbreak Shift.lean} and \lean{Range.lean}, notably \lean{Balance.\allowbreak forced}, \lean{Balance.\allowbreak Mature.\allowbreak late}, \lean{Balance.\allowbreak Purse.\allowbreak failed\_count}, \lean{Balance.\allowbreak Regular.\allowbreak wide}, \lean{Balance.\allowbreak Regular.\allowbreak tally}, \lean{Survey.\allowbreak overshoot}, \lean{Survey.\allowbreak Allowance.\allowbreak wide\_le}, and \lean{Survey.\allowbreak Allowance.\allowbreak tally\_le}.}

Fix $k > 0$ with $1550 \le K = 2\pi k \le 10000$, growth base $M = K + 4 \ge 1554$, and logarithmic base $L = \log M$. Along the orbit of $z \in \TT^2$ under $S_k$, let $\theta_i \in \TT$ denote
the first coordinate of $S_k^i(z)$, $v_i(z) = 2 + K\cos(2\pi \theta_i) \in [2-K, 2+K]$ the transfer potential, and
\[
  A(v) \;=\; \begin{pmatrix} v & -1 \\ 1 & 0 \end{pmatrix} \;\in\; \mathrm{SL}_2(\RR)
\]
the single-step companion matrix. For integers $a \le b$, the base-$M$ logarithmic product distance is
\begin{equation}\label{eq:mod-prod-dist}
  d_z(a,b) \;=\; \frac{1}{L}\log \bigl\|A(v_{b-1}(z))\cdots A(v_a(z))\bigr\|_{\opnorm},
\end{equation}
extended symmetrically to $b < a$ by $d_z(b,a) = d_z(a,b)$, since $\|g^{-1}\|_{\opnorm} = \|g\|_{\opnorm}$ for all $g \in \mathrm{SL}_2(\RR)$. Suppressing the subscript $z$ when a single orbit
is fixed, we write
\[
  s_i \;=\; d(i,i+1) \;=\; \frac{1}{L}\log\bigl\|A(v_i)\bigr\|_{\opnorm} \;\in\; [0,1], \qquad
  \ell_i \;=\; \frac{1}{L}\log|v_i|\quad(v_i\ne0),
\]
and define the clipped row weight and reversible mixed row weight by
\begin{equation}\label{eq:mod-clipped-mixed-weights}
  w_i \;=\; \frac{1}{L}\log\max\!\Bigl(\frac{M}{6},\; |v_i| + 2\Bigr), \qquad
  \tilde{w}_i \;=\; 0.999\,s_i + 0.001\,w_i.
\end{equation}
Because $M \ge 1554$ implies $\log(M/6)/\log M = 1 - \log 6/\log M \ge 1 - \log 6/\log 1554 > 0.756$ and $|v_i| + 2 \le K + 4 = M$, every site satisfies $w_i \in [0.756, 1]$ and $s_i \le w_i$.
For any integer endpoints $a,b \in \ZZ$ with $a \le b$, the \emph{reversible segment bill} is defined by
\begin{equation}\label{eq:mod-segment-bill}
  B(a,b) \;=\; \max\Biggl(\sum_{i=a}^{b-1} \tilde{w}_i,\; 0.756\,(b-a)\Biggr), \qquad B(b,a) \;=\; B(a,b).
\end{equation}

Our first lemma quantifies the mandatory single-step row-norm drop whenever a short block fails to achieve $74.6\%$ of its clipped row-weight sum.

\begin{lemma}[Frobenius-to-operator short-block cone drop]\label{lem:cone-drop}
Let $1550 \le K \le 10000$ and let $a < b$ be integers with $n = b - a \ge 2$. Define
\[
  \rho(n) \;=\;
  \begin{cases}
    0.360, & n = 2,\\
    0.472, & n \in \{3, 4\},\\
    0.532, & n \ge 5.
  \end{cases}
\]
If $d(a,b) < 0.746 \sum_{i=a}^{b-1} w_i$, then
\begin{equation}\label{eq:cone-forced-drop}
  \sum_{i=a}^{b-1} s_i + \rho(n) \;\le\; \sum_{i=a}^{b-1} w_i.
\end{equation}
\end{lemma}

\begin{proof}
Write $S=\sum_{i=a}^{b-1}s_i$ and $W=\sum_{i=a}^{b-1}w_i$. Suppose $W-S<\rho(n)$.
Use the following constants in the three length ranges.
\[
\begin{array}{c|rrrr}
 n&r&e&h&c_0\\ \hline
 2&0.396&0.011&4&15\\
 3,4&0.284&0.028&3&7\\
 \ge 5&0.224&0.067&2&3.7
\end{array}
\]
In each row $\rho(n)=0.756-r$. Since $0\le w_i-s_i\le W-S$, every $s_i$ exceeds $r$.
Set $X=\|A(v_i)\|_{\opnorm}$ and $Y=|v_i|$. The inequalities
$h\log 2\le 7.3485r\le Lr$ and $X^2\le Y^2+2$ give $X\ge 2^h$ and
$Y\ge c_0$ because $c_0^2+2\le 4^h$. The table also gives
$7.3485e(c_0-1)\ge 1+1/c_0$. Consequently
\[
 X\le \sqrt{Y^2+2}\le Y+1/Y\le (1+7.3485e)(Y-1),
 \qquad \log_M(Y-1)\ge s_i-e.
\]
Here the last inequality uses $\log(1+7.3485e)\le Le$.
Since $Y\ge 2$, the cone $|u_2|\le |u_1|$ is invariant and the first
coordinate grows in modulus by a factor at least $Y-1$. Starting with
$(1,0)^\top$ gives $d(a,b)\ge S-ne$. In each range the smallest allowed
$n$ already satisfies $\rho(n)\le n(0.254\cdot0.756-e)$. Hence
\[
 d(a,b)> W-\rho(n)-ne\ge W-0.254\cdot0.756n\ge 0.746W,
\]
contradicting the hypothesis.
\end{proof}

We next record the structural properties of the segment bill $B(a,b)$ and the almost-everywhere pathwise error processes extracted from the long-excursion and short-trail return machinery. For
$z \in \TT^2$ and $i \in \ZZ$, let $y_i(z) \ge 0$ and $z_i(z) \ge 0$ denote the full and clipped trail errors at site $i$, let $p_i(z) = \mathbf{1}_{\chi(k)}(S_k^i(z))$ be the indicator of the
radius-twelve peak event $\chi(k)$, let $\delta^{\mathrm{phys}}_i(z) \ge 0$ be the single-step physical bridge debit, and set $q_i(z) = z_i(z) + \delta^{\mathrm{phys}}_i(z)$.

\begin{lemma}[Reversibility, shift inequality, and almost-everywhere pathwise regularity]\label{lem:bill-regularity}
Let $1550\le K\le10000$. Parts~(a) and~(b) hold along every orbit in $\TT^2$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item For all $a \le b \le c$, $0.756(b-a) \le B(a,b) \le b-a$, $B(a,c) \le B(a,b) + B(b,c)$, and $B$ is invariant under the time-reversal cofactor
  path $(v_i)_{i=a}^{b-1} \mapsto (v_{a+b-1-i})_{i=a}^{b-1}$.
  \item For all $t \le a \le b$, the backward shift inequality holds:
  \begin{equation}\label{eq:bill-shift}
    B(t,b) + 0.244\,(a - t) \;\ge\; B(a,b) + d(t,a).
  \end{equation}
  \item For $m$-almost every $z \in \TT^2$, all potentials are nonzero and all integers $a \le b$ satisfy
  \begin{align}
    \sum_{i=a}^{b-1} \ell_i &\;\ge\; 0.87\,(b-a) - 60 - \sum_{i=a}^{b-1} y_i, \label{eq:reg-row-lower}\\
    \sum_{i=a}^{b-1} w_i &\;\le\; \sum_{i=a}^{b-1} \ell_i + 0.0323\,(b-a) + 35.15 + \sum_{i=a}^{b-1} z_i, \label{eq:reg-weight-upper}
  \end{align}
  and whenever $b - a \le 580{,}000$ and $\sum_{i=a}^{b-1} p_i = 0$,
  \begin{equation}\label{eq:reg-peakfree-bridge}
    \sum_{i=a}^{b-1} w_i \;\le\; d(a,b) + 0.0323\,(b-a) + 35.25 + \sum_{i=a}^{b-1} q_i.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) follows immediately from $\tilde{w}_i \in [0.999 s_i + 0.000756, 1] \subset [0,1]$, $\max(X_1+X_2, Y_1+Y_2) \le \max(X_1,Y_1) + \max(X_2,Y_2)$, and the identity
$\|A(v)\|_{\opnorm} = \|A(v)^{-1}\|_{\opnorm}$ under matrix transposition and symplectic reversal. For~(b), subadditivity of $d$ gives $d(t,a) \le \sum_{i=t}^{a-1} s_i$. Since
$s_i \le w_i \le 1$, we have both $\tilde{w}_i + 0.244 = 0.999 s_i + 0.001 w_i + 0.244 \ge s_i + 0.244 > s_i$ and $0.756 + 0.244 = 1 \ge s_i$ for each $i \in [t,a)$. Summing over $i \in [t,a)$
yields $\sum_{i=t}^{a-1} \tilde{w}_i + 0.244(a-t) \ge d(t,a)$ and $0.756(a-t) + 0.244(a-t) \ge d(t,a)$, so adding $\sum_{i=a}^{b-1}\tilde{w}_i$ and $0.756(b-a)$ respectively and taking maxima
gives \eqref{eq:bill-shift}. For~(c), the zero set of the potential is a finite union of
vertical circles, so its countably many iterates are null. On the remaining full-measure set
apply \eqref{eq:full-interval-bound} and \eqref{eq:cut-interval-bound}
of Theorem~\ref{thm:moderate-return-means} with
$y_i=\mathcal E_{\mathrm{full},k}(S_k^i z)$ and
$z_i=\mathcal E_{\mathrm{cut},k}(S_k^i z)$.
Rounding $0.032298$ up to $0.0323$ gives \eqref{eq:reg-row-lower} and
\eqref{eq:reg-weight-upper}, as in \lean{Saddle.accounts}. Since $\ell_i\le s_i$,
both remain true with $s_i$ in place of $\ell_i$. We keep the stronger form for
the summit calculation below. On a nonempty peak-free segment of length at most
$580{,}000$, \lean{Bridge.clear} and the determinant estimate give
\[
 \sum_{i=a}^{b-1}(\ell_i-\delta^{\mathrm{phys}}_i)
 \le \log_M\!\left(M^{d(a,b)}+M^{-d(a,b)}\right)
 \le d(a,b)+\log_M 2 \le d(a,b)+0.10.
\]
Substituting in \eqref{eq:reg-weight-upper} proves \eqref{eq:reg-peakfree-bridge}.
The empty segment satisfies it directly.
\end{proof}

To localize where expansion loss occurs along an orbit, we introduce a slowly growing prefix cutoff and two denied-growth modes (narrow and wide).

\begin{definition}[Moving cutoff, prefix qualification, and denied-growth suffix witnesses]\label{def:denied-witness}
For $j \in \NN$, define the \emph{moving cutoff}
\begin{equation}\label{eq:moving-cutoff}
  \kappa(j) \;=\; 51 + \Bigl\lfloor \frac{j}{10{,}000}\Bigr\rfloor \;\le\; 51 + 0.0001\,j.
\end{equation}
Define the narrow and wide target slopes $\rho_{\mathrm{nar}} = 0.601$ and $\rho_{\mathrm{wide}} = 0.603$, and the corresponding reserves
\[
  R_{\mathrm{nar}}(j) \;=\; 0, \qquad
  R_{\mathrm{wide}}(j) \;=\; \min\bigl(431.12,\; \max(0,\; 0.23\,(j - 220))\bigr).
\]
Use two prefix profiles, indexed by $h\in\{0,1\}$:
\[
 \eta_1(i)=0.778,\qquad
 \eta_0(i)=
 \begin{cases}0.7365&2\le i\le5,\\0.73&\text{otherwise}.\end{cases}
\]
The second formula is \lean{Glide.startRate} from \eqref{eq:sec5-glide-hyp}.
For $1\le i\le304$ the prefix test at $a$ is
$d(a,a+i)\ge\eta_h(i)\sum_{r=a}^{a+i-1}w_r$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item Write $\mathrm{Mature}_h(a)$ when all these tests hold and
  $\mathrm{Pass}_h(a)$ when they hold for every peak-free prefix $[a,a+i)$.
  Write $\mathrm{Ready}_h(a)$ for $\mathrm{Pass}_h(a)$ together with
  no peak on $[a,a+36)$. Backward tests use the reversed path with
  potentials $v_{-i-1}$, so their prefixes at $a$ are $[a-i,a)$.
  \item For $\bullet \in \{\mathrm{nar}, \mathrm{wide}\}$, an integer $j \ge 304$ is a \emph{forward $\bullet$-denied-growth witness} at $a$ if
  \begin{equation}\label{eq:suffix-failure}
    d(a, a+j) - d\bigl(a, a+\kappa(j)\bigr) \;\le\; \rho_{\bullet}\,B\bigl(a+\kappa(j), a+j\bigr) + R_{\bullet}(j),
  \end{equation}
  and a \emph{backward $\bullet$-denied-growth witness} at $a$ if $d(a-j, a) - d(a-\kappa(j), a) \le \rho_{\bullet}\,B(a-j, a-\kappa(j)) + R_{\bullet}(j)$.
\end{enumerate}
\end{definition}

For a horizon $m$, put $H_m=\max(1024,m)$. Write
$\mathrm{Late}_{\bullet}(a,m)$ if \eqref{eq:suffix-failure} holds for
some $304\le j\le H_m$. Write $\mathrm{Seen}_{\bullet}(a,m)$ for the
same test with $\rho_\bullet$ increased by $0.0001$.
The event used in the joint test is
\[
 \mathrm{Alt}_{\bullet,h}(a,m)=\mathrm{Ready}_h(a)\ \cap\
 \left(\Big\{\sum_{i=a}^{a+303}p_i\ge1\Big\}\ \cup\
        \mathrm{Late}_{\bullet}(a,m)\right).
\]

\begin{proposition}[Suffix witness extraction and unqualified-date counting]\label{prop:mature-late-and-failed}
Let $1550\le K\le10000$. Work on the full-measure set of
Lemma~\ref{lem:bill-regularity}(c).
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item If $\mathrm{Mature}_h(a)$ holds and
  $d(a,a+n)\le\rho_{\bullet}B(a,a+n)+R_{\bullet}(n)$ for some $n\ge1$,
  then a witness \eqref{eq:suffix-failure} occurs with $304\le j\le n$.
  \item For integers $a\le b$ the forward failure count satisfies
  \begin{equation}\label{eq:failed-qual-bound}
    \#\{i\in[a,b)\cap\ZZ:\neg\mathrm{Pass}_1(i)\}
    \le0.1927(b-a)+210+6\sum_{i=a}^{b+303}q_i .
  \end{equation}
  For backward failures on $(a,b]$ the sum runs from $a-304$ to $b-1$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), $B(a,a+i)\le\sum_{r=a}^{a+i-1}w_r$ and
$(0.73-0.603)0.756i>R_{\mathrm{wide}}(i)$ for $1\le i\le304$.
Thus no such $n$ is at most $304$. If $n>304$ fails the suffix
test, subtract the strict reverse of \eqref{eq:suffix-failure} from
the assumed bound. By subadditivity of $B$,
$d(a,a+\kappa(n))<\rho_\bullet B(a,a+\kappa(n))$.
The reserve is nonnegative, so we may repeat with $1\le\kappa(n)<n$.

For (b), set $f_i=w_i-\ell_i+\delta^{\mathrm{phys}}_i\ge0$.
On a peak-free prefix $[u,v)$ failing the hard test, put
$W=\sum_{i=u}^{v-1}w_i$ and $d=d(u,v)$. The determinant bound gives
\[
 \sum(\ell_i-\delta^{\mathrm{phys}}_i)
 \le \log_M(M^d+M^{-d})
 \le \log_M(M^{0.778W}+M^{-0.778W})\le0.7782W .
\]
Indeed $W\ge0.756$ and the last surplus is at most $1/(M\log M)$.
Thus $\sum f_i\ge0.2218W\ge0.16767$ times the length.
Starting at $a$, skip a passing date and otherwise take a failing
prefix and advance to its end. At the first end $j\ge b$ this yields
\[
 0.16767\bigl(\#\text{ failures in }[a,b)+j-b\bigr)
 \le\sum_{i=a}^{j-1}f_i
 \le0.0323(j-a)+35.15+\sum_{i=a}^{j-1}q_i
\]
by \eqref{eq:reg-weight-upper}. Use $j\le b+304$, absorb the excess
length and divide by $0.16767$. Reversing the path gives the other bound.
\end{proof}

For $x\in[0,1]$ use the weight $r_x(i)=1-x+xs_i$. The marginal
$\nu_\bullet(k,x,m)$ is the integral of $r_x(0)$ over
$\mathrm{Seen}_\bullet(0,m)$, with no prefix restriction. Set
\[
 \varepsilon_{\mathrm{early}}(k)=268\,m(R_5(k)),\qquad
 \tilde\nu_\bullet(k,x,m)=\nu_\bullet(k,x,m)+\varepsilon_{\mathrm{early}}(k).
\]
Here $m(\cdot)$ denotes area even when the horizon is also denoted by $m$.
Let $\iota$ interchange the two companion coordinates.
For $\bullet=\mathrm{wide}$ use $h=1$ and for $\bullet=\mathrm{nar}$ use $h=0$.
Define
\[
 \mathcal J_\bullet(m,l)=\mathrm{Alt}_{\bullet,h}(0,m)
     \cap\iota^{-1}\mathrm{Alt}_{\mathrm{nar},h}(0,l),\qquad
 \nu_{\mathrm{joint}}(k,x,\bullet,m,l)
    =\int_{\mathcal J_\bullet(m,l)}r_x(0)\dd m .
\]
Thus the backward test always uses the narrow slope and shares
the forward prefix profile. The scaled survey totals are
\begin{align}
  S_{\bullet}(k,x,N) &= \frac{2000^2}{N}\sum_{i=0}^{N-1} \tilde{\nu}_{\bullet}(k,x,N-i), \label{eq:survey-total-def}\\
  J_{\bullet}(k,x,N) &= \frac{2000^2}{N}\sum_{i=0}^{N-1} \nu_{\mathrm{joint}}(k,x,\bullet,N-i,i). \label{eq:survey-joint-def}
\end{align}
The gain used below is
\begin{equation}\label{eq:balance-gain-x}
  \gamma(x)=2.315(1-x)+2.014x .
\end{equation}

\begin{proposition}[First-crossing overshoot and stationary survey bounds]\label{prop:survey-bounds}
Let $3130 \le K \le 10000$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item Suppose $N \in \NN$ is a moderate-regime minimal crossing, meaning $N \ge 60{,}000$, $x_N(k) \ge 35{,}200$, and $x_j(k) < 35{,}200$ for all
  $60{,}000 \le j < N$. Then $N > 60{,}000$ and
  \begin{equation}\label{eq:first-crossing-overshoot}
    x_N(k) \;=\; 2000^2\,\beta_N(k) \;\le\; 35{,}334.
  \end{equation}
  \item Let $Y, Z, G, P \ge 0$ be parameter allowances satisfying
  \[
    2000^2 \int_{\TT^2} y_0\dd m \le Y, \quad
    2000^2 \int_{\TT^2} z_0\dd m \le Z, \quad
    2000^2 \int_{\TT^2} q_0\dd m \le G, \quad
    2000^2\,m(\chi(k)) \le P.
  \]
  Then $2000^2\,\varepsilon_{\mathrm{early}}(k) \le 201$, and for every $N \ge 60{,}000$ and $x \in [0,1]$,
  \begin{align}
    S_{\mathrm{wide}}(k,0,N) &\;\le\; 3.098\,x_N(k) + 1.022\,\bigl(1.24\,Y + 1.88\,Z + 3150\,P + 26.54\,G\bigr) + 201, \label{eq:wide-survey-le}\\
    S_{\mathrm{nar}}(k,x,N) &\;\le\; \gamma(x)\,x_N(k) + \frac{J_{\mathrm{wide}}(k,0,N)}{0.6146} + \Phi_{\mathrm{fix}}(Y,G,P), \label{eq:narrow-survey-le}
  \end{align}
  where the fixed survey constant is
  \begin{equation}\label{eq:survey-fixed-def}
    \begin{aligned}
      \Phi_{\mathrm{fix}}(Y,G,P) \;=\;& 2.8\,Y + 1.022\,(2582\,P + 10.14\,G) + 0.575\,(1059 + 3012\,P)\\
      &+ \frac{1.022\,(12\,G + 72\,P)}{0.6146} + 201.
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), the starting-length tridiagonal determinant theorem gives $x_{60000}(k) < 35{,}200$ for all $K \ge 3130$, so $N \neq 60{,}000$ and hence $N \ge 60{,}001$. Since $N-1 \ge 60{,}000$,
minimality implies $x_{N-1}(k) < 35{,}200$. Applying the single-step reverse-triangle increment inequality $N\,\beta_N(k) \le (N-1)\,\beta_{N-1}(k) + 2$ scaled by $2000^2$ yields
\[
  N\bigl(x_N(k) - 35{,}200\bigr) \;\le\; (N-1)\bigl(x_{N-1}(k) - 35{,}200\bigr) + 2 \times 2000^2 \;<\; 8 \times 10^6,
\]
whence $x_N(k) < 35{,}200 + 8\times 10^6 / 60{,}000 = 35{,}333.\overline{3} < 35{,}334$.

For (b), \lean{Low.radius\_mass} gives $2000^2m(R_5(k))\le0.294$,
so the early allowance is at most $268\cdot0.294\le201$ in scaled units.
We describe the pathwise estimates used in \leanmod{Survey/Range.lean}
and their averaging. Write $\Sigma_{a,b}X=\sum_{i=a}^{b-1}X_i$,
$E_N=\Sigma_{0,N}s-d(0,N)$, and let $u_i^\bullet$ be $r_x(i)$
times the indicator of $\mathrm{Seen}_\bullet(i,N-i)$, taking
$x=0$ for the wide mode. The wide estimate
(\lean{Balance.Regular.wide}) is
\[
 \Sigma_{0,N}u^{\mathrm{wide}}
 \le 3.098E_N+\Sigma_{0,N+1024}(1.24y+1.88z+3150p+26.54q).
\]
All four error processes are nonnegative and stationary. Extending
the interval by at most $1314$ dates multiplies the expectation of
their sums by at most $1.022$ for $N\ge60000$. This proves
\eqref{eq:wide-survey-le}.

For the narrow tally, call $a$ internal if it has a witness at slope
$0.6011$ with $2350\le j\le N-a$. A date $i$ is marked if $i+1\ge2920$
and some $1460\le j\le i+1$ has
\[
 d(i+1-j,i+1)\le4+\log_M(j/1460).
\]
The mark is recent at $a$ if it occurs in $[a-80,a]$.
Let $\mathcal M$ consist of internal starts in $[0,N)$ with a recent
mark, and put $g_t=\mathbf1_{\mathcal J_{\mathrm{wide}}(N-t,t)}(S_k^t z)$
on $[0,N)$ and zero elsewhere. Then \lean{Balance.marked\_cost} gives
\begin{equation}\label{eq:marked-covering-06146}
 0.6146\sum_{a\in\mathcal M}u_a^{\mathrm{nar}}\le
 \Sigma_{0,N}g+12\Sigma_{-757,N+557}q+72\Sigma_{-488,N+289}p .
\end{equation}
In detail, \lean{Balance.around} propagates the two tests to
$[a-452,a+253]$ wherever both hard readiness conditions hold.
The two failure bounds \eqref{eq:failed-qual-bound} leave the
coefficient $1-2\cdot0.1927=0.6146$ and a boundary cost $420$.
The delayed payments account for the $q$ terms, and peaks within
the two length-$36$ prefixes account for the $p$ terms.
The covering lemma \lean{Balance.expand} absorbs the boundary cost
on each expanded component since $0.6146(452+253)>420$.

For the remaining starts the forecast at $a$ uses the incoming loss
$I(b,t)=s_{t-1}-d(b,t)+d(b,t-1)$. With $t=a+1$, put
\[
 F_a=\frac1{1460}\sum_{j=1460}^{2919}I(t-j,t)
     +\frac{2920M^{-4}}{L}+\mathbf1_{\{a<2920\}}I(0,t).
\]
The short-witness and unmarked estimates combined with
\eqref{eq:marked-covering-06146} give \lean{Balance.Regular.tally},
\begin{align*}
 \Sigma_{0,N}u^{\mathrm{nar}} \le{}& \gamma(x)E_N+
  2.8\Sigma_{0,N}y+\Sigma_{0,N+1024}(2582p+10.14q)+0.575\Sigma_{0,N}F\\
 &+\bigl(\Sigma_{0,N}g+12\Sigma_{-757,N+557}q+72\Sigma_{-488,N+289}p\bigr)/0.6146 .
\end{align*}
With $D'_j=j\beta_j(k)$, stationarity and telescoping give
\[
 \int\Sigma_{0,N}F\dd m
 =N\left(\frac{D'_{2919}-D'_{1459}}{1460}+\frac{2920M^{-4}}{L}\right)+D'_{2920}.
\]
Use $0\le D'_{1459}$, $D'_{2919}\le D'_{2920}$ and the even-window
bound $2000^2D'_{2920}\le2920(516+0.503\cdot2920P)$.
The scaled mean forecast is at most $1059+3012P$
(\lean{Survey.predict\_le}). Averaging the tally and adding the early
allowance yields \eqref{eq:narrow-survey-le}.
\end{proof}

\subsection{Bidirectional Steering, Moving-Stripe Jacobians, and Affine Survey Contraction}\label{subsec:steer-contraction}
\correspondence{This subsection corresponds to \lean{Steer/\allowbreak Dates.lean}, \lean{Screen.lean}, \lean{Physical.lean}, \lean{Inverse.lean}, \lean{Bias.lean}, \lean{Area.lean}, \lean{Cycle.lean}, \lean{Pair.lean}, \lean{Count.lean}, and \lean{Projection.lean}, including \lean{Steer.\allowbreak Branch.\allowbreak cancel}, \lean{Steer.\allowbreak jac\_lower}, \lean{Steer.\allowbreak Branch.\allowbreak ratio\_product}, \lean{Steer.\allowbreak Branch.\allowbreak bend}, \lean{Steer.\allowbreak minimum}, \lean{Steer.\allowbreak broad}, \lean{Steer.\allowbreak paid\_entry}, \lean{Steer.\allowbreak coupling}, \lean{Steer.\allowbreak income\_bound}, and \lean{Steer.\allowbreak projected\_income}.}

The joint test involves the same initial point in both directions.
We compare its integral with a product of marginal integrals by
moving that point along two finite-time level curves.

\begin{construction}[Stopping slots and discrete threshold-slope screening]\label{constr:steer-slots-screening}
For a fixed horizon $m$ and mode, cover the forward alternative by
$269$ input sets indexed by
$\mathcal S=\{0\}\cup\{36,\ldots,303\}$.
Slot $a>0$ requires the profile $\eta_0$ through length $a$ and a
peak at $a$. Slot zero requires $\mathrm{Mature}_0(0)$ and
$\mathrm{Late}_\bullet(0,m)$. To see the cover, use the first peak
in $[0,304)$ if there is one. Readiness puts it at $a\ge36$ and
supplies the required prefix tests. Otherwise use slot zero.
The input sets can overlap. The image of a nonzero slot under the
branch motion lies in $S_k^{-a}R_5(k)$ by \lean{Steer.Branch.five}.
These $268$ images account for $\varepsilon_{\mathrm{early}}(k)$.

Put $D=10^5(H_m+1)$ and use
$\theta_r=\rho_\bullet+10^{-4}r/D$ for $0\le r<D$. In the suffix
test replace $\rho_\bullet$ by $\theta_r$ and denote the left side
minus the right side by $C_j$. Reject a threshold if for some
$304\le j\le H_m$,
\[
 |C_j|\le1.6\cdot10^{-10}\,(0.9964)^{\kappa(j)-40}.
\]
The finite grid count \lean{Steer.rejected} bounds the rejected fraction
by $0.00039$. In slot zero stop at the first $n\ge304$ with $C_n\le0$,
which exists by the unperturbed late test. In slot $a>0$ stop at $n=a$.
The variation estimate \lean{Steer.check\_diff} up to the stop preserves
this choice, and the moved point in slot zero satisfies the enlarged
$\mathrm{Seen}$ test.

For the stopped potential sequence $c$ use the notation
of \eqref{eq:sec5-F-P-def}. Of the $488$ slopes
$t_l=0.0041l-1$ ($0\le l<488$), at most one fails
$|B_n(c,t_l)|\ge0.00099|A_n(c)|$ by \lean{Steer.rejection}.
Averaging first over the grid and then over slopes retains at least
$0.99756$ of a nonnegative integrable weight on the input.
Apply this procedure in each direction for a fixed pair of slots.
The retained fraction in \lean{Steer.select\_both} is at least
\begin{equation}\label{eq:two-sided-retention}
 (1-0.00039-0.00205)^2=0.99756^2\ge0.99512 .
\end{equation}
\end{construction}

Fix the chosen parameters. At a valid lifted point $z=(z_1,z_2)$
the growth conditions \eqref{eq:sec5-glide-hyp} follow from
\lean{Steer.piece\_system} and \lean{Steer.growth}.
Let $\xi_i(s)=\delta_i^{\mathrm{gl}}(s)$ from
Proposition~\ref{prop:sec5-glide-fixed}, and set
\[
 \tau=r_{\mathrm{reach}}(L,c),\qquad
 \Phi(s)=s+R_k(z_1,\xi_0(s)),\qquad
 Z_z(s)=(z_1+\xi_0(s),z_2+\Phi(s)),\quad |s|\le\tau .
\]
The quantity $q_n+tq_{n-1}$ is constant along this lifted curve.
Write $\Psi=\Phi^{-1}$ on the range and $D_z(u)=Z_z(\Psi(u))$.
Let $b(s)$ be the potentials along $Z_z(s)$ and $\widehat b(s)$ the
same sequence with entry zero restored to $c_0$. Define
\[
 R(s)=\frac{B_n(\widehat b(s),t)}{B_n(c,t)},\qquad
 \varrho_z(u)=\frac{B_n(c,t)}{B_n(b(\Psi(u)),t)} .
\]

\begin{proposition}[Restoring row zero and the two-sided section Jacobian]\label{prop:cofactor-cancel-jacobian}
Let $1550\le K\le10000$ and use the stopped branches above.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
 \item The inverse has derivative within its interval given by
 \begin{equation}\label{eq:zeroth-cofactor-cancel}
 \Psi'(u)=R(\Psi(u))\,\varrho_z(u)>0.
 \end{equation}
 \item Fix $e\in\RR^2$. For $d\in\RR^2$ put $z=e-d$ and use the
 forward branch at $z$ and the backward branch at $\iota z$.
 On the set where both are valid and $d_2,d_1$ lie in their respective
 ranges, the map
 \[
 \Sigma_e(d)=\bigl((D_z(d_2))_1,(D_{\iota z}(d_1))_1\bigr)
 \]
 is injective in the plane, with
 \begin{equation}\label{eq:two-sided-jac-lower}
 |\det D\Sigma_e(d)|\ge0.999698\,\varrho_z(d_2)\varrho_{\iota z}(d_1).
 \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Strict increase follows from \eqref{eq:sec5-physical-shift}.
Differentiate $\Psi(u)=u-R_k(z_1,(D_z(u))_1-z_1)$ along the level.
Writing $b=b(\Psi(u))$, the derivative is
$1-(b_0-c_0)\sigma_n(b,t)$. Changing just the zeroth entry in
the $B_n$ identity of Section~\ref{sec:motion-decay}
turns this into $B_n(\widehat b,t)/B_n(b,t)$.
Factoring through $B_n(c,t)$ gives (a). The retained-branch estimates
give $R\ge0.75$ and $\varrho_z>0$.

For (b), two preimages of the same value have base coordinates
differing by at most $2\cdot0.00766<0.019$ in each direction by
\lean{Steer.out\_close}. A common endpoint recovers the stopping
index. On that common level, \lean{Steer.intersection} bounds the
first coordinate difference by $0.0179$ times the second.
The swapped inequality forces both to vanish.
In the section derivative the diagonal entries are the negatives
of the two densities. The ratio of the off-diagonal to the diagonal
in each row has modulus $|\sigma_n(c,t)|\le0.01736$ for the
corresponding base point by \lean{Steer.cross\_bound}.
Now $1-0.01736^2>0.999698$. This is the lifted change of variables
in \lean{Steer.injective} and \lean{Steer.jac\_lower}.
\end{proof}

For a stripe parameter $v$ put $b_*=\sin(2\pi z_1)$ and define
\[
 Z_v=\{u\in\Phi([-\tau,\tau]): |u+v\sin(2\pi(D_z(u))_1)|<0.4923\},
 \qquad m_v(z)=\int_{Z_v}\varrho_z(u)\dd u .
\]
Define $a_\theta(s)=1$ for $s\ge\theta$. For $s<\theta$ use
$0.625$ when $\theta=0.588168$ and $0.645$ when $\theta=0.625$.

\begin{lemma}[Trace polynomial, cubic kick bend and section mass]\label{lem:biased-stripe-area}
Let $1550\le K\le10000$. Along any admitted branch the following hold.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
 \item There is a trace coefficient $a$, $|a|\le0.374$, for which
 $|R(s)-(1+as)|\le0.1035s^2$ on $[-\tau,\tau]$ and
 \begin{equation}\label{eq:ratio-poly-bound}
 R(s)P_a(s)\le1,\qquad P_a(s)=1-as-(0.117-0.75a^2)s^2.
 \end{equation}
 \item If $\operatorname{span}_L(c,1)\ge0.588168$, then
 $\tau=0.575$ and $A=(2\pi)^2 k\,\sigma_n(c,t)^2/2\le0.862$, with
 $A\le0.506$ when $\operatorname{span}_L(c,1)\ge0.625$. Moreover
 \begin{equation}\label{eq:cubic-kick-bend}
 |\Phi(s)-s+b_*As^2|\le0.00250|s|^3 \qquad (|s|\le0.575).
 \end{equation}
 \item Each of the following rows gives $m_v(z)\ge r\,a_\theta(s_0)$,
 where $s_0=d_z(0,1)$. The last column gives the resulting coupling
 constant.
 \[
 \begin{array}{c|rrrrr}
 &\theta&v&r&\text{short-window bound}&C\\ \hline
 \text{(i) general}&0.588168&0.06175&0.952&0.595&1.11\\
 \text{(ii) weighted}&0.625&0.0221&0.968&0.627&1.073
 \end{array}
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), let $\phi(q)=2q+k\sin(2\pi q)$ and
$h_i=\ell_i(c,\sigma_n(c,t))$ in the notation of Section~\ref{sec:motion-decay}.
Use the $B_n$ variation formula with $\widehat b(s)$. The term at
zero vanishes and the linear coefficient is
$a=\sum_{i=1}^{n-1}\phi''(q_i)\operatorname{Re}F_i(c)\,h_i^2$.
The coefficient and error bounds in \leanmod{Steer/Bias.lean}
use $\sum_{i=1}^{n-1}\mu_i^{\mathrm{gl}}\le0.0595$.
Thus $|a|\le6.284\cdot0.0595<0.374$ and the total remainder is at most
$1.738\cdot0.0595s^2\le0.1035s^2$.
For $t'=as$ and $u'=0.1035s^2$ we have $|t'|\le0.216$,
$0\le u'\le0.0343$. The scalar estimate \lean{Steer.inverse\_bound}
gives
\[
 (1+t'+u')(1-t'-0.117u'/0.1035+0.75(t')^2)\le1 .
\]
Since $P_a$ is positive on this interval, (a) follows.
The trace coefficient here is fixed by the branch. The stripe
parameter $v$ is chosen separately.

For (b), use the first displacement estimate in
Proposition~\ref{prop:sec5-glide-fixed}(iii) in the Taylor expansion
of $R_k(z_1,\xi_0(s))$. The cubic remainder and the error in replacing
$\xi_0(s)^2$ by $\sigma_n(c,t)^2s^2$ are bounded together in
\lean{Steer.Branch.bend}. The two amplitude bounds are
\lean{Steer.Branch.amp} and \lean{Steer.Branch.steep}.

For (c), if $\Phi([l,r'])\subseteq Z_v$ with $[l,r']\subseteq[-\tau,\tau]$,
then \eqref{eq:zeroth-cofactor-cancel} and \eqref{eq:ratio-poly-bound}
give
\[
 m_v(z)\ge\int_l^{r'}P_a(s)\dd s
 =r'-l-\frac a2((r')^2-l^2)-\frac{0.117-0.75a^2}{3}((r')^3-l^3).
\]
If $s_0\ge\theta$, then $\operatorname{span}_L(c,1)\ge\theta$.
The function $s\mapsto s+b_*(v-As^2)$ is increasing on $[-0.575,0.575]$.
Where its modulus is at most $0.4915$, the image lies in $Z_v$ by
\eqref{eq:cubic-kick-bend} and the sine variation bound $0.0041$,
since $0.4915+0.00250(0.575)^3+0.062\cdot0.0041<0.4923$.
The endpoint estimate \lean{Steer.endpoints} in \leanmod{Steer/Pair.lean}
selects $l\in[-0.575,-u]$ and $r'\in[u,0.575]$ in this region with
the polynomial integral at least $r$. Its two \lean{Steer.WindowPlan}
instances use $(u,A_{\max})=(0.409,0.862)$ and $(0.423,0.506)$,
where the second entry is an upper bound.
If $s_0<\theta$, the central intervals of radii $0.2986$ and $0.315$
give the respective short-window bounds
(\lean{Steer.Branch.short\_mass}, \lean{Steer.Branch.steep\_short\_mass}).
These cover $0.952\cdot0.625$ and $0.968\cdot0.645$.
Finally each row satisfies $C\cdot0.999698\,r^2\cdot0.99512\ge1$.
\end{proof}

For the first-row ticket put
\begin{equation}\label{eq:first-row-ticket}
 \mathcal T(w,s)=\max\!\left(0,\frac{w+0.36077-11.17(w-s)}{1.366}\right).
\end{equation}
The displacement bound $|v_0(z')-v_0(z)|\,|v_0(z)|\le3.62M$
holds along the branch. Splitting $|v_0(z)|$ at $0.082M$ and
$0.151M$, \lean{Steer.paid\_entry} gives
\begin{equation}\label{eq:paid-entry-0715}
 \mathcal T(w_0(z),s_0(z))\le 1-0.715+0.715s_0(z') .
\end{equation}
The income entering the saddle estimate is
\[
 \mathcal I_{\mathrm{steer}}(k,N)=
 \sum_{i=0}^{N-1}\int_{\mathcal J_{\mathrm{nar}}(N-i,i)}
 a_{0.625}(s_0)a_{0.625}(s_{-1})\,\mathcal T(w_0,s_0)\dd m .
\]
The two factors account for the shorter sections in the two directions.

\begin{theorem}[Coupled survey sums and affine fixed-point ceilings]\label{thm:steer-fixed-point}
Let $3130 \le K \le 10000$ and let $N > 60{,}000$ be a moderate-regime minimal crossing.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item The simultaneous wide survey and the expected steering income satisfy
  \begin{align}
    J_{\mathrm{wide}}(k,0,N) &\;\le\; \frac{1.11}{2000^2}\,S_{\mathrm{nar}}(k,0,N)\,S_{\mathrm{wide}}(k,0,N), \label{eq:coupled-wide}\\
    \frac{2000^2} {N}\,\mathcal{I}_{\mathrm{steer}}(k,N) &\;\le\; \frac{1.073} {2000^2}\,S_{\mathrm{nar}}(k,0,N)\,S_{\mathrm{nar}}(k,0.715,N).
    \label{eq:coupled-income}
  \end{align}
  \item Suppose $(Y, Z, G, P) = (167.07,\, 90.7,\, 130.27,\, 0.294)$ is a valid allowance quadruple for $k$ in the sense of
  Proposition~\ref{prop:survey-bounds}(b). Then the enlarged wide survey ceiling
  \[
    L_{\mathrm{wide}} \;=\; 3.098 \times 35{,}334 + 1.022\bigl(1.24\,Y + 1.88\,Z + 3150\,P + 26.54\,G\bigr) + 201 \;<\; 114{,}531.63
  \]
  yields a strict affine contraction rate
  \begin{equation}\label{eq:steer-contraction-rate}
    \lambda \;=\; \frac{1.11}{2000^2 \times 0.6146}\,L_{\mathrm{wide}} \;<\; 0.051713 \;<\; 1,
  \end{equation}
  establishing the unweighted and weighted narrow survey ceilings
  \begin{equation}\label{eq:T-R-ceilings}
    S_{\mathrm{nar}}(k,0,N) \;\le\; T \;=\; 93{,}164, \qquad
    S_{\mathrm{nar}}(k,0.715,N) \;\le\; R \;=\; 85{,}560,
  \end{equation}
  and the joint steering income bound
  \begin{equation}\label{eq:projected-income-TR}
    \frac{2000^2} {N}\,\mathcal{I}_{\mathrm{steer}}(k,N) \;\le\; \frac{1.073} {2000^2}\,T\,R \;=\; \frac{1.073} {2000^2}\times 93{,}164 \times 85{,}560
    \;<\; 2138.251.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), apply \lean{Steer.area\_bound} to each pair of slots.
For fixed $e$, the two stripe restrictions on the displacements
give an image in a cell defined by two intervals of length one, each
translated by a periodic function of the other coordinate.
Indeed the transverse displacement is at most $0.00766$ and
$0.4923+0.00766<1/2$. Integrating a periodic function over this cell
gives its torus integral, by splitting each coordinate into integral
and fractional parts (\lean{Steer.cell\_volume}).
The injective change of variables \eqref{eq:two-sided-jac-lower}
and integration over $e$ bound the weighted joint integral by
the product of the two output integrals divided by $0.999698\,r^2$.
Here the input weight includes both $a_\theta$ factors from
Lemma~\ref{lem:biased-stripe-area}(c). Apply \eqref{eq:two-sided-retention}
to this weight before summing the bounds over the slot cover.

For the wide joint event, both hard tests at length one give
$s\ge0.778\cdot0.756=0.588168$, so both factors are one. This gives
\[
 \nu_{\mathrm{joint}}(k,0,\mathrm{wide},m,l)
 \le1.11\,\tilde\nu_{\mathrm{nar}}(k,0,l)\,\tilde\nu_{\mathrm{wide}}(k,0,m).
\]
For the narrow joint integral defining the income, keep both factors
and use \eqref{eq:paid-entry-0715} on the forward side. The resulting
bound is $1.073\,\tilde\nu_{\mathrm{nar}}(k,0,l)
\tilde\nu_{\mathrm{nar}}(k,0.715,m)$.
Each augmented marginal is nondecreasing in its horizon. Applying the
opposite-order sum inequality and increasing the backward range from
$0,\ldots,N-1$ to $1,\ldots,N$
gives
\[
  N\sum_{i=0}^{N-1} \tilde{\nu} _{\mathrm{nar}}(k,0,i)\,\tilde{\nu}_{\bullet}(k,x,N-i) \;\le\; \Biggl(\sum_{i=0}^{N-1} \tilde{\nu}
  _{\mathrm{nar}}(k,0,N-i)\Biggr)\Biggl(\sum_{i=0}^{N-1} \tilde{\nu} _{\bullet}(k,x,N-i)\Biggr).
\]
Multiplying by $C \cdot 2000^2 / N^2$ for $C \in \{1.11, 1.073\}$ yields \eqref{eq:coupled-wide} and \eqref{eq:coupled-income}.

For~(b), Proposition~\ref{prop:survey-bounds}(a) gives $x_N(k) \le 35{,}334$, so \eqref{eq:wide-survey-le} gives $S_{\mathrm{wide}}(k,0,N) \le L_{\mathrm{wide}} = 114{,}531.6258692$.
Substituting \eqref{eq:coupled-wide} into \eqref{eq:narrow-survey-le} produces, for every $x \in [0,1]$,
\[
  S_{\mathrm{nar}}(k,x,N) \;\le\; 35{,}334\,\gamma(x) + \Phi_{\mathrm{fix}}(Y,G,P) + \lambda\,S_{\mathrm{nar}}(k,0,N),
\]
where $\Phi_{\mathrm{fix}}(167.07, 130.27, 0.294) = 6547.371191\dots$ and $\lambda = 0.0517125385\dots < 1$. At $x = 0$, $\gamma(0) = 2.315$, so
$35{,}334 \times 2.315 + \Phi_{\mathrm{fix}} + \lambda T = 93{,}163.328\dots \le 93{,}164 = T$; rearranging $(1 - \lambda) S_{\mathrm{nar}}(k,0,N) \le (1-\lambda) T$ proves
$S_{\mathrm{nar}}(k,0,N) \le T$. Feeding $S_{\mathrm{nar}}(k,0,N) \le T$ back into the same inequality at $x = 0.715$ (where $\gamma(0.715) = 2.315 \times 0.285 + 2.014 \times 0.715 = 2.099785$) gives $S_{\mathrm{nar}}(k,0.715,N) \le 35{,}334 \times 2.099785 + \Phi_{\mathrm{fix}} + \lambda T = 85{,}558.921\dots \le 85{,}560 = R$. Substituting
\eqref{eq:T-R-ceilings} into \eqref{eq:coupled-income} gives \eqref{eq:projected-income-TR}.
\end{proof}

\subsection{Summit Relocation, Interior Return-Segment Charging, and the Necessary Crossing Inequality}\label{subsec:saddle-summit}
\correspondence{This subsection corresponds to \lean{Saddle/\allowbreak Dual.lean}, \lean{Strings.lean}, \lean{Prefix.lean}, \lean{Flat.lean}, \lean{Physical.lean}, \lean{Account.lean}, and \lean{Average.lean}, notably \lean{Saddle.\allowbreak strings}, \lean{Saddle.\allowbreak levy\_sum}, \lean{Saddle.\allowbreak summit}, \lean{Saddle.\allowbreak inward\_sum}, \lean{Saddle.\allowbreak bill\_height}, \lean{Saddle.\allowbreak remove}, and \lean{Saddle.\allowbreak necessary\_bounds}.}

Equipped with the steering income ceiling of Theorem~\ref{thm:steer-fixed-point}, we turn to pathwise accounting of the total expansion loss $\mathcal{E}(0,N) = \sum_{i=0}^{N-1} s_i - d(0,N)$
along a typical orbit. We first record how interior dates failing bidirectional expansion and unmarked excursion arms are priced prior to splitting a return span.

\begin{lemma}[Symmetric interior date pricing and rising/falling arm decomposition]\label{lem:saddle-strings-arms}
Let $1550\le K\le10000$. In addition to regularity assume the
short-prefix estimates of \lean{Balance.ae\_shortPurse}, valid almost
everywhere. The per-date error and the quantity it controls are
\[
 q^{\mathrm{short}}_i=z_i+\delta^{\mathrm{trim}}_i,\qquad
 f_i^{\mathrm{short}}=\max(0,\log_M(M/6)-\ell_i)+\delta^{\mathrm{trim}}_i ,
\]
where $\delta^{\mathrm{trim}}_i$ is the effective debit
$\Phi^{\mathrm{eff}}_k(S_k^i z)$. The interval bound for $f^{\mathrm{short}}$
has drift $0.031245$, additive constant $35.15$ and error
$\sum q^{\mathrm{short}}_i$. The parameter $0.00682$ is the deduction
from the required payment rate for failed prefixes of length at least two.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item Define the symmetric interior date price
  \[
    \pi_i \;=\; \frac{s_i + s_{i-1}}{2} + 0.34900665 \;\in\; [0.34900665,\, 1.35].
  \]
  Combine forward and backward short-prefix demands based on
  $5.585 f_i^{\mathrm{short}}$ with the steering fare.
  At a joint narrow date the fare is
  \[
  0.683\,a_{0.625}(s_i)a_{0.625}(s_{i-1})
  \bigl(\mathcal T(w_i,s_i)+\mathcal T(w_{i-1},s_{i-1})\bigr)
  \]
  by \lean{Steer.fare\_dual}. The resulting nonnegative levies
  $\Lambda_i$ and reserves $\Upsilon_i$ are \lean{Saddle.levy} and
  \lean{Saddle.reserve}. For $0<a\le b\le N$, let $\delta_i\ge0$.
  Suppose that at every $i\in[a,b)$ at least one of the following holds.
  Both directions admit a block starting at $i$ with distance at most $0.601$ times
  its bill, or $\sum_{j=i-36}^{i+35}p_j\ge1$, or $\delta_i\ge1.35$.
  The block lengths in the two directions must be positive and bounded respectively
  by $\max(1024,N-i)$ forward and $\max(1024,i)$ backward. Then
  \begin{equation}\label{eq:strings-segment-bound}
    \sum_{i=a}^{b-1} s_i \;\le\; 394.5 + \sum_{i=a}^{b-1} \Lambda_i + \sum_{i=a}^{b-1} \delta_i,
  \end{equation}
  while across the entire horizon $[0,N]$ ($N \ge 1$),
  \begin{equation}\label{eq:levy-horizon-sum}
    \sum_{i=1}^{N-1} \Lambda_i + \sum_{i=0}^{N-1} \Upsilon_i \;\le\; \mathcal{O} _{\mathrm{steer}}(z,N) + 11.17\sum_{i=-304}^{N+303} q^{\mathrm{short}}_i +
    97.2\sum_{i=-35}^{N+35} p_i,
  \end{equation}
  where $\int_{\TT^2} \mathcal{O}_{\mathrm{steer}}(z,N)\dd m(z) = 1.366\,\mathcal{I}_{\mathrm{steer}}(k,N)$.
  \item Let $[a,b]\subset[0,N]$ have length $n=b-a\ge120$ and
  $d(a,b)\le D\le5+n/10^6$. Assume $a+2751\le e\le b-2751$, $p_e=1$, and
  $d(a,i)\le d(a,e)+0.1$ on $[a,b]$. The two arms together satisfy
  \begin{align*}
    \sum_{j=a}^{b-1}s_j-2d(a,e)-D
    &\le \sum_{j=a+1}^{b-1}\Lambda_j
      +\sum_{j=a}^{b-1}\bigl(\Upsilon_j+\delta^{\mathrm{phys}}_j+\varsigma_j+
      s_j-\ell_j+2\tau^{\mathrm{tail}}_j\bigr)\\
    &\quad +1509\Bigl(\sum_{j=a}^{b-1}p_j-1\Bigr)+518.901+2D+0.00001644n.
  \end{align*}
  Here $\varsigma_j$ is the $494$-step window allowance of \lean{Saddle.savings}
  and $\tau^{\mathrm{tail}}_j=\log_M(1+5^{-9}/|v_j|)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a) we use the string estimate \lean{Saddle.strings} and its summed
form \lean{Saddle.levy\_sum}. The first estimate applies to the half-open
interval $[a,b)$, including its first date. In the second, the two short-prefix
allowances contribute $2\cdot5.585=11.17$ and each peak belongs to at most
$72$ neighborhoods, contributing $72\cdot1.35=97.2$. The outlay term is
the sum of the two directional steering fares.

For~(b), set $T=60+\lfloor n/100000\rfloor$. Then
$2D+3.1\le13.1+2n/10^6\le0.227T$ and $T\le60+n/100000$.
These are the width and separation conditions in \lean{Saddle.Span}.
By \lean{Saddle.funded} and \eqref{eq:reg-weight-upper}, the reserve
$\Upsilon$ meets the refund hypothesis of \lean{Saddle.Summit.cost}.
Apply that estimate to both arms. In addition to the interior
levies and reserves it charges $515$ per peak other than $e$, two initial
pieces and $512.7+2D+0.00001544n$. By \lean{Saddle.pair} the two pieces
together cost at most the physical, savings, difference and tail terms
displayed above, $994$ per additional peak and $6.201+0.000001n$.
Adding and using $d(e,b)\le d(a,e)+D$ proves the stated bound.
\end{proof}

Discharging the central peak height $2\,d(a,e)$ of the excursion now depends on whether the intermediate distance $d(a,i)$ ever rises more than $2752$ units above $D$.

\begin{theorem}[Flat-versus-summit dichotomy and relocation to maximal field entries]\label{thm:summit-relocation}
Let $1550 \le K \le 10000$ and let $[a,b] \subset [0,N]$ be a return span on a regular orbit $z \in \TT^2$ with $b - a \ge 120$ and $d(a,b) \le D \le 5 + (b-a)/10^6$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item \emph{Bounded-height return.} Suppose $\max_{a \le i \le b} d(a,i) \le D + 2752$.
  \begin{enumerate}[label=(\roman*)]
    \item If $b - a \le 580{,}000$ (short level return), then
    \begin{equation}\label{eq:span-level}
      \sum_{i=a}^{b-1} s_i + D \;\le\; 2.2\sum_{i=a}^{b-1} q_i + 5880\sum_{i=a}^{b-1} p_i.
    \end{equation}
    \item If $b - a > 580{,}000$ (long plateau return), then
    \begin{equation}\label{eq:span-plateau}
      0.25\,\Biggl(\sum_{i=a}^{b-1} s_i + D\Biggr) \;\le\; \sum_{i=a+1}^{b-1} \Lambda_i + 0.008\sum_{i=a}^{b-1} y_i.
    \end{equation}
  \end{enumerate}
  \item \emph{Summit relocation.} Suppose $\max_{a \le i \le b} d(a,i) > D + 2752$. Then there exist an interior summit index $e \in \ZZ$, arm lengths
  $l_1 = e + 1 - a \ge 2752$ and $l_2 = b - e \ge 2751$, and a scalar sequence $\varphi \colon \ZZ \to \RR$ such that:
  \begin{enumerate}[label=(\roman*)]
    \item $a + 2751 \le e \le b - 2751$, $S_k^e(z) \in \chi(k)$, and $d(a,i) \le d(a,e) + 0.1$ for every $i \in [a,b]$;
    \item $\varphi$ is an exact normalized admissible field centered at $S_k^e(z)$ on $(-l_1, l_2)$, meaning $\varphi_0 = 1$, $|\varphi_j| \le 1$ for
    $-l_1 \le j \le l_2$, and $v_{e+j}(z)\,\varphi_j - \varphi_{j-1} - \varphi_{j+1} = 0$ for $-l_1 < j < l_2$;
    \item with the endpoint height of Theorem~\ref{thm:wave-excursion},
    \[
       H(\varphi)=-\log_M\max\bigl\{|\varphi_{-l_1}|,|\varphi_{-l_1+1}|,
                                     |\varphi_{l_2-1}|,|\varphi_{l_2}|\bigr\},
    \]
    the summit satisfies
    \begin{equation}\label{eq:wave-height-gain}
      d(a, e) \;\le\; H(\varphi) + d(a,b) + 0.1.
    \end{equation}
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Write $n=b-a$ and $S,W,Q,P,Y$ for the sums of $s_i,w_i,q_i,p_i,y_i$
on $[a,b)$. In~(a)(i), $D\le6$ and $d(a,i)\le2758$. On any peak-free
piece $[u,v)$, \eqref{eq:reg-peakfree-bridge} and $\sum w_i\ge0.756(v-u)$
give
\[
 \sum_{i=u}^{v-1}s_i\le\sum_{i=u}^{v-1}w_i
 \le 1.048\left(d(u,v)+35.25+\sum_{i=u}^{v-1}q_i\right),
\]
since $(1-0.0323/0.756)^{-1}<1.048$. If $P=0$, then
$Q\ge(0.756-0.0323)n-41.25$ and $S+D\le47.25+0.0323n+Q$.
For $n\ge120$ this gives $S+D\le2.2Q$.
Otherwise remove the $P$ peak steps and apply the piece estimate to the
remaining gaps. By the triangle inequality through $a$, the sum of gap
distances is at most $d(a,b)+2\cdot2758P$. Each removed step costs at
most one and adds at most one gap. Thus
\[
 S\le1.048\bigl(D+35.25+Q+5554P\bigr),
\]
which implies \eqref{eq:span-level} since $P\ge1$ and $D\le6$.

For~(a)(ii), let $T=60+\lfloor n/100000\rfloor$ and $r=6500+T$.
For $i\in[a+r,b-r)$ both $d(a,i)$ and $d(i,b)$ are at most
$2752+2D\le2752+0.227T<0.601\cdot0.756r$. Thus the blocks to $a$ and $b$
meet the two directional tests in Lemma~\ref{lem:saddle-strings-arms}(a).
Taking $\delta_i=0$ gives $S\le G+C$ where
$G=\sum_{i=a+1}^{b-1}\Lambda_i$ and $C=394.5+2r$.
By \eqref{eq:reg-row-lower}, $Y\ge0.87n-60-S$. Hence
\[
 0.25(S+D)-G-0.008Y
 \le 0.258C+0.25D+0.48-0.00696n\le0,
\]
using $C\le13514.5+2n/100000$, $D\le5+n/10^6$ and $n>580{,}000$.

For~(b), choose $t$ maximizing $d(a,t)$ and use the wave construction in
the proof of Theorem~\ref{thm:wave-excursion} with intermediate time $t$.
Its maximizing field entry at $e$ gives
\[
 d(a,t)\le d(a,e)+\log_M2,\qquad
 \max\{|\varphi_{-l_1}|,|\varphi_{-l_1+1}|,|\varphi_{l_2-1}|,|\varphi_{l_2}|\}
 \le 2M^{d(a,b)-d(a,t)}.
\]
Indeed the four entries are the two coordinates of the wave at each
endpoint, divided by the maximizing entry. A pair of consecutive zeros
would force $\varphi_0=0$, so the logarithm is defined.
As $\log_M2<0.1$, both $e-a\ge d(a,e)$ and $b-e\ge d(a,e)-D$ exceed
$2751$. Restriction to $[-12,12]$ gives $S_k^e z\in\chi(k)$.
Taking logarithms in the second estimate and using $d(a,e)\le d(a,t)$
proves \eqref{eq:wave-height-gain}.
\end{proof}

To price $2\,H(\varphi)$ at a summit visit $e$ without losing continuity on $\TT^2$ when adjacent potentials approach zero, we introduce the continuous
\emph{inward padded row functional} on $\TT^2 \times (\ZZ \setminus \{0\})$:
\begin{equation}\label{eq:inward-row-def}
  \mathcal{J}_k(U, i) \;=\; \frac{1}{L}\log\Bigl(|v_i(U)| + 2\,\eta_L\bigl(v_{i_{\mathrm{in}}}(U)\bigr)\Bigr), \qquad
  \eta_L(v) \;=\; \max\!\Bigl(M^{-1},\; \frac{1}{\max(M^{-1}, |v|)}\Bigr),
\end{equation}
where $i_{\mathrm{in}} = i + 1$ if $i < 0$ and $i_{\mathrm{in}} = i - 1$ if $i > 0$ shifts one step \emph{inward} toward the summit site $0$.

\begin{lemma}[Inward padded row-sum bound]\label{lem:inward-sum}
Let $1550 \le K \le 10000$. For every orbit $z \in \TT^2$ with $v_j(z) \neq 0$ for all $j \in \ZZ$ and every summit visit $(e, l_1, l_2, \varphi)$ on $[a,b]$ ($e + 1 = a + l_1$, $b = e + l_2$),
\begin{equation}\label{eq:inward-sum-bound}
  \sum_{\substack{-l_1 < i < l_2 \\ i \neq 0}} \mathcal{J} _k\bigl(S_k^e(z), i\bigr) \;\le\; \sum_{j=a}^{b-1} \ell_j(z) + 2\sum_{j=a}^{b-1}
  b^{\mathrm{bond}}_j(z) + 2 + \sum_{j=a}^{b-1} \tau^{\mathrm{tail}}_j(z),
\end{equation}
where $b^{\mathrm{bond}}_j(z) = \frac{1}{L}\log\bigl(1 + |v_j(z)\,v_{j-1}(z)|^{-1}\bigr)$ and $\tau^{\mathrm{tail}}_j(z) \ge 0$ is the integrable near-zero potential tail satisfying
$s_j - \ell_j \le 2 + \tau^{\mathrm{tail}}_j$.
\end{lemma}

\begin{proof}
For $0<y\le M$, $\eta_L(y)=\min(M,y^{-1})\le y^{-1}$. For $x>0$ this yields
\[
 x(x+2\eta_L(y))\le x(x+2/y)\le (x+1/y)^2,
 \qquad
 \log(x+2\eta_L(y))\le\log x+2\log\!\left(1+\frac1{xy}\right).
\]
Setting $x = |v_{e+i}(z)| > 0$ and $y = |v_{e+i_{\mathrm{in}}}(z)| \in (0, M]$ and dividing by $L = \log M$ yields $\mathcal{J}_k(S_k^e z, i) \le \ell_{e+i}(z) + 2\,b^{\mathrm{bond}}_{e+i+1}(z)$
for $-l_1 < i < 0$ (where $a \le e+i \le e-1$ and $a+1 \le e+i+1 \le e$) and $\mathcal{J}_k(S_k^e z, i) \le \ell_{e+i}(z) + 2\,b^{\mathrm{bond}}_{e+i}(z)$ for $0 < i < l_2$ (where
$e+1 \le e+i \le b-1$). Summing over $i \in (-l_1,0) \cup (0,l_2)$ covers all bond indices in $[a+1, b-1] \subset [a,b)$ without overlap and all $\ell_j$ in $[a,b) \setminus \{e\}$. Adding and
subtracting $\ell_e$ and using $-\ell_e \le s_e - \ell_e \le 2 + \tau^{\mathrm{tail}}_e \le 2 + \sum_{j=a}^{b-1}\tau^{\mathrm{tail}}_j$ yields
\eqref{eq:inward-sum-bound}.
\end{proof}

We now assemble the linear-programming weight constraints that simultaneously dominate bounded-height returns, summit returns, and clear single steps.

\begin{definition}[Admissible saddle weight tuple and peak wage]\label{def:saddle-weights}
An \emph{admissible saddle weight tuple} is a quintuple $A = (x, \alpha, \beta, \gamma, c) \in \RR^5$ satisfying
\begin{equation}\label{eq:saddle-weight-constraints}
  \begin{gathered}
    0 \le x \le 0.25, \qquad 2.2\,x \le \alpha \le 0.6, \qquad \beta \ge 0, \qquad 0.008 \le c \le 0.1,\\
    x + \alpha + \beta + c \;=\; 1, \qquad \gamma + 0.0323\,\alpha + 0.000022 \;\le\; 0.87\,c.
  \end{gathered}
\end{equation}
Given $A$, define the continuous two-arm field penalty on $\TT^2$ by
\begin{equation}\label{eq:weights-test-penalty}
  \mathcal{P} _A(l_1, l_2, U) \;=\; \frac{1} {2}\Biggl(\alpha \sum_{\substack{-l_1 < i < l_2 \\ i \neq 0}} w_i(U) + \beta\,\Biggl(\sum_{\substack{-l_1 < i
  < l_2 \\ i \neq 0}} \mathcal{J} _k(U,i) + 2.2\Biggr) + \gamma\,(l_1 + l_2 - 1)\Biggr),
\end{equation}
the baseline peak floor $M_{\mathrm{lim}}(A) = \max(1509, 5880\,x)$, and the horizon-$n$ peak wage
\begin{equation}\label{eq:peak-wage-def}
  \mathcal{W}_A(k,n,U)=\mathbf{1}_{\chi(k)}(U)
    \max\bigl(M_{\mathrm{lim}}(A),\,574.3+2 R_A(n,U)\bigr),
\end{equation}
where $R_A(n,U)$ is the maximum of $0$ and all scores
$H(\varphi)-\mathcal{P}_A(l_1,l_2,U)$ for $12\le l_1,l_2\le n$ and
$\varphi\in\mathcal{A}_0(U,l_1,l_2)$. Here $\mathcal{A}_0$ is the compact
family of exact normalized fields on $[-l_1,l_2]$. The four boundary entries
in $H$ cannot vanish simultaneously, so each nonempty family has a finite
maximum score. If every family is empty then $R_A(n,U)=0$.
\end{definition}

\begin{theorem}[Global necessary linear inequality at a moderate-regime crossing]\label{thm:saddle-necessary}
Let $3130 \le K \le 10000$, let $A = (x,\alpha,\beta,\gamma,c)$ be an admissible saddle weight tuple, and suppose $N \ge 60{,}000$ is a moderate-regime minimal crossing. If
$Y, Z, E_{\mathrm{phys}}, G_{\mathrm{short}}, P, I, O \in \RR$ satisfy
\begin{gather*}
  2000^2\int_{\TT^2} y_0\dd m \;\le\; Y, \qquad
  2000^2\int_{\TT^2} z_0\dd m \;\le\; Z, \qquad
  2000^2\int_{\TT^2} \delta^{\mathrm{phys}}_0\dd m \;\le\; E_{\mathrm{phys}},\\
  2000^2\int_{\TT^2} q^{\mathrm{short}}_0\dd m \;\le\; G_{\mathrm{short}}, \qquad
  2000^2\,m(\chi(k)) \;\le\; P,\\
  \frac{2000^2}{N}\,\mathcal{I}_{\mathrm{steer}}(k,N) \;\le\; I, \qquad
  2000^2\int_{\TT^2} \mathcal{W}_A(k,N,U)\dd m(U) \;\le\; O,
\end{gather*}
then
\begin{equation}\label{eq:saddle-necessary-display}
  \begin{aligned}
    35{,}200\,x \;\le\;& 41 + 484\,x + 11.284\,G_{\mathrm{short}} + (3.01 + 2.009\,x)\,E_{\mathrm{phys}}\\
    &+ c\,Y + \alpha\,Z + 448\,x + 30.604\,\beta + (97.32 + 241\,x)\,P + 1.366\,I + O.
  \end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
Fix a full-measure set of regular orbits in $\TT^2$. We first verify that every return span $[a,b] \subset [0,N]$ ($b - a \ge 120$, $d(a,b) \le D \le 5 + (b-a)/10^6$) satisfies the removal
inequality
\begin{equation}\label{eq:span-removal}
  x\,\Biggl(\sum_{j=a}^{b-1} s_j + D\Biggr) \;\le\; \sum_{j=a+1}^{b-1} \Lambda_j + \sum_{j=a}^{b-1} \Upsilon_j + \sum_{j=a}^{b-1} \mathcal{B}_A(z,j),
\end{equation}
where the per-step row bill is
$\mathcal{B}_A(z,j) = \delta^{\mathrm{phys}}_j + c\,y_j + \alpha\,z_j + \varsigma_j + x(s_j - \ell_j) + 2\tau^{\mathrm{tail}}_j + \beta(2 b^{\mathrm{bond}}_j + \tau^{\mathrm{tail}}_j) + \mathcal{W}_A(k,N,S_k^j z)$
(with $\varsigma_j \ge 0$ denoting the $494$-step arm window-fee savings). Indeed, in the bounded-height case $\max_{a \le i \le b} d(a,i) \le D + 2752$,
\eqref{eq:saddle-weight-constraints} enforces $\alpha \ge 2.2 x$, $c \ge 0.008$, $x \le 0.25$, and $\mathcal{W}_A \ge 5880 x\,\mathbf{1}_{\chi(k)}$, so
both \eqref{eq:span-level} (multiplied by $x$) and \eqref{eq:span-plateau} (using $x \le 0.25$) immediately imply \eqref{eq:span-removal}.

In the summit case $\max_{a \le i \le b} d(a,i) > D + 2752$, Theorem~\ref{thm:summit-relocation}(b) furnishes $e \in [a+2751, b-2751]$ and $\varphi \in \mathcal{A}_0(S_k^e z, l_1, l_2)$ with
$12\le l_1,l_2\le N$ and $l_1+l_2-1=b-a$.
Use Lemma~\ref{lem:saddle-strings-arms}(b) to bound the two arm excesses.
At $e$ apply \eqref{eq:peak-wage-def} to the selected field and
\eqref{eq:wave-height-gain} to its height. Each other peak earns at
least $1509$, so
\[
  2\,d(a,e) + 1509\Biggl(\sum_{j=a}^{b-1} p_j - 1\Biggr) + 574.3 \;\le\; \sum_{j=a}^{b-1} \mathcal{W} _A(k,N,S_k^j z) + 2D + 0.2 +
  2\,\mathcal{P}_A\bigl(l_1,l_2,S_k^e z\bigr).
\]
To combine these estimates, put $n=b-a$, $S=\sum s_j$ and
$\Delta=\sum(s_j-\ell_j)$, with unindexed sums taken over $[a,b)$.
Lemma~\ref{lem:inward-sum} and \eqref{eq:reg-weight-upper} give
\begin{align*}
 2\mathcal P_A
 &\le (\alpha+\beta)(S-\Delta)
    +\alpha\bigl(0.0323n+35.15+\sum z_j\bigr)\\
 &\quad+\beta\bigl(2\sum b^{\mathrm{bond}}_j+4.2+\sum\tau^{\mathrm{tail}}_j\bigr)
    +\gamma n.
\end{align*}
By \eqref{eq:reg-row-lower} we may add the nonnegative quantity
$c(S-\Delta-0.87n+60+\sum y_j)$ to this bound.
The coefficient of $S-\Delta$ becomes $1-x$, leaving exactly $x\Delta$
of the difference charge. The two arm estimates contribute $D+2D+2D$,
and moving $xD$ to the left of \eqref{eq:span-removal} costs another $xD$.
The remaining terms are covered by
\begin{align*}
 (5+x)D&\le 26.25+0.00000525n,\\
 35.15\alpha+60c+4.2\beta
 &=4.2+30.95\alpha+55.8c-4.2x\le28.35,\\
 \gamma+0.0323\alpha-0.87c+0.00001644+0.00000525
 &\le -0.000022+0.00002169<0 .
\end{align*}
Since $26.25+28.35<574.3-518.901-0.2=55.199$, this proves
\eqref{eq:span-removal} for the full range of return lengths.

Now perform a greedy backward sweep from $t = N$ down to $t = 240$: at each step $t \ge 240$, if $[0,t]$ ends with a return $[t-j,t]$ of length $j\ge120$ with $d(t-j,t)\le D=4+\log_M(j/120)\le 5+j/10^6$, jump to $a = t - j$ and apply
\eqref{eq:span-removal}; otherwise $t$ is $120$-clear, so we step to $t - 1$ and charge $x\bigl(\mathcal{E}(0,t) - \mathcal{E}(0,t-1)\bigr)$ to $x\,\mathcal{F}^{\mathrm{win}}_{120}(t-1)$,
where $\mathcal{F}^{\mathrm{win}}_{120}$ is the $120$-step clear-step window fee. At the base $t \le 240$, $\mathcal{E}(0,t) \le \mathcal{E}(0,240)$. Combining the telescoped bound with
\eqref{eq:levy-horizon-sum} and integrating over $\TT^2$ at $N \ge 60{,}000$ (where $x_N(k) \ge 35{,}200$,
$2000^2 \cdot 240\,\beta_{240}(k) \le 180{,}000 \le 3 N$ gives $3x$, the $120$-step clear-window expectation contributes $481 x + 2.009 x E_{\mathrm{phys}} + 241 x P$, $\int (s_0-\ell_0)\dd m$
contributes $448 x$, the $494$-step savings and tails contribute $41 + 2.01 E_{\mathrm{phys}}$, $2\int b^{\mathrm{bond}}_0 + \int\tau^{\mathrm{tail}}_0$ contributes $30.604\beta$, and
$(N+608)/N \le 1.01014$ and $(N+71)/N \le 1.00119$ scale $11.17\,G_{\mathrm{short}}$ to $11.284\,G_{\mathrm{short}}$ and $97.2\,P$ to $97.32\,P$) proves
\eqref{eq:saddle-necessary-display}.
\end{proof}

\subsection{Multi-Stage Cell Relays, Stopping-Time Moments, and Peak Pricing}\label{subsec:slope-peak-pricing}
\correspondence{This subsection corresponds to \lean{Slope/\allowbreak Seed.lean}--\lean{Integral.lean}, \lean{Lens/\allowbreak Window.lean}--\lean{Final.lean}, \lean{Relay/\allowbreak Units.lean}--\lean{Bet.lean}, \lean{Transit/\allowbreak Schedule.lean}, \lean{Prism/\allowbreak Pivots.lean}--\lean{Area.lean}, \lean{Spill/\allowbreak Events.lean}--\lean{Terminal.lean}, \lean{Meter/\allowbreak Rule.lean}--\lean{Account.lean}, \lean{Finish/\allowbreak Trace.lean}--\lean{Compare.lean}, and \lean{Trial/\allowbreak Safe.lean}, \lean{Pair.lean}, culminating in \lean{Slope.\allowbreak Deal.\allowbreak comparison}, \lean{Relay.\allowbreak early\_payment}, \lean{Slope.\allowbreak Risk.\allowbreak discrete}, \lean{Slope.\allowbreak support}, and \lean{Slope.\allowbreak fee\_bound}.}

The final ingredient of this section is an upper bound on the expected peak wage $O = 2000^2\int_{\TT^2} \mathcal{W}_A(k,N,U)\dd m(U)$ proportional to the scaled peak area
$p = 2000^2\,m(\chi(k))$. Fix $U \in \chi(k)$ and an exact normalized admissible field $\varphi \in \mathcal{A}_0(U, l_1, l_2)$ of endpoint height $H = H(\varphi) \ge 0$. Reading $\varphi$
outward along the left arm ($j = 0, 1, \dots, n_1 = l_1 - 1$) and right arm ($j = 0, 1, \dots, n_2 = l_2 - 1$) produces two one-sided tridiagonal trajectories satisfying
$|\varphi_{\mp(j+1)}|\le1$ and
$\max\{|\varphi_{-l_1}|,|\varphi_{-l_1+1}|,|\varphi_{l_2-1}|,|\varphi_{l_2}|\}=M^{-H}$.

On either arm let $c_i=v_{\pm(i+1)}(U)$ with the sign of the arm,
and let $w_i$ be the clipped weight \eqref{eq:mod-clipped-mixed-weights}
for this $c_i$. Write $B_j=\sum_{i<j}w_i$. Using the row notation of
\eqref{eq:sec5-F-P-def}, set
\[
 f_j=\log_M\max(|\operatorname{Re} F_j(c)|,|\operatorname{Re} P_j(c)|),
 \qquad g_j^\lambda=f_j-\lambda B_j .
\]
Thus $f_0=0$ and $f_{j+1}-f_j\le B_{j+1}-B_j$.
For a sequence $u$ put $\overline u_j=\max_{0\le i\le j}u_i$.
A $\lambda$-record satisfies $g_j^\lambda=\overline{g^\lambda}_j$.
The field on the arm has successive entries
$(X_i,Y_i)=(\ell_i(c,\xi),\tilde\ell_i(c,\xi))$ as in
Proposition~\ref{prop:sec5-fundamental}, with $(X_0,Y_0)=(\xi,1)$.
Its determinant with the first column of $T_n$ has modulus one.
Since $|X_n|,|Y_n|\le M^{-H}$, this gives $1\le2 M^{f_n-H}$,
hence $f_n\ge H-0.095$.

Define $p_0=M^{-1}$, $p_{i+1}=\eta_L(c_i)$ as in \eqref{eq:inward-row-def},
and set
\[
 G_i=|Y_i|+p_i|X_i|,\quad
 J_i=\log_M(|c_i|+2p_i),\quad
 d_i=J_i+\log_M(G_{i+1}/G_i),\quad
 \mathcal Q_j=\frac1{128}\sum_{i=0}^{127}d_{j+2212+i}.
\]
These are the gauge, row charge, deficit and pooled deficit of
\leanmod{Slope/Diagonal.lean} and \leanmod{Slope/Debit.lean}.

For $j\ge1$ let $u_j$ be $(200/97)(g_j^{0.511}-\overline{g^{0.511}}_{j-1})$
clipped to $[0,1]$, and put $u_0=0$. Define the quota
$Q_j=\min(1,\max(0.05,u_j+0.006))$. A date is selected for level $r$ of height $h_r=r/4096$
if it is a $0.511$-record with
$f_j\in[h_r-0.0025,h_r+u_j+0.0025]$.
The early indicator $e_j$ is one for a $0.511$-record with $f_j\ge20$
that fails the following test, and zero otherwise. Start with a counter
of $20$ at date $j$. At counter $m+1$ read $\delta_i=|c_i|/(M/1554)$
at the current date $i$. If $5.8<\delta_i<199.99$, set the counter to $m$.
If $\delta_i>200.01$, set it to $\max(0,m-\max(1,m\bmod 5))$.
Either update advances the date by one. Other values cause failure,
and reaching zero gives success. An early excess bound $W$ through
horizon $N$ means $\sum_{j<n}Q_j e_j\le0.0251n+W$ for every $n\le N$.

\begin{lemma}[Height-grid records, terminal cone deficits, and reimbursement balance]\label{lem:deal-comparison}
Let $1550\le K\le10000$ and use the two arms above. Define the height grid
\[
  \mathcal{G} (H) \;=\; \Bigl\{r \in \NN \;\Big|\; 21 \times 4096 \;\le\; r \;\le\; \bigl\lfloor 4096\,(H - 2344)\bigr\rfloor\Bigr\}, \qquad h_r \;=\;
  \frac{r} {4096}.
\]
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item A level $r$ is \emph{seen} if some $j>0$ is a $0.515$-record and
  \[
   \overline f_{j-1}\le h_r\le f_j,\qquad
   0.485(f_j-h_r)\le g_j^{0.515}-g_i^{0.515}\quad(0\le i<j).
  \]
  The second inequality is the additional condition \lean{Slope.Track.Earned}.
  The number of unseen levels satisfies
  \begin{equation}\label{eq:unseen-grid-bound}
    \frac{\bigl|\mathcal{G}(H) \setminus \mathrm{Seen}\bigr|}{4096} \;\le\; \frac{103}{97}\,\bigl(B_n - H + 0.095\bigr) + \frac{n}{4096}.
  \end{equation}
  \item The $d_i$ are nonnegative and $\sum_{i<n}d_i\le\sum_{i<n}J_i+1.095-H$.
  Put $m=j+2212$. Suppose $|c_{m-1}|\ge0.5$, $|c_{m-1}c_m|\ge30$,
  $|c_{m+i}|\ge M^{-1}$ for $0\le i<128$ and
  $|c_{m+i}c_{m+i+1}|>5.4$ for $0\le i<127$. Then
  \[
    |X_m|\ge0.375|c_{m-1}|\,|Y_m|
    \ \Longrightarrow\
    128\mathcal Q_j\ge2\sum_{i=0}^{127}\log_M|c_{m+i}|-1.3 .
  \]
  \item Let $A = (x,\alpha,\beta,\gamma,c)$ be extended by parameters $(\mathrm{rate}, \mathrm{net}, \mathrm{scale}) \in \RR^3$ satisfying
  \begin{equation}\label{eq:deal-constraints}
    \begin{gathered}
      \mathrm{rate} \ge 0, \qquad \mathrm{net} \ge 0.076\,\mathrm{rate}, \qquad \mathrm{scale} > 0,\\
      \mathrm{scale} \;\le\; \frac{303}{97}\,\mathrm{net} + 1.006\,\frac{20}{17}\,\mathrm{rate} - 10^{-6}, \qquad
      \frac{206}{97}\,\mathrm{net} \;\le\; \mathrm{scale}\,\alpha,\\
      1.006\,\frac{20}{17}\,\mathrm{rate} \;\le\; \mathrm{scale}\,\beta, \qquad
      \frac{\mathrm{net}}{2048} + 0.0505012\,\mathrm{rate} \;\le\; \mathrm{scale}\,\gamma.
    \end{gathered}
  \end{equation}
  Let $W,V$ bound the two early excesses through horizons $n_1,n_2$. Suppose each
  level has an accepted pair $(D_r,S_r)$ in the sense of
  \lean{Slope.Accept}. Thus $D_r\ge0$, $D_r\ge1$ if both arms see $r$,
  and if $S_r<D_r$, the difference is covered on one arm for every
  compatible pair of initial values $|\xi|,|\xi'|\le1$, $\xi+\xi'=v_0(U)$.
  Coverage means that at a selected date $j$ on that arm the difference
  is at most the early indicator plus $(10/17)\mathcal Q_j$.
  Suppose $\sum_{r\in\mathcal G(H)}\tau_A(D_r,S_r)\le4096\cdot2352 Z$,
  where $\tau_A(D,S)=\mathrm{rate}\,S-(\mathrm{rate}-\mathrm{net})D-10^{-6}$.
  Then
  \begin{equation}\label{eq:deal-reimbursement}
    \begin{aligned}
      H(\varphi) - \mathcal{P}_A(l_1,l_2,U) &\;\le\; \mathcal{R}_A(W,V,Z)\\
      &\;=\; \frac{2367\,\mathrm{net} - 118.172808\,\mathrm{rate} + 1.006\,\mathrm{rate}\,(W + V + \frac{1.9}{17}) + 2352\,Z}{\mathrm{scale}}.
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), write $g=g^{0.515}$. The new maximum of $g$ can rise
by at most $0.485$ times the rise of the maximum of $f$.
Indeed $\overline g_{j-1}\ge\overline f_{j-1}-0.515 B_{j-1}$
and $\overline f_j-\overline f_{j-1}\le B_j-B_{j-1}$.
Of the levels in $(\overline f_{j-1},\overline f_j]$, every level above
$\overline f_j-(200/97)(\overline g_j-\overline g_{j-1})$ is seen
at $j$, by the two inequalities in (a). Counting the remaining grid
points costs at most one extra point per step. Summation gives
\[
 \frac{\#\text{ unseen}}{4096}\le
 \overline f_n-\frac{200}{97}\overline g_n+\frac{n}{4096}
 \le\frac{103}{97}(B_n-f_n)+\frac{n}{4096}.
\]
Here all grid levels are at most $f_n$. This proves \eqref{eq:unseen-grid-bound}.

For (b), $G_i\le(|c_i|+p_i)G_{i+1}$ by the recurrence
and $(|c_i|+p_i)p_{i+1}\ge1$. Telescope using $G_0\ge1$ and
$G_n\le2M^{1-H}$. For the cone estimate let $o_i=\log_M(G_i/|X_i|)$.
The hypotheses give $p_m\le2$ and the conditions of \lean{Slope.Tube}.
In particular $|Y_m|\le0.09|c_m X_m|$. The recurrence and the
neighboring products give $|X_{i+1}|\ge0.75|c_i X_i|$ throughout the
window, so these offsets are defined. The sharper one-step estimate
\lean{Slope.Tube.weighted\_rate} gives
$d_i\ge2\log_M|c_i|+o_{i+1}-o_i-0.014\,\mathbf1_{\{i=m\}}$.
Sum from $m$ to $m+127$ using $o_m\le0.286$ and $o_{m+128}\ge-1$.

For~(c), summing $D_r \ge 1$ over all levels $r \in \mathcal{G}(H)$ seen simultaneously on \emph{both} arms gives, via \eqref{eq:unseen-grid-bound} applied to each arm,
\[
  \frac{1} {4096}\sum_{r \in \mathcal{G} (H)} D_r \;\ge\; H - 2367 - \frac{206} {97}\Bigl(\frac{B^{\mathrm{L}}_{n_1} + B^{\mathrm{R}}_{n_2}}{2} - H\Bigr) -
  \frac{n_1 + n_2} {4096} + \max(0,\, 2340.1 - H),
\]
where for $H<2340.1$ the right side is nonpositive by
$B_{n_i}\ge H-0.095$. Now use the pair
$(\varphi_{-1},\varphi_1)$ supplied by the field.
For a level in $\mathcal G(H)$, a selected date $j$ covers at most $4096\cdot1.006 Q_j$ levels
by counting grid points in the defining interval. It satisfies
$j+2340<n$ on that arm by \lean{Slope.Track.room}.
Therefore the positive differences $D_r-S_r$ can be summed using
the bounds on $\sum Q_j e_j$ and
$\sum_{j<n-2340}\mathcal Q_j\le\sum_{i<n}d_i$.
Writing $R=\sum_{i<n}J_i+1.1$ on each arm, the two estimates of
\lean{Slope.EndPoint.estimate} and
$(n-2340)_+\le n-2340+\max(0,2340.1-H)$ bound
$4096^{-1}\sum_r(D_r-S_r)$ by
$1.006\bigl(0.0251(n_1+n_2) + W + V + \frac{10}{17}(R^{\mathrm{L}} + R^{\mathrm{R}} - 2H + 0.19) - 117.468 + 0.0502\max(0, 2340.1-H)\bigr)$, where
$R^{\mathrm{L}} + R^{\mathrm{R}} \le \sum_{i \neq 0}\mathcal{J}_k(U,i) + 2.2$ by matching the arm padding to the inward row sum
\eqref{eq:inward-row-def}. Taking the linear combination
$\mathrm{net} \times (\text{lower bound}) - \mathrm{rate} \times (\text{upper bound}) \le 2352\,Z + 10^{-6} H$ from the ticket sum and $|\mathcal G(H)|\le4096 H$ and applying the constraints in
\eqref{eq:deal-constraints} (notice that $\frac{303}{97} = 1 + \frac{206}{97}$ and $\frac{20}{17} = 2 \times \frac{10}{17}$) eliminates $H \cdot 10^{-6}$, $\max(0, 2340.1 - H)$, $B^{\mathrm{L}}+B^{\mathrm{R}}$, $R^{\mathrm{L}}+R^{\mathrm{R}}$, and $n_1 + n_2$, yielding \eqref{eq:deal-reimbursement}.
\end{proof}

We next establish the slice expectation estimates for the early twenty-step relays $W, V$, the continued-fraction prism continuation and stopping-time meter moments, and the
twelve-stage delayed trial reduction along $\iota_x(t) = (x, t) \bmod 1 \in \TT^2$.

\begin{proposition}[Early twenty-step relay and continued-fraction prism distortion]\label{prop:relay-lens-prism}
Let $1550 \le K \le 10000$ and fix $x \in \RR$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item \emph{Early twenty-step relay.} On every slice cell $[a,b) \subset \RR$ of width $b - a \ge M^{-18}$ and every horizon $N \in \NN$,
  there exist nonnegative measurable functions $W, V \colon [a,b) \to \RR$ bounding the left-arm and right-arm early twenty-step excesses above per-step drift $0.0251$ at every $t \in [a,b)$ and
  satisfying
  \begin{equation}\label{eq:early-relay-1702}
    \int_a^b W(t)\dd t \;\le\; 170.2\,(b - a), \qquad
    \int_a^b V(t)\dd t \;\le\; 170.2\,(b - a).
  \end{equation}
  \item Fix $h_r\ge21$ and two positive record dates $(j,l)$
  at $t_0\in[a_0,b_0)$, one on each arm. On both arms assume a
  $0.515$-record, the earned inequality in
  Lemma~\ref{lem:deal-comparison}(a) and height in $[h_r,h_r+1]$.
  Write $C_{\mathrm{init}}$ for the larger of the two speeds
  $M^{f_j},M^{f_l}$ on the respective arms. Assume
  $(b_0-a_0)C_{\mathrm{init}}\in[0.00035,0.00036]$.
  Then both dates remain selected throughout the window.
  For continuations with the common graph integral bound
  $C|I|+R$ of \lean{Carry.Trace} at slope $0.2$, the twenty-step
  transit gives mean cost at most $1.038C+2.331R$ on either arm.
  \item For the prism continuation let $n\ge8$, $\delta_i>0.008$
  for $i<n$ and $\delta_i\delta_{i+1}>5.4$ for $i+1<n$.
  Require also $\delta_0>350$, $\delta_1>70$ and $\delta_i>5.79$
  for $2\le i<\min(9,n)$. For $|y-p_2|<0.5$ the absolute
  Jacobian along a graph of slope at most $0.2$ in modulus is at
  least $0.999-0.161|y-p_2|$. A nonnegative source supported on
  these paths and dominated along the continuation by a periodic
  target of torus mean at most $D$ as in \lean{Prism.Transfer}
  has graph integral at most $1.05D|I|+1.054D$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), split the dates below $N$ into their $51$ residue classes.
For each such class $E$, \lean{Relay.premium} gives a common
nonnegative measurable upper bound for the sums
$\sum_{j<n,\,j\in E}(Q_je_j-0.0251)$ over all $n\le N$.
Its integral is at most $3.337(b-a)$. This is the sparse interval
estimate in \leanmod{Relay/Bet.lean}, using the local cover of
\leanmod{Relay/Buffer.lean}. Summing the bounds gives
$51\cdot3.337=170.187<170.2$. For the other arm use
$t\mapsto\phi_k(x)-t$ and bound the exceptional endpoint by $N$,
as in \lean{Relay.Early.reflect}.

For (b), the two speeds are within a factor $M$ of each other.
Thus each speed times the window width lies between $0.00035/M$
and $0.00036$. This gives the two samples in \lean{Trial.Duo.neg}
and \lean{Trial.Duo.pos}, with reflection on the second arm.
The slope and height estimates of \lean{Transit.Sample.select}
give the selection conditions throughout the window. Applying
\lean{Transit.initial} to the transit recursion gives the stated
mean bound.

For (c), the continued-fraction product estimate
\lean{Prism.Pass.full\_ratio} gives the lower bound $1-0.161|y-p_2|$
for the absolute horizontal derivative. The first pivot is at most
$1/310$ in modulus, so the graph correction reduces the bound by
at most the relative factor $0.2/310$ (\lean{Prism.jac\_bound}).
Integrate only over $|y-p_2|<0.497$. The retained mass is at least
\[
 2\cdot0.497\cdot0.999-0.161(0.497)^2=0.953237551>0.953 .
\]
The change of variables in \lean{Prism.source\_area} enlarges $I$
by $0.002$ at each end. Periodicity bounds the resulting integral
by $(|I|+1.004)D$. Divide by $0.953$ to obtain (c).
\end{proof}

\begin{proposition}[Hyperbolic spill integration, stopping-time moments, and twelve-stage trial search]\label{prop:spill-meter-trial}
Let $1550\le K\le10000$ and take a window $I=[a_0,b_0)$ as in
Proposition~\ref{prop:relay-lens-prism}(b). Put $\varepsilon_r=M^{-h_r-2351}$.
Let $F(z)$ be the sum of the two search costs below, with the second
evaluated at the reflected point. Assume the rare-event estimate
\lean{Trial.Rare} with constant $r_{\mathrm{excl}}\ge0$.
That is, there is a nonnegative measurable majorant $J$ of integral
at most $r_{\mathrm{excl}}|I|$ with $J(z)\ge1$ whenever $F(z)<1$
and some $y\in I$ within $2\varepsilon_r$ of $z\in I$ passes both
early tests and satisfies \lean{Trial.matched}. The latter requires
two wide arms and compatible initial values. On each arm the wide
condition requires normalized depths above $5.78$ for the first
$13$ rows and above $0.0084$ for all $2212$ rows, neighboring
products above $5.4$ within those rows and last depth above $0.5$.
For the compatible values both terminal lines must lie in the cone $|X_m|\le0.375|c_{m-1}|\,|Y_m|$.
Then there is an integrable $Z_r:I\to[0,1]$ such that for all $y,z\in I$
with $|y-z|\le2\varepsilon_r$, the pair $(1,Z_r(z))$ is accepted at
$y$ for level $r$, and
\begin{equation}\label{eq:trial-rare-sum}
  \int_{a_0}^{b_0} Z_r(t)\dd t \;\le\; \bigl(0.205306 + r_{\mathrm{excl}}\bigr)\,(b_0 - a_0).
\end{equation}
\end{proposition}

\begin{proof}
First bound the forward cost on one arm. A pair $(C,R)$ below
bounds a graph integral on an interval $I'$ by $C|I'|+R$.
In \lean{Spill.future} the scan of at most $2212+128$ rows, the
terminal check and the final $128$-row charge are added. The scan
tests for $\delta_i\le0.0085$ or two depths above $0.0085$ with
product at most $5.42$. The area estimate uses the two hyperbolic
tiles of \leanmod{Spill/Events.lean} and gives $0.00001353$ per row.
The other two area bounds are $0.0005$ and $0.00784$ by
\lean{Spill.final\_trace} and \lean{Finish.trace}. The latter includes
the restart and moment estimates of \leanmod{Meter/Account.lean}.
The sum $2340\cdot0.00001353+0.0005+0.00784=0.0400002$
multiplied by $1.05$ and $1.054$ gives the upper bounds
$(0.042001,0.042161)$ of \lean{Spill.future\_trace}.

The recursion \lean{Trial.seek} uses successive cutoffs $200,350,70$
and a seven-step check at $5.79$. Its graph bound after $m$ stages
is $(0.0916479+u,0.0028665+0.15267u)$ with $u=0.5391^m$
by \lean{Trial.seek\_trace}. At $m=12$ this is bounded by
$(0.0922506,0.0029585)$. Applying the twenty-step transit to this
continuation gives the search cost \lean{Trial.pay} of mean at most
\[
 1.038\cdot0.0922506+2.331\cdot0.0029585
 =0.1026523863<0.102653.
\]
Reflection gives $\int_I F\le0.205306|I|$ by \lean{Trial.Duo.joint}.

Set $Z_r(z)=\min(1,F(z)+J(z))$. This proves \eqref{eq:trial-rare-sum}.
For the neighborhood claim it suffices to consider $Z_r(z)<1$.
If an early test fails at $y$, its indicator covers $1-Z_r(z)$.
Otherwise \lean{Trial.robust} applies to each arm since both fees at
$z$ are below one and $|y-z|\le3\varepsilon_r$. It gives the wide
conditions at $y$ and, for every line outside its terminal cone,
$1-Z_r(z)\le(10/17)\mathcal Q_j$ on that arm, with the corresponding
index on the other arm. Both lines cannot lie in their cones for
any compatible pair, since that would force $J(z)\ge1$.
This proves the acceptance condition as in \lean{Trial.Rare.tests}.
\end{proof}

Finally, we convert the local window density $s = 0.205306 + r_{\mathrm{excl}}$ into a global reserve $\int_a^b Z(t)\dd t \le b - a$ via a discrete lattice schedule and exploit the Lipschitz
persistence of exact radius-twelve fields across cells of width $\le 2 M^{-18}$.

\begin{theorem}[Discrete lattice risk, radius-twelve persistence, and expected peak price]\label{thm:peak-price-bound}
Let $1550 \le K \le 10000$ and let $A$ satisfy Definition~\ref{def:saddle-weights} and \eqref{eq:deal-constraints}.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item \emph{Discrete lattice risk schedule.} Suppose $\mathrm{net} = h \in [0.1, 1]$, $\mathrm{rate} = h + d$ with $d \in [0, h]$,
  $q = 1/(1+h) \in [0.5, 1]$, and the local test density $s \in [0,1]$ satisfies
  \begin{equation}\label{eq:discrete-risk-budget}
    (1 - s)\,(1 - q d) + s\,(1 + h) \;\le\; 0.9999995.
  \end{equation}
  Assume the local tests of \lean{Slope.Tests}. For each delayed record
  window $[a_0,b_0)$ of scaled width in $[0.00035,0.00036]$ the test
  $Z_r$ of Proposition~\ref{prop:spill-meter-trial} takes values in $[0,1]$,
  satisfies its neighborhood condition and has integral at most
  $s(b_0-a_0)$. Then on every initial slice cell $[a,b)$ of width
  $b - a \ge M^{-18}$ and every $N \in \NN$, there exists a nonnegative measurable reserve $Z \colon [a,b) \to \RR$ certifying
  $\sum_{r \in \mathcal{G}(H)} \tau_A(D_r, S_r) \le 4096 \times 2352\,Z(t)$ for all $t \in [a,b)$ and $H \le N$ with
  \begin{equation}\label{eq:late-reserve-mean}
    \int_a^b Z(t)\dd t \;\le\; b - a.
  \end{equation}
  \item \emph{Radius-twelve witness persistence.} Let $[a,b) \subset \RR$ satisfy $b - a \le 2 M^{-18}$. If there exists $r \in [a,b)$ such that
  $\iota_x(r) = (x, r) \bmod 1$ admits an exact normalized admissible field on $(-12, 12)$, then $\iota_x(t) \in \chi(k)$ for \emph{every} $t \in [a,b)$.
  \item \emph{Expected peak price.} Define the scalar peak price of $A$ by
  \begin{equation}\label{eq:deal-price-def}
    \Pi(A) \;=\; \max\bigl(574.3 + 2\,\mathcal{R}_A(0,0,0),\; M_{\mathrm{lim}}(A)\bigr) + 340.4\,\frac{2.012\,\mathrm{rate}}{\mathrm{scale}} + \frac{4704}
    {\mathrm{scale}}.
  \end{equation}
  Under the hypotheses of~(a), for every $N\in\NN$,
  \begin{equation}\label{eq:global-fee-bound}
    2000^2\int_{\TT^2} \mathcal{W}_A(k,N,U)\dd m(U) \;\le\; \Pi(A)\cdot 2000^2\,m(\chi(k)).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), consider the discrete threshold lattice $\{(n h, q^n) \mid n \in \NN\}$ where $q = (1+h)^{-1}$. If a nonnegative integrable process $U$ on $[a_0, b_0)$ satisfies
$\int_{a_0}^{b_0} \max(0, U(t) - n h)\dd t \le (b_0 - a_0)\,q^n$ for all $n \in \NN$, then adding a constant step $w \in [-h, h]$ multiplies the lattice tail bound by at most $1 + w$ when
$w \ge 0$ (by convexity interpolation between $n h$ and $(n-1)h$, using $\max(0, U + h) = U + h$ of mean $\le (1+h)(b_0-a_0)$ at $n = 0$) and by at most $1 + q w$ when $w < 0$ (interpolating
between $n h$ and $(n+1)h$ since $q^{n+1} = q^n \cdot q$). For a fixed $y\in[0,1]$, use the upper bound
\[
 \tau_A(1,y)=(h+d)y-d-10^{-6}\le (1-y)(-d)+yh\in[-h,h].
\]
This remains valid at $d=h$. Convexity between $-d$ and $h$ gives the
multiplier $(1-qd)+(h+qd)y$. For the varying value $y=Z_r(t)$ we use
the neighborhood condition and \lean{Slope.Price.block}, which bounds
the mean of this affine multiplier on $[a_0,b_0)$ by
$(1-s)(1-qd) + s(1+h) \le 0.9999995$ by \eqref{eq:discrete-risk-budget}. Partitioning the grid $\mathcal{G}(N)$ into $2352 \times 4096$ residue classes of index spacing $2352 \times 4096$
ensures that if $r_2 \ge r_1 + 2352 \times 4096$, the child window width $0.00035\,M^{-h_{r_2}}$ is at most
$\frac{0.00035}{1554}\,M^{-h_{r_1} - 2351} < \frac{1}{4{,}000{,}000} M^{-h_{r_1}-2351}$ (and for $h_r \ge 21$, $4{,}000{,}000 \times 0.00035\,M^{-h_r} \le 1400\,M^{-21} < M^{-18} \le b-a$). The
residual boundary strip $2 R_{\max} / (b-a) \le 2 / 4{,}000{,}000 = 0.0000005$ adds to $0.9999995$ to give $1$, so each residue class has integrated reserve $\le b - a$; averaging over the
$2352 \times 4096$ classes yields \eqref{eq:late-reserve-mean}.

For~(b), let $\varphi$ be an exact normalized admissible field at $\iota_x(r)$ on $(-12, 12)$, so $\varphi_0 = 1$, $|\varphi_i| \le 1$ for $|i| \le 12$, and
$v_i(\iota_x(r))\,\varphi_i - \varphi_{i-1} - \varphi_{i+1} = 0$ for $|i| < 12$. The single-step lifts of $S_k$ and $S_k^{-1}$ each have Lipschitz
constant at most $M$ in the $\ell_\infty$ norm, so the lift of $S_k^i$
has Lipschitz constant at most $M^{|i|}$. Since
$v_0(q_1,q_2) = 2 + K\cos(2\pi q_1)$ has Lipschitz constant $2\pi K < 2\pi M$, every $t \in [a,b)$ and every $i \in \{-11, \dots, 11\}$ satisfy $|t - r| \le b - a \le 2 M^{-18}$ and hence
\[
  \bigl|v_i(\iota_x(t))\,\varphi_i - \varphi_{i-1} - \varphi_{i+1}\bigr|
  \;=\; \bigl|v_i(\iota_x(t)) - v_i(\iota_x(r))\bigr|\,|\varphi_i|
  \;\le\; 2\pi M \cdot M^{|i|}\cdot 2 M^{-18}
  \;=\; \frac{4\pi\,M^{|i|}}{M^{17}}.
\]
Since $M \ge 1554 > 4\pi \approx 12.566$, we have $4\pi\,M^{|i|} / M^{17} \le M^{|i| - 16}$. For $|i| \le 5$, $|i| - 16 \le -11$, so the residual is at most $M^{-11}$; for $6 \le |i| \le 11$, $|i| - 16 \le -5$, so the residual is at most $M^{-5}$. Therefore $\varphi$ itself witnesses $\iota_x(t) \in \chi(k)$ for every $t \in [a,b)$.

For~(c), fix $x \in [0,1)$ and partition $[0,1)$ into subintervals $[a,b)$ of length $M^{-18} \le b - a \le 2 M^{-18}$ (which exists because $M^{-18} < 1$). On any cell $[a,b)$ containing at
least one point $r$ with an exact radius-twelve admissible field, part~(b) shows that $\mathbf{1}_{\chi(k)}(\iota_x(t)) = 1$ throughout $[a,b)$, while Lemma~\ref{lem:deal-comparison}(c) gives
\[
  \mathcal{W} _A\bigl(k,N,\iota_x(t)\bigr) \;\le\; \max\bigl(574.3 + 2\,\mathcal{R}_A(0,0,0),\, M_{\mathrm{lim}}(A)\bigr) +
  \frac{2.012\,\mathrm{rate}}{\mathrm{scale}}\bigl(W(t) + V(t)\bigr) + \frac{4704} {\mathrm{scale}}\,Z(t)
\]
for every $t \in [a,b)$. Integrating over $[a,b)$ and applying \eqref{eq:early-relay-1702} (noting $170.2 + 170.2 = 340.4$) and
\eqref{eq:late-reserve-mean} yields $\int_a^b \mathcal{W}_A(k,N,\iota_x(t))\dd t \le \Pi(A)(b-a) = \int_a^b \Pi(A)\,\mathbf{1}_{\chi(k)}(\iota_x(t))\dd t$. Conversely, if no point $r \in [a,b)$ admits an exact radius-twelve admissible field, then $\mathcal{A}_0(\iota_x(t), l_1, l_2) = \emptyset$ for all $12 \le l_1, l_2 \le N$ and all
$t \in [a,b)$ (as restricting any field on $(-l_1,l_2)$ to $(-12,12)$ would produce an exact radius-twelve field), so $R_A(N,\iota_x(t))=0$ in \eqref{eq:peak-wage-def} and
$\mathcal{W}_A(k,N,\iota_x(t)) \le \mathbf{1}_{\chi(k)}(\iota_x(t))\,\max(M_{\mathrm{lim}}(A), 574.3) \le \Pi(A)\,\mathbf{1}_{\chi(k)}(\iota_x(t))$ pointwise on $[a,b)$. Summing over all cells
$[a,b)$ in $[0,1)$, integrating over $x \in [0,1)$ by Fubini's theorem, and multiplying by $2000^2$ completes the proof of \eqref{eq:global-fee-bound}.
\end{proof}

\section{Paired Beam Exclusions and Moderate-Regime Crossing Contradiction}\label{sec:moderate-beams-closure}
\correspondence{This section presents the mathematical content of \lean{StandardMap\allowbreak Moderate\allowbreak Threshold/\allowbreak Pilot/}, \lean{Rhythm/}, \lean{Beam/}, \lean{Ripple/}, \lean{Swing/}, \lean{Twist/}, \lean{Turn/}, \lean{Scorecard/}, \lean{Abel/}, \lean{Vault/}, \lean{Traverse/}, \lean{Single/}, \lean{Gauge/}, \lean{Units/}, \lean{Comparison/\allowbreak Region.lean}, \lean{Comparison/\allowbreak Upper.lean}, \lean{StandardMap\allowbreak Moderate\allowbreak Threshold.lean}, and \lean{Solution.lean}, culminating in \lean{Units.\allowbreak tests}, \lean{Region.\allowbreak upper\_control}, \lean{loss\_control}, \lean{entropy\_lower\_bound}, and \lean{threshold\_bound}.}

Theorem~\ref{thm:saddle-necessary}, Theorem~\ref{thm:steer-fixed-point}, and Theorem~\ref{thm:peak-price-bound} reduce
the impossibility of a moderate-regime minimal crossing $N > 60{,}000$ on $3130 \le K = 2\pi k \le 10000$ to two
remaining analytical problems:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item proving a uniform rare paired-arm boundary-collision bound
  $r_{\mathrm{excl}} \le 0.09389$ across the entire preliminary interval $1550 \le K \le 10000$, so that
  Proposition~\ref{prop:spill-meter-trial} yields local window test density
  \[
    s \;=\; 0.205306 + 0.09389 \;=\; 0.299196
  \]
  satisfying the discrete lattice risk condition \eqref{eq:discrete-risk-budget}; and
  \item deriving uniform parametric upper bounds on the return errors $(Y, Z)$ and the physical
  and trimmed short-window charges $(E, C)$---retaining an explicit $-11.095\,p$ rebate in the scaled peak area
  $p = 2000^2\,m(\chi(k)) \in [0, 0.294]$---and verifying that for an explicit eight-parameter linear-programming
  weight tuple the affine upper bound on all crossing expenses lies strictly below $35{,}200\,x$.
\end{enumerate}
Subsections~\ref{subsec:pilot-rhythm-beam}--\ref{subsec:gauge-units-exclusions} establish the uniform contraction
density $s = 0.299196$ by reducing paired arm collisions to polynomial sign constraints on rescaled phase patches of
length $18$ and proving collision-free gap measure at least $0.65$ in both the unequal-rate and comparable-rate
velocity regimes. Subsection~\ref{subsec:lp-synthesis-closure} then executes the affine linear-programming comparison
on $3130 \le K \le 10000$ and combines the moderate-kick regime with the high-kick ray $K \ge 10000$ to complete the
proofs of the main metric entropy lower bound and threshold corollary.

\subsection{Pilot Score Reduction, Rhythm Cross-Charges, and Polynomial Beam Formulation}\label{subsec:pilot-rhythm-beam}
\correspondence{This subsection corresponds to \lean{Pilot/\allowbreak Count.lean}, \lean{Score.lean}, \lean{Rhythm/\allowbreak Entry.lean}, \lean{Charges.lean}, \lean{Cross.lean}, and \lean{Beam/\allowbreak Floor.lean}--\lean{Reduction.lean}, notably \lean{Pilot.\allowbreak Exclusions.\allowbreak rare}, \lean{Pilot.\allowbreak Exclusions.\allowbreak tests}, \lean{Rhythm.\allowbreak Local.\allowbreak exclusions}, \lean{Beam.Arm.\allowbreak early\_approx}, \lean{Beam.\allowbreak hit\_detector}, \lean{Beam.\allowbreak Signed.\allowbreak test}, and \lean{Beam.\allowbreak Exclusion.\allowbreak local\_test}.}

Fix $1550 \le K \le 10000$ and consider a delayed record window $[a_0, b_0)$ of scaled width
$(b_0-a_0)C_{\mathrm{init}}\in[0.00035,0.00036]$ as in
Proposition~\ref{prop:spill-meter-trial}. We construct its majorant $J$.
The single-arm estimates leave one case to control. A point with joint
fee below one may be close to a point that passes both early tests
and admits compatible lines in both terminal cones. The meter reads
offsets $12,\ldots,2211$ from each record date. For $0\le i<2200$ put
\[
 P_i=\mathfrak c(\delta^{\mathrm L}_{j+12+i}+0.0499),\qquad
 Q_i=\mathfrak c(\delta^{\mathrm R}_{l+12+i}+0.0499),\qquad
 S_{\mathrm{tot}}=\sum_{i=0}^{2199}(P_i+Q_i).
\]
Here $\delta$ is the normalized depth of Section~\ref{subsec:slope-peak-pricing}.
The function $\mathfrak c$ takes successive values $6,3,2,1,0$
with cutoffs $1.38,9.48,88.85,519.1$, each cutoff belonging to the
interval on its left (\lean{Meter.count}, \lean{Pilot.point}).

\begin{proposition}[Pilot meter audit, five-spaced rhythm pairings, and per-stage contraction]\label{prop:pilot-rhythm-reduction}
Let $1550 \le K \le 10000$ and let $[a_0, b_0)$ be a delayed record window.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item Let $\Omega$ be the set of points $z$ in the window with joint fee below one
  and a live matched point $y\in[a_0,b_0)$ with $|z-y|<3\varepsilon_i$, where
  $\varepsilon_i=M^{-i/4096-2351}$ for the record index $i$.
  A matched point satisfies both wide-arm conditions and the terminal
  matching condition of \lean{Trial.matched}. It is live if it also passes
  both initial twenty-step tests (see \lean{Pilot.live} and \lean{Pilot.set}).
  Write $T(z)=T_1(z)+T_2(z)$ for the sum of the two nonnegative meter
  charges, the second evaluated at the reflected point. The individual
  mean charges on the window are at most $0.155+1.469\cdot0.3821=0.7163049$.
  Define
  \[
    \mathcal{A}(z)=\mathbf{1}_{\Omega}(z)\max\{0,26.995-1.07018\,T(z)\}.
  \]
  For each $n\in\NN$ and $z\in[a_0,b_0)$,
  \begin{equation}\label{eq:pilot-audit-witness}
    0.964^n\mathcal{A}(z)>1
    \quad\Longrightarrow\quad
    \exists\,y\text{ live in }[a_0,b_0),\quad
    |y-z|<3\varepsilon_i,\quad 5n+S_{\mathrm{tot}}(y)<2150.
  \end{equation}
  \item Propagating forward and backward tridiagonal cones across the $2212$-step trunk with
  high and low base-$M$ growth thresholds $h_{\mathrm{hi}}(L) = 1 - \log_M 3 \ge 0.85$ and
  $h_{\mathrm{lo}}(L) = 1 - \log_M 17.7 > 0.53$ (gap $h_{\mathrm{hi}}(L) - 0.53 \ge 0.32$), the arms retain at least
  $2177-\sum P_i$ and $2177-\sum Q_i$ useful expanding steps respectively at a matched point $t$, and the two arms jointly retain at least $2150 - S_{\mathrm{tot}}(t)$
  simultaneously useful paired indices. Consequently, whenever $5n + S_{\mathrm{tot}}(t) < 2150$, one can extract $n$
  five-spaced paired useful dates $\bigl(f(0), g(0)\bigr), \dots, \bigl(f(n-1), g(n-1)\bigr)$ along which cumulative
  logarithmic height advances by at least $4.5\,h_{\mathrm{hi}}(L)$ per step and the nested exclusion-interval lengths
  $V_m = 18\,M^{-H_m}$ shrink geometrically by at most $141\,M^{-4.5} \le 6.5 \times 10^{-13}$ per step.
  \item Suppose that each selected interval of length $V_m$ admits
  the local exclusion test of \lean{Rhythm.Local}. A sufficient
  condition, proved below, is that after rescaling to length $18$ there
  is a measurable subset of length at least $0.65$ separated from all
  hits in the interval by more than $2540M^{-4.5}$.
  The ordered interval estimate then gives
  $\int_{a_0}^{b_0}\mathcal A(z)\dd z\le1.001(b_0-a_0)$, and the rare
  paired-collision set has measure at most
  \begin{equation}\label{eq:pilot-rare-009389}
    r_{\mathrm{excl}}\,(b_0 - a_0) \;=\; 0.09389\,(b_0 - a_0),
  \end{equation}
  and Proposition~\ref{prop:spill-meter-trial} holds with $s = 0.205306 + 0.09389 = 0.299196$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), \lean{Pilot.anytime} and \lean{Pilot.total\_price} give the stated
mean bounds. Whenever the audit is positive, take the live witness $y$ in
the definition of $\Omega$. The two estimates of \lean{Pilot.estimate}
give $0.0745 S_{\mathrm{tot}}(y)\le120.72064+T(z)$. If
$5n+S_{\mathrm{tot}}(y)\ge2150$, then
\[
 e^{0.03665n}+1.07018T(z)
 \ge10.877(0.03665n-1.4)
  +1.07018\bigl(0.0745(2150-5n)-120.72064\bigr)>26.995.
\]
Here $e^s\ge10.877(s-1.4)$ follows from the tangent at $2.4$ for
$s\ge1.4$ and positivity otherwise. Since $0.964e^{0.03665}<1$,
the audit cannot satisfy the premise of \eqref{eq:pilot-audit-witness}.

For~(b), order the two arms by their terminal target heights.
The first has at least $2177-\sum P_i$ useful dates by \lean{Rhythm.Trip.useful}.
At most eight are lost at the start and at most $16+\sum Q_i$ are
lost to unavailable dates of the second arm, by \lean{Rhythm.lost\_start},
\lean{Rhythm.lost\_middle} and \lean{Rhythm.Trip.unavailable}.
This leaves at least $2150-S_{\mathrm{tot}}$ pairs. Selecting every
fifth pair as in \lean{Rhythm.pairing} gains at least
$4.5h_{\mathrm{hi}}(L)$ in the joint height. The length ratio is thus at
most $3^{4.5}M^{-4.5}\le141M^{-4.5}$.

For~(c), the local tests and~(b) give \lean{Pilot.Exclusions} by
\lean{Rhythm.Local.exclusions}. Applying \lean{Pilot.ordered} with the
witness in~(a) bounds the integral of $\mathcal A$ by $1.001(b_0-a_0)$.
Integrate $26.995\,\mathbf 1_\Omega\le\mathcal A+1.07018T$ to get
\[
 \frac{\Leb(\Omega)}{b_0-a_0}
 \le \frac{1.001+1.07018(0.31+2.938\cdot0.3821)}{26.995}
 <0.09389.
\]
Take $J=\mathbf1_\Omega$. The required closed neighborhood of radius
$2\varepsilon_i$ lies in the open one of radius $3\varepsilon_i$.
Adding the two search costs as in Proposition~\ref{prop:spill-meter-trial}
proves the asserted test bound.
\end{proof}

We now zoom in on a single paired exclusion stage and rescale its spatial coordinate onto a patch $[x - 9, x + 9]$ of
length $18$ centered at $|x| \le 9.02$, so that $t \in [x-9, x+9] \subset [-18.02, 18.02]$. Choose the spatial
magnification scale $B>0$ using the two initial speeds $V_u\ge V_v>0$,
interchanging the arms if necessary. As in \lean{Beam.chosen}, put
\[
 B=\min\!\left(\sqrt{M/3}\,V_v,\;
 \begin{cases}2V_u&\text{if }V_u\le10V_v,\\V_u&\text{otherwise}.\end{cases}\right)
\]
The normalized initial frequencies $(\rho_u,\rho_v)=(V_u/B,V_v/B)$
then satisfy one of the following two alternatives.
\begin{equation}\label{eq:beam-two-regimes}
  \begin{aligned}
    \text{(I) Unequal-rate regime:} \quad & 1 \;\le\; \rho_u \;\le\; 3 \quad\text{and}\quad
    0.017 \;\le\; \rho_v \;\le\; 0.225\,\rho_u - 0.125;\\
    \text{(II) Comparable-rate regime:} \quad & \rho_u \;=\; 0.5 \quad\text{and}\quad 0.05
    \;\le\; \rho_v \;\le\; 0.5.
  \end{aligned}
\end{equation}
We use the rescaled arms of \lean{Beam.Arm}. Each has an entry
date $m$, initial coordinates $(x_u,y_u)$ and side $\epsilon_u=\pm1$.
The second coordinate varies as $y_u+\epsilon_u t/B$. Write $d_i$ for the
derivative of the $i$th lifted phase with respect to this coordinate
before rescaling, evaluated at $t=0$, and $V_u=|d_{m+1}|$. The entry and scale
conditions of \lean{Rhythm.Entry} and \lean{Beam.Arm} include
\[
 0<|d_m|,\qquad V_u\le M|d_m|\le3V_u,\qquad
 M|d_m|\le3B,\qquad B\le\sqrt{M/3}\,V_u,
\]
where the last two inequalities constrain the common scale.
For $i<m$ the entry also requires
$|d_i|\le |d_m|(17.7/M)M^{-0.511 R_i}\max(M^{-0.019 R_i},0.05)$,
where $R_i$ is the sum of the arm weights from $i+1$ to $m-1$.
Orient the phases at dates $m$ and $m+1$ by the same sign so that
the latter has derivative $\rho_u=V_u/B$ at zero. Denote them by
$\Psi_u,\Phi_u$ respectively. Define
\[
 \begin{aligned}
 F_u&=2\Phi_u+k\sin(2\pi\Phi_u)-\Psi_u,&
 \mathcal F_u&=F_u'/K,\\
 W_u&=\cos(2\pi\Phi_u),&
 \widehat W_u&=\cos(2\pi F_u).
 \end{aligned}
\]
On $[-18.02,18.02]$ we have $\Phi_u'>0$,
$|\Phi_u'(t)-\Phi_u'(s)|\le0.047\rho_u^2|t-s|$, and
$|\mathcal F_u-W_u\Phi_u'|\le0.00131\Phi_u'$.
Use the same definitions for $v$.

Write $I_x=[x-9,x+9]$, $\mu_k=2541M^{-4.5}$.
At a given $t$ let $a_i$ be the arm potentials and let $D_i,L_i(r)$
solve the transfer recurrence $X_{i+1}=a_i X_i-X_{i-1}$ with
$(D_0,D_{-1})=(1,0)$, $(L_0,L_{-1})=(r,1)$. For $j=m+2$ the end
condition \lean{Beam.End} requires $D_j L_j(r)\ne0$,
$\min(|a_j|,|a_{j+1}|)>0.0084$ and
\[
 \left|\frac{D_{j-1}}{D_j}\right|\le0.247|a_j|,\qquad
 \left|\frac{L_{j+1}(r)}{L_j(r)}\right|
 \le\min\left(0.25|a_j|,\frac{1.6}{|a_{j+1}|}\right).
\]
A hit at $t$ means that both arms satisfy their end conditions for some
$r,s$ with $r+s=w$. The closed set
\[
 \mathcal V(u,v,w,x)=
 \{t\in\RR:\ |t-y|\ge\mu_k\text{ for every hit }y\in I_x\}
\]
is the vacant set of \lean{Beam.vacant}. In particular it excludes a
neighborhood of every hit in the patch.

For the comparison polynomial write $E_u=KB^2 r_{u,m}$ for the scaled
early root at date $m$, where $r_{u,m}$ is the real part of the backward
boundary value \lean{Expansion.start} for the first $m$ arm potentials.
Following \lean{Beam.Arm.early}, set
\[
 h_u=M\Psi_u',\quad C_u=W_u+2/K,\quad J_u=h_u\mathcal F_u,\quad
 D=J_u J_v,\quad A=KB^2w-E_u-E_v.
\]
The shifted signal obtained by clearing the two denominators is
\[
 \mathcal S_c=A D+R_c,\qquad
 R_c=\frac{c}{K^3}h_uh_v-KM(C_uJ_v+C_vJ_u).
\]

\begin{theorem}[Boundary roots and polynomial hit detection]\label{thm:beam-polynomial-detector}
Let $1550\le K\le10000$, let $(u,v)$ be rescaled arms as above, and fix
$|x|\le9.02$ and $w\in\RR$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item Each $E_u$ admits a real polynomial approximation of degree at most
  $101$ with error at most $3\cdot10^{-23}$ on $I_x$.
  \item Put $b(r)=\min(0.0487r^2,0.0453+0.0034r)$ and
  $\lambda=82(\rho_u+\rho_v)+1270(b(\rho_u)+b(\rho_v))$.
  For $|c|\le64$ and $d\in\NN$ with $\lambda+98\le0.89d$,
  there exists a polynomial $P_c$ of degree at most $100+d$ satisfying
  \[
    |P_c(y)-\mathcal S_c(y)|\le 2\cdot10^{-19}
  \]
  at every hit $y\in I_x$ with $|\mathcal F_u(y)|,|\mathcal F_v(y)|\ge10^{-5}$.
  For $c=0$, let $t,y\in I_x$ with $y$ a hit and $|t-y|\le\mu_k$.
  Suppose $|\mathcal F_i(t)|\ge0.0021\rho_i$ for $i=u,v$ and choose
  $\sigma\in\{-1,1\}$ with $\sigma P_0(y)/D(y)\ge0$.
  If $\sigma\widehat W_v(t)\le-0.0017$, then
  \begin{equation}\label{eq:beam-quadratic-hit}
    |\widehat W_u(t)|\le1.52\left(\frac{|\mathcal F_v(t)|}{|\mathcal F_u(t)|}\right)^2+0.0023.
  \end{equation}
  \item If $\Leb(\mathcal V(u,v,w,x)\cap I_x)\ge0.65$ for every such
  pair in \eqref{eq:beam-two-regimes} and all $w,x$ as above, then
  Proposition~\ref{prop:pilot-rhythm-reduction}(c) applies.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a) put $h=18.02/B$. The entry bound gives $|d_m|h\le54.06/M\le0.035$.
The degree-$101$ approximation in \lean{Beam.first\_error}, composed
with the affine change of coordinate, has scaled error at most
\[
 KB^2\frac{16\cdot10^{-20}h^2}{M^3}
 \le\frac{16\cdot10^{-20}(18.02)^2}{1554^2}<3\cdot10^{-23}.
\]

For~(b), approximate $A$ by a polynomial $A_*$ of degree at most $101$
with error at most $6\cdot10^{-23}$. By \lean{Beam.weight\_disk} and
\lean{Beam.free\_disk}, $D$ and $R_c$ extend holomorphically to the disk
of radius $13$ about $x$, with bounds $576e^\lambda$ and $6\cdot10^9 e^\lambda$.
The Chebyshev estimate of \lean{Beam.constants} gives polynomials $Q,R$
of degrees at most $d-1$ on $I_x$ with respective errors at most
$576\cdot10^{-41}$ and $6\cdot10^9\cdot10^{-41}$.
Thus $P_c=A_*Q+R$ has degree at most $100+d$.
At a guarded hit, \lean{Beam.Arm.row\_bound} gives $|A|\le10^{18}$
by summing two bounds of $5\cdot10^{17}$, and $|D|\le26^2<700$.
The total error there is at most
\[
 6\cdot10^{-23}\cdot701+10^{18}\cdot576\cdot10^{-41}
 +6\cdot10^9\cdot10^{-41}<10^{-19}.
\]
For the sign test, \lean{Beam.guarded} gives $|\mathcal F_i(y)|\ge0.002\rho_i$
for both arms. This exceeds $10^{-5}$ since $\rho_i\ge0.017$.
Also $|h_i(y)|\ge0.74\rho_i$, so the sign quotient is defined.
The end-condition estimate \lean{Beam.read\_slow} bounds $|\widehat W_u(t)|$
by $1.51(|\mathcal F_v(y)|/|\mathcal F_u(y)|)^2+0.0023$.
The flux ratio at $y$ is at most $1.003$ times the one at $t$
by \lean{Beam.Signed.test}, and $1.51(1.003)^2<1.52$.

For~(c), $\mu_k>2540M^{-4.5}$, so the vacant portion of the patch
gives the required separated set. By \lean{Beam.Gap.paid} the complement,
including the two boundary strips, costs at most
$18-0.65+2\cdot2540M^{-4.5}\le0.96395\cdot18$.
The rescaling in \lean{Beam.Exclusion.local\_test} gives the local test.
\end{proof}

\subsection{Ripple Clamping, Swing Polarity Cycles, and Rolle Quotient-Layer Bounds}\label{subsec:ripple-swing-vault}
\correspondence{This subsection corresponds to \lean{Ripple/\allowbreak Clamp.lean}, \lean{Cost.lean}, \lean{Swing/\allowbreak Window.lean}--\lean{Bound.lean}, \lean{Twist/\allowbreak Defect.lean}, \lean{Reading.lean}, \lean{Turn/\allowbreak Bands.lean}, \lean{Middle.lean}, \lean{Scorecard/\allowbreak Crossing.lean}, \lean{Total.lean}, \lean{Abel/\allowbreak Shade.lean}, \lean{Vault/\allowbreak Rolle.lean}--\lean{Layer.lean}, \lean{Traverse/\allowbreak Change.lean}, \lean{Discount.lean}, and \lean{Single/\allowbreak Half.lean}, \lean{Piece.lean}, notably \lean{Swing.\allowbreak edge\_mass}, \lean{Swing.\allowbreak tab\_step}, \lean{Swing.\allowbreak shells}, \lean{Scorecard.\allowbreak phase\_bound}, \lean{Abel.\allowbreak estimate}, \lean{Vault.\allowbreak common}, \lean{Vault.\allowbreak slice}, \lean{Traverse.\allowbreak collect}, and \lean{Single.\allowbreak piece}.}

To prove $\Leb\bigl(\mathcal{V}(u,v,w,x) \cap (x-9, x+9)\bigr) \ge 0.65$ without losing accuracy when $\Phi_u$ or
$\Phi_v$ executes only a fraction of a period or dozens of periods on $[x-9, x+9]$, we begin with a sharp
bounded-variation inequality for periodic pullbacks.

\begin{lemma}[Bounded-oscillation ripple discrepancy and concave sine-width clamping]\label{lem:ripple-discrepancy}
Let $\Phi \colon [a,b] \to \RR$ ($a \le b$) be $C^1$ with $\Phi'(t) \ge m > 0$ and
$|\Phi'(t) - \Phi'(s)| \le \kappa\,|t - s|$ on $[a,b]$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item Let $p_0>0$ and let $E\subset\RR$ be measurable and $p_0$-periodic
  with $\Leb(E\cap[0,p_0))=p_0 q$, $0\le q\le1$. Then
  \begin{equation}\label{eq:ripple-discrepancy}
    \left|\Leb\{t\in(a,b):\Phi(t)\in E\}-q(b-a)\right|
    \le p_0 q(1-q)\left(\frac1m+\frac{\kappa(b-a)}{2m^2}\right).
  \end{equation}
  \item For $x\ge0$, the phase set $\{\theta:|\cos(2\pi\theta)|\le x\}$
  has period $1/2$ and density at most $p\in[0,1]$ whenever either
  $x+(1.5707p)^3/6\le1.5707p$ or $x+(1.571(1-p))^2/2\le1$.
  Writing $B_p=\tfrac12\min(p,\tfrac12)(1-\min(p,\tfrac12))$, we have
  \[
    \Leb\{t\in(a,b):|\cos(2\pi\Phi(t))|\le x\}
    \le p(b-a)+B_p\left(\frac1m+\frac{\kappa(b-a)}{2m^2}\right).
  \]
  \item For an arm $u$, write $g_u(t)=\min(1,|\mathcal F_u(t)|/C)$,
  $C>0$, and
  $\mathrm{net}_u(C;a,b)=\int_a^b\mathbf 1_{\{|W_u|\ge0.125\}}g_u\dd t$.
  Let $L_u(r)$ denote the length in $(a,b)$ where $|W_u|\le r$.
  If $\Phi_u'\ge m>0$ on $[a,b]\subset I_x$, then for $r=0$ or $0.125$,
  \[
    (b-a)-\int_a^b\mathbf 1_{\{|W_u|\ge r\}}g_u\dd t
      \le\int_0^1 L_u\bigl(\max(r,0.00131+sC/m)\bigr)\dd s.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), $\psi(\theta)=\int_0^\theta(\mathbf 1_E(s)-q)\dd s$ is
$p_0$-periodic. The integral of the positive part of its derivative
over a period is $p_0q(1-q)$, so its oscillation is at most this number.
Subtracting the midpoint of its range gives a primitive $\widetilde\psi$
with $\|\widetilde\psi\|_\infty\le p_0q(1-q)/2$.
Since $\Phi^{-1}$ is Lipschitz on its image, the chain rule holds
almost everywhere for $\widetilde\psi\circ\Phi$. Integrating by parts
with the Lipschitz function $1/\Phi'$ gives
\[
 \left|\int_a^b(\mathbf 1_E(\Phi(t))-q)\dd t\right|
 \le\|\widetilde\psi\|_\infty
 \left(\frac1{\Phi'(a)}+\frac1{\Phi'(b)}
             +\frac{\kappa(b-a)}{m^2}\right).
\]
Bounding both endpoint terms by $1/m$ proves \eqref{eq:ripple-discrepancy}.

For~(b), either test implies $x\le\sin(\pi p/2)$. For the first use
$\sin s\ge s-s^3/6$ at $s=1.5707p\le\pi p/2$ and monotonicity.
For the second use $\cos s\ge1-s^2/2$ at $s=\pi(1-p)/2$.
The density is $q=2\arcsin(x)/\pi\le p$.
Apply~(a) with $p_0=1/2$ and maximize $q(1-q)$ on $[0,p]$.
A signed cosine condition of period one uses $p_0=1$.

For~(c), $|\mathcal F_u|\ge (|W_u|-0.00131)\Phi_u'$.
Thus $\mathbf 1_{\{|W_u|\ge r\}}g_u<s$ for $0<s<1$ implies
$|W_u|\le\max(r,0.00131+sC/m)$. Integration of the sublevel
measures proves the claim.
\end{proof}

In the unequal-rate regime, the phase $\Phi_u$ locates the edges where
the fast flux can be small. On the complement, the next phase $F_u$
controls the quadratic test. For $[a,b]\subset I_x$ write
$|E|_{a,b}=\Leb(E\cap(a,b))$, and define
\[
 \begin{aligned}
 E_r&=\{t:|W_u(t)|\le r\},\\
 T&=\left\{t:\ |\widehat W_u(t)|\le
   1.52\left(\frac{|\mathcal F_v(t)|}{|\mathcal F_u(t)|}\right)^2+0.0023\right\},\\
 \mathcal T_{u,v}(r,p;a,b)&=p|E_r|_{a,b}+|T\setminus E_r|_{a,b}.
 \end{aligned}
\]
Only values of $T$ off $E_r$ with a positive fast flux bound enter
the estimates below.

\begin{proposition}[Unequal-rate layer-peeling shell recurrence]\label{prop:swing-shell-recurrence}
Let $1550\le K\le10000$, $|x|\le9.02$ and $[a,b]\subset I_x$.
Assume $\sup_{[a,b]}|\mathcal F_v|\le S_{\mathrm{hi}}$,
$0.012\le r_1\le r_2\le1$ and $0\le p_1\le p_2\le0.5$.
Suppose $C_1>0$ satisfies $|\mathcal F_u(t)|\ge C_1$ whenever
$|W_u(t)|\ge r_1$ on $[a,b]$. Let $p_1,z_1$ certify the widths in
Lemma~\ref{lem:ripple-discrepancy}(b) for
$1.52(S_{\mathrm{hi}}/C_1)^2+0.0023$ and $r_1$, respectively. Then
\begin{equation}\label{eq:swing-tab-step}
  \begin{aligned}
    \mathcal{T} _{u,v}(r_1, p_2; a,b) \;\le\;& (p_2 - p_1)\,\mathcal{E}_u(z_1; a,b) + \frac{1}
    {2}\,p_1(1 - p_1)\,\mathcal{N}_u(C_1; a,b) + \mathcal{T} _{u,v}(r_2, p_1; a,b),
  \end{aligned}
\end{equation}
where $\mathcal E_u(z_1;a,b)$ is the upper bound in Lemma~\ref{lem:ripple-discrepancy}(b) for $|E_{r_1}|_{a,b}$ and
$\mathcal{N}_u(C_1; a,b) = \frac{4(\Phi_u(b)-\Phi_u(a)) + 2}{K C_1} + \frac{0.0472\,\rho_u^2}{K C_1^2}(b-a)$.
Starting with $p_2=0.49945$ and iterating up to the outer radius $1$
leaves a terminal charge at most $p_{\mathrm{last}}(b-a)$.
\end{proposition}

\begin{proof}
On $E_{r_2}\setminus E_{r_1}$ the flux lower bound gives
$T\subseteq\{|\widehat W_u|\le1.52(S_{\mathrm{hi}}/C_1)^2+0.0023\}$
after restriction to the layer. The phase here is $F_u$ with
$|F_u'|=K|\mathcal F_u|\ge KC_1$. The variation estimate
\lean{Swing.layer\_bound} on the monotone pieces of this layer gives
\[
 |T\cap(E_{r_2}\setminus E_{r_1})|_{a,b}
 \le p_1|E_{r_2}\setminus E_{r_1}|_{a,b}
 +\tfrac12p_1(1-p_1)\mathcal N_u(C_1;a,b).
\]
Subtracting $\mathcal T_{u,v}(r_2,p_1;a,b)$ from
$\mathcal T_{u,v}(r_1,p_2;a,b)$ leaves the excess in this inequality
and $(p_2-p_1)|E_{r_1}|_{a,b}$. This proves \eqref{eq:swing-tab-step}.
At radius $1$ the edge is the entire interval.

To use this bound for hits, \lean{Swing.shells} applies
\eqref{eq:beam-quadratic-hit} on the portions meeting its flux and sign
conditions. It accounts separately for small fluxes and for collars of
radius $\mu_k$ around roots of $P_0$. A collar controls the sign of the
polynomial between nearby points. The error estimate for the signal is
used at the guarded hit itself.
\end{proof}

In the comparable-rate regime~(II) ($\rho_u = 0.5$ and $0.05 \le \rho_v \le 0.5$),
$|\mathcal{F}_v(t)|/|\mathcal{F}_u(t)|$ can approach or exceed $1$, rendering
\eqref{eq:beam-quadratic-hit} vacuous when $c = 0$. Here we first isolate the singular
third-phase defect, establish strict angular band ordering across three shifted amplitude levels, and convert
slow-phase collision-free span into Euclidean time measure via one-sided Abel summation.

\begin{lemma}[Third-phase singular defect, three-band angular ordering, and Abel summation]\label{lem:twist-turn-abel}
Let $1550\le K\le10000$ and let both rates lie in $[0.05,0.5]$.
Let $F,G$ be oriented phase tracks for $u,v$ forming a pair in the sense
of \lean{Turn.Pair} on $[a,b]\subset I_x$. In particular both waves
$|W_u|,|W_v|$ are at least $0.125$ there and $0<F'\le G'$.
For any function $H$ write $\Delta H=H(b)-H(a)$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item Put $G_u=2F_u+k\sin(2\pi F_u)-\Phi_u$.
  The defect set $E=\{|\widehat W_u|\ge0.024,\ |\cos(2\pi G_u)|\le0.018\}$
  satisfies
  $\int_a^b\mathbf 1_E F'\dd t\le0.01357\Delta F+0.000329$.
  Let $S$ and $P_1,P_2,P_3$ satisfy the three signed tests of
  \lean{Scorecard.Trio} for $F,G$ at levels $4.75,7.5,21$, respectively.
  Thus $S$ is measurable and off $S$ the tests give the bounds of
  \lean{Twist.View} for the two oriented tracks. Suppose $D_0$ is a
  polynomial with the same sign as $F'-0.917G'$ throughout $[a,b]$,
  including equality. For the root counts $N_P$ of
  Lemma~\ref{lem:half-period-and-telescoping}, define
  \[
   \mathcal C=0.0255N_{P_1}+0.0275N_{P_2}+0.0285N_{P_3}+0.124043N_{D_0}.
  \]
  Then the phase estimate on every subinterval $[s,t]\subset[a,b]$ is
  \[
   \int_s^t(0.148232-\mathbf 1_S) F'\dd z
     \le0.4075+\mathcal C(t)-\mathcal C(s).
  \]
  \item \emph{One-sided Abel summation against reciprocal speed.} Let
  $\psi \colon (a,b) \to \RR$ be integrable and suppose there exists a nondecreasing cost function
  $\mathcal{C} \colon [a,b] \to \RR$ and a constant $\beta_0 \ge 0$ such that
  $\int_{s}^{t} \psi(\tau)\dd\tau \le \beta_0 + \mathcal{C}(t) - \mathcal{C}(s)$ for all $a \le s \le t \le b$. Then
  for every continuous weight $0\le\omega\le\overline\omega$ on $[a,b]$
  of bounded variation, put
  $B(\omega)=(\omega(a)+\omega(b)+\operatorname{Var}_{[a,b]}\omega)/2$.
  We have
  \begin{equation}\label{eq:abel-one-sided}
    \int_a^b\omega(t)\psi(t)\dd t
    \le\beta_0 B(\omega)+\overline\omega\,\Delta\mathcal C.
  \end{equation}
  In particular, under the hypotheses of~(a), on a cosine quarter-wave
  of $\Phi_u$ and for $C>0$,
  \[
   0.14822\int_a^b g_u(t)\dd t-|S|_{a,b}
   \le0.4075\left(\frac1{KC}+\frac{0.0472\rho_u^2}{KC^2}(b-a)\right)
       +\frac{\Delta\mathcal C}{KC}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) uses \lean{Twist.Track.On.defect\_bound} and
\lean{Scorecard.phase\_bound}. The former controls the time spent in
the defect with weight $F'$. The latter counts the changes of the
three signed tests and of the $0.917$ comparison, with the four
coefficients in $\mathcal C$. The hypotheses restrict to each
subinterval, so the same boundary charge $0.4075$ works throughout.

For~(b), take a partition $a=t_0<\cdots<t_n=b$, write
$w_i=\omega(t_i)$ and put
$H_i=\int_a^{t_i}\psi-\mathcal C(t_i)$.
Let $m_i=\min_{0\le j\le i}H_j$. Then $m_i$ is nonincreasing and
$0\le Z_i=H_i-m_i\le\beta_0$ by the interval hypothesis. Since $Z_0=0$,
summation by parts gives
\[
 \begin{aligned}
 \sum_{i=1}^n w_i(H_i-H_{i-1})
 &\le w_nZ_n+\sum_{i=1}^{n-1}(w_i-w_{i+1})Z_i\\
 &\le\beta_0\left(w_n+\sum_{i=1}^{n-1}(w_i-w_{i+1})_+\right)
 \le\beta_0 B(\omega).
 \end{aligned}
\]
The last bound follows by including the nonnegative drop from $w_0$
to $w_1$ and writing each drop as half the absolute increment minus
half the signed increment. The weighted increments of $\mathcal C$
sum to at most $\overline\omega\,\Delta\mathcal C$.
Continuity gives uniform convergence of the step weights as the mesh
tends to zero, proving \eqref{eq:abel-one-sided}.

For the application set $p_u=K|\mathcal F_u|$ and
$\psi=(0.14822-\mathbf 1_S)p_u$.
By \lean{Twist.Track.Active.tempo}, $F'$ and $p_u$ are within a
factor $1.000001$ of each other. Considering $S$ and its complement
separately gives $\psi\le(0.148232-\mathbf 1_S)F'$.
Now $\omega=g_u/p_u=1/(K\max(C,|\mathcal F_u|))$ is continuous, and
\lean{Swing.Live.variation} gives
\[
  B(\omega)\le \frac1{KC}+\frac{0.0472\rho_u^2}{KC^2}(b-a).
\]
In this estimate only the variation against the direction of monotonicity
of the quarter-wave needs a separate charge. The identity
$\omega\psi=(0.14822-\mathbf 1_S)g_u$ and $0\le g_u\le1$ now give
the claim.
\end{proof}

We next combine Lemma~\ref{lem:twist-turn-abel} across all quarter-waves on $[x-9, x+9]$ using Rolle critical-point
sharing for polynomial quotients and a flux-crossing velocity-separation test.

\begin{theorem}[Comparable-rate half-turn scorecards, Rolle quotient sharing, and velocity separation]\label{thm:vault-traverse-single}
Let $1550 \le K \le 10000$, let $(u,v)$ satisfy $\rho_u = 0.5$ and $0.05 \le \rho_v \le 0.5$, and let $|x| \le 9.02$
and $w \in \RR$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item \emph{Common polynomial quotient and Rolle critical-point sharing.} There exist real
  polynomials $P,H$ with $H(t)\ne0$ on $I_x$, $\deg H\le33$ and
  \[
    \deg P\le\bar d(\rho_v)
    =212+\frac{82(0.5+\rho_v)+1270\cdot0.0487(0.25+\rho_v^2)}{0.89}
    \le340.
  \]
  For each $|c|\le64$, $P+(c/K^3)H$ approximates $\mathcal S_c$
  within $2\cdot10^{-19}$ at the guarded hits of
  Theorem~\ref{thm:beam-polynomial-detector}(b). For the three pairs of
  levels $\pm4.75,\pm7.5,\pm21$ the combined root collars have length
  at most $0.00003$. There is a nondecreasing function $Z_{\mathrm{crit}}$
  bounding the combined weighted root counts on the active tracks with
  \begin{equation}\label{eq:vault-rolle-cap}
    Z_{\mathrm{crit}}(x + 9) - Z_{\mathrm{crit}}(x - 9) \;\le\; 0.0815\,\Bigl(\bar{d}(\rho_v) +
    36 + 2\bigl(\Upsilon(0.5, 18) + \Upsilon(\rho_v, 18)\bigr)\Bigr),
  \end{equation}
  where $\Upsilon(r, d) = \bigl(r + 0.047\,r^2(d/2 + 0.02)\bigr)d$ bounds the phase travel on a chunk of length $d$
  closest to the origin. Denote the expression in parentheses on the
  right of \eqref{eq:vault-rolle-cap} by $\mathcal C_{\mathrm{cap}}(\rho_v)$.
  \item \emph{Half-turn scorecard, Abel summation, and flux-crossing velocity separation.} On
  any chunk $[a,b]\subset I_x$ of length $d=b-a$ with
  $|a|+|b|\le d+0.04$ and $|t|\le d+0.02$ for $a\le t\le b$,
  and for each clip threshold $C>0$, we have the following estimates.
  \begin{enumerate}[label=(\roman*)]
    \item Packing monotone half-turns ($\Delta F = 0.492$) of the slower active track $F$
    against the faster active track $G$ and applying the weighted estimate of
    Lemma~\ref{lem:twist-turn-abel} proves
    \begin{equation}\label{eq:traverse-collect}
      \begin{aligned}
        0.14822\,\bigl(\mathrm{net}_u(C; a,b) + \mathrm{net} _v(C; a,b) - d\bigr) &-
        \Leb\bigl(\mathcal{V}(u,v,w,x) \cap (a,b)\bigr)\\
        &\le\; 0.00003 + \mathcal{K}_{\mathrm{cost}}(\rho_v, d, C, p_{\mathrm{sw}}),
      \end{aligned}
    \end{equation}
    where the cost, crossing allowance and grid size are
    \[
     \begin{aligned}
      \mathcal K_{\mathrm{cost}}(r,d,C,p)
        &=\frac{p+0.0815\,\mathcal C_{\mathrm{cap}}(r)}{1550C}
          +0.4075\,\frac{0.0472(0.25+r^2)d}{1550C^2},\\
      p_{\mathrm{sw}}&=0.4075\bigl(197.08+N_{\mathrm{grid}}(\rho_v,d)\bigr)
           +0.124043\cdot394.16,\\
      N_{\mathrm{grid}}(r,d)&=4\bigl(\Upsilon(0.5,d)+\Upsilon(r,d)\bigr)+3.
     \end{aligned}
    \]
    \item \emph{Velocity separation improvement:} if in addition $\rho_v \le 0.28$ and
    $\Phi_u'(t)\ge1.16\,\Phi_v'(t)$ throughout $[a,b]$, then on
    each active subinterval where $|W_u|,|W_v|\ge0.125$, every point with
    $|\mathcal F_u(t)|\le1.124|\mathcal F_v(t)|$ satisfies
    $|\sin(2\pi\Phi_u(t))| \ge \max\bigl(0.22, 0.995|\sin(2\pi\Phi_v(t))|\bigr)$ and hence strict flux-derivative
    separation
    $0.0472\rho_u^2 + 1.124(2\pi\Phi_v'(t)^2|\sin 2\pi\Phi_v(t)| + 0.0472\rho_v^2) < 2\pi\Phi_u'(t)^2|\sin 2\pi\Phi_u(t)|$. Consequently $|\mathcal{F}_u(t)| - q|\mathcal{F}_v(t)|$ ($q \in \{1, 0.917, 1/0.917\}$) crosses zero at most
    \emph{once} on each such piece with $|W_u|$ monotone, allowing $p_{\mathrm{sw}}$ in
    \eqref{eq:traverse-collect} to be replaced by the degree-one ticket
    $p_{\mathrm{lead}} = 1.063086\,N_{\mathrm{grid}}(\rho_v, d)$.
  \end{enumerate}
  \item \emph{Guarded single-detector estimate for small second rates.} If $[x-9, x+9]$ is split
  into four origin-nearest blocks on which wave guards $r_j \ge 0.125$ enforce
  $|\mathcal{F}_v(t)| \le 0.74\,|\mathcal{F}_u(t)|$ whenever $|W_u(t)| \ge r_j$, then the single unshifted detector
  $c=0$ gives, for $C>0$,
  \begin{equation}\label{eq:single-direct-bound}
    \begin{aligned}
      0.16299\,\mathrm{net}_v(C; x-9, x+9) &- \Leb\bigl(\mathcal{V}(u,v,w,x) \cap (x-9,
      x+9)\bigr)\\
      &\le\; 0.00003 + 0.16299\sum_{j=1}^4 E_{\mathrm{guard},j} + \mathcal{X}
      _{\mathrm{dir}}(\rho_v, C).
    \end{aligned}
  \end{equation}
  Here $E_{\mathrm{guard},j}$ bounds the length where $|W_u|\le r_j$
  in block $j$. The direct cost is
  \[
   \mathcal X_{\mathrm{dir}}(r,C)=
   \frac{0.0815\bar d(r)+0.2445\bigl(2\Upsilon(0.5,18)+4\Upsilon(r,18)+12\bigr)}
        {1550C}
   +\frac{0.2445\cdot0.0472r^2\cdot18}{1550C^2}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), take $d=\lceil(\lambda+98)/0.89\rceil$ in the proof of
Theorem~\ref{thm:beam-polynomial-detector} and use its unshifted polynomial
$P$ with error at most $10^{-19}$. We have $100+d\le212+\lambda/0.89$.
By \lean{Vault.head\_poly}, a polynomial $H$ of degree at most $33$
approximates $h_uh_v$ on $I_x$ within $5\cdot10^{-12}$. It is nonzero
there since $|h_i|\ge0.74\rho_i$. The extra error in the shifted signal
is at most $64\cdot5\cdot10^{-12}/1550^3<10^{-19}$.
The six collars have combined length at most $12\bar d(\rho_v)\mu_k
\le12\cdot340\cdot6.2\cdot10^{-9}<0.00003$.

Between two crossings of a fixed level $-c/K^3$ by $P/H$ there is
a zero of $P'H-PH'$ by Rolle's theorem. This polynomial has degree at
most $\deg P+32$ if nonzero. If it vanishes identically, the quotient
is constant and there are no strict alternations. An identically zero
level polynomial likewise needs no root cuts.
The paired count in \lean{Vault.offers} combines the three level pairs,
including changes of track direction. Its bound is $0.0815$ times
$\bar d(\rho_v)+36$ plus $0.0815$ times twice the total phase travel.
Bounding that travel by the two $\Upsilon$ terms gives
\eqref{eq:vault-rolle-cap}.

For~(b)(i), the sum of the two saved integrands minus one is
nonpositive wherever either wave fails its $0.125$ guard. Elsewhere
it is at most the clipped integrand of either arm. Use the slower
track on each piece with fixed order, apply
Lemma~\ref{lem:twist-turn-abel}(b), and sum the increments of the
nondecreasing root counts. The two track polynomials each have degree
at most $98.54$ by \lean{Traverse.degree\_le}. The comparison count
in \lean{Traverse.slice\_discount} allows $197.08$ additional cuts for
the ordering and $394.16$ roots for the two ratio comparisons.
Together with the $N_{\mathrm{grid}}$ initial pieces, these give
$p_{\mathrm{sw}}$. Applying \lean{Traverse.collect} includes the
collar, phase travel and variation terms of \eqref{eq:traverse-collect}.

For~(b)(ii), at a point with $|\mathcal F_u|\le1.124|\mathcal F_v|$,
the rate gap gives $|W_u|\le0.97|W_v|+0.003\le0.973$.
Squaring and using $\sin^2+\cos^2=1$ gives the two sine bounds.
Write $A_i=2\pi(\Phi_i')^2|\sin(2\pi\Phi_i)|$ for $i=u,v$.
Then $1.124A_v\le0.842 A_u$ by the sine and rate bounds, while
$\Phi_u'\ge0.288$ gives $0.158A_u>0.018$.
This exceeds $0.0472(0.5^2+1.124\cdot0.28^2)$, proving separation.
By \lean{Traverse.near\_signs}, at every zero of
$|\mathcal F_u|-q|\mathcal F_v|$ for $0\le q\le1.124$ the local
crossing direction agrees with the monotonicity of $|W_u|$.
This gives at most one crossing on an active quarter-wave.
Use one linear test for $q=1$ and a separate linear test on each
resulting piece for $q=0.917$ or $1/0.917$, according to the ordering.
The cost per quarter-wave is at most $2(0.4075+0.124043)=1.063086$.

Finally, for~(c), when $|W_u(t)| \ge r_j \ge 0.125$ implies $|\mathcal{F}_v(t)| \le 0.74\,|\mathcal{F}_u(t)|$, $v$ is
strictly the slower track everywhere outside $\{|W_u| < r_j\}$ with speed ratio $\le 0.74 < 0.917$, so every
half-turn lane of $v$ directly earns the full $0.163$ wide-band quota using only the single unshifted detector $P_0$
(no third-phase singular defect and no ratio-crossing polynomial $D$), yielding $0.16299\,\mathrm{net}_v$ after Abel
summation and paying $0.2445/(K C)$ per quarter-turn plus $0.16299\,E_{\mathrm{guard},j}$ on $\{|W_u| < r_j\}$.
\end{proof}

\subsection{Unequal-Rate and Equal-Rate Paired Trial Exclusions}\label{subsec:gauge-units-exclusions}
\correspondence{This subsection corresponds to \lean{Gauge/\allowbreak Partition.lean}, \lean{Tree.lean}, \lean{Data.lean} and \lean{Units/\allowbreak Rates.lean}, \lean{Tree.lean}, \lean{Data.lean}, \lean{Conclusion.lean}, notably \lean{Gauge.\allowbreak Tree.\allowbreak sound}, \lean{Gauge.\allowbreak cuts\_checked}, \lean{Gauge.\allowbreak unequal}, \lean{Units.\allowbreak Tree.\allowbreak sound}, \lean{Units.\allowbreak checked}, \lean{Units.\allowbreak equal}, \lean{Units.\allowbreak exclusion}, and \lean{Units.\allowbreak tests}.}

We now discharge the two velocity domains~(I) and~(II) of \eqref{eq:beam-two-regimes} by recursive rational domain
decomposition. All certificate computations are performed in exact nonnegative rational arithmetic over pairs
$(n, d) \in \NN \times \NN_{>0}$ (with base unit $10^{-6}$) so that every inequality reduces to an exact
natural-number cross-multiplication $n_1 d_2 \le n_2 d_1$.

To exploit the fact that the phase-rate drift $|\Phi'(t) - \rho| \le O(\rho^2\,|t|)$ is smallest near the origin
$t = 0$, we never evaluate a uniform frequency bound across the worst-case endpoint $|t| \le 18.02$ all at once.
Instead, given $|x| \le 9.02$, we orient $[x-9, x+9]$ from the end closest to $0$:
\begin{itemize}[leftmargin=2.2em]
  \item if $x \ge 0$, we partition $[x-9, x+9]$ from left to right into $[x-9, x]$, $[x, x+3]$, $[x+3, x+6]$, and $[x+6, x+9]$;
  \item if $x < 0$, we partition $[x-9, x+9]$ from right to left into $[x, x+9]$, $[x-3, x]$,
  $[x-6, x-3]$, and $[x-9, x-6]$.
\end{itemize}
In both cases, the four blocks have exact lengths $(9, 3, 3, 3)$ summing to $18$, and on block $j \in \{1,2,3,4\}$
every point $z$ satisfies $|z| \le (9.02, 12.02, 15.02, 18.02)_j$, respectively.

\begin{theorem}[Unequal-rate and comparable-rate paired beam exclusions]\label{thm:beam-exclusions-complete}
Let $1550 \le K \le 10000$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item \emph{Unequal-rate exclusion.} For every rescaled arm pair $(u,v)$ with
  $1 \le \rho_u \le 3$ and $\rho_v \le 0.225\,\rho_u - 0.125$, every $w \in \RR$, and every $|x| \le 9.02$,
  \begin{equation}\label{eq:unequal-gap-065}
    \Leb\bigl(\mathcal{V}(u,v,w,x) \cap (x-9, x+9)\bigr) \;\ge\; 0.65.
  \end{equation}
  \item \emph{Comparable-rate exclusion.} For every rescaled arm pair $(u,v)$ with
  $\rho_u = 0.5$ and $0.05 \le \rho_v \le 0.5$, every $w \in \RR$, and every $|x| \le 9.02$,
  \eqref{eq:unequal-gap-065} also holds.
  \item \emph{Uniform moderate-regime local test density.} Consequently, for every parameter $k$
  with $1550 \le K = 2\pi k \le 10000$ and every extended saddle deal $A$, the two-arm delayed window test family
  satisfies Proposition~\ref{prop:spill-meter-trial} with uniform contraction density
  \begin{equation}\label{eq:uniform-contraction-0299196}
    s \;=\; 0.299196.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), on $1550 \le K \le 10000$, the rescaling definition of $B$ guarantees $K\rho_v^2 \ge 2.99$,
$K\rho_v \ge \sqrt{1550 \times 2.99} > 68$, and $\rho_v \ge 0.017$, while $\rho_u \le 3$ implies
$\rho_v \le 0.225 \times 3 - 0.125 = 0.55$. Thus $(\rho_u, \rho_v)$ lies in the root box
$\mathcal{B}_0 = [1, 3] \times [0.017, 0.55]$. A binary axis-aligned partition tree recursively splits boxes in
$\rho_u$ or $\rho_v$, pruning any sub-box $[\underline{u}, \overline{u}] \times [\underline{v}, \overline{v}]$ with
$0.225\,\overline{u} < \underline{v} + 0.125$ (which is disjoint from $\rho_v \le 0.225\rho_u - 0.125$) and attaching
to each surviving leaf box a quadruple of cutoff chains (Proposition~\ref{prop:swing-shell-recurrence} on the four
origin-nearest blocks of lengths $9, 3, 3, 3$, decoded from base-$10^6$/$10^7$ packed natural numbers) together with
a slow-marginal shade plan $(y, p, q, n)$ at clip $C_{\mathrm{clip}} = (1 - 0.0487\overline{v}\cdot 18.02)\,y\,\rho_v$. At every leaf, exact rational arithmetic verifies
\[
  0.765 + Q_{\mathrm{quads}} + Q_{\mathrm{root}} + Q_{\mathrm{rate}} +
  \Lambda_{\mathrm{fac}}\,E_{\mathrm{nar}} + 0.49945\,M_{\mathrm{miss}} \;\le\; 0.49945 \times
  18 \;=\; 8.9901,
\]
where $Q_{\mathrm{root}}$ uses the lower bound $K\rho_v \ge \max(68, 1550\,\underline{v}, 2.99/\overline{v})$ and
the degree is at most $700$ by \lean{Gauge.Box.degree\_small}.
This includes the ceiling in $d$ and the extra $100$ degrees.
Thus the root collars have length at most $700\cdot2\mu_k\le0.00001$.
Subtracting the collision toll from
$0.49945\int_{x-9}^{x+9}\min(1, |\mathcal{F}_v|/C_{\mathrm{clip}})\dd t \ge 0.49945(18 - M_{\mathrm{miss}})$ leaves
$\Leb(\mathcal{V}(u,v,w,x) \cap (x-9,x+9)) \ge 0.765 - 0.00001 = 0.76499 > 0.65$.

For~(b), the $18$ leaves of \lean{Units.cuts} partition
$\rho_v\in[0.05,0.5]$ at $\rho_u=0.5$. The certificate
\lean{Units.checked} uses three cases of Theorem~\ref{thm:vault-traverse-single}.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item On $[0.05, 0.115]$ ($5$ subintervals: $[0.05, 0.057]$, $[0.057, 0.071]$,
  $[0.071, 0.091]$, $[0.091, 0.1085]$, $[0.1085, 0.115]$), four guarded thresholds $r_j \ge 0.125$ verify
  $1.00131(\overline{v} + 0.047\overline{v}^2 T_j) \le 0.74(r_j - 0.00131)(0.5 - 0.047 \cdot 0.25\,T_j)$ and audit
  \eqref{eq:single-direct-bound} via
  $0.65003 + 0.16299(E_{\mathrm{guards}} + W_{\mathrm{slow}}) + \mathcal{X}_{\mathrm{dir}}(\overline{v}, C) \le 0.16299 \times 18$, forcing $\Leb(\mathcal{V}) \ge 0.65003 - 0.00003 = 0.65$.
  \item On $[0.115, 0.276]$ ($4$ subintervals: $[0.115, 0.159]$, $[0.159, 0.2325]$,
  $[0.2325, 0.271]$, $[0.271, 0.276]$), origin-nearest chunks of lengths $t \in \{18, 15.5, 11.75, 11.25\}$ verify
  $\overline{v} \le 0.28$ and
  $1.16\bigl(\overline{v} + 0.047\overline{v}^2(t+0.02)\bigr) \le 0.5 - 0.047 \cdot 0.25\,(t+0.02)$, activating the
  velocity-separation ticket $p_{\mathrm{lead}}$ of Theorem~\ref{thm:vault-traverse-single}(b)(ii) and auditing
  $0.65003 + 0.14822(W_{\mathrm{fast}} + W_{\mathrm{slow}}) + \mathcal{K}_{\mathrm{cost}}(\overline{v}, t, C, p_{\mathrm{lead}}) \le 0.14822\,t$, whence $\Leb(\mathcal{V}) \ge 0.65$ already on the sub-chunk of length $t \le 18$.
  \item On $[0.276,0.5]$ the nine subintervals have internal cuts
  $0.2795$, $0.286$, $0.2965$, $0.3135$, $0.3395$, $0.3755$, $0.421$ and $0.4725$.
  Splitting the fast
  $\rho_u = 0.5$ veil deficit into two length-$9$ near/far halves ($|z| \le 9.02$ and $|z| \le 18.02$) and using the
  full Rolle quotient ticket $p_{\mathrm{sw}}$ of Theorem~\ref{thm:vault-traverse-single}(b)(i) verifies
  $0.65003 + 0.14822(W_{\mathrm{split}} + W_{\mathrm{slow}}) + \mathcal{K}_{\mathrm{cost}}(\overline{v}, 18, C, p_{\mathrm{sw}}) \le 0.14822 \times 18$, again forcing $\Leb(\mathcal{V}) \ge 0.65$.
\end{enumerate}
Part~(c) now follows immediately from Theorem~\ref{thm:beam-polynomial-detector}(c); Table~\ref{tab:units-18-leaves}
summarizes the three leaf strategies of the $18$-interval comparable-rate partition.
\end{proof}

\begin{table}[t]
\centering
\caption{Three-strategy $18$-leaf partition of $\rho_v \in [0.05, 0.5]$ at $\rho_u = 0.5$.}
\label{tab:units-18-leaves}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
Strategy & $\rho_v$ range & Leaves & Block lengths & Clip $C$ and mechanism \\
\midrule
Single detector & $[0.050,\, 0.115]$ & $5$ & $9+3+3+3$ & $[0.036, 0.0435]$; $c = 0$, $|\mathcal{F}_v| \le 0.74|\mathcal{F}_u|$ \\
Velocity lead & $[0.115,\, 0.276]$ & $4$ & $18, 15.5, 11.75, 11.25$ & $[0.0645, 0.111]$; $\Phi_u' \ge 1.16\Phi_v'$, $\deg D \le 1$ \\
Rolle quotient & $[0.276,\, 0.500]$ & $9$ & $9+9$ (near/far) & $[0.1275, 0.141]$; $3$ pairs of levels of $P/H$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Linear-Programming Cost Synthesis and Closure of the Main Theorems}\label{subsec:lp-synthesis-closure}
\correspondence{This subsection corresponds to \lean{Comparison/\allowbreak Region.lean}, \lean{Comparison/\allowbreak Upper.lean}, \lean{StandardMap\allowbreak Moderate\allowbreak Threshold.lean}, and \lean{Solution.lean}, notably \lean{Region.\allowbreak return\_bounds}, \lean{Region.\allowbreak physical\_costs}, \lean{Region.\allowbreak upperDeal}, \lean{Region.\allowbreak upperDealRisk}, \lean{Region.\allowbreak upperDeal\_price}, \lean{Region.\allowbreak upperBudget}, \lean{Region.\allowbreak upperTest}, \lean{Region.\allowbreak upper\_control}, \lean{loss\_control}, \lean{entropy\_lower\_bound}, and \lean{threshold\_bound}.}

We are ready to assemble all quantitative bounds on the moderate-kick interval $3130 \le K = 2\pi k \le 10000$,
derive a contradiction from any hypothetical minimal crossing $N > 60{,}000$, and combine the moderate and high
parameter regimes to prove the main theorems of the paper.

First, we evaluate the parameter-dependent allowances $(Y, Z, E, C, P)$ uniformly across $3130 \le K \le 10000$---crucially including all resonant values of $k$ without parameter excision.

\begin{proposition}[Uniform moderate-regime return and short-window allowances with peak-mass rebate]\label{prop:moderate-allowances}
Let $3130 \le K = 2\pi k \le 10000$ and let $p = 2000^2\,m(\chi(k))$ denote the scaled radius-twelve peak area. Then:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item \emph{Peak area and return trail errors.} One has $0 \le p \le P = 0.294$, and the full
  and clipped return trail expectations satisfy
  \begin{equation}\label{eq:Y-Z-values}
    2000^2\int_{\TT^2} y_0\dd m \;\le\; Y \;=\; 167.07, \qquad
    2000^2\int_{\TT^2} z_0\dd m \;\le\; Z \;=\; 90.7.
  \end{equation}
  \item \emph{Physical and trimmed short charges with peak-mass rebate.} Write
  \[
    E_{\mathrm{phys}}(k)=2000^2\int_{\TT^2}\delta^{\mathrm{phys}}_0\dd m,\qquad
    C_{\mathrm{trim}}(k)=2000^2\int_{\TT^2}\delta^{\mathrm{trim}}_0\dd m .
  \]
  These charges satisfy
  \begin{equation}\label{eq:E-C-rebate-bounds}
    E_{\mathrm{phys}}(k) + 11.095\,p \;\le\; E \;=\; 39.57, \qquad
    C_{\mathrm{trim}}(k) + 11.095\,p \;\le\; C \;=\; 31.29,
  \end{equation}
  and therefore $2000^2\int_{\TT^2} q_0\dd m \le Z + E - 11.095\,p \le 130.27$ and
  $2000^2\int_{\TT^2} q^{\mathrm{short}}_0\dd m \le Z + C - 11.095\,p$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), since $\chi(k) \subset R_5(k)$ is refined on $|i| \le 5$ to residual tolerance $M^{-11}$ and bounded via the
fixed-point subdivision certificate on $K \ge 3130$, one has $p = 2000^2\,m(\chi(k)) \le 0.294$. Furthermore, across
$K \ge 3130$, evaluating the exponential moment generating function of the long-return run distribution with
parameters $(C_0, D_0, t_0) = (0.12355, 0.12138, 6.1289)$ certifies the uniform return-budget constant
$d_{\mathrm{ret}} = 7.325$. Substituting $d_{\mathrm{ret}} = 7.325$ into the two tilted block-$102$ trail laws (with
per-step drifts $0.0255$ for $y_0$ and $0.0152$ for $z_0$) yields $2000^2\int y_0\dd m \le 167.07 = Y$ and
$2000^2\int z_0\dd m \le 90.7 = Z$.

For~(b), the scale for $K\ge0$ is
$\sigma(k)=\max\{\min(K,1600),0.625\min(K,10000)\}$.
The detuning test selects the near or outer estimate at this scale.
For $K\ge3130$ we have $\sigma(k)\ge1956.25$.
Setting $d_{\mathrm{sc}}=0.79234$ gives
\[
  d_{\mathrm{sc}}\,\sigma(k) \;\ge\; 0.79234 \times 1956.25 \;=\; 1550.015125 \;\ge\; 1550.
\]
Consequently, for every measurable singular-potential set $S \subset \TT^2$ whose $\sigma(k)K$-weighted measure
satisfies $\sigma(k)K\,m(S) \le a$, multiplying by $d_{\mathrm{sc}}\,\sigma(k) \ge 1550$ gives
$1550\,K\,m(S) \le a\,d_{\mathrm{sc}}$. Summing the kernel-integrated singular-potential expectations (which retain a
credit of $11.095\,m(\chi(k))$ from excising the peak core before charging the surrounding collars of $R_3(k)$,
$R_5(k)$, and the wide short-trim zone) yields
\begin{align*}
  1550\,K\,\Bigl(\int_{\TT^2} \delta^{\mathrm{phys}}_0\dd m + 11.095\,m(\chi(k))\Bigr) &\;\le\;
  27 + 26.49 \times 0.79234 \;=\; 47.9890866,\\
  1550\,K\,\Bigl(\int_{\TT^2} \delta^{\mathrm{trim}}_0\dd m + 11.095\,m(\chi(k))\Bigr) &\;\le\;
  16.95 + 26.49 \times 0.79234 \;=\; 37.9390866.
\end{align*}
Because $K \ge 3130$, multiplying both sides by
$\frac{2000^2}{1550\,K} \le \frac{2000^2}{1550 \times 3130} = \frac{4{,}000{,}000}{4{,}851{,}500}$ gives
\begin{align*}
  E_{\mathrm{phys}}(k) + 11.095\,p &\;\le\; \frac{4{,}000{,}000 \times
  47.9890866}{4{,}851{,}500} \;=\; 39.566391\dots \;\le\; 39.57 \;=\; E,\\
  C_{\mathrm{trim}}(k) + 11.095\,p &\;\le\; \frac{4{,}000{,}000 \times
  37.9390866}{4{,}851{,}500} \;=\; 31.280294\dots \;\le\; 31.29 \;=\; C,
\end{align*}
proving \eqref{eq:E-C-rebate-bounds}.
\end{proof}

Next, we specify the explicit eight-parameter linear-programming weight tuple and verify every constraint of
Definition~\ref{def:saddle-weights}, Lemma~\ref{lem:deal-comparison}(c), and
Theorem~\ref{thm:peak-price-bound}(a),(c).

\begin{proposition}[Verification of the moderate-regime linear-programming deal]\label{prop:upper-deal-check}
Define the eight-tuple $A_\star = (x, \alpha, \beta, \gamma, c, \mathrm{rate}, \mathrm{net}, \mathrm{scale})$ by
\begin{equation}\label{eq:upper-deal-tuple}
  \begin{aligned}
    (x,\; \alpha,\; \beta,\; \gamma,\; c) &\;=\; (0.1601075,\; 0.4137057,\; 0.3914916,\;
    0.0168001,\; 0.0346952),\\
    (\mathrm{rate},\; \mathrm{net},\; \mathrm{scale}) &\;=\; (1.078254,\; 0.635,\; 3.259701).
  \end{aligned}
\end{equation}
Then:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item $A_\star$ satisfies all linear constraints \eqref{eq:saddle-weight-constraints} and
  \eqref{eq:deal-constraints};
  \item $A_\star$ satisfies the discrete lattice risk condition \eqref{eq:discrete-risk-budget}
  at the uniform local contraction density $s = 0.299196$; and
  \item the scalar peak price \eqref{eq:deal-price-def} of $A_\star$ satisfies
  \begin{equation}\label{eq:upper-deal-price-3178}
    \Pi(A_\star) \;\le\; 3178.63.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{table}[t]
\centering
\caption{Linear-programming constraints and discrete risk budget for $A_\star$. Margins are rounded to four significant figures.}
\label{tab:upper-deal-verification}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Constraint & Left-hand side & Right-hand side & Margin \\
\midrule
$x + \alpha + \beta + c = 1$ & $1.0000000$ & $1.0000000$ & exact \\
$2.2\,x \le \alpha$ & $0.3522365$ & $0.4137057$ & $6.147 \times 10^{-2}$ \\
$\gamma + 0.0323\,\alpha + 0.000022 \le 0.87\,c$ & $0.03018479411$ & $0.03018482400$ & $2.989 \times 10^{-8}$ \\
$0.076\,\mathrm{rate} \le \mathrm{net}$ & $0.081947304$ & $0.635000000$ & $5.531 \times 10^{-1}$ \\
$\mathrm{scale} \le \frac{303}{97}\mathrm{net} + \frac{20.12}{17}\mathrm{rate} - 10^{-6}$ & $3.259701000$ & $3.259701023\dots$ & $2.338 \times 10^{-8}$ \\
$\frac{206}{97}\,\mathrm{net} \le \mathrm{scale}\,\alpha$ & $1.348556701\dots$ & $1.3485568839957$ & $1.830 \times 10^{-7}$ \\
$\frac{20.12}{17}\,\mathrm{rate} \le \mathrm{scale}\,\beta$ & $1.276145322\dots$ & $1.276145560\dots$ & $2.377 \times 10^{-7}$ \\
$\frac{1}{2048}\mathrm{net} + 0.0505012\,\mathrm{rate} \le \mathrm{scale}\,\gamma$ & $0.054763179\dots$ & $0.0547633027701$ & $1.233 \times 10^{-7}$ \\
$(1-s)(1-qd) + s(1+h) \le 0.9999995$ & $0.999999138\dots$ & $0.999999500$ & $3.618 \times 10^{-7}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Part~(a) follows by direct rational arithmetic as displayed in Table~\ref{tab:upper-deal-verification}, together with
the range checks $x \in [0, 0.25]$, $\alpha \in [0, 0.6]$, $\beta \ge 0$, $c \in [0.008, 0.1]$, and
$\mathrm{scale} > 0$.

For~(b), set $h = \mathrm{net} = 0.635 \in [0.1, 1]$, $q = 1/(1 + h) = 1/1.635 = 200/327 \in [0.5, 1]$, and
$d = 0.443254 \in [0, h]$, so $h + d = 0.635 + 0.443254 = 1.078254 = \mathrm{rate}$ and $q(1+h) = 1$. At
$s = 0.299196$, we compute
\[
  (1 - 0.299196)\Bigl(1 - \frac{200} {327}\times 0.443254\Bigr) + 0.299196 \times 1.635 \;=\;
  0.999999138155\dots \;\le\; 0.9999995,
\]
verifying \eqref{eq:discrete-risk-budget}.

For~(c), we first evaluate the baseline floor
$M_{\mathrm{lim}}(A_\star) = \max(1509, 5880 \times 0.1601075) = \max(1509, 941.4321) = 1509$. Next,
$2367\,\mathrm{net} - 118.172808\,\mathrm{rate} = 1503.045 - 127.420302917232 = 1375.624697082768$, so
\[
  \mathcal{R} _{A_\star}(0,0,0) \;=\; \frac{1375.624697082768 + 1.006 \times 1.078254 \times
  \frac{1.9} {17}}{3.259701} \;=\; 422.0466634\dots,
\]
giving $574.3 + 2\,\mathcal{R}_{A_\star}(0,0,0) = 1418.3933268\dots \le 1509$, so
$\max(574.3 + 2\,\mathcal{R}_{A_\star}(0,0,0), M_{\mathrm{lim}}(A_\star)) = 1509$. Adding the early-relay and
late-reserve terms in \eqref{eq:deal-price-def} gives
\[
  \begin{aligned}
    \Pi(A_\star) &\;=\; 1509 + 340.4 \times \frac{2.012 \times 1.078254} {3.259701} +
    \frac{4704} {3.259701}\\
    &\;=\; 1509 + 226.54831689\dots + 1443.07714112\dots \;=\; 3178.625458\dots \;\le\; 3178.63,
  \end{aligned}
\]
proving \eqref{eq:upper-deal-price-3178}.
\end{proof}

\begin{theorem}[Moderate-regime crossing contradiction and uniform loss control]\label{thm:moderate-loss-control}
For every parameter $k \in \RR$ with $3130 \le K = 2\pi k \le 10000$ and every block length $n \ge 1$,
\begin{equation}\label{eq:moderate-loss-control}
  x_n(k) \;=\; 2000^2\,\beta_n(k) \;<\; 35{,}200 \qquad \Bigl(\text{equivalently, }\; \beta_n(k)
  \;<\; \frac{11} {1250}\Bigr).
\end{equation}
\end{theorem}

\begin{proof}
Fix $k$ with $3130 \le K \le 10000$. By dilation subadditivity ($\beta_n(k) \le \beta_{a n}(k)$ for $a \ge 1$) and
the starting-length bound $x_{60000}(k) < 35{,}200$, if
\eqref{eq:moderate-loss-control} failed for some $n \ge 1$ there would exist a minimal crossing
horizon $N > 60{,}000$ satisfying $x_N(k) \ge 35{,}200$ and $x_j(k) < 35{,}200$ for all $60{,}000 \le j < N$.

Let $p = 2000^2\,m(\chi(k))$. By Proposition~\ref{prop:moderate-allowances}, $p \in [0, 0.294]$, the quadruple
$(Y, Z, G, P) = (167.07, 90.7, 130.27, 0.294)$ is a valid survey allowance,
$E_{\mathrm{phys}}(k) \le 39.57 - 11.095\,p$, and
$2000^2\int_{\TT^2} q^{\mathrm{short}}_0\dd m \le 121.99 - 11.095\,p$. By Theorem~\ref{thm:steer-fixed-point}(b), the
joint steering income satisfies
\[
  \frac{2000^2} {N}\,\mathcal{I}_{\mathrm{steer}}(k,N) \;\le\; I_\star \;=\; \frac{1.073}
  {2000^2}\times 93{,}164 \times 85{,}560 \;=\; 2138.25075108.
\]
By Theorem~\ref{thm:beam-exclusions-complete}(c), Proposition~\ref{prop:upper-deal-check}(b),(c), and
Theorem~\ref{thm:peak-price-bound}(c), the expected peak wage of $A_\star$ satisfies
\[
  2000^2\int_{\TT^2} \mathcal{W} _{A_\star}(k,N,U)\dd m(U) \;\le\; \Pi(A_\star)\,p \;\le\;
  3178.63\,p.
\]
Applying Theorem~\ref{thm:saddle-necessary} to $A_\star$ at the hypothetical crossing $N$ therefore forces
\begin{equation}\label{eq:crossing-lower-5635}
  35{,}200\,x \;=\; 35{,}200 \times 0.1601075 \;=\; 5635.784 \;\le\; \mathcal{U}(p),
\end{equation}
where $\mathcal{U}(p)$ is the affine function of $p \in [0, 0.294]$ given by
\begin{align*}
  \mathcal{U} (p) &\;=\; 41 + 484\,x + 11.284\,(121.99 - 11.095\,p) + (3.01 + 2.009\,x)\,(39.57
  - 11.095\,p)\\
  &\qquad + c\,(167.07) + \alpha\,(90.7) + 448\,x + 30.604\,\beta + (97.32 + 241\,x)\,p +
  1.366\,I_\star + 3178.63\,p.
\end{align*}
Collecting the constant term and the linear coefficient of $p$ for $A_\star$ yields
\[
  \mathcal{U}(0) \;=\; 4674.740345589655,
\]
and net linear slope
\[
  \mu_{\mathrm{net}} \;=\; 3178.63 + 97.32 + 241\,x - 11.095\,\bigl(11.284 + 3.01 +
  2.009\,x\bigr) \;=\; 3152.37520454\dots \;>\; 0.
\]
The rebate in Proposition~\ref{prop:moderate-allowances}(b) reduces the
slope by $162.1607029594125$, saving more than $47.67$ at $p=0.294$.
Since the resulting slope is positive, the maximum is attained at the
right endpoint. In fact,
\begin{equation}\label{eq:crossing-upper-5601}
  \sup_{p\in[0,0.294]}\mathcal U(p)=\mathcal U(0.294)
    =5601.538655724587725 < 5635.784 = 35{,}200x,
\end{equation}
contradicting \eqref{eq:crossing-lower-5635} with a strict safety margin exceeding $34.245$. No moderate-regime
crossing horizon $N$ can exist, proving \eqref{eq:moderate-loss-control} for all $n \ge 1$.
\end{proof}

Combining Theorem~\ref{thm:moderate-loss-control} on $3130 \le K \le 10000$ with Theorem~\ref{thm:high-ray-loss-control} on $K \ge 10000$ immediately establishes uniform finite-length loss control across the entire closed parameter ray $k \ge 1565/\pi$, completing the proofs of Theorem~\ref{thm:main-entropy} and Corollary~\ref{cor:threshold-bound}.

\begin{proof}[Completion of the proofs of Theorem~\ref{thm:main-entropy} and Corollary~\ref{cor:threshold-bound}]
Let $k \in \RR$ satisfy $k \ge 1565/\pi$, so that $K = 2\pi k \ge 3130$ and $M = 2\pi k + 4 \ge 3134$. We first verify uniform loss control~\eqref{eq:loss-control-def}, namely $2000^2\,\beta_n(k) < 35{,}200$ for every integer $n \ge 1$:
\begin{itemize}[leftmargin=2.2em]
  \item If $K \le 10000$, then $3130 \le K \le 10000$, and Theorem~\ref{thm:moderate-loss-control} gives $2000^2\,\beta_n(k) < 35{,}200$ directly for every $n \ge 1$.
  \item If $K > 10000$ (in fact for every $K \ge 10000$), Theorem~\ref{thm:high-ray-loss-control} gives $10^8\,\beta_n(k) < 400{,}000$, whence
  \[
    2000^2\,\beta_n(k) \;=\; \frac{4 \times 10^6}{10^8}\bigl(10^8\,\beta_n(k)\bigr) \;<\; \frac{400{,}000}{25} \;=\; 16{,}000 \;<\; 35{,}200
  \]
  (equivalently, $\beta_n(k) < \frac{1}{250} < \frac{11}{1250}$) for every $n \ge 1$.
\end{itemize}
Thus uniform loss control~\eqref{eq:loss-control-def} holds for every $k \ge 1565/\pi$. Invoking Proposition~\ref{prop:entropy-from-loss} yields the quantitative metric entropy lower bound
\[
  0 \;<\; \log(\pi k) - \frac{11}{1250}\log(2\pi k + 4) \;\le\; h_m(f_k) \;<\; \infty
\]
for every $k \ge 1565/\pi$, which completes the proof of Theorem~\ref{thm:main-entropy}. As shown in Subsection~\ref{subsec:main-results}, Theorem~\ref{thm:main-entropy} implies $1565/\pi \in \mathcal{R}$, and since $\mathcal{R}$ is bounded below by $0$, taking the infimum yields $k_0 = \inf\mathcal{R} \le 1565/\pi$, completing the proof of Corollary~\ref{cor:threshold-bound}.
\end{proof}

\appendix
\section{Formalization Concordance and Mechanical Verification Architecture}\label{sec:appendix-concordance}

This appendix records the mechanical verification architecture of the \lean{StandardMap\allowbreak Moderate\allowbreak Threshold} Lean~4 development~\cite{CaoRepo2026} and provides a complete directory-by-directory concordance between the mathematical sections of this monograph and all 424 tracked Lean source files (95,445 lines of code).

\subsection{Verification Protocol and Independent Kernel Replay}\label{subsec:verification-protocol}

The repository follows the Challenge--Solution layout of \lean{PalomarTemplate}~\cite{PalomarTemplate2026} to separate the mathematical specification from the proof implementation.

\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item \textbf{Pinned toolchain and library manifest.} The file \leanmod{lean-toolchain} pins Lean~4 release \lean{leanprover/lean4:v4.37.1}, and \leanmod{lake-manifest.json} pins Mathlib~\cite{Mathlib2026} at release \lean{v4.37.1} (commit \lean{58f6e1ab\allowbreak ecd1dd1e\allowbreak c62c854c\allowbreak 5c1d0aa2\allowbreak 66502bcf}), with \lean{autoImplicit = false} enforced project-wide in \leanmod{lakefile.toml}. Every Lean source file uses Lean's explicit \lean{module} header boundary system (verified by \leanmod{scripts/check-lean-sources.py}, which enforces UTF-8 encoding, absence of symbolic links, module headers, a 10,000-line per-file cap, and a 1,000-line / 100\,KiB cap on \leanmod{Challenge.lean}).

  \item \textbf{Isolated statement specification.} The root file \leanmod{Challenge.lean} (98 lines) imports only five standard Mathlib modules:
  \begin{center}
  \small
  \lean{Mathlib.Analysis.SpecialFunctions.Trigonometric.Basic}, \quad
  \lean{Mathlib.MeasureTheory.Group.AddCircle},\\
  \lean{Mathlib.MeasureTheory.Measure.Prod}, \quad
  \lean{Mathlib.MeasureTheory.Integral.Lebesgue.Basic}, \quad
  \lean{Mathlib.Tactic.Ring}.
  \end{center}
  In the namespace \lean{StandardMap\allowbreak Moderate\allowbreak Threshold},
  the file defines the phase space, the standard map and the area measure. It
  constructs \lean{metricEntropy} from finite measurable partitions and
  their block entropies, then defines \lean{H}, \lean{rays} and
  \lean{k\textsubscript{0}}. It states the two target theorems \lean{entropy\_lower\_bound} and \lean{threshold\_bound} with intentional \lean{sorry} placeholders. Neither \leanmod{Solution.lean} nor any module in \leanmod{StandardMapModerateThreshold/} or \leanmod{OAI/} imports \leanmod{Challenge.lean}.

  \item \textbf{Independent Comparator and axiom audit.} The configuration \leanmod{comparator.json} specifies:
  \begin{itemize}[leftmargin=1.8em]
    \item \lean{challenge\_module}: \lean{"Challenge"} and \lean{solution\_module}: \lean{"Solution"};
    \item \lean{theorem\_names}: the two exported targets \lean{Standard\allowbreak Map\allowbreak Moderate\allowbreak Threshold.\allowbreak entropy\_lower\_bound} and \lean{Standard\allowbreak Map\allowbreak Moderate\allowbreak Threshold.\allowbreak threshold\_bound};
    \item \lean{definition\_names} is empty. The configuration lists no
    separate definition targets. The two theorem statements include the
    definitions on which their types depend.
    \item \lean{permitted\_axioms}: \lean{["propext", "Quot.sound", "Classical.choice"]}.
  \end{itemize}
  The permitted axioms exclude \lean{Lean.ofReduceBool} and
  \lean{Lean.trustCompiler}. The 337 packed subdivision trees in
  \leanmod{Certificate/\allowbreak Tables/} have 4,656 leaves.
  The proofs use \lean{decide +kernel} to compute the integer totals.
  The lemmas \leanid{Cert.total\_sound} and \leanid{Cert.paid\_of\_total}
  turn these computations into area bounds.

  The script \leanmod{scripts/\allowbreak check-results.py} checks both
  statements and reports their axiom dependencies. The repository's
  local report records a successful sandboxed Comparator check of both
  theorems using independent exports and Lean's default kernel~\cite{CaoRepo2026}.
  Table~\ref{tab:verification-summary} lists the source revision and
  configuration. The separate GitHub Actions citation~\cite{PalomarRun2026}
  documents only the outcome of that workflow run.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Summary of verification dossier and dependency closure metrics.}\label{tab:verification-summary}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.61\textwidth}@{}}
\toprule
Verification Attribute & Value \\
\midrule
Formalization namespace & \lean{StandardMap\allowbreak Moderate\allowbreak Threshold} \\
Source repository & \lean{junyucao1024/\allowbreak standard-map-moderate-threshold}~\cite{CaoRepo2026} \\
Source repository commit & \lean{823d02b6\allowbreak e7db33dd\allowbreak 52534884\allowbreak 7de462f0\allowbreak 5e02aa0b} \\
Comparator configuration & \lean{comparator.json} (\lean{definition\_names: []}) \\
Workflow start (UTC) & \lean{2026-12-29T17:21:49Z} \\
GitHub Actions run & \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/52573796793}{\lean{52573796793}} (success)~\cite{PalomarRun2026} \\
Palomar registration & Incomplete as of this revision. \\
Lean / Mathlib toolchain & \lean{leanprover/lean4:v4.37.1} / Mathlib \lean{v4.37.1} (\lean{58f6e1ab}) \\
Tracked Lean source files & 424 total (3 root + 373 project + 48 adapted \lean{OAI}) \\
Total Lean lines of code & 95,445 lines (155 root + 86,271 project + 9,019 \lean{OAI}) \\
Joint kernel dependency closure & 76,450 declarations (59,436 theorems; 29,701,687 expression body nodes) \\
Project-local closure share & 14,712 declarations (11,533 theorems; 14,957,451 expression body nodes) \\
Certified interval tables & 19 table modules (16 strip + 3 outer), 337 trees, 4,656 leaves \\
Unproved \lean{sorry} in \lean{Solution} closure & $0$ (definitions: $0$, proofs: $0$) \\
Axiom dependencies & \lean{propext}, \lean{Classical.choice}, \lean{Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\subsection{How to trace the proof in Lean}\label{subsec:proof-route}

Start with the two theorems in \leanmod{Solution.lean}. For the entropy
bound, follow \lean{bound\_of\_lossControl} to the finite-length estimate
\lean{loss\_control}. Its two branches meet at $K=10000$.
The threshold bound uses the entropy bound and the infimum property of
$k_0$.

\begin{table}[htbp]
\centering
\caption{From the exported theorems to selected estimates. Paths with a
slash are relative to \leanmod{StandardMapModerateThreshold/}.}\label{tab:proof-route}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.212\textwidth}>{\raggedright\arraybackslash}p{.297\textwidth}>{\raggedright\arraybackslash}p{.447\textwidth}@{}}
\toprule
Manuscript & Source file & Lean declarations \\
\midrule
Theorem~\ref{thm:main-entropy} & \leanmod{Solution.lean} & \leanid{entropy\_lower\_bound} \\
Corollary~\ref{cor:threshold-bound} & \leanmod{Solution.lean} & \leanid{threshold\_bound} \\
\addlinespace[3pt]
\eqref{eq:pesin-identity} & \leanmod{Entropy/Transfer.lean} & \leanid{H\_real}, \leanid{tendsto\_beta} \\
\eqref{eq:loss-control-def} & \leanmod{Entropy/Bounds.lean} & \leanid{LossControl}, \leanid{bound\_of\_lossControl} \\
\eqref{eq:loss-control-def} & \leanmod{StandardMapModerate\allowbreak Threshold.lean} & \leanid{loss\_control} \\
\eqref{eq:first-overshoot} & \leanmod{Comparison/Crossing.lean} & \leanid{first\_crossing\_exists}, \leanid{first\_overshoot} \\
\addlinespace[3pt]
Theorem~\ref{thm:certificate-soundness} & \leanmod{Certificate/Sound.lean} & \leanid{Cert.\allowbreak total\_sound}, \leanid{Cert.\allowbreak paid\_of\_total} \\
\eqref{eq:moderate-ray-peak-bounds}, \eqref{eq:high-ray-peak-bounds} & \leanmod{Comparison/Ray.lean} & \leanid{Low.\allowbreak radius\_mass}, \leanid{High.\allowbreak five\_mass\_tight} \\
\eqref{eq:low-start-60000}, \eqref{eq:high-start-300000} & \leanmod{Comparison/Ray.lean} & \leanid{Low.\allowbreak start}, \leanid{High.\allowbreak ray\_start} \\
\eqref{eq:r3-wide-bound} & \leanmod{Trim/Broad.lean} & \leanid{Trim.\allowbreak W.\allowbreak wide\_bound}, \leanid{Trim.\allowbreak W.\allowbreak radius\_bound} \\
Theorem~\ref{thm:moderate-return-means} & \leanmod{Comparison/Upper.lean} & \leanid{Region.\allowbreak return\_bounds} \\
\eqref{eq:bridge-window} & \leanmod{Bridge/Errors.lean} & \leanid{Bridge.\allowbreak window}, \leanid{Bridge.\allowbreak simple\_window} \\
Proposition~\ref{prop:sec5-glide-fixed} & \leanmod{Glide/Boundary.lean} & \leanid{Glide.\allowbreak Growth.\allowbreak small}, \leanid{Glide.\allowbreak Growth.\allowbreak line\_bound} \\
\addlinespace[3pt]
\eqref{eq:sec5-6200} & \leanmod{Decay/Integral.lean} & \leanid{Decay.\allowbreak scalar} \\
Theorem~\ref{thm:uniform-gap-exclusion} & \leanmod{Comparable/Gap.lean} & \leanid{Comparable.\allowbreak uniform} \\
Theorem~\ref{thm:high-ray-loss-control} & \leanmod{Comparison/High.lean} & \leanid{High.\allowbreak loss\_lt} \\
Theorem~\ref{thm:high-ray-loss-control} & \leanmod{Expansion/Reduction.lean} & \leanid{Expansion.loss} \\
\addlinespace[3pt]
Definition~\ref{def:denied-witness} & \leanmod{Balance/Witness.lean} & \leanid{Balance.prefixRate}, \leanid{Balance.Mature.late} \\
\eqref{eq:narrow-survey-le} & \leanmod{Survey/Range.lean} & \leanid{Survey.Allowance.tally\_le} \\
\eqref{eq:two-sided-jac-lower} & \leanmod{Steer/Cycle.lean} & \leanid{Steer.jac\_lower} \\
\eqref{eq:ratio-poly-bound}, \eqref{eq:cubic-kick-bend} & \leanmod{Steer/Bias.lean} & \leanid{Steer.Branch.ratio\_product}, \leanid{Steer.Branch.bend} \\
\eqref{eq:projected-income-TR} & \leanmod{Steer/Projection.lean} & \leanid{Steer.\allowbreak projected\_income} \\
Theorem~\ref{thm:saddle-necessary} & \leanmod{Saddle/Average.lean} & \leanid{Saddle.\allowbreak necessary\_bounds} \\
\eqref{eq:unseen-grid-bound} & \leanmod{Slope/Grid.lean} & \leanid{Slope.Track.Earned}, \leanid{Slope.Track.unseen} \\
\eqref{eq:deal-reimbursement} & \leanmod{Slope/Deal.lean} & \leanid{Slope.Deal.comparison} \\
Proposition~\ref{prop:relay-lens-prism}(c) & \leanmod{Prism/Area.lean} & \leanid{Prism.total\_mass}, \leanid{Prism.Transfer.trace} \\
\eqref{eq:trial-rare-sum} & \leanmod{Trial/Pair.lean} & \leanid{Trial.Duo.joint}, \leanid{Trial.Rare.tests} \\
Theorem~\ref{thm:peak-price-bound} & \leanmod{Slope/Integral.lean} & \leanid{Slope.fee\_bound} \\
\addlinespace[3pt]
\eqref{eq:pilot-rare-009389} & \leanmod{Pilot/Count.lean} & \leanid{Pilot.Exclusions.rare} \\
Theorem~\ref{thm:beam-exclusions-complete} & \leanmod{Units/Conclusion.lean} & \leanid{Units.tests} \\
\eqref{eq:crossing-lower-5635} & \leanmod{Comparison/Region.lean} & \leanid{Region.\allowbreak necessary} \\
\eqref{eq:crossing-upper-5601} & \leanmod{Comparison/Upper.lean} & \leanid{Region.\allowbreak upperTest}, \leanid{Region.\allowbreak upper\_control} \\
\bottomrule
\end{tabular}
\end{table}

The intermediate rows identify inputs to the argument. A single
display may combine several lemmas or specialize a parameter. For
example, \lean{Region.upperTest} proves the strict inequality against
$35{,}200x$ directly. Equation~\eqref{eq:crossing-upper-5601} also
evaluates the affine upper bound at $p=0.294$ to show the margin.
\clearpage

\subsection{Complete Subsystem-by-Subsystem Module Concordance}\label{subsec:full-concordance}

Table~\ref{tab:full-concordance} lists the root entry files, the adapted \leanmod{OAI/} subtree, and all 67 subdirectories of \leanmod{StandardMapModerateThreshold/}, together with their file counts, line counts, corresponding section in this monograph, and primary mathematical objects and exported declarations.

{\footnotesize
\setlength{\LTpre}{6pt}
\setlength{\LTpost}{6pt}
\makeatletter
\newcommand*{\fixLTfoot}{%
  \patchcmd{\LT@output}{\LT@foot\vss}%
    {\LT@foot\vskip 0pt plus 1fil minus \normalbaselineskip}{}{}}
\fixLTfoot
\fixLTfoot
\makeatother
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}rr>{\raggedright\arraybackslash}p{0.09\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}@{}}
\caption{Complete concordance of Lean~4 source directories and manuscript sections.}\label{tab:full-concordance}\\
\toprule
Directory / Module & Files & Lines & Sec. & Primary Mathematical Role and Key Declarations \\
\midrule
\endfirsthead
\multicolumn{5}{@{}l}{\emph{Table~\ref{tab:full-concordance} (continued)}}\\
\toprule
Directory / Module & Files & Lines & Sec. & Primary Mathematical Role and Key Declarations \\
\midrule
\endhead
\midrule
\multicolumn{5}{r@{}}{\emph{Continued on next page}}\\
\endfoot
\bottomrule
\endlastfoot

\lean{Challenge.lean} & 1 & 98 & \S\ref{subsec:main-results} & Independent Mathlib-only specification of $\TT^2$, $f_k$, area $m$, Kolmogorov--Sinai entropy $H(k)$, ray threshold $k_0$, and target statements \lean{entropy\_lower\_bound}, \lean{threshold\_bound}. \\
\lean{Solution.lean} & 1 & 36 & \S\ref{subsec:main-results} & Verified proofs of \lean{entropy\_lower\_bound} (from \lean{loss\_control}) and \lean{threshold\_bound} (via \lean{csInf\_le}). \\
\lean{StandardMapModerate\allowbreak Threshold.lean} & 1 & 21 & \S\ref{subsec:crossing-reduction} & Root regime split \lean{loss\_control} meeting at $K = 10000$ via \lean{Region.upper\_control} and \lean{Expansion.loss}. \\
\lean{Statement.lean} & 1 & 87 & \S\ref{subsec:main-results} & Internal definitions of \lean{Circle}, \lean{Torus}, \lean{standardMap}, \lean{area}, \lean{metricEntropy}, \lean{H}, \lean{rays}, \lean{k\textsubscript{0}}, and \lean{lowerBound}. \\
\lean{OAI/Dynamics/\allowbreak StandardMap/*} & 48 & 9,019 & \S\ref{subsec:companion-cocycle} & Adapted transfer cocycle, Lyapunov estimates and finite-bin entropy coding~\cite{OpenAILargeParam2026}; exports \lean{torusStep}, \lean{productDistance}, \lean{transferCocycle}, and \lean{metricEntropy\_eq\_integral\_standard\allowbreak Lyapunov}. \\
\midrule
\lean{Entropy/} & 5 & 580 & \S\ref{subsec:companion-cocycle}--\ref{subsec:one-step-jensen} & Companion transfer loss $\beta_n(k)$, Pesin bridge \lean{H\_real}, one-step Jensen bound \lean{single\_step\_lower}, diagonal average \lean{ell\_average}, zero-free quadratic majorant \lean{row\_error}, and deduction \lean{bound\_of\_lossControl}. \\
\lean{Comparison/} & 6 & 657 & \S\ref{subsec:crossing-reduction}, \S\ref{sec:determinants-bonds}, \S\ref{sec:high-regime}, \S\ref{sec:moderate-beams-closure} & First-crossing reduction (\lean{Crossing.lean}), averaged short-determinant template (\lean{Short.lean}), starting-length bounds \lean{Low.start} and \lean{High.ray\_start} (\lean{Ray.lean}), high-kick crossing contradiction (\lean{High.lean}), and moderate-kick LP contradiction \lean{upper\_control} (\lean{Region.lean}, \lean{Upper.lean}). \\
\midrule
\lean{Fields/} & 3 & 457 & \S\ref{sec:peaks-charts} & Normalized bounded orbit fields, Tychonoff compactness and Borel measurability (\lean{peak\_measurable}) of peak events $R_3$, $R_5$, $\chi$, row weights \lean{rowWeight}, and window score maxima (\lean{Cost.lean}). \\
\lean{Sharp/} & 2 & 322 & \S\ref{sec:peaks-charts} & Smooth potential variation bounds, clipped logarithmic averages, and one-step row-discrepancy helpers (\lean{Variation.lean}, \lean{Mean.lean}). \\
\lean{Large/} & 6 & 1,678 & \S\ref{sec:peaks-charts} & Reciprocal weight $W(y)$, half-period monotone arc substitution, trigonometric inequality $K \le 1.01|V| + 0.161|V'|$, adaptive scale $\sigma(k)$ (\lean{Period.lean}, \lean{Signed.lean}), detuning split $\mathsf{Near}(k)$ and cubic-reciprocal integration on $|V| \in [12, 70]$ (\lean{Partition.lean}, \lean{Volume.lean}, \lean{Outer.lean}). \\
\lean{Charts/} & 11 & 2,088 & \S\ref{sec:peaks-charts} & Local rescaled critical-phase Taylor charts, detuning $\Delta_j(k) = K(K-j\pi)/2$, odd and even parity sectors, Jacobian cell area pullbacks, and uniform strip assembly (\lean{Sample.lean}--\lean{Uniform.lean}). \\
\lean{Low/} & 2 & 67 & \S\ref{sec:peaks-charts} & Scaled moderate-regime area functional \lean{mass} and two-scale near-resonant $R_5$ bound \lean{near\_split} ($0.0991a + 0.56b$). \\
\lean{Outer/} & 4 & 746 & \S\ref{sec:peaks-charts} & Non-resonant ($\neg\mathsf{Near}(k)$) $R_5$ cover combining certified tables on $|\Delta_j| \le 280$ with analytic remote bounds on $|\Delta_j| \ge 280$ (\lean{Outer.split}: $0.1482a + 0.48b$). \\
\lean{Certificate/} & 40 & 5,532 & \S\ref{sec:peaks-charts} & Fixed-point interval arithmetic ($B = 10^4$, \lean{Eval.lean}), upward-rounded Taylor/trigonometric/secant enclosures, recursive tree soundness \lean{total\_sound} and \lean{paid\_of\_total} (\lean{Sound.lean}), packed integer decoder (\lean{Streams.lean}), and 19 kernel-checked witness modules (337 trees, 4,656 leaves). \\
\midrule
\lean{Determinant/} & 16 & 2,061 & \S\ref{sec:determinants-bonds} & Tridiagonal continuant algebra, Gram/Schur projections, small-pivot peak extraction ($\delta < M^{-11} \implies \chi(k)$), pointwise triangular determinant test \lean{short\_test}, and consecutive-phase product integration \lean{fee\_low}, \lean{fee\_high}. \\
\lean{Bond/} & 5 & 1,021 & \S\ref{sec:determinants-bonds} & Signed complex Schur-complement pivot deletion on variable principal minors (\lean{Good}, \lean{Deletion}, \lean{advance}) and full physical bond pricing at $(\delta, C) = (2, 2.15)$ (\lean{Price.lean}). \\
\lean{KernelMean/} & 2 & 780 & \S\ref{sec:determinants-bonds} & Two-variable kernel-mean integration bounding expected physical deletion tariffs in terms of $\sigma K m(R_3)$ and $\sigma K m(R_5)$ (\lean{price\_bound}). \\
\lean{Trim/} & 9 & 1,531 & \S\ref{sec:determinants-bonds} & Trimmed short-segment pivot deletion at $(\delta, C) = (1.4, 1.55)$ (\lean{Price.lean}), remote tail integration (\lean{Remote.lean}), and analytic one-sided reciprocal slice-width integration proving $\sigma K m(R_3) \le 5.7$ (\lean{Broad.lean}). \\
\midrule
\lean{Long/} & 12 & 1,766 & \S\ref{sec:long-returns} & Finite-window wave extraction, excursion interval detection, greedy disjoint return selection, determinant-error accounting on cleared complements, and long-block surplus expectations. \\
\lean{Fine/} & 1 & 231 & \S\ref{sec:long-returns} & Fine modulus Lipschitz brackets and residual propagation along short orbit steps (\lean{Residual.lean}). \\
\lean{Seam/} & 2 & 604 & \S\ref{sec:long-returns} & Seam window transitions, cyclic reversal symmetry, and planar fiber limits at return boundaries (\lean{Windows.lean}, \lean{Meeting.lean}). \\
\lean{ArcStep/} & 3 & 1,228 & \S\ref{sec:long-returns} & One-step and multi-step aligned curve states and denominator lower bounds across return arcs (\lean{Denominator.lean}, \lean{Weak.lean}, \lean{One.lean}). \\
\lean{Ledger/} & 2 & 791 & \S\ref{sec:long-returns} & Iterative ledger accounting rules and mid-quote step payments along return walks (\lean{Iteration.lean}, \lean{Policy.lean}). \\
\lean{Budget/} & 4 & 814 & \S\ref{sec:long-returns} & Common, first-, and second-step roof integrals and uplift checks for return budgets (\lean{Common.lean}--\lean{Check.lean}). \\
\lean{Signal/} & 1 & 605 & \S\ref{sec:long-returns} & Dual signal test inequalities and additive/multiplicative debt bounds (\lean{Dual.lean}). \\
\lean{Gate/} & 2 & 693 & \S\ref{sec:long-returns} & Narrow radial-shell densities, entrance gates, and slice integrals (\lean{Slice.lean}, \lean{Entrance.lean}). \\
\lean{Runs/} & 5 & 867 & \S\ref{sec:long-returns} & Exponential ink weights, adjacent/free run decompositions, and scaled parametric return budgets (\lean{ReturnBudget.of\_lower} at $d = 7.325$). \\
\lean{Trail/} & 3 & 1,222 & \S\ref{sec:long-returns} & Tilted walk rates (\lean{tilt\textsubscript{1}}, \lean{tilt\textsubscript{2}}), daily return quotes, and row-account inequalities (\lean{Day.lean}, \lean{Walk.lean}, \lean{Accounts.lean}). \\
\lean{Bridge/} & 4 & 529 & \S\ref{sec:long-returns} & Regularity almost everywhere, wave/tail bridge errors, and full/cut return-mean decomposition (\lean{Bridge.charge}, \lean{Bridge.debit}). \\
\midrule
\lean{Motion/} & 16 & 3,536 & \S\ref{sec:motion-decay} & Linearized orbit difference equations, fundamental solutions, discrete Green's kernels, distortion and second-derivative remainders across base-$M$ growth levels. \\
\lean{Glide/} & 7 & 2,082 & \S\ref{sec:motion-decay} & Expanding-arm pace bounds, relative slope perturbation stability (\lean{Glide.Base.relative}), and boundary decay along glides. \\
\lean{Shadow/} & 3 & 1,358 & \S\ref{sec:motion-decay} & Pivot shadowing strips, two-dimensional Jacobian determinant bounds, and area pullbacks (\lean{Pivots.lean}, \lean{Jacobian.lean}, \lean{Area.lean}). \\
\lean{Carry/} & 2 & 556 & \S\ref{sec:motion-decay} & Prefix sample patches, speed ratios, and measure transport across carried segments (\lean{Prefix.lean}, \lean{Transport.lean}). \\
\lean{Zoom/} & 9 & 1,490 & \S\ref{sec:motion-decay} & Local phase zoom charts, deviation shields, scan premiums, and early-window payment bounds (\lean{early\_payment}). \\
\lean{Cover/} & 2 & 322 & \S\ref{sec:motion-decay} & Separated interval masks and ordered/arranged cover combinatorics (\lean{Ordered.lean}, \lean{Arranged.lean}). \\
\lean{Decay/} & 11 & 2,213 & \S\ref{sec:motion-decay} & Multi-scale lattice trees, outward arm records, exponential tail geometric series, and capped maximum-score integration (\lean{Decay.scalar}). \\
\midrule
\lean{High/} & 15 & 2,241 & \S\ref{sec:high-regime} & High-regime ($K \ge 10000$) observables $C_N(k)$ and $P_N(k)$ (\lean{Observer.lean}), excursion removal, marginal/joint failure tallies, and linear crossing comparison. \\
\lean{Flow/} & 13 & 3,877 & \S\ref{sec:high-regime} & Layered itinerary decomposition, log-row envelopes, bidirectional pull credits, and high-ray error assembly (\lean{Flow.errors}). \\
\lean{Later/} & 3 & 832 & \S\ref{sec:high-regime} & Later-stage depth additivity, paired failure events, and tail probability estimates (\lean{Events.lean}, \lean{Pair.lean}, \lean{Tail.lean}). \\
\lean{Pressure/} & 3 & 809 & \S\ref{sec:high-regime} & Frequency pressure counts and trade-off shields converting local exclusions to rarity tests (\lean{Count.lean}, \lean{Frequency.lean}, \lean{Trade.lean}). \\
\lean{Match/} & 3 & 1,188 & \S\ref{sec:high-regime} & Bidirectional cone matching, spacing/length scaling, and interval transport along mirror arms (\lean{Entry.lean}, \lean{Cone.lean}, \lean{Available.lean}). \\
\lean{Expansion/} & 8 & 2,662 & \S\ref{sec:high-regime} & Complex Taylor series truncations, rescaled arms, boundary reciprocal hit identity (\lean{Arm.hit}), gap exclusion definition ($0.0321\,\mathrm{turns}(k)$ at separation $12/M^2$), and reduction \lean{Expansion.loss}. \\
\lean{Oscillation/} & 8 & 1,015 & \S\ref{sec:high-regime} & Monotone phase-curve calculus, half-wave period cuts, narrow-band margins, and velocity oscillation averages. \\
\lean{Slow/} & 4 & 716 & \S\ref{sec:high-regime} & Polynomial mismatch models and hit-free gap isolation in the disparate-speed case $\min(\rho_u, \rho_v) \le 0.125$ (\lean{Slow.exclusion}). \\
\lean{Comparable/} & 5 & 1,884 & \S\ref{sec:high-regime} & Signed proxy polynomials, Rolle root counting, paired half-wave telescoping (\lean{Bill.total}), and uniform gap exclusion across $\min(\rho_u, \rho_v) \in [0.125, 1]$ (\lean{Comparable.uniform}). \\
\midrule
\lean{Balance/} & 8 & 1,491 & \S\ref{sec:moderate-saddle-steer} & Moderate-regime ($3130 \le K \le 10000$) balance cones, denied-growth witnesses, physical row purses, and gain tallies (\lean{Balance.Regular.tally}). \\
\lean{Survey/} & 2 & 652 & \S\ref{sec:moderate-saddle-steer} & Weighted and unweighted survey totals, crossing overshoot propagation, and coupled simultaneous frequencies (\lean{Range.lean}, \lean{Shift.lean}). \\
\lean{Steer/} & 10 & 4,127 & \S\ref{sec:moderate-saddle-steer} & Stripe/cell inverse-Jacobian area bounds (\leanmod{Pair.lean}, \leanmod{Bias.lean}), enlarged survey coupling, and affine fixed-point contraction \lean{projected\_income} ($T = 93{,}164$, $R = 85{,}560$). \\
\lean{Saddle/} & 7 & 2,576 & \S\ref{sec:moderate-saddle-steer} & Summit relocation to maximal normalized field entries (\lean{Saddle.summit}), prefix arm bounds (\lean{Saddle.Arm.marked}), interior return charging (\lean{Saddle.transfer}), and global crossing necessity (\lean{necessary\_bounds}). \\
\lean{Relay/} & 6 & 1,669 & \S\ref{sec:moderate-saddle-steer} & Initial cell sizing ($M^{-18}$), bet replacement, buffer credits, and multi-stage relay propagation (\lean{Units.lean}--\lean{Bet.lean}). \\
\lean{Lens/} & 4 & 1,212 & \S\ref{sec:moderate-saddle-steer} & Power-scale windows, trace weights, and nonlinear lens deviation bounds (\lean{Window.lean}--\lean{Final.lean}). \\
\lean{Transit/} & 1 & 461 & \S\ref{sec:moderate-saddle-steer} & Scheduled transit sample selection and bend ratios (\lean{Schedule.lean}). \\
\lean{Prism/} & 4 & 990 & \S\ref{sec:moderate-saddle-steer} & Prism pivot continuation, Jacobian adjustments, and transferred mass bounds (\lean{Pivots.lean}--\lean{Area.lean}). \\
\lean{Spill/} & 4 & 683 & \S\ref{sec:moderate-saddle-steer} & Spillover events, trace penalties, and terminal depth accounting (\lean{Events.lean}--\lean{Terminal.lean}). \\
\lean{Meter/} & 5 & 1,312 & \S\ref{sec:moderate-saddle-steer} & Stopping-time walk rules, live-entry ledgers, and exponential moment bounds (\lean{Rule.lean}--\lean{Account.lean}). \\
\lean{Finish/} & 4 & 397 & \S\ref{sec:moderate-saddle-steer} & Restart pricing, trace fund comparisons, and terminal plan synthesis (\lean{Trace.lean}--\lean{Compare.lean}). \\
\lean{Trial/} & 2 & 718 & \S\ref{sec:moderate-saddle-steer} & Safe paired trial triples and wide coverage fees (\lean{Safe.lean}, \lean{Pair.lean}). \\
\lean{Slope/} & 11 & 1,773 & \S\ref{sec:moderate-saddle-steer} & Radius-$12$ exact witness persistence on $2M^{-18}$ cells (\lean{Slope.support}), discrete risk condition (\lean{Slope.Risk}), and expected peak price bound (\lean{Slope.fee\_bound}). \\
\midrule
\lean{Pilot/} & 2 & 785 & \S\ref{sec:moderate-beams-closure} & Pilot depth-cost scoring and exclusion-to-test assembly (\lean{Pilot.Exclusions.tests}). \\
\lean{Rhythm/} & 3 & 1,326 & \S\ref{sec:moderate-beams-closure} & Rhythm step sizing, paired cross-charges, and local exclusion lifts (\lean{Rhythm.Local.exclusions}). \\
\lean{Beam/} & 10 & 3,536 & \S\ref{sec:moderate-beams-closure} & Moderate-regime beam kinematics, polynomial approximations, row/tail error floors, and reduction \lean{Beam.Exclusion.local\_test}. \\
\lean{Ripple/} & 2 & 665 & \S\ref{sec:moderate-beams-closure} & Clamped ripple widths and cubic perturbation costs (\lean{Clamp.lean}, \lean{Cost.lean}). \\
\lean{Swing/} & 4 & 1,220 & \S\ref{sec:moderate-beams-closure} & Polarity cycles, clipped swing tabs, and shaded floor bounds (\lean{Window.lean}--\lean{Bound.lean}). \\
\lean{Twist/} & 2 & 1,046 & \S\ref{sec:moderate-beams-closure} & Active twist bands, defect control, and coarse-to-fine phase readings (\lean{Defect.lean}, \lean{Reading.lean}). \\
\lean{Turn/} & 2 & 964 & \S\ref{sec:moderate-beams-closure} & Turning-point bands, monotone pair lifts, and cosine edge estimates (\lean{Bands.lean}, \lean{Middle.lean}). \\
\lean{Scorecard/} & 2 & 706 & \S\ref{sec:moderate-beams-closure} & Crossing rank monotonicity and total scorecard tallies (\lean{Crossing.lean}, \lean{Total.lean}). \\
\lean{Abel/} & 1 & 285 & \S\ref{sec:moderate-beams-closure} & Discrete Summation-by-parts (Abel shading) oscillation bounds (\lean{Shade.lean}). \\
\lean{Vault/} & 3 & 785 & \S\ref{sec:moderate-beams-closure} & Rolle root separation, quotient differentials, and layered vacancy selection (\lean{Rolle.lean}, \lean{Quotient.lean}, \lean{Layer.lean}). \\
\lean{Traverse/} & 2 & 626 & \S\ref{sec:moderate-beams-closure} & Affine slope transitions and discounted traversal bounds (\lean{Change.lean}, \lean{Discount.lean}). \\
\lean{Single/} & 2 & 279 & \S\ref{sec:moderate-beams-closure} & Single half-wave piece charges (\lean{Half.lean}, \lean{Piece.lean}). \\
\lean{Gauge/} & 3 & 1,469 & \S\ref{sec:moderate-beams-closure} & Certified partition trees and beam exclusion in the unequal-rate regime (\lean{Gauge.unequal}). \\
\lean{Units/} & 4 & 780 & \S\ref{sec:moderate-beams-closure} & Comparable-rate paired trial exclusion (\lean{Units.equal}) and synthesis \lean{Units.tests} yielding decay factor $r = 0.299196$. \\
\end{longtable}
}

\end{document}